\documentclass[11pt,letterpaper]{article}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{mathrsfs}
\usepackage[margin=1.05in]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{paperlink}{RGB}{0,0,114}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linktoc=all,linkcolor=paperlink,
 citecolor=paperlink,urlcolor=paperlink,pdfstartview=Fit,
 pdftitle={A geometric Eyring--Kramers formula for kinetic Langevin operators with Lipschitz potentials},pdfauthor={Benny Avelin and Marçal Font}}
\usepackage{enumitem}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\l@section}{\addvspace{1.0em \@plus\p@}}{\addvspace{0.4em \@plus\p@}}{}{}
\makeatother
\setlist[enumerate]{leftmargin=2.25em,itemsep=0.25em,topsep=0.35em}
\usepackage{fancyhdr}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{assumption}[theorem]{Assumption}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Hh}{\mathcal H}
\newcommand{\Lop}{\mathcal L}
\newcommand{\muE}{\mu_\eps}
\newcommand{\ind}{\mathbf1}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\N}{\mathcal N}
\DeclareMathOperator{\capa}{cap}
\DeclareMathOperator{\diver}{div}
\newcommand{\nvec}{\mathbf n}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\loc}{loc}
\title{A geometric Eyring--Kramers formula for kinetic Langevin operators with Lipschitz potentials}
\author{Benny Avelin \and Marçal Font}
\date{}
\begin{document}
\maketitle

\begin{abstract}
  We prove a geometric characterization of the Eyring--Kramers formula for the mean hitting time of the kinetic Langevin equation, for locally Lipschitz double-well potentials with at least quadratic growth at infinity.
  We show a dichotomy in the geometric characterization of the capacity, determined by whether the saddle is cusp shaped (subquadratic) or if it is quadratic or flatter.
  The geometric characterization we obtain is a kinetic analogue of the geometric characterization of Avelin, Julin and Viitasaari for the overdamped case. The proofs use only PDE methods.
\end{abstract}

\setcounter{tocdepth}{2}
\begingroup
\small
\setlength{\baselineskip}{11pt}
\tableofcontents
\endgroup

\section{Introduction}\label{sec:introduction}

In this paper we study the metastable mean hitting times for the kinetic Langevin equation
\begin{equation} \label{eq:kinetic}
  \begin{aligned}
    \dd P_t & = -\bigl ( \nabla U(Q_t) + \gamma P_t \bigr )\dd t
    +\sqrt{ 2 \gamma \eps } \dd W_t,
    \\
    \dd Q_t & = P_t\dd t,
  \end{aligned}
\end{equation}
where $\gamma>0$ is the friction, $\eps>0$ the noise level and $W_t$ a standard Brownian motion in $\R^d$, when $U$ is a locally Lipschitz double-well potential with at least quadratic growth at infinity. For small $\eps$, the dynamics stays near one minimum for an exponentially long time before it reaches the other.

This problem has a rich history. For the overdamped Langevin equation
\begin{equation}\label{eq:overdamped}
  \dd Y_t=-\nabla U(Y_t)\dd t+\sqrt{2\eps}\dd W_t,
\end{equation}
the mean transition time between the two minima is given asymptotically by the Eyring--Kramers formula~\cite{Eyring,Kramers}. It can be stated as follows. Assume that $q_a$ and $q_b$ are nondegenerate local minima of $U$, separated by a unique saddle point $q_*$ at which the Hessian $\nabla^2U(q_*)$ has a single negative eigenvalue $-\lambda_1$. Let $\tau_\eps$ be the hitting time of the ball of radius $\eps$ centered at $q_b$. Then
\begin{equation}\label{eq:ek-overdamped}
  \mathbb E^{q_a}[\tau_\eps]
  =
  \frac{2\pi}{\lambda_1}
  \sqrt{\frac{|\det\nabla^2U(q_*)|}{\det\nabla^2U(q_a)}}\,
  e^{(U(q_*)-U(q_a))/\eps}
  \bigl(1+O(\eps^{1/2}|\log\eps|^{3/2})\bigr).
\end{equation}
The large deviation theory of Freidlin and Wentzell~\cite{FW} identifies the exponential rate $U(q_*)-U(q_a)$, but not the prefactor. Bovier, Eckhoff, Gayrard and Klein~\cite{BEGK} gave the first proof of~\eqref{eq:ek-overdamped} in dimension larger than one; see also~\cite{BdH} and the survey~\cite{Berglund}. They used the connection with classical potential theory to reduce the estimate of the mean transition time to a sharp estimate of a capacity. Berglund and Gentz~\cite{BG} used this approach to extend~\eqref{eq:ek-overdamped} to saddles with nonquadratic, for instance polynomial, degeneracies. The first author together with Julin and Viitasaari~\cite{AJV,AJ} characterized the capacity geometrically. Wang and Zhu~\cite{WZ} recently proved the Eyring--Kramers formula for real-analytic potentials whose minima are non-isolated, possibly singular, zero sets, separated by a nondegenerate saddle.

For non-reversible overdamped diffusions with a Gibbs invariant measure, Landim, Mariani and Seo~\cite{LMS} obtained a sharp estimate of the mean transition time, and Lee and Seo~\cite{LeeSeo} proved the Eyring--Kramers formula; Hou~\cite{Hou} extended it to non-self-adjoint operators in divergence form through a variational capacity. In the non-reversible case, $\lambda_1$ in~\eqref{eq:ek-overdamped} is replaced by a larger value derived from the interaction between the drift and the saddle, because the process wants to cross the saddle at an angle.

Recently, Lee, Ramil and Seo~\cite{LRS} extended the Eyring--Kramers formula for $C^3$ Morse double-well potentials to the kinetic process~\eqref{eq:kinetic}, leading to a similar formula which contains a correction term in the same spirit as in the non-reversible overdamped case. Wang and Zhu~\cite{WZ3}, building on~\cite{HLWZ}, adapted their method to the third-order Langevin diffusion, and Barashkov and Laarne~\cite{BL} treated the hyperbolic $\varphi^4$ model.

Here we extend the result of~\cite{LRS} to the case of locally Lipschitz potentials, continuing the program started by the first author in~\cite{AJV,AJ} for the overdamped diffusion. The geometric approach is particularly well suited to the case when the Hessian at the saddle either does not exist or is degenerate, which happens, for instance, when the saddle is cusp shaped or when it is flat in the unstable direction (degenerate saddle).

We now give the precise setting. Fix $d\ge1$ and $\gamma>0$. Let $U\in W^{1,\infty}_{\loc}(\R^d)$, and assume there exist constants $c >0$ and $C\geq0$ such that
\begin{equation}\label{eq:confinement}
  U\ge0,
  \qquad U(q)\ge c|q|^2-C.
\end{equation}
We assume that $U$ has exactly two local minima, $q_a\ne q_b$, where non-strict local minima are also counted. Both are then strict, since a distinct nearby point with the same value would itself be a local minimum.

For $x=(q,p)\in\R^{2d}$, with position $q$ and momentum $p$, we write
\begin{equation}\label{eq:gibbs}
  \Hh(q,p)=U(q)+\frac12|p|^2,
  \qquad \rho_\eps=e^{-\Hh/\eps},
  \qquad \dd\mu_\eps=\rho_\eps\dd q\dd p,
  \qquad Z_\eps=\int\dd\mu_\eps.
\end{equation}
We call $\mu_\eps$ the Gibbs measure and $\rho_\eps$ its density. The generator of~\eqref{eq:kinetic} and its formal adjoint in $L^2(\mu_\eps)$ are
\begin{align}
  \Lop_\eps   & =p\cdot\nabla_q-(\nabla U+\gamma p)\cdot\nabla_p
  +\gamma\eps\Delta_p, \label{eq:generator}
  \\
  \Lop_\eps^* & =-p\cdot\nabla_q+(\nabla U-\gamma p)\cdot\nabla_p
  +\gamma\eps\Delta_p. \label{eq:adjoint}
\end{align}

Write $x_a=(q_a,0)$ and $x_b=(q_b,0)$. As in~\cite{AJV}, and in the spirit of the quasipotential of Freidlin and Wentzell~\cite[Chap.~4]{FW}, we define the communication height
\begin{equation}\label{eq:communication-height}
  \Hh(x_a;x_b)=\inf_{\substack{\sigma\in C([0,1];\R^{2d})\\
      \sigma(0)=x_a,\ \sigma(1)=x_b}}
  \max_{t\in[0,1]}\Hh(\sigma(t))\,.
\end{equation}
By~Lemma~\ref{lem:separator}, $\Hh(x_a;x_b)>\max\{U(q_a),U(q_b)\}$. We fix a level $\lambda$ with $\max\{U(q_a),U(q_b)\}<\lambda<\Hh(x_a;x_b)$, and let $K_a(\lambda)$ and $K_b(\lambda)$ be the connected components of the closed sublevel set $\{\Hh\leq\lambda\}$ containing $x_a$ and $x_b$, respectively.

We choose two fixed, disjoint sets $A$ and $B$ centered at $x_a$ and $x_b$. We use the tilted ellipsoids
\begin{equation}\label{eq:terminals}
  \begin{split}
    A & =\{(q,p):|q-q_a|^2+|p+\theta_A(q-q_a)|^2\le r_A^2\}, \\
    B & =\{(q,p):|q-q_b|^2+|p+\theta_B(q-q_b)|^2\le r_B^2\},
    \qquad \theta_A,\theta_B,r_A,r_B>0,
  \end{split}
\end{equation}
where the radii are so small that $A\subset K_a(\lambda)$ and $B\subset K_b(\lambda)$. In the diffusive case of~Section~\ref{sec:assumptions}, we take the radii so small that, in addition, $A\cup B$ does not meet the closure of the bridge $\N$ in~\eqref{eq:ek-neck} and $\sup_{A\cup B}\Hh\le H_*-r_*$, which is possible by~Assumption~\ref{ass:ek-global}. The tilting is there to make sure every boundary point of $A$ and $B$ is regular for the operator~\eqref{eq:generator}, meaning that the equilibrium potential $h_\eps$ (Section~\ref{sec:analytic}) attains its boundary values.

Let $\tau_B=\inf\{s\geq0:X_s\in B\}$ be the hitting time of $B$ for the process $X_t=(Q_t,P_t)$ of~\eqref{eq:kinetic}. For locally Lipschitz $U$, the drift $\nabla U$ is only locally bounded and measurable, hence the solvability and the definition of the hitting time are unclear. Instead, we define the ``mean hitting time'' analytically, through penalized parabolic problems. Specifically, for $k>0$, we let $w_{k,\eps}$ be the solution of the penalized Cauchy problem,
\begin{equation}\label{eq:ek-killed-evolution}
  \partial_tw_{k,\eps}-\Lop_\eps w_{k,\eps}+k\ind_Bw_{k,\eps}=0,
  \qquad w_{k,\eps}(0)=\ind_{B^c},
\end{equation}
and define the mean hitting time of $B$ by the limit
\begin{equation}\label{eq:ek-t-selection}
  T_\eps(x) := \lim_{t\to\infty}\lim_{k\to\infty}
  \int_0^t w_{k,\eps}(s,x)\dd s,
  \qquad x\notin B.
\end{equation}
The comparison principle gives that $0\leq w_{k,\eps}\leq1$, and that $w_{k,\eps}$ decreases as $k$ increases. As such, the above limits exist. We prove in Section~\ref{sec:ek-averaging} (Proposition~\ref{lem:ek-averaging}) that $T_\eps \in C(B^c)$. Heuristically, $\lim_{k\to\infty}w_{k,\eps}(t,x)$ is the probability $\mathbb P_x(\tau_B>t)$ that the process started at $x$ has not reached $B$ by time $t$, so $T_\eps(x)$ is $\mathbb E_x[\tau_B]$.

Throughout, constants may depend on $U$, $d$, $\gamma$ and the fixed geometric choices, but not on $\eps$, and a subscript $\eta$, as in $C_\eta$, means that they may also depend on $\eta$, which is fixed before $\eps\downarrow0$. We write $a_\eps\eqsim b_\eps$ if $a_\eps/b_\eps\to1$ as $\eps\downarrow0$, and $a\approx b$ if $a/b$ is bounded above and below by positive constants. Integrals in phase space without a domain are over $\R^{2d}$.

\subsection{Saddle assumptions}\label{sec:assumptions}

In order to state our main results, Theorems~\ref{thm:ek-cusp} and~\ref{thm:ek-diffusive},\footnote{Both results have been formally verified in
Lean~4 with Mathlib. The formalization is registered in the Palomar registry as
PALOMAR-2026-12-14-000020~v1 (\url{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-14-000020&version=1}),
and its source code is available at \url{https://github.com/BennyAvelin/kinetic-geometric-EK-lean}.}
we first need to introduce our assumptions on the potential close to the saddle. Following~\cite{AJV}, we do not assume that $U$ is smooth near the saddle, but only that it can be approximated by convex functions in the unstable and in the stable directions, i.e., that there is an affine chart $\Phi$ in which
\begin{equation}\label{sh:eq:shared-approximation}
  \Hh\circ\Phi=H_*-g+G+R,\qquad |R|\leq\omega(g)+\omega(G),\qquad \omega(t)=o(t).
\end{equation}
Here $H_*$ is the height of the saddle, and the unstable profile $g$ and the stable profile $G$ are convex functions of the longitudinal variable and of the remaining variables, respectively, both vanishing at zero. This allows the saddle to be degenerate, and we distinguish between two kinds of saddles depending on how $U$ behaves in the unstable direction. If $U$ is subquadratic, as for instance $U(q)=H_*-|q_1|^{3/2}+|q'|^2$ close to the origin, we call the saddle a cusp saddle, and if $U$ is quadratic or flatter, as for instance $U(q)=H_*-\Lambda|q_1|^m+|q'|^2$ with $\Lambda>0$ and $m\geq2$, we call it a diffusive saddle, see~Figure~\ref{fig:saddle-assumptions}. 

The two cases also differ in where the approximation is made. At a cusp saddle we can work entirely in configuration space, and the wells are separated by a hypersurface which is a plane near the saddle. At a diffusive saddle, on the other hand, the process crosses the saddle at an angle, and we need to work in a chart of phase space that follows the current (see~\eqref{eq:ek-matrices} and~\eqref{eq:ek-chart}), in which the wells are connected to the two ends of a bridge around the saddle (see~\eqref{eq:ek-neck}). The notation for the diffusive case might seem rather heavy at first, but it allows us to treat quadratic and flatter saddles in the same way. Note that the profiles, the error, the modulus $\omega$, the threshold $r_*$ and the saddle height $H_*$ are fixed separately in each of the two cases, and that in both cases the separation assumptions guarantee that $H_*$ is the communication height $\Hh(x_a;x_b)$; see~Remarks~\ref{sh:rem:saddle-height} and~\ref{rem:ek-saddle-height}.

\begin{figure}[h!]
  \centering
  \begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Stealth,line width=.6pt]
    \begin{scope}[x=1.6cm,y=1.5cm]
      \draw[black!45] (-1.08,0) -- (1.08,0);
      \node[left] at (-1.08,0) {$H_*$};
      \draw[line width=.9pt] plot[domain=-1:1,samples=161]
      (\x,{-pow(abs(\x),1.5)});
      \draw[densely dashed,line width=.8pt] plot[domain=-1:1,samples=161]
      (\x,{-.7*\x*\x});
      \draw[densely dotted,line width=1pt] plot[domain=-1:1,samples=161]
      (\x,{-.4*pow(\x,4)});
      \node[right] at (1,-1) {cusp};
      \node[right] at (1,-.7) {$m=2$};
      \node[right] at (1,-.4) {$m=4$};
    \end{scope}
    \node[below,align=center,font=\footnotesize] at (0,-1.85)
    {cusp: subquadratic\\
      diffusive: quadratic or flatter};
    \begin{scope}[shift={(5.45,-.35)}]
      \fill[black!7] (-.55,-.8) rectangle (.55,.8);
      \draw[black!45] (-.55,-.8) rectangle (.55,.8);
      \draw[densely dashed] (.4,-1.1) .. controls (0,-1) .. (0,-.8)
      -- (0,.8) .. controls (0,1) .. (-.3,1.15);
      \draw[line width=1.6pt] (0,-.5) -- (0,.5);
      \node[right,font=\footnotesize] at (.02,.26) {$Y$};
      \node[right,font=\footnotesize] at (.05,.99) {$\Sigma_*$};
      \node[above,font=\footnotesize,align=center] at (0,1.15)
      {$U\geq H_*+\eta_*$ on $\Sigma_*\setminus(\{0\}\times Y)$};
      \node[below,font=\footnotesize] at (-.55,-1.15) {$-a_0$};
      \node[below,font=\footnotesize] at (.55,-1.15) {$a_0$};
      \draw[black!60] (-.55,-1.2) -- (-.55,-1.1) (.55,-1.2) -- (.55,-1.1);
      \filldraw[fill=white] (-1.65,.15) ellipse [x radius=.48,y radius=.55];
      \filldraw[fill=white] (1.65,-.15) ellipse [x radius=.48,y radius=.55];
      \node at (-1.65,.15) {$\pi_qA$};
      \node at (1.65,-.15) {$\pi_qB$};
      \draw[->,black!60] (-2.15,-1.15) -- (2.3,-1.15) node[right,font=\footnotesize] {$q_1$};
    \end{scope}
    \begin{scope}[shift={(10.95,-.35)}]
      \fill[black!6] (-1.55,-.45) ellipse [x radius=.9,y radius=.78];
      \fill[black!6] (1.55,.45) ellipse [x radius=.9,y radius=.78];
      \draw[black!45,densely dashed] (-1.55,-.45) ellipse [x radius=.9,y radius=.78];
      \draw[black!45,densely dashed] (1.55,.45) ellipse [x radius=.9,y radius=.78];
      \fill[black!14] (-1,-.9) -- (1,0) -- (1,.9) -- (-1,0) -- cycle;
      \draw (-1,-.9) -- (1,0) (-1,0) -- (1,.9);
      \draw[line width=1.1pt] (-1,-.9) -- (-1,0) (1,0) -- (1,.9);
      \draw[densely dashed] (0,-.85) -- (0,.85);
      \node[above,font=\footnotesize] at (0,.85) {$s=0$};
      \filldraw[fill=white,rotate around={-35:(-1.95,-.55)}] (-1.95,-.55)
      ellipse [x radius=.42,y radius=.27];
      \filldraw[fill=white,rotate around={-35:(1.95,.55)}] (1.95,.55)
      ellipse [x radius=.42,y radius=.27];
      \node at (-1.95,-.55) {$A$};
      \node at (1.95,.55) {$B$};
      \node[font=\footnotesize] at (-1.6,-1.08) {$O_-$};
      \node[font=\footnotesize] at (1.6,1.08) {$O_+$};
      \draw[->,line width=.8pt] (0,0) -- (.75,0);
      \draw[->,line width=.8pt] (0,0) -- (.75,.3375);
      \node[below,font=\footnotesize] at (.5,.02) {$\nvec$};
      \node[above,font=\footnotesize] at (.55,.25) {$w$};
      \fill (0,0) circle[radius=1.2pt];
      \node[left,font=\footnotesize] at (0,-.08) {$z$};
      \node[font=\footnotesize] at (-.62,-.12) {$\N$};
    \end{scope}
    \node at (0,1.75) {(a) The unstable direction};
    \node at (5.45,1.75) {(b) Cusp saddle, in $\R^d$};
    \node at (10.95,1.75) {(c) Diffusive saddle, in $\R^{2d}$};
    \node[below,align=left,font=\footnotesize,text width=5.4cm] at (5.45,-1.85)
    {Assumptions:\\
      \ref{sh:ass:geometry}: profiles after a rotation\\
      \ref{sh:ass:separation}: $\Sigma_*$ separates the wells\\
      \ref{sh:ass:force}: profile and gradient bounds};
    \node[below,align=left,font=\footnotesize,text width=5.4cm] at (10.95,-1.85)
    {Assumptions:\\
      \ref{ass:ek-profiles}: profiles in the chart~\eqref{eq:ek-chart}\\
      \ref{ass:ek-global}: bridge ends lie in islands containing $x_a,x_b$\\
      \ref{ass:ek-defect}: weighted bound on $\partial_sR$};
  \end{tikzpicture}
  \caption{A schematic picture of the two kinds of saddles in~Section~\ref{sec:assumptions}. (a)~The unstable profile close to the saddle, for the cusp profile $g(q_1)=|q_1|^{3/2}$ (solid) and for the diffusive profiles $g=\Lambda|s|^m$ with $m=2$ (dashed) and $m=4$ (dotted). (b)~At a cusp saddle all the conditions are on $U$ in configuration space. The approximation~\eqref{sh:eq:split} holds on the shaded slab $(-a_0,a_0)\times Y_0$, the hypersurface $\Sigma_*$ (dashed), which is the plane $\{q_1=0\}$ in the slab, separates the projections $\pi_qA$ and $\pi_qB$ of $A$ and $B$ to configuration space, where $\pi_q(q,p)=q$, and the capacity~\eqref{sh:eq:geometric-capacity} is given by a minimal cut in configuration space. (c)~At a diffusive saddle the conditions are on $\Hh$ in phase space. The bridge $\N=\Phi(I\times Y)$ follows the current direction $w=a^{-1}M_\gamma\nvec$, which is in general not the normal $\nvec$ of the section $\{s=0\}$, i.e., the process crosses the saddle at an angle. The end faces of the bridge (thick) lie in the islands $O_\pm$ (dashed), i.e., components of $\{\Hh<H_*-\delta_0\}$, which meet $A$ and $B$, and the capacity~\eqref{eq:geometric-capacity} is a minimal cut divided by a geodesic distance in phase space.}
  \label{fig:saddle-assumptions}
\end{figure}

\paragraph{Cusp saddles.} Let us first consider cusp saddles. Since $\Lop_\eps$, $\Hh$, the form of the tilted ellipsoids~\eqref{eq:terminals} and the geometric capacity~\eqref{sh:eq:geometric-capacity} are unchanged under a joint translation and rotation $q\mapsto O(q-q_0)$, $p\mapsto Op$, with $O$ orthogonal, we may assume that the unstable direction is $q_1$. We write $q=(q_1,q')$ and $p=(p_1,p')$ with $q',p'\in\R^{d-1}$.

\begin{assumption}\label{sh:ass:geometry}
  We assume that there are a number $H_*$, a constant $a_0>0$, an open convex neighborhood $Y_0\subset\R^{d-1}$ of zero and convex functions $g:\R\to[0,\infty)$ and $G:\R^{d-1}\to[0,\infty)$ with $g(0)=G(0)=0$. We assume moreover that, in the coordinates above,
  \begin{equation}\label{sh:eq:split}
    U(q_1,q')=H_*-g(q_1)+G(q')+R(q_1,q'),\qquad
    |R(q_1,q')|\leq\omega(g(q_1))+\omega(G(q'))
  \end{equation}
  on $(-a_0,a_0)\times Y_0$ for some nondecreasing modulus of continuity $\omega:[0,\infty)\to[0,\infty)$ with $\omega(0)=0$ and $\omega(t)/t\to0$ as $t\downarrow0$. We also assume that there is $r_0>0$ such that $\{G<r_0\}\Subset Y_0$.
\end{assumption}

We fix $0<r_*\leq r_0$ such that $\omega(t)\leq t/8$ for $0\leq t\leq r_*$, and put $Y=\{G<r_*\}$. When $d=1$, the variables $q'$ and $p'$ are absent, $\R^{d-1}$ is a point, $Y_0=Y=\{0\}$, $G=0$, and an integral over $\R^{d-1}$ is the value of the integrand at that point; moreover, a closed embedded $C^1$ hypersurface in $\R$ is a closed discrete set, its surface measure is the counting measure and its unit normal is $\pm1$. Since $U$, $g$ and $G$ are locally Lipschitz, the error $R$ is locally Lipschitz. This is the approximation~\eqref{sh:eq:shared-approximation} with $\Phi$ the inverse of the rigid motion, unstable profile $g(q_1)$ and stable profile $G(q')+|p|^2/2$. We then assume that the two wells are separated by a hypersurface which coincides with the plane $\{q_1=0\}$ near the saddle, and that on this hypersurface the potential stays strictly above the saddle height away from $\{0\}\times Y$.

\begin{assumption}\label{sh:ass:separation}
  Assume that there are $\eta_*>0$, $\eps_1>0$ and an open set $O_*\subset\R^d$ with $q_a\in O_*$ and $q_b\notin\overline{O_*}$, such that $O_*$ lies locally on one side of its boundary $\Sigma_*=\partial O_*$, $\Sigma_*$ is a closed embedded $C^1$ hypersurface and $\int_{\Sigma_*}e^{-U/\eps_1}\dd\sigma<\infty$, where $\sigma$ is the surface measure. With $a_0$ and $Y_0$ from~Assumption~\ref{sh:ass:geometry} and $Y$ as above, we assume moreover that $\Sigma_*\cap((-a_0,a_0)\times Y_0)=\{0\}\times Y_0$, that $(-a_0,0)\times Y_0\subset O_*$, and that
  \begin{equation*}
    U\geq H_*+\eta_*\qquad\text{on }\Sigma_*\setminus(\{0\}\times Y).
  \end{equation*}
\end{assumption}

For $O_*=\{q_1<0\}$, the hypersurface $\Sigma_*$ is the plane $\{q_1=0\}$, its weighted area is finite by~\eqref{eq:confinement}, and~Assumption~\ref{sh:ass:separation} reduces to $(q_a)_1<0<(q_b)_1$ and $U(0,q')\geq H_*+\eta_*$ for $q'\notin Y$.

For technical reasons we also need some control of the gradient of the error when it couples $q_1$ and $q'$, i.e., of the function
\begin{equation}\label{sh:eq:mixed-remainder}
  \widetilde R(q_1,q')=R(q_1,q')-R(0,q')\,.
\end{equation}

\begin{assumption}\label{sh:ass:force}
  There are $0<a_1<a_0$ and $C<\infty$ with the following properties. For each sign $\sigma\in\{-1,1\}$, the function $t\mapsto g(\sigma t)/t^2$ is nonincreasing on $(0,a_1)$ and
  \begin{equation}\label{sh:eq:force-profile}
    \int_0^{a_1}\frac{\dd t}{\sqrt{g(\sigma t)}}<\infty.
  \end{equation}
  Almost everywhere on $(-a_1,a_1)\times Y_0$,
  \begin{equation}\label{sh:eq:linear-force}
    |\partial_{q_1}\widetilde R(q_1,q')|\leq C\bigl(|q_1|+\sqrt{G(q')}\bigr),\qquad
    |\nabla_{q'}\widetilde R(q_1,q')|\leq C|q_1|.
  \end{equation}
\end{assumption}

Note that Assumption~\ref{sh:ass:force} forces $g$ to be subquadratic at the saddle, i.e., $g(q_1)/q_1^2\to\infty$ as $q_1\to0$. When $\widetilde R=0$, this is the only condition needed on $g$; see~Theorem~\ref{thm:ek-separable}. It holds, for example, when $g(q_1)=|q_1|^r$ with $1\leq r<2$, $\nabla R$ is Lipschitz and $G(q')\geq c|q'|^2$. In~Section~\ref{sh:subsec:assumptions} we discuss it further and state a more general version, Assumption~\ref{sh:ass:force-general}, under which we prove the capacity theorem at cusp saddles.

\paragraph{Diffusive saddles.} Let us then consider diffusive saddles. To describe the chart, we use that the generator has the divergence form $\Lop_\eps f=\eps\rho_\eps^{-1}\diver(\rho_\eps M_\gamma\nabla f)$ (see~\eqref{ca:eq:kinetic-divergence}), where
\begin{equation}\label{eq:ek-matrices}
  S_\gamma=\begin{pmatrix}0&0\\0&\gamma\Id\end{pmatrix},\qquad
  M_\gamma=\begin{pmatrix}0&\Id\\-\Id&\gamma\Id\end{pmatrix}.
\end{equation}
Then $M_\gamma+M_\gamma^T=2S_\gamma$, and $\eps\int\rho_\eps\nabla f\cdot S_\gamma\nabla f$ is the Dirichlet energy. We call $\rho_\eps M_\gamma\nabla f$ the current of $f$.

To construct the chart, take a point $z\in\R^{2d}$ and a unit vector $\nvec=(\nvec_q,\nvec_p)$ with $\nvec_p\ne0$, which will be the normal of the dividing section $\{s=0\}$. Let $E$ be an oriented orthonormal frame of $\nvec^\perp$, so that $\det(\nvec,E)=1$, and define
\begin{equation}\label{eq:ek-chart}
  a=\nvec^TS_\gamma \nvec=\gamma|\nvec_p|^2,\qquad
  w=a^{-1}M_\gamma \nvec,\qquad P=(w,E),\qquad
  \Phi(s,y)=z+sw+Ey.
\end{equation}
The point of this choice is that a function $f(s)$ of the first coordinate $s=\nvec\cdot(x-z)$ of the chart has gradient $f'(s)\nvec$, while its current points along $M_\gamma\nvec=aw$, i.e., $w$ follows the current rather than the normal $\nvec$ of the dividing section. The factor $a^{-1}$ normalizes $w$ so that $\nvec\cdot w=1$, which gives $\det P=1$ and $P^{-T}e_1=\nvec$. The metric of the chart is the constant metric $\mathfrak g_P=P^{-T}P^{-1}$. Moreover, on functions of $s$ alone the second-order part of $\Lop_\eps$ is $\eps a\,\partial_s^2$, so $a$ is the longitudinal diffusion coefficient.

\begin{assumption}\label{ass:ek-profiles}
  Assume that there are a chart~\eqref{eq:ek-chart}, a number $r_0>0$ and convex functions $g:\R\to[0,\infty)$ and $G:\R^{2d-1}\to[0,\infty)$ with $g(0)=G(0)=0$ such that $\{g<r_0\}$ and $\{G<r_0\}$ are bounded.
  Let $H_*=\Hh(z)$, and assume that
  \begin{equation}\label{eq:ek-split}
    \Hh\circ\Phi=H_*-g(s)+G(y)+R(s,y),\qquad
    |R(s,y)|\le\omega(g(s))+\omega(G(y))
  \end{equation}
  on $\{g<r_0\}\times\{G<r_0\}$ for some nondecreasing $\omega:[0,r_0]\to[0,\infty)$ with $\omega(0)=0$ and $\omega(t)/t\to0$ as $t\downarrow0$.
\end{assumption}

We call $z$ the saddle and $g$ and $G$ the unstable and stable profiles. Since $\Hh$, $g$ and $G$ are locally Lipschitz and $\Phi$ is affine, the error $R$ is locally Lipschitz.

The condition $\nvec_p\ne0$ excludes cusp saddles. Suppose that $z=(q_0,0)$ and that $U(q_0+te)\leq U(q_0)-\phi(t)$ for small $|t|$, for some unit vector $e\in\R^d$ and some $\phi$ with $\limsup_{t\to0}\phi(t)/t^2=\infty$. At a cusp saddle as in~Assumption~\ref{sh:ass:geometry} with $\limsup_{q_1\to0}g(q_1)/q_1^2=\infty$, this holds with $e=e_1$ and $\phi=g/2$. The vector $v=(e,-(\nvec_q\cdot e)\nvec_p/|\nvec_p|^2)$ is orthogonal to $\nvec$, so $z+tv=\Phi(0,tE^Tv)$ and
\begin{equation*}
  \Hh(z+tv)\leq H_*-\phi(t)+\tfrac12t^2|v|^2<H_*
\end{equation*}
along a sequence $t\to0$. On the other hand,~\eqref{eq:ek-split} gives $\Hh\circ\Phi(0,y)\geq H_*+G(y)-\omega(G(y))\geq H_*$ for small $y$. Hence a diffusive chart is never centered at a cusp saddle. The cusp case requires $g(q_1)/q_1^2\to\infty$ (Assumption~\ref{sh:ass:sharp}), so unstable profiles for which $g(q_1)/q_1^2$ is unbounded but does not tend to infinity are covered by neither case.

We fix $r_*>0$ such that $4r_*<r_0$ and $\omega(t)\le t/8$ for $0\le t\le4r_*$, and define the bridge around the saddle by
\begin{equation}\label{eq:ek-neck}
  I=\{g<4r_*\}=(s_-,s_+),\qquad Y=\{G<r_*\},\qquad
  \N=\Phi(I\times Y),\qquad I_c=\{g<r_*/8\}=(s_c^-,s_c^+).
\end{equation}
Note that $g$ may vanish to high order at $0$, so the saddle may be degenerate in the unstable direction. Still, since $g$ is convex with $g(0)=0$ and $\{g<r_0\}$ has compact closure, $I$ and $I_c$ are bounded open intervals containing $0$. The bridge $\N$ has the end faces $\Phi(\{s_\pm\}\times\overline Y)$ and the lateral boundary $\Phi(\overline I\times\partial Y)$. We also fix a longitudinal cutoff $\phi_0\in C^\infty(\R;[0,1])$ which equals one on $(-\infty,s_c^-]$ and zero on $[s_c^+,\infty)$, is strictly decreasing on $I_c$, and satisfies $\phi_0(0)=1/2$ and $\phi_0'(0)<0$.

Let us now formulate the connection and separation conditions. Following~\cite{AJV}, we call the connected components of the sublevel sets $\{\Hh<H_*-\delta\}$ with $\delta>0$ islands. The conditions say that the two ends of the bridge lie in islands which contain $x_a$ and $x_b$, respectively, and that outside the bridge there is no other way from one well to the other below the level $H_*+r_*/8$. In order to state the separation condition, let $W_*=\{\Hh<H_*+r_*/8\}$, let $s(x)=\nvec\cdot(x-z)$ be the first coordinate of $x$ in the chart, and set
\begin{equation}\label{eq:ek-side-sets}
  \begin{split}
    A_\N & =\{x_a\}\cup\{x\in\partial\N\cap W_*:\phi_0(s(x))=1\}, \\
    B_\N & =\{x_b\}\cup\{x\in\partial\N\cap W_*:\phi_0(s(x))=0\}.
  \end{split}
\end{equation}

\begin{assumption}\label{ass:ek-global}
  Assume that $x_a,x_b\notin\overline\N$ and $\max\{U(q_a),U(q_b)\}<H_*-r_*$. We also assume that there is $\delta_0>0$ such that the ends of the bridge $\N$, $\Phi(\{s_-\}\times\overline Y)$ and $\Phi(\{s_+\}\times\overline Y)$ lie in the islands $O_-$ and $O_+$ of $\{\Hh<H_*-\delta_0\}$, respectively, and that $x_a\in O_-$ and $x_b\in O_+$. Moreover, we assume that no connected component of $W_*\setminus\overline\N$ has closure meeting both $A_\N$ and $B_\N$.
\end{assumption}

Since $A$ and $B$ shrink to $x_a$ and $x_b$ as $r_A,r_B\downarrow0$, the first condition allows us to take the radii as required after~\eqref{eq:terminals}. Then $A$ is connected, contains $x_a$ and lies in $W_*\setminus\overline\N$, so it lies in the component of $W_*\setminus\overline\N$ containing $x_a$, and likewise for $B$. Hence the last condition also holds when $A$ is added to $A_\N$ and $B$ to $B_\N$. Moreover, $O_-\cap A^\circ$ and $O_+\cap B^\circ$ are non-empty, since they contain $x_a$ and $x_b$.

Finally, we need some control over the error $R$ of the expansion in~\eqref{eq:ek-split}.

\begin{assumption}\label{ass:ek-defect}
  Assume that there is $\delta_\eps\downarrow0$ such that, with $Z_{G,\eps}=\int_Ye^{-G/\eps}\dd y$,
  \begin{equation}\label{eq:ek-defect}
    \frac{\delta_\eps}{\eps\log(1/\eps)}\longrightarrow\infty,
    \qquad
    D_\eps:=\int_{\{g<2\delta_\eps\}\times Y}
    e^{-(G+R)/\eps}|\partial_sR|\dd s\dd y=o(\eps Z_{G,\eps}).
  \end{equation}
\end{assumption}

\subsection{Geometric capacities and the main theorems}\label{sec:saddle}

At a cusp saddle the capacity is given by a minimal cut in configuration space, as in~\cite[(1.9)]{AJV}. Let $\pi_q(q,p)=q$, and let $\mathcal S_q(A,B)$ be the \emph{configuration cuts}, i.e., the closed $C^1$ hypersurfaces in $\R^d\setminus(\pi_qA\cup\pi_qB)$ which separate $\pi_qA$ from $\pi_qB$ (see~Definition~\ref{sh:def:cuts}). We define the geometric capacity at a cusp saddle as
\begin{equation}\label{sh:eq:geometric-capacity}
  \mathcal G^{\mathrm C}_\eps(A,B)
  =\eps(2\pi\eps)^{(d-1)/2}
  \inf_{\Sigma\in\mathcal S_q(A,B)}\int_\Sigma e^{-U/\eps}\dd\sigma\,.
\end{equation}

At a diffusive saddle we need, as in~\cite[Theorem~1]{AJV}, both the minimal cut and the geodesic distance, and since the process crosses the saddle in phase space we measure them in the metric $\mathfrak g_P$ of the chart~\eqref{eq:ek-chart}, in which the coordinates $(s,y)$ are Euclidean. Let $\mathcal C(A,B)$ be the absolutely continuous paths $\sigma:[0,1]\to\R^{2d}$ from $A$ to $B$, and $\mathcal S(A,B)$ the closed $C^1$ hypersurfaces in $\R^{2d}\setminus(A\cup B)$ which separate $A$ from $B$ (see~Definition~\ref{def:ek-geometry}). We define the geodesic distance and the minimal cut as
\begin{equation*}
  d_{\eps,P}(A,B)=\inf_{\sigma\in\mathcal C(A,B)}\int_0^1e^{\Hh(\sigma)/\eps}|P^{-1}\dot\sigma|\dd t,\qquad
  V_{\eps,P}(A,B)=\inf_{\Sigma\in\mathcal S(A,B)}\int_\Sigma e^{-\Hh/\eps}\dd\sigma_{\mathfrak g_P},
\end{equation*}
where $\sigma_{\mathfrak g_P}$ is the surface measure in $\mathfrak g_P$. The geometric capacity at a diffusive saddle is defined as
\begin{equation}\label{eq:geometric-capacity}
  \mathcal G^{\mathrm D}_\eps(A,B) = \eps a e^{H_*/\eps}
  \frac{V_{\eps,P}(A,B)}{d_{\eps,P}(A,B)}
  \,,
\end{equation}
where $a$ is as in~\eqref{eq:ek-chart}.

Our main results are the Eyring--Kramers formulas for the two different saddle cases mentioned above:

\begin{theorem}[Cusp case]\label{thm:ek-cusp}
  Let Assumptions~\ref{sh:ass:geometry}, \ref{sh:ass:separation} and~\ref{sh:ass:force} hold. Then there is a neighborhood $V_0$ of $x_a$, depending only on $U$ and $B$, such that if $A\subset V_0$, then, for every small enough $r>0$, it holds
  \begin{equation}\label{eq:ek-cusp-time}
    T_\eps(x_a)=[1+o(1)]\,
    \frac{(2\pi\eps)^{d/2}\int_{B_d(q_a,r)}e^{-U(q)/\eps}\dd q}{\mathcal G^{\mathrm C}_\eps(A,B)}\,.
  \end{equation}
\end{theorem}

\begin{theorem}[Diffusive case]\label{thm:ek-diffusive}
  Let Assumptions~\ref{ass:ek-profiles}, \ref{ass:ek-global} and~\ref{ass:ek-defect} hold. Then there is a neighborhood $V_0$ of $x_a$, depending only on $U$ and $B$, such that if $A\subset V_0$, then, for every small enough $r>0$, it holds
  \begin{equation}\label{eq:ek-diffusive-time}
    T_\eps(x_a)=[1+o(1)]\,
    \frac{(2\pi\eps)^{d/2}\int_{B_d(q_a,r)}e^{-U(q)/\eps}\dd q}{\mathcal G^{\mathrm D}_\eps(A,B)}\,.
  \end{equation}
\end{theorem}

We prove both theorems in~Section~\ref{sec:ek-applications}, together with a separable variant of the cusp case, Theorem~\ref{thm:ek-separable}. In the same section we verify the assumptions in a number of examples, which include, at cusp saddles, the logarithmic profiles $g(q_1)=q_1^2\log(1/|q_1|)^\alpha$ near zero, for every $\alpha>0$ when the saddle is separable and for $\alpha>2$ in general, and at diffusive saddles both quadratic saddles (Proposition~\ref{prop:ek-quadratic}) and degenerate power saddles $U=H_*-\Lambda|q_1|^m+U_\perp(q')$ with $\Lambda>0$, $m>2$ and convex $U_\perp$ (Corollary~\ref{cor:ek-power-saddle}). Even the potential $U(q)=|1-q^4|$ in dimension one, which has corners at its minima, satisfies all the assumptions (Proposition~\ref{prop:ek-global-corner-example}).

\paragraph{Related work.} For the kinetic process, the exponentially small eigenvalues have also been studied directly. H\'erau, Hitrik and Sj\"ostrand~\cite{HHS} obtained their Eyring--Kramers asymptotics for the Kramers--Fokker--Planck operator, and Bony, Le Peutrec and Michel~\cite{BLM} extended this to more general Fokker--Planck type operators, in both cases for Morse potentials, and Delande~\cite{Delande} treated operators with degenerate coefficients. Closer to our approach, Ramil~\cite{Ramil}, building on~\cite{RR}, studied the capacity of the kinetic process for smooth potentials and smooth sets. We compare his definition of the capacity with ours in Section~\ref{sec:analytic}. For non-reversible overdamped diffusions, see also~\cite{BR}.

Lee, Ramil and Seo state their Eyring--Kramers law~\cite[Theorem~2.6]{LRS} for the hitting time of the ball of radius $\eps$ around $x_b$, and their averaging step uses the flatness estimate~\cite[Proposition~2.10]{LRS}, which holds within distance $\eps^\beta$ of the minimum, $\beta\in(1/2,1]$, with a polynomially small relative error. Since the process relaxes inside a well long before it leaves it, we instead get relative exponential leveling (Theorem~\ref{thm:poisson-flatness}), which holds on a fixed neighborhood of the minimum, and this allows us to take $A$ and $B$ fixed. This is expected to hold since at first order the hitting time is dominated by the crossing. For Morse double wells, Corollary~\ref{cor:ek-morse} recovers their formula for these sets, assuming that $U$ is $C^3$ near the saddle.

\paragraph{Outline of the proof.} As in~\cite{BEGK,LRS}, the averaging identity (Proposition~\ref{lem:ek-averaging}) and relative exponential leveling (Theorem~\ref{thm:poisson-flatness}) reduce $T_\eps(x_a)$ to the ratio of $\int h_\eps^*\dd\mu_\eps$, with $h_\eps^*$ from~\eqref{eq:potential-selection}, and the capacity $c_\eps$ of~\eqref{eq:ek-source-mass}, up to an exponentially small relative error. The two quantities depend on different parts of the potential. The numerator depends only on the starting well, since $h_\eps^*$ is close to the indicator of $K_a(\lambda)$ (Theorem~\ref{thm:well-mass}), while the capacity is determined by the saddle, and as in the overdamped case the capacity is the main difficulty. At a cusp saddle the unstable profile reaches the value $\eps$ within a distance $o(\sqrt\eps)$ of the saddle, as in the limit of infinite barrier frequency in~\cite[Sec.~VII.E.2]{HTB}. The configuration current (Lemma~\ref{sh:lem:current}) bounds the capacity from above, and on the plane $\{q_1=0\}$ the equilibrium potential is close to its boundary value on the side toward which $p_1$ points, which gives the matching lower bound (Theorem~\ref{sh:thm:capacity}). At a diffusive saddle the Dirichlet energy controls only the momentum derivatives of $h_\eps$, and we instead compare $h_\eps$ with a longitudinal trial field (Section~\ref{cp:sec:kinetic-global}) through two pairings whose sum contains only momentum derivatives (Theorem~\ref{thm:ek-geometric-capacity}). As in~\cite{LeeSeo,LRS}, the capacity enters through its weak expression evaluated on a trial lifting.

\section{Preliminaries}\label{sec:common}

\subsection{Equilibrium potentials and capacity}\label{sec:analytic}
Heuristically, $h_\eps(x)$ is the probability that the process started at $x$ hits $A$ before $B$, and $h_\eps^*(x)$ is the same probability for the time-reversed process. As for the mean hitting time, we do not use the process. Instead, we construct the equilibrium potentials as limits of penalized whole-space parabolic equations, in which the penalties impose the values on $A$ and $B$. For kinetic equations, traces require care where transport is tangent to the boundary (see~\cite[Section~1C]{AAMN} and~\cite[Section~1.1]{AH}), and we leave the construction, including these boundary arguments and the estimates for the Dirichlet energy, to~Appendix~\ref{ca:sec:kinetic}. Here we only state, in~Proposition~\ref{prop:pde-input} below, what the quantitative estimates use about the Cauchy problem (items~\ref{item:cauchy-existence}--\ref{item:cauchy-duality}) and about the penalized equilibrium potentials (item~\ref{item:cauchy-penalty}), and we prove the proposition in~Appendix~\ref{app:cauchy}.

For $k>0$, solve by~Proposition~\ref{prop:pde-input}\ref{item:cauchy-existence} the whole-space weak equation
\begin{equation}\label{eq:adjoint-penalty-evolution}
  \partial_t u_{k,\eps}^*-\Lop_\eps^*u_{k,\eps}^*
  +k\ind_{A^\circ\cup B^\circ}u_{k,\eps}^*=k\ind_{A},
  \qquad u_{k,\eps}^*(0)=0.
\end{equation}
By~Lemmas~\ref{ca:lem:kinetic-soft} and \ref{ca:lem:kinetic-weak-capacity}, the adjoint equilibrium potential $h_\eps^*$ is the limit
\begin{equation}\label{eq:potential-selection}
  h_{k,\eps}^*=\lim_{t\to\infty}u_{k,\eps}^*(t),
  \qquad h_\eps^*=\lim_{k\to\infty}h_{k,\eps}^*.
\end{equation}
The first limit is monotone in $t$ and holds pointwise, and the properties of $h_{k,\eps}^*$ and the modes of the second limit are recorded in~Proposition~\ref{prop:pde-input}\ref{item:cauchy-penalty}. We define the equilibrium potential $h_\eps$ in the same way, with $\Lop_\eps$ in place of $\Lop_\eps^*$ in the evolution equation:
\begin{equation*}
  h_{k,\eps}=\lim_{t\to\infty}u_{k,\eps}(t),\qquad
  h_\eps=\lim_{k\to\infty}h_{k,\eps}.
\end{equation*}
Lemmas~\ref{ca:lem:kinetic-soft} and \ref{ca:lem:kinetic-weak-capacity} also show that $h_{k,\eps}$ and $h_\eps$ have the properties and limit modes recorded for $h_{k,\eps}^*$ and $h_\eps^*$ in~Proposition~\ref{prop:pde-input}\ref{item:cauchy-penalty}, with the forward operator in place of the adjoint. In~Section~\ref{sec:flatness} we relate $h_{k,\eps},h_\eps$ to their adjoint counterparts by reversing the momentum.

\begin{proposition}\label{prop:pde-input}
  Write $\|\cdot\|_2$ for the norm of $L^2(\mu_\eps)$.
  Assume \eqref{eq:confinement} and fix $\eps>0$. Let $\kappa\geq0$ be bounded and measurable on $\R^{2d}$, and let $f$ and $g$ be bounded and measurable on $\R^{2d}$ and on $(0,\infty)\times\R^{2d}$, respectively.
  \begin{enumerate}[label=(\roman*)]
    \item\label{item:cauchy-existence} The problem
          \begin{equation}\label{eq:cauchy}
            \partial_tu-\Lop_\eps u+\kappa u=g\quad\text{in }(0,\infty)\times\R^{2d},\qquad u(0)=f,
          \end{equation}
          has a unique weak solution in the sense of~\eqref{ca:eq:kinetic-cauchy-weak} that is bounded on every finite time strip and satisfies $u\in C([0,T];L^2(\mu_\eps))$ and $\nabla_pu\in L^2((0,T)\times\R^{2d},\dd t\dd\mu_\eps)$ for every $T>0$. If $g$ does not depend on time, then for every $s>0$ the function $t\mapsto u(t+s)$ is the solution with initial datum $u(s)$. For $0\leq t_1<t_2$,
          \begin{equation}\label{eq:cauchy-energy}
            \frac12\|u(t_2)\|_2^2+\int_{t_1}^{t_2}\Bigl(\gamma\eps\|\nabla_pu\|_2^2+\int\kappa u^2\dd\mu_\eps\Bigr)\dd t
            =\frac12\|u(t_1)\|_2^2+\int_{t_1}^{t_2}\!\!\int gu\dd\mu_\eps\dd t.
          \end{equation}
    \item\label{item:cauchy-comparison} If $u_1,u_2$ solve~\eqref{eq:cauchy} with data $f_1\leq f_2$ and sources $g_1\leq g_2$, then $u_1\leq u_2$. If $g_1=g_2$, then $\|(u_1(t)-u_2(t))_+\|_2\leq\|(f_1-f_2)_+\|_2$. If $\kappa_1\geq\kappa_2$ and both problems have the same data $f\geq0$ and source $g\geq0$, the solution with absorption $\kappa_1$ lies below the solution with absorption $\kappa_2$.
    \item\label{item:cauchy-stationary} If $w$ is bounded, $\nabla_pw\in L^2(\mu_\eps)$ and $-\Lop_\eps w+\kappa w=g_0$ in distributions for a bounded $g_0$, then $u(t)=w$ is the solution with $f=w$ and $g=g_0$. Moreover, if $u$ solves~\eqref{eq:cauchy} and $0\leq t_1<t_2$, then $W=\int_{t_1}^{t_2}u(t)\dd t$ satisfies
          \begin{equation}\label{eq:cauchy-time-integral}
            -\Lop_\eps W+\kappa W=u(t_1)-u(t_2)+\int_{t_1}^{t_2}g(t)\dd t,
            \qquad \|\nabla_pW\|_2^2\leq(t_2-t_1)\int_{t_1}^{t_2}\|\nabla_pu(t)\|_2^2\dd t,
          \end{equation}
          with the equation in distributions.
    \item\label{item:cauchy-duality} If $u$ solves~\eqref{eq:cauchy} and $u^*$ solves the corresponding problem for $\Lop_\eps^*$, with the same $\kappa$, bounded datum $f^*$ and bounded source $g^*$, then for every $t>0$
          \begin{equation}\label{eq:cauchy-duality}
            \int u(t)f^*\dd\mu_\eps+\int_0^t\!\!\int u(\tau)g^*(t-\tau)\dd\mu_\eps\dd\tau
            =\int fu^*(t)\dd\mu_\eps+\int_0^t\!\!\int g(\tau)u^*(t-\tau)\dd\mu_\eps\dd\tau.
          \end{equation}
          If $u,w$ are bounded, $\nabla_pu,\nabla_pw\in L^2(\mu_\eps)$, and $-\Lop_\eps u=r$, $-\Lop_\eps^*w=r^*$ in distributions with bounded $r,r^*$, then $\int rw\dd\mu_\eps=\int ur^*\dd\mu_\eps$.
    \item\label{item:cauchy-penalty} The penalized adjoint equilibrium potentials $h_{k,\eps}^*$ defined in \eqref{eq:potential-selection} have continuous representatives selected by the time evolution and satisfy
          \begin{equation}\label{eq:finite-penalty-equation}
            0\le h_{k,\eps}^*\le1,\qquad \nabla_ph_{k,\eps}^*\in L^2(\mu_\eps),\qquad
            -\Lop_\eps^*h_{k,\eps}^*+k\ind_{A^\circ\cup B^\circ}h_{k,\eps}^*=k\ind_{A}.
          \end{equation}
          They converge pointwise and strongly in $L^2(\mu_\eps)$ to $h_\eps^*\in[0,1]$ as $k\to\infty$.
  \end{enumerate}
  Items~\ref{item:cauchy-existence}--\ref{item:cauchy-stationary} hold also with $\Lop_\eps^*$ in place of $\Lop_\eps$.
\end{proposition}

By~Lemma~\ref{ca:lem:kinetic-weak-capacity}, the penalty limit of this construction yields nonnegative equilibrium measures with
\begin{equation}\label{eq:ek-sources}
  -\rho_\eps\Lop_\eps h_\eps=\mu_{A,\eps}-\mu_{B,\eps},\qquad
  -\rho_\eps\Lop_\eps^*h_\eps^*=\eta_{A,\eps}-\eta_{B,\eps}.
\end{equation}
Each measure is supported on the boundary of its set, and the identities are understood in the weighted distributional sense of~\eqref{ca:eq:kinetic-distribution-convention}. The two measures on $\partial A$ have the same mass, and, as for reversible diffusions in~\cite[(2.9)--(2.13)]{BEGK}, we call their common value the capacity:
\begin{equation}\label{eq:ek-source-mass}
  c_\eps:=\capa_\eps(A,B)
  =\mu_{A,\eps}(\partial A)=\eta_{A,\eps}(\partial A).
\end{equation}
Note that the measures in~\eqref{eq:ek-sources} define $c_\eps$ even when $h_\eps^*$ has no continuous extension to $\partial A$. Ramil~\cite[Section~3.3, Theorem~3.11 and Remark~3.12]{Ramil} likewise defines the equilibrium measure as a distribution, and shows that the forward and adjoint capacities coincide. He works with smooth potentials satisfying a growth condition, and with bounded connected $C^{3,1}$ sets with a path-connected complement in the sense of~\cite[Assumption~3.3]{Ramil}. Let $f$ be a smooth lifting of the boundary values (see~Lemma~\ref{lem:separator}), i.e., a compactly supported function equal to one near $A$ and zero near $B$. By~Lemma~\ref{ca:lem:kinetic-weak-capacity}, we may test~\eqref{eq:ek-sources} against $f$, and we get $c_\eps=\int h_\eps^*(-\Lop_\eps f)\dd\mu_\eps$. This is the weak definition of the equilibrium measure and capacity in~\cite[Proposition~2.8]{LRS}.

\subsection{Paths through sublevels}\label{sec:geometry}

In~Section~\ref{sec:wells} we carry local estimates from one region to another along paths in sublevels of $\Hh$. When $\Hh$ has only two local minima, every point is joined to one of them by a path at an arbitrarily small increase of energy. If the minima are strict, then at every level between the higher minimum value and the communication height the closed sublevel has exactly two components, one containing each minimum. Smoothing the indicator of a neighborhood of one of them, we obtain the lifting $f$ used there.

\begin{lemma}\label{lem:sublevel-access}
  Let $\Hh:\R^{2d}\to\R$ be continuous with compact sublevels, and suppose that its only local minima, including non-strict local minima, are the two distinct points $x_a,x_b$. Every nonempty connected component of $\{\Hh<t\}$ contains at least one of these points. Consequently, for every $x\in\R^{2d}$ and $\eta>0$, there is a polygonal path from $x$ to one of $x_a,x_b$ on which $\Hh<\Hh(x)+\eta$.

\end{lemma}
\begin{proof}
  Let $C$ be a component of $\{\Hh<t\}$. Then $\partial C\subset\{\Hh=t\}$, since a boundary point has value at most $t$, and if its value were smaller, a connected ball in the open sublevel meeting $C$ would belong to $C$. The closure of $C$ is compact, and a minimizer of $\Hh$ on this closure has value smaller than $t$, since $C$ contains such a point. It therefore lies in $C$ and is a local minimum in the ambient space. Since open connected subsets of Euclidean space are polygonally connected, it remains to apply this to the component containing $x$ at level $\Hh(x)+\eta$.\qedhere
\end{proof}

\begin{lemma}\label{lem:separator}
  Let $\Hh:\R^{2d}\to\R$ be continuous with compact sublevels, and suppose that its only local minima, including non-strict local minima, are two distinct strict minima $x_a,x_b$. Define $\Hh(x_a;x_b)$ by~\eqref{eq:communication-height}. Then $\Hh(x_a;x_b)>\max\{\Hh(x_a),\Hh(x_b)\}$. For every
  $\max\{\Hh(x_a),\Hh(x_b)\}<\lambda<\Hh(x_a;x_b)$, the closed sublevel $\{\Hh\leq\lambda\}$ has exactly two connected components, containing $x_a$ and $x_b$, respectively. There is $f\in C_c^\infty(\R^{2d})$, with $0\leq f\leq1$, equal to one near its $x_a$ component and zero near its $x_b$ component, such that
  \begin{equation*}
    \supp(\partial^\alpha f)\subset\{\Hh>\lambda\}\qquad(|\alpha|\geq1)\,.
  \end{equation*}
  If moreover $\Hh(q,p)=U(q)+|p|^2/2$ with $U$ locally Lipschitz, $x_a=(q_a,0)$, $x_b=(q_b,0)$, $A\subset K_a(\lambda)$ and $B\subset K_b(\lambda)$, then $f=1$ near $A$ and $f=0$ near $B$. For $0<\eps\leq1$,
  \begin{equation*}
    |\Lop_\eps f|+|\Lop_\eps^*f|\leq C\ind_{K_f}\quad\text{almost everywhere},\qquad K_f\Subset\{\Hh>\lambda\}\,,
  \end{equation*}
  with $\Lop_\eps,\Lop_\eps^*$ as in~\eqref{eq:generator} and \eqref{eq:adjoint}.
\end{lemma}
\begin{proof}
  Choose disjoint small closed balls centered at the minima on which strict minimality holds. On the boundary sphere centered at $x_i$, compactness and strict minimality give a minimum value $\Hh(x_i)+\delta_i$, with $\delta_i>0$. Every path between the minima crosses both spheres, and thus $\Hh(x_a;x_b)\geq\max_i(\Hh(x_i)+\delta_i)>\max_i\Hh(x_i)$.

  At every level $t$ between $\max_i\Hh(x_i)$ and $\Hh(x_a;x_b)$, the open sublevel has exactly two components. Indeed, each component contains a minimum by Lemma~\ref{lem:sublevel-access}, and if both minima belonged to one component, then, by polygonal connectivity, they would be joined by a path of height less than $t$, contrary to $t<\Hh(x_a;x_b)$. We denote by $C_a(t),C_b(t)$ the components containing $x_a,x_b$.

  We identify the components of the closed sublevel by intersecting nested compact sets. Fix $c$ with $\lambda<c<\Hh(x_a;x_b)$. For $t_m\downarrow\lambda$ with $\lambda<t_m<c$, the compact connected sets $\overline{C_i(t_m)}$ are nested, so their intersection $F_i$ is compact and connected. It contains $x_i$ and lies in $\{\Hh\leq\lambda\}$. If $\Hh(x)\leq\lambda$, then $\Hh(x)<t_m<c$ for every $m$, so $x$ lies in some $C_i(t_m)$ at each level. The connected set $C_i(t_m)$ contains $x_i$ and lies in $\{\Hh<c\}$, so $C_i(t_m)\subset C_i(c)$. As $C_a(c)$ and $C_b(c)$ are disjoint, the index $i$ is the same for every $m$, and hence $x\in\bigcap_m\overline{C_i(t_m)}=F_i\subset F_a\cup F_b$. The same argument, applied to the connected closure $\overline{C_i(t_m)}\subset\{\Hh\leq t_m\}$, shows that $\overline{C_i(t_m)}\subset C_i(c)$, so $F_a$ and $F_b$ are disjoint. Thus $F_a,F_b$ are exactly the two components of the closed sublevel.

  The same argument applies at level $c$, and we let $4\rho$ be smaller than the distance between the two disjoint compact components of $\{\Hh\leq c\}$. Let $f$ be the convolution of the indicator of the $2\rho$-neighborhood of the $x_a$ component with a smooth nonnegative kernel of unit integral supported in $B_\rho$. Then $f\in C_c^\infty$, $0\le f\le1$, $f=1$ on the $\rho$-neighborhood of the $x_a$ component and $f=0$ on the $\rho$-neighborhood of the $x_b$ component. Every derivative of positive order vanishes on a neighborhood of $\{\Hh\leq c\}$, so its support, which is compact, lies in $\{\Hh>c\}\subset\{\Hh>\lambda\}$. The sets $A,B$ lie in the respective components $K_a(\lambda),K_b(\lambda)$, so the constructed function has their prescribed values. Finally, the operator bound holds because $p$ and the weak gradient $\nabla U$ are bounded on the compact support of the derivatives, and $\eps\leq1$.
\end{proof}

\subsection{Local kinetic Poincar\'e inequalities}\label{sec:moments}

Diffusion acts only in $p$, while our estimates must also control variation in $q$. This control comes from transport, which converts first moments in momentum into position derivatives, measured in a negative norm. Both the name and the argument are taken from the kinetic Poincar\'e inequality of Albritton--Armstrong--Mourrat--Novack~\cite[Theorem~1.3 and Steps~1--3 of its proof]{AAMN}. We need the inhomogeneous form, since the absorption terms will enter as an $L^2$ source.

\begin{lemma}\label{lem:local-moment}
  Let $Q=Q_q\times Q_p\subset\R^d\times\R^d$ be a product of bounded open cubes, let $\gamma>0$, and suppose $\nabla U\in L^\infty(Q_q;\R^d)$. For $0<\eps\leq1$, set
  \begin{equation*}
    \Lop_\eps=p\cdot\nabla_q-(\nabla U(q)+\gamma p)\cdot\nabla_p+\gamma\eps\Delta_p\,.
  \end{equation*}
  If $u,\nabla_p u,r\in L^2(Q)$ and $-\Lop_\eps u=r$ in distributions on $Q$, then
  \begin{equation}\label{eq:local-moment}
    \inf_{c\in\R}\|u-c\|_{L^2(Q)}\leq C_Q\bigl(\|\nabla_p u\|_{L^2(Q)}+\|r\|_{L^2(Q)}\bigr)\,,
  \end{equation}
  where $C_Q$ depends only on $Q,d,\gamma$ and $\|\nabla U\|_{L^\infty(Q_q)}$.
\end{lemma}

We also need the kinetic Poincar\'e inequality with an integrable source. For a finite-measure set $E$, write $(u)_E=|E|^{-1}\int_Eu$.

\begin{lemma}\label{lem:poisson-moment-l1}
  Let $Q=Q_q\times Q_p$ be a product of bounded open cubes, and suppose that $\nabla U\in L^\infty(Q_q;\R^d)$. If $0<\eps\leq1$, $u,\nabla_p u\in L^2(Q)$, $r\in L^1(Q)$, and $-\Lop_\eps u=r$ in distributions on $Q$, then
  \begin{equation}\label{eq:poisson-moment-l1}
    \|u-(u)_Q\|_{L^1(Q)}
    \leq C_Q\bigl(\|\nabla_p u\|_{L^2(Q)}+\|r\|_{L^1(Q)}\bigr)\,,
  \end{equation}
  where $C_Q$ depends only on $Q,d,\gamma$ and $\|\nabla U\|_{L^\infty(Q_q)}$.
\end{lemma}

Let us first carry out a calculation common to both proofs, under the assumptions $u,\nabla_p u\in L^2(Q)$, $r\in L^1(Q)$ (which covers the first lemma, since $Q$ is bounded) and $-\Lop_\eps u=r$.

Choose $\zeta\in C_c^\infty(Q_p)$ with integral one, and put
\begin{equation*}
  a(q)=\int_{Q_p}u(q,p)\zeta(p)\dd p\,,\qquad z(q,p)=u(q,p)-a(q)\,.
\end{equation*}
Now, if we let $b(q)$ be the ordinary momentum average of $u$, since $u,\nabla_p u\in L^2(Q)$, by Fubini's theorem and the standard Poincaré inequality applied on each $Q_p$ we have $\|u-b\|_{L^2(Q)}\leq C_Q\|\nabla_p u\|_{L^2(Q)}$. Now, $a-b=\int_{Q_p}(u-b)\zeta\dd p$, Cauchy-Schwarz and the fact that $\zeta$ has integral one give $\|a-b\|_{L^2(Q)}\leq|Q_p|^{1/2}\|u-b\|_{L^2(Q)}$, and hence (up to some relabeling of the constant),
\begin{equation}\label{eq:local-moment-velocity}
  \|z\|_{L^2(Q)}\leq C_Q\|\nabla_p u\|_{L^2(Q)}\,.
\end{equation}

Set $\zeta_j=-\partial_{p_j}\zeta$, so that, after an integration by parts, $\int_{Q_p}\zeta_j\dd p=0$ and $\int_{Q_p}p_i\zeta_j\dd p=\delta_{ij}$. Testing $-\Lop_\eps u=r$ against $\varphi(q)\zeta_j(p)$, where $\varphi\in C_c^\infty(Q_q)$, yields
\begin{equation}\label{eq:local-moment-test}
  -\int_Q u\zeta_j p\cdot\nabla_q\varphi\dd q\dd p
  =\int_Q\varphi\bigl[(\nabla U+\gamma p)\zeta_j+\gamma\eps\nabla_p\zeta_j\bigr]\cdot\nabla_p u\dd q\dd p
  -\int_Q r\varphi\zeta_j\dd q\dd p\,.
\end{equation}
In order not to differentiate $\nabla U$, we have integrated the diffusion term by parts in $p$ and kept the drift term as an $L^2$ function. Substituting $u=a+z$, we obtain, in distributions on $Q_q$,
\begin{equation}\label{eq:local-moment-identity}
  \partial_{q_j}a=-\sum_{i=1}^d\partial_{q_i}M_{ij}+N_j-S_j\,,
\end{equation}
where
\begin{align*}
  M_{ij}(q) & =\int_{Q_p}p_i\zeta_j(p)z(q,p)\dd p\,,                                                                           \\
  N_j(q)    & =\int_{Q_p}\bigl[(\nabla U(q)+\gamma p)\zeta_j(p)+\gamma\eps\nabla_p\zeta_j(p)\bigr]\cdot\nabla_p u(q,p)\dd p\,, \\
  S_j(q)    & =\int_{Q_p}r(q,p)\zeta_j(p)\dd p\,.
\end{align*}
By~\eqref{eq:local-moment-velocity}, boundedness of $p$ and $\nabla U$ on $Q$, and $\eps\leq1$,
\begin{equation}\label{eq:poisson-tensor-bounds}
  \sum_{i,j}\|M_{ij}\|_{L^2(Q_q)}+\sum_j\|N_j\|_{L^2(Q_q)}
  \leq C_Q\|\nabla_p u\|_{L^2(Q)},\qquad
  \sum_j\|S_j\|_{L^1(Q_q)}\leq C_Q\|r\|_{L^1(Q)}\,.
\end{equation}
If $r\in L^2(Q)$, we also have, by Cauchy--Schwarz,
\begin{equation*}
  \sum_j\|S_j\|_{L^2(Q_q)}\leq C_Q\|r\|_{L^2(Q)}\,.
\end{equation*}

\begin{proof}[Proof of Lemma~\ref{lem:local-moment}]
  Pair~\eqref{eq:local-moment-identity} with a vector field $\varphi\in H_0^1(Q_q;\R^d)$. The terms containing $M_{ij}$ are bounded by $\|M_{ij}\|_2\|\partial_{q_i}\varphi_j\|_2$, and the terms containing $N_j,S_j$ by $(\|N_j\|_2+\|S_j\|_2)\|\varphi_j\|_2$. Using~\eqref{eq:poisson-tensor-bounds} for $M_{ij}$ and $N_j$ and the $L^2$ bound for $S_j$ just above, we get $\|\nabla_q a\|_{H^{-1}(Q_q;\R^d)}\leq C_Q(\|\nabla_p u\|_{L^2(Q)}+\|r\|_{L^2(Q)})$, with $H^{-1}=(H_0^1)^*$.

  On the cube $Q_q$ the negative norm controls the oscillation, and by~\cite[Lemma~3.1]{AAMN} we have $\|a-(a)_{Q_q}\|_{L^2(Q_q)}\leq C_Q\|\nabla_qa\|_{H^{-1}(Q_q;\R^d)}$. Combining this with~\eqref{eq:local-moment-velocity}, and multiplying the position norm by $|Q_p|^{1/2}$, we arrive at~\eqref{eq:local-moment} with $c=(a)_{Q_q}$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:poisson-moment-l1}]
  We use the common calculation, with $z=u-a$, and put $c_0=(a)_{Q_q}$ and
  \begin{equation*}
    h=\operatorname{sgn}(a-c_0)-(\operatorname{sgn}(a-c_0))_{Q_q}\,.
  \end{equation*}
  Then $\int_{Q_q}h=0$, $\|h\|_\infty\leq2$, and $\int_{Q_q}ah=\|a-c_0\|_{L^1(Q_q)}$. To recover $\int_{Q_q}ah$ from~\eqref{eq:local-moment-identity}, we need a vector field with divergence $h$. For an exponent $s_*>\max\{d,2\}$, the Bogovski\u{\i} right inverse on a cube provides $W\in W_0^{1,s_*}(Q_q;\R^d)$ with
  \begin{equation*}
    \nabla_q\cdot W=h,\qquad
    \|W\|_{W^{1,s_*}(Q_q)}\leq C_Q\|h\|_{L^{s_*}(Q_q)}\leq C_Q\,.
  \end{equation*}
  The cube is starlike with respect to an interior ball, so the finite-$s_*$ bound and the zero-boundary support property follow from~\cite[Corollary~3.4, Remark~3.5 and Proposition~4.1(ii)]{CostabelMcIntosh}, at top form degree. Morrey's inequality ($s_*>d$) and H\"older's inequality ($s_*>2$) imply
  \begin{equation*}
    \|W\|_{L^\infty(Q_q)}+\|\nabla_qW\|_{L^2(Q_q)}\leq C_Q\,.
  \end{equation*}
  In dimension one the same bounds follow from the explicit primitive $W(t)=\int_{\inf Q_q}^th(\tau)\dd\tau$.

  We pair~\eqref{eq:local-moment-identity} with $W$ by approximating $W$ in $W_0^{1,s_*}$ by compactly supported smooth vector fields. They converge uniformly and in $H^1$, so the terms containing $S\in L^1$ and $M,N\in L^2$ converge, and so does the divergence pairing, as $a\in L^2$. Consequently,
  \begin{align*}
    \|a-c_0\|_{L^1(Q_q)}
     & =-\sum_{i,j}\int_{Q_q}M_{ij}\partial_{q_i}W_j\dd q
    -\sum_j\int_{Q_q}N_jW_j\dd q+\sum_j\int_{Q_q}S_jW_j\dd q         \\
     & \leq C_Q\bigl(\|\nabla_p u\|_{L^2(Q)}+\|r\|_{L^1(Q)}\bigr)\,.
  \end{align*}
  Together with~\eqref{eq:local-moment-velocity}, this bounds $\|u-c_0\|_{L^1(Q)}$, and since $|Q|\,|(u)_Q-c_0|\leq\|u-c_0\|_{L^1(Q)}$, we obtain~\eqref{eq:poisson-moment-l1}.
\end{proof}

\subsection{Convex Laplace integrals}\label{sec:convex-laplace}

Near the saddle and in the examples, the capacity estimates involve Gibbs integrals of convex profiles. Both bounds we need come from a dilation: multiplying the exponent by a constant $c>0$ changes such an integral by at most a factor $\max\{c,c^{-1}\}^N$, and the set where the profile is large has exponentially small Gibbs measure. The second bound controls the error in the saddle approximation~\eqref{sh:eq:shared-approximation}. The argument is the convexity argument behind the Laplace bounds and sublevel doubling in~\cite[Section~3.2, (3.10)]{AJV}.

\begin{lemma}\label{cg:lem:convex-scaling}
  Let $K\subset\R^N$ be an open convex set containing zero, and let $f:K\to[0,\infty)$ be finite convex with $f(0)=0$. Suppose $Z(1)=\int_Ke^{-f/\eps}\dd x\in(0,\infty)$, and set $Z(c)=\int_Ke^{-cf/\eps}\dd x$. Then
  \begin{equation}\label{cg:eq:convex-scaling}
    \begin{aligned}
      Z(1)\leq Z(c)\leq c^{-N}Z(1) & \quad(0<c\leq1)\,, \\
      c^{-N}Z(1)\leq Z(c)\leq Z(1) & \quad(c\geq1)\,.
    \end{aligned}
  \end{equation}
\end{lemma}
\begin{proof}
  For $0<c\leq1$ we have $f(cx)\leq cf(x)$ by convexity. Changing variables and using $cK\subset K$, we get
  \begin{equation*}
    Z(c)\leq\int_Ke^{-f(cx)/\eps}\dd x=c^{-N}\int_{cK}e^{-f(y)/\eps}\dd y\leq c^{-N}Z(1)\,.
  \end{equation*}
  For $c\geq1$, integrate over $K/c\subset K$ and use $cf(y/c)\leq f(y)$, which follows from convexity and $f(0)=0$:
  \begin{equation*}
    Z(c)\geq c^{-N}\int_Ke^{-cf(y/c)/\eps}\dd y\geq c^{-N}Z(1)\,.
  \end{equation*}
  The remaining inequalities follow from $f\geq0$.
\end{proof}

For $K$ and $f$ as in Lemma~\ref{cg:lem:convex-scaling}, the set $\{f>t\}$ has exponentially small mass under the Gibbs measure $\dd\pi_\eps=Z(1)^{-1}e^{-f/\eps}\dd x$. For $0\leq\beta\leq1/2$ and $t>0$, we have $e^{-(1-\beta)f/\eps}\leq e^{-t/(4\eps)}e^{-f/(4\eps)}$ on $\{f>t\}$, and hence, by~\eqref{cg:eq:convex-scaling} with $c=1/4$, we obtain the exponentially tilted tail bound
\begin{equation}\label{cg:eq:tilted-tail}
  \int_{\{f>t\}}e^{\beta f/\eps}\dd\pi_\eps\leq e^{-t/(4\eps)}\frac{\int_Ke^{-f/(4\eps)}\dd x}{Z(1)}\leq4^Ne^{-t/(4\eps)}\,.
\end{equation}

The transverse Gibbs integral at cusp saddles in~Section~\ref{sh:sec:gibbs} and the distance, cut and current estimates at diffusive saddles in~Sections~\ref{cg:sec:geometry} and \ref{cp:sec:kinetic-global} are computed on a saddle neighborhood that does not shrink with $\eps$. On such a neighborhood the error is small relative to the profile only close to the minimum point $0$ of $f$, and elsewhere it is merely bounded by a fraction of the profile. This suffices, because by~\eqref{cg:eq:tilted-tail} the Gibbs mass of $\{f>t\}$ stays exponentially small even when weighted by $e^{\beta f/\eps}$ with $\beta\leq1/2$. As in the proof of~\cite[Lemma~3.9]{AJV}, we split $K$ into a small sublevel of $f$ and its complement, and bound the integral over the complement as in~\cite[(3.13)]{AJV}.

\begin{lemma}\label{cg:lem:fixed-comparison}
  Let $K\subset\R^N$ be bounded, open, convex, and contain zero. Let $f\geq0$ be finite convex on a neighborhood of $\overline K$, with $f(0)=0$. Suppose $R$ is measurable, $|R|\leq f/8$, and for every $\delta>0$ there exists $t_\delta>0$ such that $|R|\leq\delta f$ on $\{f\leq t_\delta\}$. Set
  \begin{equation*}
    Z_{f,\eps}=\int_Ke^{-f/\eps}\dd x\,,\qquad \dd\pi_\eps=Z_{f,\eps}^{-1}e^{-f/\eps}\dd x\,,\qquad \theta_\eps=e^{-R/\eps}\,.
  \end{equation*}
  Then there is $c_f>0$, depending on $f$ and $K$, such that $Z_{f,\eps}\geq c_f\eps^N$ for all sufficiently small $\eps$. Moreover,
  \begin{equation}\label{cg:eq:fixed-comparison}
    \int_K|\theta_\eps-1|\dd\pi_\eps+\int_K(\theta_\eps+\theta_\eps^{-1}-2)\dd\pi_\eps\longrightarrow0\qquad(\eps\downarrow0)\,.
  \end{equation}
\end{lemma}
\begin{proof}
  Since $f$ is finite and convex near $0$ and $f(0)=0$, we have $f(x)\leq L|x|$ on a ball centered at $0$, and the lower bound for $Z_{f,\eps}$ follows by integrating over a ball of radius $c_0\eps$.

  Fix $0<\delta<1/8$ and set $S_\delta=\{f\leq t_\delta\}$. On $S_\delta$, the sum of the two integrands in \eqref{cg:eq:fixed-comparison} is bounded by $3(e^{\delta f/\eps}-1)$, while on $K\setminus S_\delta$ it is bounded by $4e^{f/(8\eps)}$. Using Lemma~\ref{cg:lem:convex-scaling} on the first set and \eqref{cg:eq:tilted-tail} with $\beta=1/8$ on the second, we conclude that
  \begin{align*}
    \int_K\bigl(|\theta_\eps-1|+\theta_\eps+\theta_\eps^{-1}-2\bigr)\dd\pi_\eps
     & \leq3\int_{S_\delta}(e^{\delta f/\eps}-1)\dd\pi_\eps
    +4\int_{K\setminus S_\delta}e^{f/(8\eps)}\dd\pi_\eps                  \\
     & \leq3\bigl((1-\delta)^{-N}-1\bigr)+4^{N+1}e^{-t_\delta/(4\eps)}\,.
  \end{align*}
  Letting first $\eps\downarrow0$ and then $\delta\downarrow0$, we obtain~\eqref{cg:eq:fixed-comparison}.
\end{proof}

\section{Capacity averaging}\label{sec:ek-averaging}

The equilibrium measure $\eta_{A,\eps}$ introduced in~Section~\ref{sec:analytic} has total mass $c_\eps$, the capacity between $A$ and $B$. We establish an exact identity for the average of the mean hitting time over $\partial A$ against this measure: after normalization by $c_\eps$, the average is the integral of the adjoint equilibrium potential divided by the capacity. In~Section~\ref{sec:wells} we show that this integral is asymptotic to the Gibbs mass of the starting well and that the hitting time is nearly constant near $x_a$. The capacity is estimated in~Sections~\ref{sh:sec:proof} and~\ref{sec:drift} for cusp saddles and diffusive saddles, respectively; Section~\ref{sec:ek-applications} combines these results to obtain the Eyring--Kramers formulas.

The difficulty is that we do not yet know whether the mean hitting time is finite. We begin by counting only the time spent before a fixed terminal time, so that the quantity we average is bounded. A finite-time averaging identity then gives a bound that does not grow with the terminal time. We show that this control extends throughout the region outside the target, allowing the terminal time to tend to infinity and yielding the identity~\eqref{eq:ek-averaging}.

\begin{proposition}[Capacity averaging]\label{lem:ek-averaging}
  Let $A,B$ be the tilted ellipsoids~\eqref{eq:terminals}. For every $\eps>0$, the mean hitting time~\eqref{eq:ek-t-selection} is finite and continuous on $\R^{2d}\setminus B$. It is nonnegative and satisfies
  \begin{equation}\label{eq:ek-poisson-global}
    T_\eps,\nabla_p T_\eps\in L^2_{\loc}(\R^{2d}\setminus B),\qquad
    -\Lop_\eps T_\eps=1\quad\text{in distributions on }\R^{2d}\setminus B.
  \end{equation}
  For the adjoint equilibrium measure $\eta_{A,\eps}$ of~\eqref{eq:ek-sources}, one has
  \begin{equation}\label{eq:ek-averaging}
    \int_{\partial A}T_\eps\dd\eta_{A,\eps}
    =\int h_\eps^*\dd\mu_\eps.
  \end{equation}
\end{proposition}

This is the kinetic counterpart of the averaging identities in~\cite[(2.27)]{BEGK} and~\cite[Proposition~2.9]{LRS}.

\subsection{Finite-penalty duality}\label{sec:ek-finite-time}

Fix $\eps>0$. For $k,T>0$, put
\begin{equation*}
  \begin{aligned}
    u_{k,T}         & =\int_0^T w_{k,\eps}(t)\dd t,       \\
    \eta_{A,k,\eps} & =k\ind_A(1-h_{k,\eps}^*)\mu_\eps\,.
  \end{aligned}
\end{equation*}
Here $w_{k,\eps}$ solves~\eqref{eq:ek-killed-evolution}, and $h_{k,\eps}^*$ is the penalized adjoint equilibrium potential of~\eqref{eq:potential-selection}.

\begin{proposition}\label{prop:ek-penalty-finite-time}
  For every $k,T>0$, $0\leq u_{k,T}\leq T$, $\nabla_pu_{k,T}\in L^2(\mu_\eps)$,
  \begin{equation}\label{eq:ek-penalty-truncated-poisson}
    -\Lop_\eps u_{k,T}+k\ind_Bu_{k,T}=\ind_{B^c}-w_{k,\eps}(T)\quad\text{in distributions},
  \end{equation}
  and
  \begin{equation}\label{eq:ek-penalty-finite-time}
    \int_A u_{k,T}\dd\eta_{A,k,\eps}
    =\int h_{k,\eps}^*[\ind_{B^c}-w_{k,\eps}(T)]\dd\mu_\eps\,.
  \end{equation}
\end{proposition}
\begin{proof}
  By comparison in~Proposition~\ref{prop:pde-input}\ref{item:cauchy-comparison}, $0\leq w_{k,\eps}(t)\leq1$, and hence $0\leq u_{k,T}\leq T$. The time-integral identity~\eqref{eq:cauchy-time-integral}, with $t_1=0$, $t_2=T$ and zero source, gives~\eqref{eq:ek-penalty-truncated-poisson} and $\nabla_pu_{k,T}\in L^2(\mu_\eps)$. By~\eqref{eq:finite-penalty-equation}, $0\leq h_{k,\eps}^*\leq1$, $\nabla_ph_{k,\eps}^*\in L^2(\mu_\eps)$ and, since $A$ and $B$ have null boundaries,
  \begin{equation*}
    -\Lop_\eps^*h_{k,\eps}^*=k\ind_A(1-h_{k,\eps}^*)-k\ind_Bh_{k,\eps}^*\,.
  \end{equation*}
  The two right-hand sides are bounded. The stationary pairing in~Proposition~\ref{prop:pde-input}\ref{item:cauchy-duality}, applied to $u=u_{k,T}$ and $w=h_{k,\eps}^*$, gives
  \begin{equation*}
    \int h_{k,\eps}^*[\ind_{B^c}-w_{k,\eps}(T)]\dd\mu_\eps-k\int_Bh_{k,\eps}^*u_{k,T}\dd\mu_\eps
    =\int_Au_{k,T}\dd\eta_{A,k,\eps}-k\int_Bh_{k,\eps}^*u_{k,T}\dd\mu_\eps\,.
  \end{equation*}
  Since both terms on $B$ have the same penalty rate $k$, they cancel, proving~\eqref{eq:ek-penalty-finite-time}.
\end{proof}

\subsection{Penalty limit at fixed time}\label{sec:ek-penalty-limit}

For $t>0$, write
\begin{equation}\label{eq:ek-selected-killed-evolution}
  w_\eps(t)=\lim_{k\to\infty}w_{k,\eps}(t)\,.
\end{equation}
The limit exists almost everywhere because $w_{k,\eps}$ decreases in $k$ by~Proposition~\ref{prop:pde-input}\ref{item:cauchy-comparison}; the next proposition specifies its continuous exterior representative.

\begin{proposition}\label{prop:ek-penalty-limit}
  Fix $\eps>0$, and for $T>0$ put $u_T=\int_0^Tw_\eps(t)\dd t$.
  \begin{enumerate}[label=(\alph*)]
    \item At each $t>0$, $w_{k,\eps}(t)\to w_\eps(t)$ strongly in $L^2(\mu_\eps)$, and $w_\eps(t)=0$ almost everywhere on $B$. On $(0,\infty)\times(\R^{2d}\setminus B)$ the limit has a continuous representative, the convergence is locally uniform, and, for this representative,
          \begin{equation}\label{eq:ek-killed-time-order}
            0\leq w_\eps(t+s,x)\leq w_\eps(t,x)\leq1
            \qquad(s,t>0,\ x\notin B)\,.
          \end{equation}
    \item For every $T>0$, $0\leq u_T\leq T$, and the global $L^2$ representative of $u_T$ is zero almost everywhere on $B$. On $\R^{2d}\setminus B$, $u_T$ is continuous, equals at every point the inner limit in~\eqref{eq:ek-t-selection} at $t=T$, and is the locally uniform limit of $u_{k,T}$. Moreover,
          \begin{equation}\label{eq:ek-selected-truncated-poisson}
            \nabla_pu_T\in L^2(\mu_\eps),\qquad
            -\Lop_\eps u_T=1-w_\eps(T)
            \quad\text{in distributions on }\R^{2d}\setminus B\,.
          \end{equation}
    \item For every $T>0$,
          \begin{equation}\label{eq:ek-selected-finite-time}
            \int_{\partial A}u_T\dd\eta_{A,\eps}
            =\int h_\eps^*[1-w_\eps(T)]\dd\mu_\eps\,.
          \end{equation}
  \end{enumerate}
\end{proposition}

\begin{proof}
  Write $\|\cdot\|_2=\|\cdot\|_{L^2(\mu_\eps)}$. Positivity and comparison give $0\leq w_{k,\eps}\leq1$ and monotonicity in $k$. Bounded convergence in the finite Gibbs measure gives strong $L^2$ convergence at each fixed time. The whole-space Cauchy energy identity~\eqref{eq:cauchy-energy}, with $t_1=0$, $t_2=T$, zero source, absorption coefficient $\kappa=k\ind_B$ and initial datum $\ind_{B^c}$, gives
  \begin{equation}\label{eq:ek-penalty-killed-energy}
    \frac12\|w_{k,\eps}(T)\|_2^2
    +\gamma\eps\int_0^T\|\nabla_pw_{k,\eps}(t)\|_2^2\dd t
    +k\int_0^T\!\int_Bw_{k,\eps}(t)^2\dd\mu_\eps\dd t
    =\frac12\mu_\eps(B^c)\,.
  \end{equation}
  For fixed $k$, the source $-k\ind_Bw_{k,\eps}$ is bounded. The Dirichlet energy and~Lemma~\ref{ca:lem:kinetic-local-estimates} give continuous representatives at positive times. Thus comparisons hold pointwise for these representatives. On a compact cylinder in $(0,\infty)\times(\R^{2d}\setminus B)$, the penalty vanishes and~\eqref{eq:ek-penalty-killed-energy} bounds $\nabla_pw_{k,\eps}$ in $L^2$, independently of $k$. By the substitution after~Lemma~\ref{ca:lem:kinetic-local-estimates}, that lemma applies. Since $0\leq w_{k,\eps}\leq1$ and the source is zero, it gives a common H\"older exponent and a common bound for all $k$ on each smaller cylinder. The functions $w_{k,\eps}$ are therefore uniformly bounded and equicontinuous on every compact subset of $(0,\infty)\times(\R^{2d}\setminus B)$.

  Being equicontinuous and decreasing in $k$, the family converges locally uniformly to its pointwise limit $w_\eps$, which is continuous. For each fixed $t>0$, both this convergence and the $L^2(\mu_\eps)$ convergence proved above apply to $w_{k,\eps}(t)$, so the two limits agree almost everywhere outside $B$.

  Since $0\leq w_{k,\eps},w_\eps\leq1$, the time interval $(0,\delta)$ contributes at most $2\delta$ to $|u_{k,T}-u_T|$. Hence $u_{k,T}\to u_T$ locally uniformly outside $B$, and $u_T$ is continuous there. Bounded convergence also identifies $u_T$ with the global $L^2$ limit of $u_{k,T}$. Cauchy--Schwarz in time together with~\eqref{eq:ek-penalty-killed-energy} gives
  \begin{equation}\label{eq:ek-integrated-penalty-energy}
    \|\nabla_pu_{k,T}\|_2^2
    \leq T\int_0^T\|\nabla_pw_{k,\eps}(t)\|_2^2\dd t
    \leq\frac{TZ_\eps}{2\gamma\eps}\,.
  \end{equation}
  Here $Z_\eps=\mu_\eps(\R^{2d})$, see~\eqref{eq:gibbs}. The bound in~\eqref{eq:ek-integrated-penalty-energy} gives a subsequence for which $\nabla_pu_{k,T}$ converges weakly in $L^2(\mu_\eps)$. Since $u_{k,T}\to u_T$ in $L^2(\mu_\eps)$, integration by parts against compactly supported smooth vector fields shows that the limit is $\nabla_pu_T$, so $\nabla_pu_T\in L^2(\mu_\eps)$. By~\eqref{eq:ek-penalty-truncated-poisson}, $-\Lop_\eps u_{k,T}=1-w_{k,\eps}(T)$ outside $B$. Test this equation with $\varphi\in C_c^\infty(\R^{2d}\setminus B)$ and let $k\to\infty$. The locally uniform convergence of $u_{k,T}$ and strong $L^2(\mu_\eps)$ convergence of $w_{k,\eps}(T)$ give~\eqref{eq:ek-selected-truncated-poisson}.

  We check that the limit is zero on $B$ at every positive time. Since
  \begin{equation*}
    (\partial_t-\Lop_\eps)w_{k,\eps}=-k\ind_Bw_{k,\eps}\leq0\,,
  \end{equation*}
  $w_{k,\eps}$ is a nonnegative subsolution of the equation without penalty, and so are its truncations, by~Lemma~\ref{ca:lem:local-chain-rule}; see also the proof of~Lemma~\ref{lem:kinetic-upper} in~Section~\ref{sec:flatness}. Fix $t>0$ and $K\Subset B^\circ$. After the change $y=-q$, cover $\{t\}\times K$ by finitely many smaller kinetic cylinders whose larger cylinders remain in $(0,\infty)\times B^\circ$ and a fixed finite time interval. The local upper bound~\eqref{ca:eq:kinetic-local-upper} has constants independent of $k$. The penalty term in~\eqref{eq:ek-penalty-killed-energy}, and the upper and lower weight bounds on those compact cylinders, bound the relevant space-time squared norm by $C/k$. Hence
  \begin{equation*}
    \sup_Kw_{k,\eps}(t)\leq C_{K,t,\eps}k^{-1/2}\longrightarrow0\,.
  \end{equation*}
  Finite-$k$ continuity makes the essential-supremum estimate valid at the specified time. Exhaust $B^\circ$ and use the zero volume of $\partial B$. Thus $w_\eps(t)=0$ almost everywhere on $B$ for each $t>0$, and bounded convergence in time makes the global $u_T$ zero there as well.

  For $s>0$, by~Proposition~\ref{prop:pde-input}\ref{item:cauchy-existence}, the functions $w_{k,\eps}(\cdot+s)$ and $w_{k,\eps}$ solve~\eqref{eq:ek-killed-evolution} with data $w_{k,\eps}(s)$ and $\ind_{B^c}$. The contraction of positive parts in~Proposition~\ref{prop:pde-input}\ref{item:cauchy-comparison} gives, for $t>0$,
  \begin{equation*}
    \|(w_{k,\eps}(t+s)-w_{k,\eps}(t))_+\|_2
    \leq\|(w_{k,\eps}(s)-\ind_{B^c})_+\|_2\,.
  \end{equation*}
  The last norm tends to zero because $w_\eps(s)\leq \ind_{B^c}$ almost everywhere: the limit is zero on $B$ and at most one outside. Strong convergence at the fixed times gives $w_\eps(t+s)\leq w_\eps(t)$ almost everywhere. Continuity outside $B$ gives~\eqref{eq:ek-killed-time-order} at every $x\in\R^{2d}\setminus B$, for all $s,t>0$.

  Finally, $\eta_{A,k,\eps}$ is supported in $A$, its mass is bounded independently of $k$ by~Lemma~\ref{ca:lem:kinetic-soft}, and it converges weakly to $\eta_{A,\eps}$ as $k\to\infty$ by~Lemma~\ref{ca:lem:kinetic-weak-capacity}. Local uniform convergence of $u_{k,T}$ near $A$ and weak convergence of $\eta_{A,k,\eps}$ therefore give convergence of the integral on the left of~\eqref{eq:ek-penalty-finite-time}. The fixed test in this passage is $u_T$ multiplied by a compact cutoff equal to one near $A$, which is continuous because $A\Subset\R^{2d}\setminus B$. On the right, strong $L^2$ convergence of both bounded factors gives $L^1$ convergence of their product. Since $h_\eps^*=0$ almost everywhere on $B$ (Lemma~\ref{ca:lem:kinetic-weak-capacity}), the resulting integral of $h_\eps^*[\ind_{B^c}-w_\eps(T)]$ is exactly the right side of~\eqref{eq:ek-selected-finite-time}. The pointwise limit $u_T=\lim_{k\to\infty}u_{k,T}$ outside $B$ and~\eqref{eq:ek-selected-killed-evolution} give the stated inner-limit identification.
\end{proof}

\subsection{The infinite-time limit}\label{sec:ek-infinite-time}

\begin{proof}[Proof of Proposition~\ref{lem:ek-averaging}]
  Fix $\eps>0$. Write $u_\infty=\sup_{T>0}u_T$, initially allowing infinity. By~Proposition~\ref{prop:ek-penalty-limit},
  \begin{equation*}
    0\leq\int_{\partial A}u_T\dd\eta_{A,\eps}
    =\int h_\eps^*[1-w_\eps(T)]\dd\mu_\eps\leq Z_\eps\,.
  \end{equation*}
  The functions $u_T$ increase with $T$, since $w_\eps\geq0$. Monotone convergence gives $\int_{\partial A}u_\infty\dd\eta_{A,\eps}\leq Z_\eps$. The capacity $c_\eps=\eta_{A,\eps}(\partial A)$ of~\eqref{eq:ek-source-mass} is strictly positive by~Theorem~\ref{ca:thm:energy}. Hence $u_\infty(z)<\infty$ for some $z\in\partial A$. Since $A\cap B=\emptyset$, $z$ is an interior point of $\R^{2d}\setminus B$, where $u_T$ is continuous.

  \emph{Step 1: The local Harnack inequality.} For every finite $T$, the nonnegative continuous function $u_T$ satisfies
  \begin{equation*}
    -\Lop_\eps u_T=1-w_\eps(T),\qquad 0\leq w_\eps(T)\leq1
    \quad\hbox{in }\R^{2d}\setminus B\,.
  \end{equation*}
  Set $y=-q$ and $f_T(\tau,y,p)=u_T(-y,p)$, independent of the artificial time $\tau$. By the substitution after~Lemma~\ref{ca:lem:kinetic-local-estimates}, $f_T$ solves~\eqref{ca:eq:kinetic-local-equation} with drift bounded on compact cylinders of the reflected domain and source $1-w_\eps(T,-y,p)\in[0,1]$, and~\eqref{eq:ek-selected-truncated-poisson} gives $\nabla_pf_T\in L^2_{\loc}$; as in the proof of that lemma, its transport derivative lies in $L^2_{\tau,y}H^{-1}_p$. Thus the Harnack inequality~\cite[Theorem~1.6 and Remark~1.7]{GIMV}, after translation and kinetic scaling, gives
  \begin{equation}\label{eq:ek-inhomogeneous-harnack}
    \sup_{Q_\ell^-}f_T\leq C\bigl(\inf_{Q_\ell^+}f_T+\ell^2\bigr)\,.
  \end{equation}
  Here the earlier cylinder is centered at $(\tau,y,p)$ and the later one at $(\tau+h,y+hp,p)$, where $h=\tau_0\ell^2$ and $\tau_0>0$ is fixed. Their time, momentum and transported position radii are fixed multiples of $\ell^2$, $\ell$ and $\ell^3$. In particular, for a fixed $c>0$, the later cylinder contains all points at time $\tau+h$ satisfying
  \begin{equation*}
    |p'-p|<c\ell,\qquad |y'-y-hp|<c\ell^3.
  \end{equation*}
  The equation is used on an enclosing cylinder of the same scale. On a fixed compact neighborhood, $C$, $c$ and $\tau_0$ can be chosen uniformly for all sufficiently small $\ell$, independently of $T$.

  \emph{Step 2: Harnack chains around the target.} We construct admissible curves with $\dot y=p$ and bounded $\dot p$, and apply~\eqref{eq:ek-inhomogeneous-harnack} along them, as in~\cite[Section~4]{AEP}. In the reflected coordinates, with $q_b,\theta_B,r_B$ from~\eqref{eq:terminals},
  \begin{equation*}
    \widetilde B=\{(y,p):|r|^2+|w|^2\leq r_B^2\},
    \qquad r=y+q_b,\quad w=p-\theta_B r.
  \end{equation*}
  We first show that any point outside $\widetilde B$ can be joined to a point with $|r|>r_B$. If $|r_0|\leq r_B$, then $w_0\ne0$. Set $e=w_0/|w_0|$ and choose $M>\max\{|w_0|,r_B+|\theta_B|r_B+1\}$. Prescribe $\dot w=Ke$ until $w=Me$, with $\dot r=w+\theta_B r$. As $K\to\infty$, the duration and the displacement of $r$ tend to zero, while $|w|\geq|w_0|$. Since $|r_0|^2+|w_0|^2>r_B^2$, this part of the curve stays outside $\widetilde B$ for large $K$. Next hold $w=Me$. The curve stays outside $\widetilde B$ because $M>r_B$, and, as long as $|r|\leq r_B$,
  \begin{equation*}
    \frac{\dd}{\dd t}(e\cdot r)=M+\theta_B e\cdot r
    \geq M-|\theta_B|r_B>1.
  \end{equation*}
  It therefore reaches $|r|>r_B$ in finite time. Both parts have bounded $\dot p$.

  Any two phase points with $|r|>r_B$ can be joined outside $\widetilde B$. A linear change of momentum over a sufficiently short interval moves $r$ arbitrarily little. We can therefore reduce to endpoints with $p=0$, keeping these changes in $|r|>r_B$. For $d\geq2$, join the resulting configurations by a smooth curve in $\{|r|>r_B\}$ with zero endpoint velocities and set $p=\dot r$. The same construction applies for $d=1$ when the configurations are on the same side of $[-r_B,r_B]$. To join opposite sides, cross $[-r_B,r_B]$ with constant momentum $P$ of the required sign and $|P|>r_B+|\theta_B|r_B$. Then $|P-\theta_B r|>r_B$ throughout the crossing. The changes between $0$ and $P$ take place in $|r|>r_B$.

  To end at a prescribed point outside $\widetilde B$, apply the first construction to its momentum reflection, with $\theta_B$ replaced by $-\theta_B$. Reverse the resulting curve and reflect its momentum. This gives a curve with $\dot y=p$ from $|r|>r_B$ to the prescribed point. Concatenating the three curves joins any two points outside $\widetilde B$, with $p$ Lipschitz and the image compactly contained in $\R^{2d}\setminus\widetilde B$.

  Let $(y(t),p(t))$, $0\leq t\leq L$, be such a curve, and put $t_j=jh$ with $h=L/N=\tau_0\ell^2$. Since $\dot y=p$ and $\dot p$ is bounded, for large $N$ consecutive points $(t_j,y(t_j),p(t_j))$ and $(t_{j+1},y(t_{j+1}),p(t_{j+1}))$ lie in the earlier and later cylinders of one Harnack estimate, whose enclosing cylinders stay outside $\widetilde B$. Iterating~\eqref{eq:ek-inhomogeneous-harnack} gives
  \begin{equation*}
    f_T(0,y(0),p(0))
    \leq C^N f_T(L,y(L),p(L))+\ell^2\sum_{j=1}^N C^j.
  \end{equation*}
  The curve, $N$ and $\ell$ are independent of $T$, and $f_T$ is independent of its time variable.

  For $x=(q,p)\in \R^{2d}\setminus B$ and $z=(q_z,p_z)$ fixed above, choose the curve from $(-q,p)$ to $(-q_z,p_z)$. The preceding estimate gives
  \begin{equation*}
    u_T(x)\leq C_x\bigl(u_T(z)+1\bigr)
    \leq C_x\bigl(u_\infty(z)+1\bigr)\qquad(T>0)\,.
  \end{equation*}
  Pulling the first cylinder back under $y=-q$ gives the same bound on a neighborhood of $x$. By compactness, $\sup_T\sup_Ku_T<\infty$ for every compact $K\Subset \R^{2d}\setminus B$.

  \emph{Step 3: Local energy and continuity.} Fix $K\Subset \R^{2d}\setminus B$ and a compact neighborhood $K'\Subset \R^{2d}\setminus B$ of $K$. Step~2 bounds $u_T$ uniformly on $K'$, and $0\leq w_\eps(T)\leq1$. After adjoining time and setting $y=-q$, Lemma~\ref{ca:lem:kinetic-local-estimates} gives a common H\"older exponent and bound on $K$, independently of $T$. Being equicontinuous and increasing to the finite function $u_\infty$, the family $u_T$ converges to $u_\infty$ locally uniformly on $\R^{2d}\setminus B$, and $u_\infty$ is continuous. For a smooth compact cutoff $\chi$ in $\R^{2d}\setminus B$, the weighted identity of~Lemma~\ref{ca:lem:local-chain-rule} for the stationary $u_T$, with source $1-w_\eps(T)$, $\beta(s)=s^2/2$ and test $\chi^2$, gives
  \begin{equation*}
    \gamma\eps\int\chi^2|\nabla_pu_T|^2\dd\mu_\eps
    =\int\chi^2u_T[1-w_\eps(T)]\dd\mu_\eps
    +\frac12\int u_T^2\Lop_\eps^*(\chi^2)\dd\mu_\eps\,.
  \end{equation*}
  Its hypotheses follow from local boundedness and~\eqref{eq:ek-selected-truncated-poisson}. Since $u_T$ is uniformly bounded on the compact support of $\chi$ and $|1-w_\eps(T)|\leq1$, the right side is bounded independently of $T$. Taking $\chi=1$ on a given compact set therefore bounds $\nabla_pu_T$ in $L^2$ on that set. A subsequence converges weakly, and by the locally uniform convergence of $u_T$ its limit is $\nabla_pu_\infty$. Thus $u_\infty,\nabla_pu_\infty\in L^2_{\loc}(\R^{2d}\setminus B)$.

  \emph{Step 4: Limit of $w_\eps$ and $T\to\infty$.} By~\eqref{eq:ek-killed-time-order}, $w_\eps(t,x)$ decreases to a nonnegative limit as $t\to\infty$. Since
  \begin{equation*}
    \int_0^\infty w_\eps(t,x)\dd t=u_\infty(x)<\infty
    \qquad(x\in \R^{2d}\setminus B),
  \end{equation*}
  that limit is zero. Letting $T\to\infty$ in the weak form of~\eqref{eq:ek-selected-truncated-poisson}, with locally uniform convergence of $u_T$ and bounded pointwise convergence of $w_\eps(T)$, gives $-\Lop_\eps u_\infty=1$ in distributions on $\R^{2d}\setminus B$. By~Proposition~\ref{prop:ek-penalty-limit}(b), $u_T$ equals the inner limit in~\eqref{eq:ek-t-selection} at $t=T$ at every point of $\R^{2d}\setminus B$, so $u_\infty=T_\eps$ on $\R^{2d}\setminus B$.

  Finally let $T\to\infty$ in~\eqref{eq:ek-selected-finite-time}, by monotone convergence on the left and dominated convergence on the right, where $h_\eps^*=0$ almost everywhere in $B$. Hence
  \begin{equation*}
    \int_{\partial A}u_\infty\dd\eta_{A,\eps}
    =\int h_\eps^*\dd\mu_\eps\,.
  \end{equation*}
  This proves~Proposition~\ref{lem:ek-averaging}.
\end{proof}

\section{Estimates near the minima}\label{sec:wells}

In order to use the averaging identity~\eqref{eq:ek-averaging}, we need to understand both of its sides near the minima. Most of the Gibbs measure of a well lies near its minimum. We show that $h_\eps^*$ is close to one in the starting well and to zero in the target well, so that we can identify this measure on the right-hand side. On the left-hand side we have an average of $T_\eps$, and we show that $T_\eps$ varies little near $x_a$ relative to its value there. This will let us replace the average by $T_\eps(x_a)$.

Except in~Section~\ref{sec:poisson-flatness}, we assume~\eqref{eq:confinement} and that $q_a,q_b$ are the only local minima of $U$, including non-strict local minima. Both are then strict, as explained after~\eqref{eq:confinement}. For the estimates of this section and of~Section~\ref{sec:common}, $A$ and $B$ may be any disjoint closures of bounded Lipschitz neighborhoods of $x_a$ and $x_b$ that contain fixed balls centered at $x_a$ and $x_b$ and are contained in $K_a(\lambda)$ and $K_b(\lambda)$, respectively. The tilted ellipsoids~\eqref{eq:terminals} are one instance, and we need this generality only for the momentum-reflected pair in~Section~\ref{sec:flatness}.

Constants such as $C$, $c$ and $\eps_0$ may change from line to line. They may depend on $d$, $\gamma$, $U$, the sets $A,B$ and the quantities fixed in the statement at hand, but never on $\eps$, on the penalty $k$, or on the functions and absorption coefficients to which the statement is applied.

\subsection{A weighted kinetic Poincar\'e inequality}\label{sec:weighted}

For the estimate that is proven in Proposition~\ref{prop:absorbed-decay} of the next subsection we need a Poincar\'e inequality in $L^2(\mu_\eps)$ in which the norm of $u$ on $A^\circ\cup B^\circ$ takes the place of a mean value. On a single cube, Lemma~\ref{lem:local-moment} shows that a solution of $-\Lop_\eps u=r$ is close to a constant when $\nabla_p u$ and $r$ are small. Chaining such cubes along the paths of Lemma~\ref{lem:sublevel-access}, on which the energy rises by less than $\eta$, we compare $u$ on a whole compact sublevel with $u$ on $A$ and $B$. Along such a path the Gibbs density drops by at most a factor $e^{\eta/\eps}$, and since the cubes do not depend on $\eps$, this is the only loss in $\eps$ in~\eqref{eq:weighted-control}.

\begin{proposition}\label{prop:weighted-control}
  Under the standing assumptions of~Section~\ref{sec:wells}, fix $R>\max\{U(q_a),U(q_b)\}$. Then, for every $\eta>0$ there exists $C_\eta<\infty$ such that, whenever $0<\eps\leq1$, $u,\nabla_p u,r\in L^2(\mu_\eps)$ and $-\Lop_\eps u=r$ in distributions, one has
  \begin{equation}\label{eq:weighted-control}
    \|u\|_{L^2(\mu_\eps)}^2
    \leq C_\eta e^{\eta/\eps}\bigl(\|\nabla_p u\|_{L^2(\mu_\eps)}^2+\|r\|_{L^2(\mu_\eps)}^2
    +\|u\|_{L^2(A^\circ\cup B^\circ,\mu_\eps)}^2\bigr)\\
    +\|u\|_{L^2(\{\Hh\geq R\},\mu_\eps)}^2\,.
  \end{equation}
\end{proposition}
\begin{proof}
  By doing the split $\|u\|_{L^2(\mu_\eps)}^2=\|u\|_{L^2(\{\Hh<R\},\mu_\eps)}^2+\|u\|_{L^2(\{\Hh\geq R\},\mu_\eps)}^2$, it suffices to estimate $\|u\|_{L^2(\{\Hh<R\},\mu_\eps)}^2$. We will cover the closed sublevel $K_R=\{\Hh\leq R\}$ by initial cubes and join each to a well by overlapping product cubes. This lets us apply Lemma~\ref{lem:local-moment} on each cube and compare averages on successive cubes.

  \emph{Step 1. A finite cover by a chain of cubes.}
  First, the set $K_R$ is closed by continuity of $\Hh$ and bounded by $c|q|^2+\frac12|p|^2\leq R+C$ on $K_R$ from~\eqref{eq:confinement}. Thus $K_R$ is compact. For each $x\in K_R$, Lemma~\ref{lem:sublevel-access} gives a continuous path $\Gamma_x:[0,1]\to\R^{2d}$ from $x$ to $a_x\in\{x_a,x_b\}$ with $\max_{t\in[0,1]}\Hh(\Gamma_x(t))\leq\Hh(x)+\eta/8$.

  Write $Q(z,b)=z+(-b,b)^{2d}$ for the product cube of side $2b$ centered at $z$. By continuity of $\Hh$ and compactness of $\Gamma_x([0,1])$, choose $b_x>0$ such that
  \begin{equation*}
    \begin{aligned}
      \overline{Q(\Gamma_x(t),b_x)}&\subset\{\Hh<\Hh(x)+\eta/4\}
        &&(0\leq t\leq1),\\
      \overline{Q(x,b_x)}&\subset\{|\Hh-\Hh(x)|<\eta/8\}.
    \end{aligned}
  \end{equation*}
  By uniform continuity of $\Gamma_x$, we can take a partition $0=t_0<\cdots<t_{m_x}=1$ such that
  \begin{equation*}
    \sup_{t\in[t_k,t_{k+1}]}|\Gamma_x(t)-\Gamma_x(t_k)|_\infty<b_x/2
    \qquad(0\leq k<m_x).
  \end{equation*}
  Set $Q_{x,k}=Q(\Gamma_x(t_k),b_x)$ for $0\leq k\leq m_x$ and $V_x=Q_{x,0}$. Hence, by the previous bound, each segment $\Gamma_x([t_k,t_{k+1}])$ lies in $Q_{x,k}$, and $\Gamma_x(t_{k+1})\in Q_{x,k}\cap Q_{x,k+1}$, so successive cubes have overlaps of positive volume. 
  
  Now, since $K_R$ is compact, we can find a finite subcover of the open sets $V_{x_j}$. We choose $x_1,\ldots,x_J\in K_R$ with $K_R\subset\bigcup_{j=1}^J V_{x_j}$ as the centers of the open product cubes and, to simplify notation, we write $V_j=V_{x_j}$, $m_j=m_{x_j}$, and, $Q_{j,k}=Q_{x_j,k}$.

  \emph{Step 2: An estimate along each chain.}
  Let us first prove an unweighted estimate on each chain. At fixed $\eps$, the density $\rho_\eps$ is bounded above and below on each of the cubes defined in Step 1, so the hypotheses of Proposition \ref{prop:weighted-control} imply those of~Lemma~\ref{lem:local-moment} there. Using this lemma and fact that the average $(u)_{Q_{j,k}}$ is the constant that attains the infimum of $\|u-c\|_{L^2(Q_{j,k})}$, we get
  \begin{equation}\label{eq:single-cube-bound}
    \|u-(u)_{Q_{j,k}}\|_{L^2(Q_{j,k})}^2\leq C_\eta\int_{Q_{j,k}}\bigl(|\nabla_p u|^2+|r|^2\bigr)\dd q\dd p\,.
  \end{equation}
  Now, for every $y\in Q_{j,k}\cap Q_{j,k+1}$, by the triangle inequality and the fact that $2|a||b|\leq|a|^2+|b|^2$, we have
  \begin{equation*}
    |(u)_{Q_{j,k}}-(u)_{Q_{j,k+1}}|^2\leq2|u-(u)_{Q_{j,k}}|^2+2|u-(u)_{Q_{j,k+1}}|^2
  \end{equation*}
  Fix a chain $j$ and write $c_k=(u)_{Q_{j,k}}$ for $0\leq k\leq m_j$. For $0\leq k<m_j$, integrating over $E_k=Q_{j,k}\cap Q_{j,k+1}$ and dividing by $|E_k|>0$ gives
  \begin{equation}\label{eq:weighted-control-overlap}
    |c_k-c_{k+1}|^2\leq \frac{2}{|E_k|}
    \left(\|u-c_k\|_{L^2(Q_{j,k})}^2+\|u-c_{k+1}\|_{L^2(Q_{j,k+1})}^2\right).
  \end{equation}

  To estimate $c_{m_j}$ using $u$ on $A^\circ\cup B^\circ$, choose $\varrho_j>0$ such that
  \begin{equation*}
    D_j=\{y:|y-a_{x_j}|<\varrho_j\}\subset Q_{j,m_j}\cap(A^\circ\cup B^\circ).
  \end{equation*}
  Such a ball exists because the open set on the right contains $a_{x_j}$. Averaging $|c_{m_j}|^2\leq 2|u|^2+2|u-c_{m_j}|^2$ over $D_j$ and using~\eqref{eq:single-cube-bound} on $Q_{j,m_j}$ gives
  \begin{equation}\label{eq:weighted-control-terminal}
    |c_{m_j}|^2\leq \frac{2}{|D_j|}
    \left(\int_{D_j}|u|^2\dd q\dd p+C_\eta\int_{Q_{j,m_j}}(|\nabla_p u|^2+|r|^2)\dd q\dd p\right).
  \end{equation}

  Since $c_0$ is the average on $V_j$, we have $\|u\|_{L^2(V_j)}^2=\|u-c_0\|_{L^2(V_j)}^2+|V_j|\,|c_0|^2$. Substituting $c_0=c_{m_j}+\sum_{k=0}^{m_j-1}(c_k-c_{k+1})$ and applying Cauchy--Schwarz gives
  \begin{equation}\label{eq:weighted-control-telescope}
    \|u\|_{L^2(V_j)}^2\leq \|u-c_0\|_{L^2(V_j)}^2
    +|V_j|(m_j+1)\left(|c_{m_j}|^2+\sum_{k=0}^{m_j-1}|c_k-c_{k+1}|^2\right).
  \end{equation}
  Using~\eqref{eq:single-cube-bound}, \eqref{eq:weighted-control-overlap}, and~\eqref{eq:weighted-control-terminal} in~\eqref{eq:weighted-control-telescope} gives
  \begin{equation}\label{eq:weighted-control-chain}
    \int_{V_j}|u|^2\dd q\dd p
    \leq C_\eta\left(\sum_{k=0}^{m_j}\int_{Q_{j,k}}\bigl(|\nabla_p u|^2+|r|^2\bigr)\dd q\dd p+\int_{D_j}|u|^2\dd q\dd p\right)\,.
  \end{equation}
  The local estimates are uniform in $\eps$, and the chain lengths, cubes, overlap volumes, and balls are fixed independently of $\eps$. Thus $C_\eta$ in~\eqref{eq:weighted-control-chain} is independent of $\eps$.

  \emph{Step 3: The global weighted estimate.}
  The bounds on $\Hh$ give
  \begin{equation}\label{eq:weighted-control-height}
    \max_{0\leq k\leq m_x}\sup_{Q_{x,k}}\Hh
    \leq \Hh(x)+\frac\eta4\leq \inf_{V_x}\Hh+\frac{3\eta}{8}
    \leq \inf_{V_x}\Hh+\frac\eta2.
  \end{equation}
  where, in the second inequality, we used that $x\in \overline{Q(x,b_x)}$, so $\Hh-\Hh(x)<\eta/8$ there and we can take infimum over $V_x$.

  In order to insert the Gibbs density, we put $h_j=\inf_{V_j}\Hh$, so that $\rho_\eps\leq e^{-h_j/\eps}$ on $V_j$. For every $y$ in the chain of $V_j$, \eqref{eq:weighted-control-height} yields $\Hh(y)-h_j\leq\eta/2$, and hence
  \begin{equation}\label{eq:weighted-control-ratio}
    e^{-h_j/\eps}=e^{(\Hh(y)-h_j)/\eps}\rho_\eps(y)
    \leq e^{\eta/(2\eps)}\rho_\eps(y)\,,
  \end{equation}
  i.e., on the whole chain the density is smaller than its bound $e^{-h_j/\eps}$ on $V_j$ by at most the factor $e^{\eta/(2\eps)}$. We multiply~\eqref{eq:weighted-control-chain} by $e^{-h_j/\eps}$, use~\eqref{eq:weighted-control-ratio} on the right-hand side, including the integral over $D_j\subset Q_{j,m_j}$, and sum over $j$, which leads to
  \begin{equation*}
    \int_{\{\Hh<R\}}|u|^2\rho_\eps\dd q\dd p
    \leq C_\eta e^{\eta/(2\eps)}\bigl(\|\nabla_p u\|_{L^2(\mu_\eps)}^2+\|r\|_{L^2(\mu_\eps)}^2
    +\|u\|_{L^2(A^\circ\cup B^\circ,\mu_\eps)}^2\bigr)\,.
  \end{equation*}
  Since $e^{\eta/(2\eps)}\leq e^{\eta/\eps}$, if we add the term $\|u\|^2_{L^2(\{\Hh\geq R\},\mu_\eps)}$ to both sides we obtain~\eqref{eq:weighted-control}.
\end{proof}

\subsection{Decay of the evolution with absorption}\label{sec:decay}

Heuristically, the solution of the parabolic equation below is the probability that the process has survived up to time $t$, when it is killed at rate $k$ in $A^\circ\cup B^\circ$ and at rate one in the high-energy set $\{\Hh\geq R\}$. Since every point is joined to one of the minima at an energy cost less than $\eta$, we expect the process to be killed within a time of order $\eps^{-1}e^{\eta/\eps}$. Let us make this precise in $L^2(\mu_\eps)$. The killing is exactly what controls the last two terms in~\eqref{eq:weighted-control}, and we apply that estimate to time averages of the solution.

\begin{proposition}\label{prop:absorbed-decay}
  Under the assumptions of~Proposition~\ref{prop:weighted-control}, fix $R>\max\{U(q_a),U(q_b)\}$. For $k\geq1$, let $\varpi_{k,\eps}$ be the solution of
  \begin{equation}\label{eq:absorbed-evolution}
    \partial_t\varpi_{k,\eps}-\Lop_\eps \varpi_{k,\eps}+(k\ind_{A^\circ\cup B^\circ}+\ind_{\{\Hh\geq R\}})\varpi_{k,\eps}=0,
    \qquad \varpi_{k,\eps}(0)=1.
  \end{equation}
  Then, for every $\eta>0$ there is $C_\eta<\infty$ such that, for $0<\eps\leq1$, $k\geq1$ and $t\geq0$,
  \begin{equation}\label{eq:absorbed-decay}
    0\leq \varpi_{k,\eps}(t)\leq1,\qquad
    \|\varpi_{k,\eps}(t)\|_{L^2(\mu_\eps)}\leq2e^{-t/M_\eta(\eps)}\sqrt{Z_\eps},
    \qquad M_\eta(\eps)=C_\eta\eps^{-1}e^{\eta/\eps}\,.
  \end{equation}
  Here $Z_\eps=\mu_\eps(\R^{2d})$ as in~\eqref{eq:gibbs}.
\end{proposition}
\begin{proof}
  Fix $0<\eps\leq1$ and write $\|\cdot\|_2=\|\cdot\|_{L^2(\muE)}$. By~Proposition~\ref{prop:pde-input}\ref{item:cauchy-stationary}, the constant $0$ is the solution with zero datum, and the constant $1$ is the solution with datum $1$ and nonnegative source $k\ind_{A^\circ\cup B^\circ}+\ind_{\{\Hh\geq R\}}$. By~Proposition~\ref{prop:pde-input}\ref{item:cauchy-comparison}, since the absorptions are ordered in $k$, we have $0\leq \varpi_{k,\eps}\leq \varpi_{1,\eps}\leq1$, so in order to get \eqref{eq:absorbed-decay} it suffices to treat $\varpi=\varpi_{1,\eps}$, with absorption $\kappa=\ind_{A^\circ\cup B^\circ}+\ind_{\{\Hh\geq R\}}\leq2$.

  For each $s>0$, Proposition~\ref{prop:pde-input}\ref{item:cauchy-existence} shows that $t\mapsto\varpi(t+s)$ solves the same equation as $\varpi$, with initial datum $\varpi(s)$. Since $\varpi(s)\leq1=\varpi(0)$, comparison in~Proposition~\ref{prop:pde-input}\ref{item:cauchy-comparison} gives $\varpi(t+s)\leq\varpi(t)$ for every $t\geq0$, hence $\varpi$ is nonincreasing in time.

  Now, fix $t\geq0$ and $\tau>0$, and put $W=\int_t^{t+\tau}\varpi(s)\dd s$. As $\varpi$ is nonincreasing, $W\geq\tau \varpi(t+\tau)\geq0$, and hence
  \begin{equation}\label{eq:absorbed-average-lower}
    \tau\|\varpi(t+\tau)\|_2\leq\|W\|_2.
  \end{equation}
  By~\eqref{eq:cauchy-time-integral} in Proposition~\ref{prop:pde-input}\ref{item:cauchy-stationary}, $W$ solves
  \begin{equation}\label{eq:absorbed-average-equation}
    -\Lop_\eps W=\varpi(t)-\varpi(t+\tau)-\kappa W
  \end{equation}
  in distributions. In order to bound the right-hand side we use the energy identity~\eqref{eq:cauchy-energy} with $t_1=t$ and $t_2=t+\tau$, which gives
  \begin{equation}\label{eq:varpi-energy-identity}
    2\int_t^{t+\tau}\Bigl(\gamma\eps\|\nabla_p\varpi(s)\|_2^2+\int\kappa \varpi(s)^2\dd\muE\Bigr)\dd s
    =\|\varpi(t)\|_2^2-\|\varpi(t+\tau)\|_2^2\leq\|\varpi(t)\|_2^2.
  \end{equation}
  By using~\eqref{eq:cauchy-time-integral}, Cauchy--Schwarz in time and~\eqref{eq:varpi-energy-identity} we get
  \begin{align*}
    \|\nabla_pW\|_2^2     & \leq\tau\int_t^{t+\tau} \|\nabla_p\varpi(s)\|_2^2 \dd s\leq\frac{\tau}{2\gamma\eps}\|\varpi(t)\|_2^2, \\
    \int\kappa W^2\dd\muE & \leq \tau\int_t^{t+\tau}\kappa\int \varpi(s)^2\dd\mu_\eps\dd s\leq \frac{\tau}{2}\|\varpi(t)\|_2^2.  
  \end{align*}
  Now, we can combine these bounds and use $(a+b+c)^2\leq3(a^2+b^2+c^2)$, $\kappa^2\leq 2\kappa$, and $\|\varpi(t+\tau)\|_2^2\leq\|\varpi(t)\|_2^2$ to get
  \begin{equation*}
        \|\varpi(t)-\varpi(t+\tau)-\kappa W\|_2^2
                          \leq6\|\varpi(t)\|_2^2+6\int\kappa W^2\dd\muE\leq(6+3\tau)\|\varpi(t)\|_2^2 
  \end{equation*}
  where the last bound uses $\kappa^2\leq2\kappa$. In particular, $W$, $\nabla_pW$ and the source $\varpi(t)-\varpi(t+\tau)-\kappa W$ belong to $L^2(\muE)$.

  We may therefore apply~Proposition~\ref{prop:weighted-control} to~\eqref{eq:absorbed-average-equation}, with $\eta>0$, and use $\ind_{A^\circ\cup B^\circ},\ind_{\{\Hh\geq R\}}\leq\kappa$. For $\tau\geq1$ and $\eps\leq1$ we obtain, by enlarging $C_\eta$ so that $C_\eta\geq1$,
  \begin{equation*}
    \|W\|_2^2\leq C_\eta e^{\eta/\eps}\Bigl(\|\nabla_pW\|_2^2+\|\varpi(t)-\varpi(t+\tau)-\kappa W\|_2^2+\int\kappa W^2\dd\muE\Bigr)
    \leq C_\eta'\eps^{-1}e^{\eta/\eps}\tau\|\varpi(t)\|_2^2.
  \end{equation*}
  Now, we choose $\tau=4C_\eta'\eps^{-1}e^{\eta/\eps}$, enlarging $C_\eta'$ so that $\tau\geq1$ and so that the numerical constants coming from the previous estimates are absorbed into it. Then~\eqref{eq:absorbed-average-lower} combined with the previous inequality yields $\|\varpi(t+\tau)\|_2\leq\frac12\|\varpi(t)\|_2$.
  Writing $T=j\tau+s$ with an integer $j\geq0$ and $0\leq s<\tau$, and using $\|\varpi(s)\|_2\leq\sqrt{Z_\eps}$ (which we get from $\varpi\leq 1$), we conclude that
  \begin{equation*}
    \|\varpi(T)\|_2\leq2^{-j}\|\varpi(s)\|_2\leq 2^{-j}\sqrt{Z_\eps}\leq2e^{-T\log2/\tau}\sqrt{Z_\eps}.
  \end{equation*}
  where the last inequality uses that $j=(T-s)/\tau$ and $s<\tau$.
  This proves~\eqref{eq:absorbed-decay} with~$M_\eta(\eps)=\tau/\log2$.
\end{proof}

\subsection{Localization of the adjoint equilibrium potential}\label{sec:localization}

Recall that, heuristically, $h_\eps^*(x)$ is the probability that the time-reversed process started at $x$ hits $A$ before $B$. From a point of the well $K_a(\lambda)$ this process should reach $A$ long before it climbs to the level $\lambda$, and similarly with $K_b(\lambda)$ and $B$. We therefore expect $h_\eps^*$ to be close to the lifting $f$ of~Lemma~\ref{lem:separator}, except in $\{\Hh>\lambda\}$, whose Gibbs measure is at most of order $e^{-\lambda/\eps}$. For technical reasons we add absorption on a high-energy set $\{\Hh\geq R\}$, $R>\lambda$, in order to use the decay in~Proposition~\ref{prop:absorbed-decay}. The source term that this creates is bounded, since $h^*_{k,\eps}$ and $f$ take values in $[0,1]$.

\begin{proposition}\label{prop:mass-localization}
  Under the assumptions of~Proposition~\ref{prop:weighted-control}, let $f$ and $\lambda$ be as in Lemma~\ref{lem:separator}, with $A\subset K_a(\lambda)$ and $B\subset K_b(\lambda)$, the components defined after~\eqref{eq:communication-height}. Then, for every $\eta>0$ there are $C_\eta<\infty$ and $\eps_\eta>0$ such that
  \begin{equation}\label{eq:mass-localization}
    \int|h_\eps^*-f|\dd\mu_\eps
    \le C_\eta\eps^{-2}
    \exp\left(-\frac{\lambda-\eta}{\eps}\right),
    \qquad 0<\eps<\eps_\eta.
  \end{equation}
  The same estimate holds with $h_\eps^*$ replaced by $h_{k,\eps}^*$, uniformly for $k\ge1$.
\end{proposition}
\begin{proof}
  Fix $R>\lambda$, so that $A\cup B\subset\{\Hh\le\lambda\}\subset\{\Hh<R\}$, and set $\kappa_k=k\ind_{A^\circ\cup B^\circ}+\ind_{\{\Hh\geq R\}}$. Let $\varpi_{k,\eps}$ be the solution of~\eqref{eq:absorbed-evolution}. With norms taken in $L^2(\mu_\eps)$, Proposition~\ref{prop:absorbed-decay} shows that, uniformly in $k\geq1$,
  \begin{equation}\label{eq:localization-time}
    \|\varpi_{k,\eps}(t)\|_2\leq2e^{-t/M_\eta(\eps)}\sqrt{Z_\eps},\qquad
    M_\eta(\eps)=C_\eta\eps^{-1}e^{\eta/\eps}.
  \end{equation}

  Put $e_k=h_{k,\eps}^*-f$. Using $\ind_{A^\circ\cup B^\circ}f=\ind_{A}$, we can write the penalized equation~\eqref{eq:finite-penalty-equation} as
  \begin{equation}\label{eq:compensated-source}
    -\Lop_\eps^*e_k+\kappa_ke_k=F_k,\qquad F_k=\Lop_\eps^*f+\ind_{\{\Hh\geq R\}} e_k.
  \end{equation}
  Proposition~\ref{prop:pde-input}\ref{item:cauchy-penalty} also gives us $0\leq h_{k,\eps}^*\leq 1$ and $\nabla_p h_{k,\eps}^*\in L^2(\mu_\eps)$, so $|e_k|\le1$, $\nabla_pe_k\in L^2(\mu_\eps)$, and the nonnegative function~$\varphi_\eps=|\Lop_\eps^*f|+\ind_{\{\Hh\geq R\}}$ satisfies $|F_k|\leq \varphi_\eps$. Now, consider the solution $z_k$ of the adjoint problem
  \begin{equation*}
    \partial_tz_k-\Lop_\eps^*z_k+\kappa_kz_k=\varphi_\eps,\qquad z_k(0)=|e_k|.
  \end{equation*}
  By~Proposition~\ref{prop:pde-input}\ref{item:cauchy-stationary}, the stationary functions $e_k$ and $-e_k$ solve the same problem as $z_k$ with data $\pm e_k$ and sources $\pm F_k$. Then, since $\pm e_k\leq |e_k|=z_k(0)$ and $\pm F_k\leq |F_k|\leq \varphi_\eps$, Proposition~\ref{prop:pde-input}\ref{item:cauchy-comparison} tells us that $|e_k|\leq z_k(T)$ for every $T>0$. 
  
  Using this estimate for $|e_k|$ and applying the duality identity~\eqref{eq:cauchy-duality} of Proposition~\ref{prop:pde-input}\ref{item:cauchy-duality} with $u=\varpi_{k,\eps}$, $u^*=z_k$, $f=1$, $g=0$, $f^*=|e_k|$ and $g^*=\varphi_\eps$, we get
  \begin{equation}\label{eq:ek-bound}
    \int|e_k|\dd\mu_\eps\leq\int z_k(T)\dd\mu_\eps
    =\int|e_k|\varpi_{k,\eps}(T)\dd\mu_\eps
    +\int_0^T\!\!\int \varphi_\eps \varpi_{k,\eps}(t)\dd\mu_\eps\dd t.
  \end{equation}
  Since $|e_k|\leq1$, the first term on the right is at most $2e^{-T/M_\eta(\eps)}Z_\eps$ by \eqref{eq:localization-time}, which vanishes as $T\to\infty$.

  Now, for fixed $t>0$, we can find two different upper bounds for $\int\varphi_\eps\varpi_{k,\eps}(t)\dd\mu_\eps$. First, since $\varpi_{k,\eps}\leq1$, we can bound it by $\int\varphi_\eps\dd\mu_\eps$. Second, by Cauchy--Schwarz and~\eqref{eq:localization-time}, we have a bound by $2\|\varphi_\eps\|_2\sqrt{Z_\eps}e^{-t/M_\eta(\eps)}$. Therefore,
  \begin{equation*}
    \int\varphi_\eps\varpi_{k,\eps}(t)\dd\mu_\eps\leq\min\left\{\int\varphi_\eps\dd\mu_\eps, 2\|\varphi_\eps\|_2\sqrt{Z_\eps}e^{-t/M_\eta(\eps)}\right\}
  \end{equation*}
  If we call $a=\int\varphi_\eps\dd\mu_\eps$ and $b=2\|\varphi_\eps\|_2\sqrt{Z_\eps}$, then by Cauchy-Schwarz on $a$ we find that $b>a$, hence we have that $a$ is smaller than $be^{-t/M_\eta(\eps)}$ from $t=0$ until $t_*=M_\eta(\eps)\log(b/a)$. Hence, since $a,b\geq 0$,
  \begin{equation*}
    \int_0^T\int\varphi_\eps\varpi_{k,\eps}(t)\dd\mu_\eps\dd t\leq\int_0^{t_*}a\dd t+\int_{t_*}^\infty be^{-t/M_\eta(\eps)}\dd t
    =M_\eta(\eps)a\left[1+\log(b/a)\right].
  \end{equation*}
  Therefore, since the right-hand side does not depend on $T$, we can take $T\to\infty$ in \eqref{eq:ek-bound} to obtain
  \begin{equation}\label{eq:localization-log}
    \int|e_k|\dd\mu_\eps
    \le M_\eta(\eps)\left(\int\varphi_\eps\dd\mu_\eps\right)
    \left[1+\log\left(\frac{2\|\varphi_\eps\|_2\sqrt{Z_\eps}}{\int\varphi_\eps\dd\mu_\eps}\right)\right].
  \end{equation}
  Since $\varphi_\eps$ does not depend on $k$ and~\eqref{eq:localization-time} is uniform in $k\ge1$, so is~\eqref{eq:localization-log}.

  Let us now bound $\int\varphi_\eps\dd\mu_\eps$ from below, so that the previous logarithm makes sense and we can get the desired estimate for $|e_k|$. Consider $\mathcal{B}$ to be a bounded open ball centered at some $(q_0,p_0)$ with $|p_0|$ large enough that $\mathcal{H}(q_0,p_0)>R$, and with small enough radius such that $\overline{\mathcal B}\subset\{\Hh>R\}$. Then $\varphi_\eps\geq1$ on $\mathcal B$ by definition, and hence
  \begin{equation}\label{eq:localization-alpha-lower}
    \int\varphi_\eps\dd\mu_\eps\geq\int_{\mathcal{B}} e^{-\Hh(x)/\eps}\dd x\ge |\mathcal B|\exp\left(-\frac{\sup_{\overline{\mathcal B}}\Hh}{\eps}\right)>0.
  \end{equation}
  Since $f\in C_c^\infty$ and $\nabla U$ is locally bounded, $|\mathcal{L}^*_\eps f|$ is bounded, and so $\varphi_\eps\le C_f$ for $0<\eps\le1$. Additionally, by~Lemma~\ref{lem:separator}, its support lies in $\{\Hh\ge\lambda\}$. Fix $\eps_0\le1$. As $\Hh\ge0$ and $Z_{\eps_0}<\infty$ by~\eqref{eq:confinement}, for $0<\eps\le\eps_0$, in order to maintain the exponential factor on $\lambda$, we have that $Z_\eps\le Z_{\eps_0}$ and
  \begin{equation}\label{eq:gibbs-tail}
    \int_{\{\Hh\ge\lambda\}}e^{-\Hh/\eps}\dd x= e^{-\lambda/\eps}\int_{\{\mathcal{H}\geq\lambda\}}e^{-(\Hh-\lambda)/\eps}\dd x
    \leq e^{-\lambda/\eps}\int e^{-(\Hh-\lambda)/\eps_0}\dd x= e^{-\lambda/\eps+\lambda/\eps_0}Z_{\eps_0}.
  \end{equation}
  In particular, $\int\varphi_\eps\dd\mu_\eps\le Ce^{-\lambda/\eps}$ and, by some redefinition of $C$, $2\|\varphi_\eps\|_2\sqrt{Z_\eps}\le C$. Then, using the lower bound~\eqref{eq:localization-alpha-lower} and adjusting the constants, the last term in~\eqref{eq:localization-log} is bounded by $C(1+\eps^{-1})$. Therefore, for $0<\eps\le\eps_0$, by using the inserting the bounds above and the definition of $M_\eta(\eps)$ into~\eqref{eq:localization-log}, we have, for $\eps\leq 1$,
  \begin{equation*}
    \int|e_k|\dd\mu_\eps\leq C_\eta \eps^{-1}e^{\eta/\eps}Ce^{-\lambda/\eps}(1+\eps^{-1})\leq C_\eta\eps^{-2}e^{-(\lambda-\eta)/\eps}.
  \end{equation*}
  by some redefinition of the constants, proving the estimate for $h_{k,\eps}^*$.

  Finally, for each $\eps$, Proposition~\ref{prop:pde-input}\ref{item:cauchy-penalty} shows that $\|h_{k,\eps}^*-h_\eps^*\|_{L^2(\mu_\eps)}\to0$, and since $\mu_\eps(\R^{2d})=Z_\eps<\infty$, the convergence also holds in $L^1(\mu_\eps)$. Therefore, since the bound we proved does not depend on $k$, and the integrals of $|h_{k,\eps}^*-f|$ converge to the integral of $|h_\eps^*-f|$, we may let $k\to\infty$ and obtain~\eqref{eq:mass-localization}.
\end{proof}

The error in~\eqref{eq:mass-localization} is measured in $L^1(\mu_\eps)$ on all of $\R^{2d}$, and its exponent $-(\lambda-\eta)/\eps$ involves neither $U(q_a)$ nor $U(q_b)$. The estimate therefore applies for either ordering of $U(q_a)$ and $U(q_b)$, as does Theorem~\ref{thm:well-mass} below.

\subsection{Gibbs measure of a well}\label{sec:mass}

Proposition~\ref{prop:mass-localization} and~\eqref{eq:gibbs-tail} show that $h_\eps^*$ is exponentially close in $L^1(\mu_\eps)$ to the indicator of the starting well. A crude bound, which uses only that $U$ is Lipschitz near $q_a$, shows that the Gibbs measure of this well is at least a power of $\eps$ times $e^{-U(q_a)/\eps}$. Since $\lambda>U(q_a)$, the localization error is exponentially smaller than this, and hence negligible.

\begin{theorem}[Gibbs measure of a well]\label{thm:well-mass}
  Under the standing assumptions of~Section~\ref{sec:wells}, let $h_\eps^*$ be the adjoint equilibrium potential~\eqref{eq:potential-selection}. Fix $\lambda$ with $\max\{U(q_a),U(q_b)\}<\lambda<\Hh(x_a;x_b)$ (see~\eqref{eq:communication-height}) such that $A\subset K_a(\lambda)$ and $B\subset K_b(\lambda)$. Then, for every $\eta>0$ there are $C_\eta<\infty$ and $\eps_\eta>0$ such that
  \begin{equation}\label{eq:well-indicator-error}
    \int\bigl|h_\eps^*-\ind_{K_a(\lambda)}\bigr|\dd\muE
    \leq C_\eta\eps^{-2}e^{-(\lambda-\eta)/\eps}
    \qquad(0<\eps<\eps_\eta)\,.
  \end{equation}
  In particular,
  \begin{equation}\label{eq:well-mass}
    \int h_\eps^*\dd\muE
    =[1+o(1)]\int_{K_a(\lambda)}e^{-\Hh/\eps}\dd q\dd p
    \qquad(\eps\downarrow0)\,.
  \end{equation}
  Equivalently, for every sufficiently small fixed $r>0$,
  \begin{equation}\label{eq:local-well-mass}
    \int h_\eps^*\dd\muE
    =[1+o(1)](2\pi\eps)^{d/2}
    \int_{B_d(q_a,r)}e^{-U(q)/\eps}\dd q\,.
  \end{equation}
\end{theorem}

\begin{proof}
  We divide the proof in 3 steps, one for each conclusion.

  \emph{Step 1.} Choose $f$ at level $\lambda$ as in~Lemma~\ref{lem:separator}, which equals one on $K_a(\lambda)$ and zero on $K_b(\lambda)$, including their points at energy $\lambda$. Since $\{\Hh\leq \lambda\}=K_a(\lambda)\cup K_b(\lambda)$ and $f$ and $\ind_{K_a(\lambda)}$ have the same value there, and we have that $0\leq f\leq1$, so in $\{\mathcal{H}>\lambda\}$ their difference is at most $1$, then $|f-\ind_{K_a(\lambda)}|\leq\ind_{\{\Hh>\lambda\}}$. Also, by~\eqref{eq:gibbs-tail}, $\muE(\{\Hh>\lambda\})\le Z_{\eps_0}e^{\lambda/\eps_0}e^{-\lambda/\eps}$ for $0<\eps\le\eps_0\le1$. Therefore, by using these two bounds, the triangle inequality and~Proposition~\ref{prop:mass-localization} we have, after some redefinition of the constants, that
  \begin{equation*}
    \int\left|h_\eps^*-\ind_{K_a(\lambda)}\right|\dd\muE
    \leq\int|h_\eps^*-f|\dd\muE+\int|f-\ind_{K_a(\lambda)}|\dd\muE
    \leq C_\eta\eps^{-2}e^{-(\lambda-\eta)/\eps}\,,
  \end{equation*}
  proving~\eqref{eq:well-indicator-error}.

  \emph{Step 2.} Observe that we can write
  \begin{equation}\label{eq:relative-well-mass}
    \left|\frac{\int h_\eps^*\dd\mu_\eps}{\mu_\eps(K_a(\lambda))}-1\right|=\frac{\left|\int \left(h_\eps^*-\ind_{K_a(\lambda)}\right)\dd\mu_\eps\right|}{\muE(K_a(\lambda))}\leq\frac{\int\left|h^*_\eps-\ind_{K_a(\lambda)}\right|\dd\mu_\eps}{\mu_\eps(K_a(\lambda))}
  \end{equation}
  Proving \eqref{eq:well-mass} is now reduced to showing that the right-hand side of this inequality tends to zero as $\eps\downarrow0$. The numerator is bounded by~\eqref{eq:well-indicator-error}, so it remains to bound $\mu_\eps(K_a(\lambda))$ from below. 
  
  By continuity, $\{\Hh<\lambda\}$ contains a connected product neighborhood of $x_a=(q_a,0)$, which therefore lies in $K_a(\lambda)$. Let $L$ be a Lipschitz constant of $U$ on a position ball centered at $q_a$. For all sufficiently small $\eps$, the product $B_d(q_a,\eps)\times B_d(0,\sqrt\eps)$ lies in that neighborhood, and hence
  \begin{equation*}
    \Hh(q,p)=U(q)+|p|^2/2\leq U(q_a)+L|q-q_a|+\eps/2\leq U(q_a)+(L+1/2)\eps
  \end{equation*}
  on it. Then, since the two balls have volumes $|B_d(0,1)|\eps^d$ and $|B_d(0,1)|\eps^{d/2}$ respectively, we obtain
  \begin{equation}\label{eq:local-mass-lower-bound}
    \muE(K_a(\lambda))=\int_{K_a(\lambda)}e^{-\Hh/\eps}\dd q\dd p
    \geq|B_d(0,1)|^2e^{-L-1/2}\eps^{3d/2}e^{-U(q_a)/\eps}\,.
  \end{equation}
  Now choose $0<\eta<\lambda-U(q_a)$. Therefore, by~\eqref{eq:well-indicator-error} and~\eqref{eq:local-mass-lower-bound}, the right hand side in~\eqref{eq:relative-well-mass} is at most
  \begin{equation*}
    C_\eta\eps^{-2-3d/2}
    e^{-(\lambda-U(q_a)-\eta)/\eps}\longrightarrow0\, \qquad \text{as }\eps\downarrow0.
  \end{equation*}
  which proves~\eqref{eq:well-mass}.

  \emph{Step 3.} Let us now replace $K_a(\lambda)$ by a fixed product neighborhood of $x_a$. Indeed, define $D_r=B_d(q_a,r)\times B_d(0,r)$, with $r>0$ chosen small enough that $\overline{D_r}\subset\{\Hh<\lambda\}\cap K_a(\lambda)$. Then, by~\eqref{eq:well-mass}, it will be enough to show that
  \begin{equation*}
  \frac{\mu_\eps(K_a(\lambda)\setminus D_r)}{\mu_\eps(D_r)}\longrightarrow0\,,\qquad (\eps\downarrow0).
  \end{equation*}
  because then, by definition of $\Hh$ and $D_r$,
  \begin{equation*}
    \mu_\eps(D_r)=\int_{D_r}e^{-\Hh/\eps}\dd q\dd p
    =\left(\int_{B_d(q_a,r)}e^{-U(q)/\eps}\dd q\right)
    \left(\int_{B_d(0,r)}e^{-|p|^2/(2\eps)}\dd p\right)\,.
  \end{equation*}
  and, after the substitution $p=\sqrt\eps\,\nu$, the last factor divided by $\eps^{d/2}$ is $\int_{|\nu|<r/\sqrt\eps}e^{-|\nu|^2/2}\dd\nu$, which tends to $(2\pi)^{d/2}$ by dominated convergence.

  In order to bound $\mu_\eps(K_a(\lambda)\setminus D_r)$, we will prove that $x_a$ is the unique minimizer of $\Hh$ in $K_a(\lambda)$, which is not directly implied by the fact that $x_a$ and $x_b$ are the only local minimizers of $\Hh$ because there could be minimizers of $\Hh$ on the boundary of $K_a(\lambda)$. Once we show that $x_a$ is the unique minimizer on $K_a(\lambda)$, every other point of $K_a(\lambda)$ has energy strictly larger than $U(q_a)$. Since $K_a(\lambda)\setminus D_r$ is compact and $\Hh$ is continuous, $\Hh$ attains its minimum there at some point $y_r$. Then, since $y_r\neq x_a$, we can define $\delta_r:=\Hh(y_r)-U(q_a)>0$, hence $\Hh\geq U(q_a)+\delta_r$ on $K_a(\lambda)\setminus D_r$.

  To see that $x_a$ is the unique minimizer of $\Hh$ in $K_a(\lambda)$, suppose that $x_*\neq x_a$ also minimizes $\Hh$ on $K_a(\lambda)$. Then $\Hh(x_*)\leq\Hh(x_a)=U(q_a)<\lambda$, so by continuity of $\Hh$ there is an open ball centered at $x_*$ contained in $\{\Hh<\lambda\}$ and, since $x_*\in K_a(\lambda)$, this ball is also contained in $K_a(\lambda)$. Therefore, $x_*$ is a local minimizer of $\Hh$, which is a contradiction, since it's not $x_a$ neither can it be $x_b$, which is in $K_b(\lambda)$.

  Consequently, using the lower bound we obtained for $\Hh$ on $K_a(\lambda)\setminus D_r$, we have
  \begin{equation*}
    0\leq\muE(K_a(\lambda)\setminus D_r)=\int_{K_a(\lambda)\setminus D_r}e^{-\Hh/\eps}\dd q\dd p
    \leq |K_a(\lambda)|e^{-(U(q_a)+\delta_r)/\eps}\,.
  \end{equation*}
  Finally, for sufficiently small $\eps$, we have that $B_d(q_a,\eps)\times B_d(0,\sqrt{\eps})\subset D_r$, so we can repeat the argument we used to obtain~\eqref{eq:local-mass-lower-bound} to get the same lower bound for $\mu_\eps(D_r)$. Therefore, we have
  \begin{equation*}
    \frac{\mu_\eps(K_a(\lambda)\setminus D_r)}{\mu_\eps(D_r)}
    \leq \frac{|K_a(\lambda)|}{|B_d(0,1)|^2}e^{L+1/2}\eps^{-3d/2}e^{-\delta_r/\eps}\longrightarrow0\,,\qquad (\eps\downarrow0),
  \end{equation*}
  concluding the proof.
\end{proof}

In order to evaluate the Gibbs integral near the minimum, we assume in addition a positive definite quadratic expansion of $U$ at $q_a$.

\begin{corollary}\label{thm:mass}
  Under the assumptions of~Theorem~\ref{thm:well-mass}, suppose in addition that
  \begin{equation}\label{eq:quadratic-minima}
    U(q_a+z)=U(q_a)+\frac12 z^TQ_az+o(|z|^2)
    \quad(z\to0),\qquad Q_a=Q_a^T>0\,.
  \end{equation}
  Then
  \begin{equation}\label{eq:main-mass}
    \int h_\eps^*\dd\muE
    =[1+o(1)]\frac{(2\pi\eps)^d}{\sqrt{\det Q_a}}
    e^{-U(q_a)/\eps}\,.
  \end{equation}
\end{corollary}

\begin{proof}
  Choose $r>0$ sufficiently small for~\eqref{eq:local-well-mass} to hold. By~\eqref{eq:quadratic-minima}, we may decrease $r$ so that, for some $c>0$,
  \begin{equation*}
    U(q_a+z)-U(q_a)\geq c|z|^2\qquad(|z|<r)\,.
  \end{equation*}
  With the change of variables $q=q_a+\sqrt\eps\,y$,
  \begin{equation*}
    \int_{B_d(q_a,r)}e^{-U(q)/\eps}\dd q
    =\eps^{d/2}e^{-U(q_a)/\eps}
    \int_{|y|<r/\sqrt\eps}
    \exp\left(-\frac{U(q_a+\sqrt\eps\,y)-U(q_a)}{\eps}\right)\dd y\,.
  \end{equation*}
  Extended by zero outside its domain, the integrand in the last integral converges to $e^{-y^TQ_ay/2}$ for each $y$ and is bounded by $e^{-c|y|^2}$. By dominated convergence, and evaluating the Gaussian integral, we obtain
  \begin{equation}\label{eq:laplace-mass}
    \int_{B_d(q_a,r)}e^{-U(q)/\eps}\dd q
    =[1+o(1)]\frac{(2\pi\eps)^{d/2}}{\sqrt{\det Q_a}}
    e^{-U(q_a)/\eps}\,.
  \end{equation}
  Inserting~\eqref{eq:laplace-mass} into~\eqref{eq:local-well-mass} proves~\eqref{eq:main-mass}.
\end{proof}

The Gaussian expression in~Corollary~\ref{thm:mass} is the analogue of Lee--Ramil--Seo~\cite[Proposition~2.11]{LRS}, with $Q_a$ in place of the Hessian of $U$ at $q_a$, which need not exist.

\subsection{Exponential leveling of the equilibrium potentials}\label{sec:flatness}

The constants of the estimates in~Lemma~\ref{ca:lem:kinetic-local-estimates} depend on the diffusion coefficient $\gamma\eps$. In order to obtain bounds that are uniform in $\eps$, we apply the upper bound of~Lemma~\ref{lem:kinetic-upper} and the Harnack and subsolution estimates in the proof of~Theorem~\ref{thm:poisson-flatness} with the rescaled time $\eps\tau$. Heuristically, over a time of order $\eps$ the noise and the drift move the momentum by an amount of order $\eps$, and the position then moves by an amount of order $\eps^2$ away from the transported center. In these units the diffusion coefficient becomes $\gamma$ and the drift stays bounded, see~\eqref{eq:thermal-rescaled}. For $\mathscr A\in\{\Lop_\eps,\Lop_\eps^*\}$, put $\sigma=-1$ if $\mathscr A=\Lop_\eps$ and $\sigma=1$ if $\mathscr A=\Lop_\eps^*$. For $x_0=(q_0,p_0)\in\R^{2d}$ and $0<\eps\leq1$, define the affine bijection $\Phi_{x_0,\eps}$ of $\R^{1+2d}$ by
\begin{equation}\label{eq:thermal-rescaling}
  \Phi_{x_0,\eps}(\tau,y,\nu)=(t,q,p),\qquad
  t=\eps\tau,\qquad q=q_0+\sigma(\eps\tau p_0+\eps^2y),\qquad p=p_0+\eps\nu\,.
\end{equation}
We call $(q,p)$ the physical phase point of $(\tau,y,\nu)$, and for a function $w$ on phase space we write $w\circ\Phi_{x_0,\eps}$ for $(\tau,y,\nu)\mapsto w(q,p)$. For $\sigma=-1$ the map also reflects the position variable, as recorded after~Lemma~\ref{ca:lem:kinetic-local-estimates}.

\begin{lemma}\label{lem:thermal-rescaling}
  Let $U$ be locally Lipschitz, $\gamma>0$ and $\mathscr A\in\{\Lop_\eps,\Lop_\eps^*\}$, with $\sigma$ and $\Phi_{x_0,\eps}$ as in~\eqref{eq:thermal-rescaling}. Let $K\subset D\subset\R^{2d}$ with $K$ compact and $D$ open, and let $\mathcal Q\subset\R^{1+2d}$ be a bounded open set whose time projection has length at most $\ell$. There are a compact set $K'\subset D$ and $\eps_1\in(0,1]$ such that the following hold for all $x_0\in K$ and $0<\eps\leq\eps_1$.
  \begin{enumerate}[label=(\roman*)]
    \item\label{item:thermal-projection} The physical phase points of $\mathcal Q$ lie in $K'$.
    \item\label{item:thermal-equation} Let $w,\nabla_pw\in L^2_{\loc}(D)$ and $g\in L^\infty_{\loc}(D)$ satisfy $-\mathscr Aw=g$ in distributions on $D$. Then $Z=w\circ\Phi_{x_0,\eps}$ and $\nabla_\nu Z$ belong to $L^2(\mathcal Q)$, and, in distributions on $\mathcal Q$,
          \begin{equation}\label{eq:thermal-rescaled}
            (\partial_\tau+\nu\cdot\nabla_y)Z=\gamma\Delta_\nu Z+B_\eps\cdot\nabla_\nu Z+\eps\,g\circ\Phi_{x_0,\eps},\qquad
            B_\eps=\sigma \nabla U(q)-\gamma p\,,
          \end{equation}
          where $(q,p)$ is the physical phase point of $(\tau,y,\nu)$. The same holds with $\leq$ in place of $=$ in $-\mathscr Aw=g$ and in the equation of~\eqref{eq:thermal-rescaled}. Moreover $|B_\eps|\leq B_*$ on $\mathcal Q$, with $B_*$ independent of $x_0$ and $\eps$.
    \item\label{item:thermal-norm} If a set $E$ contains the physical phase points of $\mathcal Q$ and $\varphi\geq0$ is measurable on $E$, then
          \begin{equation}\label{eq:thermal-norm}
            \int_{\mathcal Q}\varphi\circ\Phi_{x_0,\eps}\dd\tau\dd y\dd\nu\leq\ell\eps^{-3d}\int_E\varphi\dd q\dd p\,.
          \end{equation}
  \end{enumerate}
\end{lemma}
\begin{proof}
  Let $\rho=\frac12\operatorname{dist}(K,\R^{2d}\setminus D)$, with $\rho=1$ if $D=\R^{2d}$, and let $K'=\{x:\operatorname{dist}(x,K)\leq\rho\}$. Let $R$ bound $|\tau|,|y|,|\nu|$ on $\mathcal Q$. For $(\tau,y,\nu)\in\mathcal Q$ and $\eps\leq1$, the position and momentum excursions in~\eqref{eq:thermal-rescaling} are at most $\eps R(\max_K|p|+1)$ and $\eps R$. Hence~\ref{item:thermal-projection} holds with $\eps_1=\min\{1,\rho/(R(\max_K|p|+2))\}$.

  For~\ref{item:thermal-norm}, at fixed $\tau$ the map $(y,\nu)\mapsto(q,p)$ is affine with Jacobian determinant of absolute value $\eps^{2d}\eps^d=\eps^{3d}$. Changing variables at each $\tau$ and integrating over the time projection of $\mathcal Q$, we obtain~\eqref{eq:thermal-norm}.

  For~\ref{item:thermal-equation}, the definitions~\eqref{eq:generator} and \eqref{eq:adjoint} write $-\mathscr Aw=g$ as
  \begin{equation*}
    \sigma p\cdot\nabla_qw=\gamma\eps\Delta_pw+(\sigma \nabla U-\gamma p)\cdot\nabla_pw+g\,.
  \end{equation*}
  In~\eqref{eq:thermal-rescaling}, $\partial_\tau$ contributes $\sigma\eps p_0\cdot\nabla_q$ and $\nu\cdot\nabla_y$ contributes $\sigma\eps^2\nu\cdot\nabla_q$. Since $p_0+\eps\nu=p$,
  \begin{equation*}
    (\partial_\tau+\nu\cdot\nabla_y)Z=\sigma\eps(p\cdot\nabla_qw)\circ\Phi_{x_0,\eps},\qquad
    \nabla_\nu Z=\eps(\nabla_pw)\circ\Phi_{x_0,\eps},\qquad
    \Delta_\nu Z=\eps^2(\Delta_pw)\circ\Phi_{x_0,\eps}\,.
  \end{equation*}
  These identities hold in distributions, since $Z$ is the pullback of the time-independent extension of $w$ under the affine bijection $\Phi_{x_0,\eps}$. Multiplying the preceding equation by $\eps$, we get~\eqref{eq:thermal-rescaled}, and the inequality case is identical. By~\ref{item:thermal-projection}, $|B_\eps|\leq\|\nabla U\|_{L^\infty}+\gamma\max_{K'}|p|=:B_*$, with the essential supremum over the configuration projection of $K'$. Finally, $Z$ and $\nabla_\nu Z$ belong to $L^2(\mathcal Q)$ by~\ref{item:thermal-norm} with $E=K'$, applied to $w^2$ and $|\nabla_pw|^2$.
\end{proof}

\begin{lemma}\label{lem:kinetic-upper}
  Let $D_0\Subset D_1\subset\R^{2d}$ be bounded open sets, let $\gamma>0$, and let $U\in W^{1,\infty}_{\loc}(\R^d)$. Let $0\leq\kappa\in L^\infty(D_1)$, and let $w$ be a bounded nonnegative function with $\nabla_pw\in L^2_{\loc}(D_1)$ and
  \begin{equation*}
    \Lop_\eps^*w=-p\cdot\nabla_qw+(\nabla U-\gamma p)\cdot\nabla_p w+\gamma\eps\Delta_pw=\kappa w
    \quad\text{in distributions on }D_1\,.
  \end{equation*}
  Then
  \begin{equation}\label{eq:kinetic-upper}
    \operatorname*{ess\,sup}_{D_0}w\leq C\eps^{-3d/2}\|w\|_{L^2(D_1)},\qquad 0<\eps\leq\eps_0\,,
  \end{equation}
  where the norm is taken with respect to Lebesgue measure and $C,\eps_0$ do not depend on $\kappa$ or $w$. If $w$ has a continuous representative on $D_0$, the essential supremum may be replaced by its pointwise supremum.
\end{lemma}
\begin{proof}
  We first show that $w$ and its truncations are subsolutions in the sense required by the subsolution case of~Lemma~\ref{ca:lem:kinetic-local-estimates}. The equation puts $p\cdot\nabla_qw$ locally in $L^2_qH^{-1}_p$: the diffusion term is a momentum divergence of an $L^2$ field, and the other terms belong to $L^2$. Applying~Lemma~\ref{ca:lem:local-chain-rule} with $\mathscr A=\Lop_\eps^*$ to the stationary equation $-\Lop_\eps^*w=-\kappa w$, we see that, for every convex nondecreasing $\beta\in C^2(\R)$,
  \begin{equation*}
    -\Lop_\eps^*\beta(w)=-\beta'(w)\kappa w-\gamma\eps\beta''(w)|\nabla_pw|^2\leq0
    \quad\text{in distributions on }D_1\,,
  \end{equation*}
  since $w$, $\kappa$, $\beta'$ and $\beta''$ are nonnegative. For $m\in\R$, mollifications of $s\mapsto(s-m)_+$ are such functions and converge to it uniformly. Each term of $\Lop_\eps^*\beta(w)$ is a derivative of a product of $\beta(w)$ with a locally bounded coefficient, up to the term $d\gamma\beta(w)$ from $\nabla_p\cdot p=d$, so the inequality passes to the limit. Thus $\Lop_\eps^*(w-m)_+\geq0$ in distributions on $D_1$, with $\nabla_p(w-m)_+=\ind_{\{w>m\}}\nabla_pw\in L^2_{\loc}(D_1)$. For $\beta(s)=s$ we also get $\Lop_\eps^*w\geq0$.

  Fix $x_0=(q_0,p_0)\in\overline{D_0}$. We rescale around $x_0$ by~Lemma~\ref{lem:thermal-rescaling}, with $\mathscr A=\Lop_\eps^*$ (so $\sigma=1$), $K=\overline{D_0}$ and $D=D_1$, on the cylinder $\mathcal Q_1$, where
  \begin{equation*}
    \mathcal Q_r=\{(\tau,y,\nu):1/8-r^2<\tau<1/8,\ |y|<r^3,\ |\nu|<r\},\qquad 0<r\leq1\,.
  \end{equation*}
  These are backward kinetic cylinders, as before~Lemma~\ref{ca:lem:kinetic-local-estimates}, translated in time so that the origin is an interior point of $\mathcal Q_{1/2}$. We take $\eps_0=\eps_1$. For $0<\eps\leq\eps_0$, part~\ref{item:thermal-equation} of that lemma, in its inequality form with $g=0$, shows that $Z=w\circ\Phi_{x_0,\eps}$ and its truncations $(Z-m)_+=(w-m)_+\circ\Phi_{x_0,\eps}$ are subsolutions of~\eqref{eq:thermal-rescaled} on $\mathcal Q_1$ with zero source, and $|B_\eps|\leq B_*$.

  At this scale the subsolution estimate~\eqref{ca:eq:kinetic-local-upper} of~Lemma~\ref{ca:lem:kinetic-local-estimates} applies with $\gamma$ in place of $\gamma\eps$, drift $B_\eps$ and the cylinders $\mathcal Q_{1/2}\subset\mathcal Q_1$. Together with~\eqref{eq:thermal-norm} for $\ell=1$, $E=D_1$ and $\varphi=w^2$, it yields
  \begin{align}
    \operatorname*{ess\,sup}_{\mathcal Q_{1/2}}Z & \leq C\|Z\|_{L^2(\mathcal Q_1)}\,,\label{eq:kinetic-upper-unit}  \\
    \|Z\|_{L^2(\mathcal Q_1)}                    & \leq\eps^{-3d/2}\|w\|_{L^2(D_1)}\,,\label{eq:kinetic-upper-norm}
  \end{align}
  where $C$ depends only on $d,\gamma$ and $B_*$, and hence not on $\eps$ or $x_0$.

  By~\eqref{eq:kinetic-upper-unit} and~\eqref{eq:kinetic-upper-norm},
  \begin{equation*}
    Z\leq C\eps^{-3d/2}\|w\|_{L^2(D_1)}
    \quad\text{almost everywhere on }\mathcal Q_{1/2}\,.
  \end{equation*}
  For $|t|<\min\{\eps/8,\eps^2/(16(|p_0|+1))\}$, the time-$t$ section of $\Phi_{x_0,\eps}(\mathcal Q_{1/2})$ contains the product ball $B_d(q_0,\eps^2/16)\times B_d(p_0,\eps/2)$: its position section is the ball of radius $\eps^2/8$ centered $q_0+tp_0$, and $|tp_0|<\eps^2/16$. Since $\Phi_{x_0,\eps}$ is an affine bijection, it follows from Fubini's theorem that $w$ satisfies the same bound almost everywhere on this product ball. These open neighborhoods cover $\overline{D_0}$, and a finite subcover proves~\eqref{eq:kinetic-upper}.
\end{proof}

Let us now combine the local upper bound, which is uniform in the penalty, with~Proposition~\ref{prop:mass-localization}, in order to obtain pointwise control of both equilibrium potentials near the minima. Similar bounds are proved probabilistically in~\cite[Proposition~7.1]{LRS} and, for overdamped dynamics, by potential theory in~\cite[Lemma~3.3 and Remark~3.4]{AJV}.

\begin{theorem}\label{thm:flatness}
  Assume~\eqref{eq:confinement} and that $q_a,q_b$ are the only local minima of $U$, including non-strict local minima; both are then strict, see the paragraph after~\eqref{eq:confinement}. Let $\lambda$ and $f$ be as in~Lemma~\ref{lem:separator}. Choose bounded open sets $V_a,V_b$ and $\widetilde V_a,\widetilde V_b$ such that
  \begin{equation*}
    \overline V_a\subset\widetilde V_a,\qquad
    \overline V_b\subset\widetilde V_b,\qquad
    f=1\ \text{on }\widetilde V_a,\qquad
    f=0\ \text{on }\widetilde V_b\,,
  \end{equation*}
  and
  \begin{equation*}
    \lambda_0:=\max\left\{\sup_{\widetilde V_a}\Hh,
    \sup_{\widetilde V_b}\Hh\right\}<\lambda\,.
  \end{equation*}
  Suppose that $A\subset\widetilde V_a$ and $B\subset\widetilde V_b$.
  Then, for every $0<c<(\lambda-\lambda_0)/2$, there are $C_c<\infty$ and $\eps_c>0$ such that
  \begin{equation}\label{eq:flatness-exponential}
    \sup_{V_a}(1-u_\eps)+\sup_{V_b}u_\eps\le C_c e^{-c/\eps}
    \quad(0<\eps<\eps_c)
  \end{equation}
  for $u_\eps=h_\eps^*$ and for $u_\eps=h_\eps$.
\end{theorem}

Since $f$ is constant near each minimum and $\Hh(x_a),\Hh(x_b)<\lambda$, sets as in the theorem exist, for instance small neighborhoods of the minima. Note that the sets $V_a,V_b$ need not contain the minima. The inclusions $A\subset\widetilde V_a$, $B\subset\widetilde V_b$ can be arranged whenever $\max_{A\cup B}\Hh<\lambda$, in particular after replacing $\lambda$ by a larger level below $\Hh(x_a;x_b)$.

\begin{proof}[Proof of Theorem~\ref{thm:flatness}]
  We first estimate the penalized adjoint equilibrium potentials uniformly in the penalty, then pass to $h_\eps^*$, and finally obtain $h_\eps$ by reflection. By the analytic construction in~Proposition~\ref{prop:pde-input}, $0\le h_{k,\eps}^*\le1$ and $h_{k,\eps}^*$ has locally square-integrable momentum derivatives. The sets $\widetilde V_a,\widetilde V_b$ are disjoint, since $f=1$ on the first and $f=0$ on the second. Moreover, $\widetilde V_a\subset\{\Hh<\lambda\}$ and $f=0$ on $K_b(\lambda)$, so $\widetilde V_a\subset K_a(\lambda)$, and similarly $\widetilde V_b\subset K_b(\lambda)$. As $A\subset\widetilde V_a$ and $B\subset\widetilde V_b$ by hypothesis, Proposition~\ref{prop:mass-localization} applies. The penalized equation is
  \begin{equation*}
    -\Lop_\eps^*h_{k,\eps}^*
    =k\ind_{A}(1-h_{k,\eps}^*)-k\ind_{B}h_{k,\eps}^*\,.
  \end{equation*}
  Put $w_{a,k}=1-h_{k,\eps}^*$ and $w_{b,k}=h_{k,\eps}^*$. As $\widetilde V_a\cap B=\emptyset$ and $\widetilde V_b\cap A=\emptyset$, the penalized equation reads, on $\widetilde V_a$ and $\widetilde V_b$, respectively,
  \begin{equation}\label{eq:flatness-subsolutions}
    \Lop_\eps^*w_{a,k}=k\ind_{A}w_{a,k}\ge0,
    \qquad
    \Lop_\eps^*w_{b,k}=k\ind_{B}w_{b,k}\ge0\,.
  \end{equation}
  Each $w_{i,k}$ is bounded and nonnegative, with a locally square-integrable momentum gradient, so we may apply~Lemma~\ref{lem:kinetic-upper} on $V_i\Subset\widetilde V_i$ with $\kappa=k\ind_A$ or $\kappa=k\ind_B$ and obtain
  \begin{equation}\label{eq:flatness-local-upper}
    \sup_{V_i}w_{i,k}\le C\eps^{-3d/2}
    \|w_{i,k}\|_{L^2(\widetilde V_i)},\qquad i=a,b\,.
  \end{equation}
  This is where we need that the constants of~Lemma~\ref{lem:kinetic-upper} do not depend on $\kappa$, since here $\kappa$ grows with $k$. For each finite $k$, the bound holds at every point by continuity.

  Fix $0<\eta<\lambda-\lambda_0$. On $\widetilde V_i$ we have $0\le w_{i,k}\le1$, $w_{i,k}^2\le w_{i,k}$ and $w_{i,k}=|h_{k,\eps}^*-f|$. Since $\Hh\le\lambda_0$ there, we can use the localization estimate, which is uniform in the penalty, to get
  \begin{align*}
    \int_{\widetilde V_i}w_{i,k}^2\dd q\dd p
     & \le e^{\lambda_0/\eps}\int_{\widetilde V_i}w_{i,k}\dd\mu_\eps \\
     & \le e^{\lambda_0/\eps}\int|h_{k,\eps}^*-f|\dd\mu_\eps
    \le C_\eta\eps^{-2}e^{-(\lambda-\lambda_0-\eta)/\eps}\,.
  \end{align*}
  Inserting this in~\eqref{eq:flatness-local-upper} and adding the two estimates, we conclude that there are $C_\eta<\infty$ and $\eps_\eta>0$ such that, for $0<\eps<\eps_\eta$ and every $k\ge1$,
  \begin{equation}\label{eq:flatness-parameterized}
    \sup_{V_a}(1-h_{k,\eps}^*)+\sup_{V_b}h_{k,\eps}^*
    \le C_\eta\eps^{-1-3d/2}
    \exp\left(-\frac{\lambda-\lambda_0-\eta}{2\eps}\right)\,.
  \end{equation}

  At fixed $\eps$, the defining penalty limit in~Proposition~\ref{prop:pde-input} gives $h_{k,\eps}^*\to h_\eps^*$ at every point. As the right-hand side of~\eqref{eq:flatness-parameterized} does not depend on $k$, we may let $k\to\infty$ in $(1-h_{k,\eps}^*(x))+h_{k,\eps}^*(y)$ for each $x\in V_a$ and $y\in V_b$, and then take the two suprema. The same estimate therefore holds for $h_\eps^*$, also at points of $\partial A$ or $\partial B$ that lie in these sets. Given $c<(\lambda-\lambda_0)/2$, we choose $0<\eta<\lambda-\lambda_0-2c$, so that $(\lambda-\lambda_0-\eta)/2>c$ and the factor $\eps^{-1-3d/2}$ can be absorbed for small $\eps$. This proves~\eqref{eq:flatness-exponential} for $u_\eps=h_\eps^*$.

  It remains to treat $h_\eps$, which we obtain from the adjoint case by reversing the momentum. Let $\mathcal R(q,p)=(q,-p)$. Direct substitution shows that $\Lop_\eps(\phi\circ\mathcal R)=(\Lop_\eps^*\phi)\circ\mathcal R$, i.e., reversing the momentum turns the generator into its adjoint, and clearly $\ind_{\mathcal RA}\circ\mathcal R=\ind_A$ and $\ind_{\mathcal RB}\circ\mathcal R=\ind_B$. Composed with $\mathcal R$, the adjoint penalized evolution~\eqref{eq:adjoint-penalty-evolution} for $(\mathcal RA,\mathcal RB)$ therefore becomes the forward penalized equation (Section~\ref{sec:analytic}) for $(A,B)$, with the same initial value, and by uniqueness the two evolutions coincide. The identity survives the limit in time and then the pointwise penalty limit. Writing the sets as subscripts after a semicolon, we get
  \begin{equation*}
    h_{k,\eps;A,B}=h_{k,\eps;\mathcal RA,\mathcal RB}^*\circ\mathcal R,
    \qquad h_{\eps;A,B}=h_{\eps;\mathcal RA,\mathcal RB}^*\circ\mathcal R\,.
  \end{equation*}
  These are~\eqref{ca:eq:kinetic-reversal} for the pair $\mathcal RA,\mathcal RB$. For reflection-invariant sets, the second identity is the definition $h^*(q,p)=h(q,-p)$ of~\cite[(2.14)]{LRS}. Lee, Ramil and Seo connect it with the adjoint equation in~\cite[Lemmas~4.4 and~4.5]{LRS}. A tilted ellipsoid, however, need not be invariant under this reflection.

  This is why we allowed more general sets $A,B$ at the beginning of~Section~\ref{sec:wells}. Propositions~\ref{prop:pde-input}, \ref{prop:weighted-control}, \ref{prop:absorbed-decay} and~\ref{prop:mass-localization}, and the adjoint estimate above, apply also to the reflected sets, since their proofs use only that the sets are disjoint closures of bounded Lipschitz neighborhoods of $x_a,x_b$ that contain fixed balls centered at $x_a,x_b$ and are contained in $K_a(\lambda),K_b(\lambda)$. Since $\Hh\circ\mathcal R=\Hh$, the components $K_a(\lambda),K_b(\lambda)$ and the energy differences for the reflected sets are unchanged, and $f\circ\mathcal R$ is a lifting equal to one on $\mathcal R(\widetilde V_a)$ and zero on $\mathcal R(\widetilde V_b)$. We may therefore apply the case $u_\eps=h_\eps^*$ of~\eqref{eq:flatness-exponential} to the reflected pair with the sets $\mathcal R(V_i),\mathcal R(\widetilde V_i)$. For $x\in V_i$ we have $\mathcal Rx\in\mathcal R(V_i)$ and $h_{\eps;A,B}(x)=h_{\eps;\mathcal RA,\mathcal RB}^*(\mathcal Rx)$, so the estimate for the reflected adjoint potential is exactly the estimate for $h_\eps$.
\end{proof}

\subsection{Relative exponential leveling}\label{sec:poisson-flatness}

The averaging identity~\eqref{eq:ek-averaging} involves only an average of the mean hitting time over the boundary of $A$. In order to get its value at the minimum, we need to know that it hardly varies near the minimum. Heuristically, a process started close to a strict minimum relaxes inside the well long before it leaves it. The time it needs to reach a set outside the well should therefore depend on the starting point only up to an exponentially small relative error. We prove this for every finite nonnegative solution of $-\Lop_\eps T_\eps=1$ near a strict minimum. Following Day~\cite{Day} and Eizenberg~\cite{Eizenberg}, who proved exponential leveling for elliptic small-noise Dirichlet problems, we call this relative exponential leveling.

By a local weak solution of $-\Lop_\eps T=1$ on an open set $D\subset\R^{2d}$ we mean a real function $T$ such that
\begin{equation}\label{eq:poisson-local-class}
  T,\nabla_p T\in L^2_{\loc}(D),\qquad -\Lop_\eps T=1\quad\text{in distributions on }D\,.
\end{equation}
By Step~2 of the proof of~Theorem~\ref{thm:poisson-flatness}, such a solution has a locally continuous representative, and pointwise values refer to it.

\begin{theorem}[Relative exponential leveling]\label{thm:poisson-flatness}
  Let $U$ be locally Lipschitz, let $q_0$ be a strict local minimum of $U$, and put $x_0=(q_0,0)$. Let $D$ be an open neighborhood of $x_0$. Choose $\varrho>0$ such that $\overline B_{2d}(x_0,\varrho)\subset D$ and $\Hh(x)>\Hh(x_0)$ for $0<|x-x_0|\leq \varrho$. Fix levels
  \begin{equation*}
    \Hh(x_0)<b_1<b_2<b_3<\min_{|x-x_0|=\varrho}\Hh(x)\,.
  \end{equation*}
  Let $Q$ be an open product cube containing $x_0$ with $\overline Q\subset\{\Hh<b_1\}$, and let $V$ be an open neighborhood of $x_0$ with $\overline V\subset Q$. Set
  \begin{equation}\label{eq:poisson-gap}
    \Delta=b_1-\sup_Q\Hh>0\,.
  \end{equation}
  There are constants $C_0<\infty$ and $\eps_0\in(0,1]$ such that every nonnegative local weak solution $T_\eps$ of $-\Lop_\eps T_\eps=1$ on $D$, with $0<\eps<\eps_0$, satisfies $T_\eps(x_0)>0$ and
  \begin{equation}\label{eq:poisson-flatness-polynomial}
    \sup_{x\in V}\left|\frac{T_\eps(x)}{T_\eps(x_0)}-1\right|
    \leq C_0\eps^{-3d/2}\exp\left(-\frac{\Delta}{4\eps}\right)\,.
  \end{equation}
  In particular, for every $0<c<\Delta/4$ there are $C_c<\infty$ and $\eps_c\in(0,\eps_0]$ such that
  \begin{equation}\label{eq:poisson-flatness-exponential}
    \sup_{x\in V}\left|\frac{T_\eps(x)}{T_\eps(x_0)}-1\right|
    \leq C_c e^{-c/\eps}\qquad(0<\eps<\eps_c)\,.
  \end{equation}
\end{theorem}

\begin{proof}
  \phantom{.}

  \emph{Step 1: A cutoff inside the well.}
  Let $W$ be the component of $\{\Hh<b_3\}$ containing $x_0$. The closure $\overline Q$ is a connected subset of $\{\Hh<b_1\}\subset\{\Hh<b_3\}$ containing $x_0$, so it lies in $W$. The component $W$ is contained in $B_{2d}(x_0,\varrho)$, since otherwise, by polygonal connectivity of open connected sets, a path in $W$ would cross the sphere, contrary to the choice of $b_3$. Moreover, $\partial W\subset\{\Hh=b_3\}$, as in the proof of~Lemma~\ref{lem:sublevel-access}. As $\Hh>b_3$ on the sphere $\{|x-x_0|=\varrho\}$, it follows that $\overline W\subset B_{2d}(x_0,\varrho)$.

  Choose $\theta\in C^\infty(\R)$ with $0\leq\theta\leq1$, $\theta=1$ on $(-\infty,b_1]$ and $\theta=0$ on $[b_2,\infty)$. Define
  \begin{equation}\label{eq:poisson-cutoff}
    \chi(x)=\begin{cases}\theta(\Hh(x)),&x\in W,\\0,&x\notin W.\end{cases}
  \end{equation}
  Since $b_2<b_3$, the support of $\chi$ is a compact subset of $W$. The zero extension $\chi$ is Lipschitz and smooth in $p$, with bounded momentum derivatives, and by the weak chain rule for the locally Lipschitz function $\Hh$ we have
  \begin{equation}\label{eq:poisson-cutoff-properties}
    (p\cdot\nabla_q-\nabla U\cdot\nabla_p)\chi=0\quad\text{almost everywhere},\qquad
    \supp(\nabla_p\chi)\subset W\cap\{b_1\leq\Hh\leq b_2\}\,.
  \end{equation}
  Moreover, $\chi=1$ on $Q$, as $Q\subset W$ and $\Hh<b_1$ on $Q$.

  \emph{Step 2: The logarithmic identity.}
  We first check that, for each $\eps$, the function $T_\eps$ is locally continuous. On each product $D_q\times D_p\Subset D$ we can solve the equation for the transport term,
  \begin{equation*}
    p\cdot\nabla_qT_\eps=(\nabla U+\gamma p)\cdot\nabla_p T_\eps-\gamma\eps\Delta_pT_\eps-1
    \in L^2(D_q;H^{-1}(D_p))\,.
  \end{equation*}
  Thus the stationary extension in time, after reflection of the position variable, belongs to the weak class of~\cite[Theorem~1.4]{GIMV} and has a locally continuous representative. We use this representative whenever a pointwise value occurs, and in particular $T_\eps$ is bounded on compact subsets of $D$.

  Let $\delta>0$ and put $\psi_\delta=\log(T_\eps+\delta)$. For technical reasons we keep $\delta$ until Step~6, since a priori $T_\eps$ may vanish, whereas $T_\eps+\delta\geq\delta$. That $T_\eps(x_0)>0$ we learn only in Step~6, by letting $\delta\downarrow0$ in bounds that do not depend on $\delta$. We show that
  \begin{equation}\label{eq:poisson-log-equation}
    -\Lop_\eps \psi_\delta=\frac1{T_\eps+\delta}+\gamma\eps|\nabla_p \psi_\delta|^2
    \quad\text{in distributions on }D\,.
  \end{equation}

  Indeed, Lemma~\ref{ca:lem:local-chain-rule} with $\mathscr A=\Lop_\eps$, applied to the stationary extension in time of $-\Lop_\eps T_\eps=1$ and to a $C^2(\R)$ extension of $r\mapsto\log(r+\delta)$ from $[0,\infty)$, yields~\eqref{eq:poisson-log-equation} in ordinary distributions. In particular, $\psi_\delta$ is locally bounded and has a local $L^2$ momentum gradient, and the right side of~\eqref{eq:poisson-log-equation} is locally $L^1$.

  The weighted weak form of this equation, for a smooth compactly supported $\phi$, is
  \begin{equation*}
    \int\phi\left(\frac1{T_\eps+\delta}+\gamma\eps|\nabla_p\psi_\delta|^2\right)\dd\mu_\eps
    =\gamma\eps\int\nabla_p \psi_\delta\cdot\nabla_p\phi\dd\mu_\eps
    +\int \psi_\delta(p\cdot\nabla_q\phi-\nabla U\cdot\nabla_p\phi)\dd\mu_\eps.
  \end{equation*}
  By mollification it extends to $\phi=\chi^2$, since on a compact subset of $D$ the functions $\rho_\eps$, $\psi_\delta$, $p$ and $\nabla U$ are bounded, while $\nabla_p\psi_\delta\in L^2$ and the right side of~\eqref{eq:poisson-log-equation} is in $L^1$. In the limit the last integral vanishes, since $(p\cdot\nabla_q-\nabla U\cdot\nabla_p)\chi=0$ almost everywhere by~\eqref{eq:poisson-cutoff-properties}, and we are left with the exact logarithmic identity
  \begin{equation}\label{eq:poisson-reciprocal-identity}
    \int\frac{\chi^2}{T_\eps+\delta}\dd\mu_\eps
    +\gamma\eps\int\chi^2|\nabla_p \psi_\delta|^2\dd\mu_\eps
    =2\gamma\eps\int\chi\nabla_p\chi\cdot\nabla_p \psi_\delta\dd\mu_\eps\,.
  \end{equation}
  By Young's inequality,
  \begin{equation}\label{eq:poisson-reciprocal-bound}
    \int\frac{\chi^2}{T_\eps+\delta}\dd\mu_\eps
    +\frac{\gamma\eps}{2}\int\chi^2|\nabla_p \psi_\delta|^2\dd\mu_\eps
    \leq2\gamma\eps\int|\nabla_p\chi|^2\dd\mu_\eps
    \leq C\eps e^{-b_1/\eps}\,,
  \end{equation}
  where in the last inequality we used that $\nabla_p\chi$ is bounded and, by~\eqref{eq:poisson-cutoff-properties}, has compact support in $\{\Hh\geq b_1\}$. Note that $C$ does not depend on $T_\eps$ or $\delta$.

  \emph{Step 3: The geometric mean.}
  Since $\rho_\eps\geq e^{-\sup_Q\Hh/\eps}$ and $\chi=1$ on $Q$,~\eqref{eq:poisson-reciprocal-bound} implies
  \begin{equation}\label{eq:poisson-log-local-energy}
    \|\nabla_p \psi_\delta\|_{L^2(Q)}^2\leq C e^{-\Delta/\eps},\qquad
    \left\|\frac1{T_\eps+\delta}\right\|_{L^1(Q)}\leq C\eps e^{-\Delta/\eps}\,.
  \end{equation}
  By~\eqref{eq:poisson-log-local-energy}, the right side of~\eqref{eq:poisson-log-equation} satisfies
  \begin{equation*}
    \left\|\frac1{T_\eps+\delta}+\gamma\eps|\nabla_p\psi_\delta|^2\right\|_{L^1(Q)}\leq C\eps e^{-\Delta/\eps}\,.
  \end{equation*}
  For each $\delta$ the logarithm $\psi_\delta$ and its momentum gradient belong to $L^2(Q)$, so we may apply~Lemma~\ref{lem:poisson-moment-l1}. The mean of $\psi_\delta$ over $Q$ is $\log M_\delta$, where
  \begin{equation*}
    M_\delta=\exp\left(\frac1{|Q|}\int_Q\log(T_\eps+\delta)\dd q\dd p\right)
  \end{equation*}
  is the geometric mean of $T_\eps+\delta$ on $Q$, and the lemma shows that
  \begin{equation}\label{eq:poisson-log-oscillation}
    \|\psi_\delta-\log M_\delta\|_{L^1(Q)}\leq C e^{-\Delta/(2\eps)}\,.
  \end{equation}
  The geometric mean is large, since by Jensen's inequality for the reciprocal and~\eqref{eq:poisson-log-local-energy},
  \begin{equation}\label{eq:poisson-normalization}
    M_\delta^{-1}
    \leq\frac1{|Q|}\int_Q\frac1{T_\eps+\delta}\dd q\dd p
    \leq C\eps e^{-\Delta/\eps}\,.
  \end{equation}

  \emph{Step 4: A uniform bound for a $f_\delta=(T_\eps+\delta)/M_\delta$.}
  Choose a bounded open set $V'$ with $\overline V\subset V'$ and $\overline{V'}\subset Q$. The normalized function $f_\delta=(T_\eps+\delta)/M_\delta$ satisfies $-\Lop_\eps f_\delta=M_\delta^{-1}$. Its logarithm $\psi_\delta-\log M_\delta$ is small in $L^1(Q)$ by~\eqref{eq:poisson-log-oscillation}, and its source is exponentially small by~\eqref{eq:poisson-normalization}. In order to bound $f_\delta$ pointwise, we use the Harnack inequality of~\cite[Theorem~1.6 and Remark~1.7]{GIMV} with the rescaled time $\eps\tau$. Its earlier and later cylinders $\mathcal Q^-$ and $\mathcal Q^+$ have positive volume and bounded normalized time intervals, and we translate them in normalized time so that the origin $(\tau,y,\nu)=(0,0,0)$ lies strictly inside $\mathcal Q^-$. For $\bar x=(\bar q,\bar p)\in\overline{V'}$ we rescale around $\bar x$ by~Lemma~\ref{lem:thermal-rescaling} with $\mathscr A=\Lop_\eps$, $K=\overline{V'}$ and $D=Q$, on the ambient cylinder of~\cite[Theorem~1.6]{GIMV}, which contains $\mathcal Q^\pm$. Here $\sigma=-1$, i.e., the rescaling reflects the position variable, and for small $\eps$ the physical phase points of the ambient cylinder lie in $Q$ for every $\bar x\in\overline{V'}$. By~\eqref{eq:thermal-rescaled} with $g=M_\delta^{-1}$, the pullback $f_\delta\circ\Phi_{\bar x,\eps}\geq0$ solves an equation with diffusion $\gamma$, drift bounded uniformly in $\bar x$ and $\eps$, and constant source $\eps M_\delta^{-1}$. As $\log(f_\delta\circ\Phi_{\bar x,\eps})$ is the pullback of $\psi_\delta-\log M_\delta$, we get from~\eqref{eq:thermal-norm} with $E=Q$ and from~\eqref{eq:poisson-log-oscillation} that
  \begin{equation*}
    \int_{\mathcal Q^+}|\log(f_\delta\circ\Phi_{\bar x,\eps})|\dd\tau\dd y\dd\nu
    \leq C\eps^{-3d}\|\psi_\delta-\log M_\delta\|_{L^1(Q)}
    \leq C\eps^{-3d}e^{-\Delta/(2\eps)}\,.
  \end{equation*}
  For small $\eps$ the right side is less than $|\mathcal Q^+|/2$. Hence $|\log(f_\delta\circ\Phi_{\bar x,\eps})|\leq1$ on a subset of $\mathcal Q^+$ of positive measure, and in particular $\inf_{\mathcal Q^+}(f_\delta\circ\Phi_{\bar x,\eps})\leq e$. The Harnack inequality, with the bounded constant source $\eps M_\delta^{-1}$, now yields
  \begin{equation*}
    \sup_{\mathcal Q^-}(f_\delta\circ\Phi_{\bar x,\eps})
    \leq C\left(\inf_{\mathcal Q^+}(f_\delta\circ\Phi_{\bar x,\eps})+\eps M_\delta^{-1}\right)
    \leq C\left(e+C\eps^2e^{-\Delta/\eps}\right)\leq C\,.
  \end{equation*}
  By continuity the bound holds at the normalized origin, i.e., at $\bar x$, and as it is uniform in $\bar x\in\overline{V'}$ we conclude that
  \begin{equation}\label{eq:poisson-normalized-upper}
    \sup_{V'}f_\delta\leq C\,,
  \end{equation}
  where neither $C$ nor the smallness threshold for $\eps$ depends on $T_\eps$ or $\delta$.

  \emph{Step 5: Bound for $|f_\delta-1|$.}
  For $s\leq\log C$ we have $|e^s-1|^2\leq C'|s|$, and~\eqref{eq:poisson-normalized-upper} allows us to use this with $s=\log f_\delta$ on $V'$. By~\eqref{eq:poisson-log-oscillation} we obtain
  \begin{equation}\label{eq:poisson-normalized-l2}
    \|f_\delta-1\|_{L^2(V')}\leq C e^{-\Delta/(4\eps)}\,.
  \end{equation}
  For the supremum we take the cylinders $\mathcal Q_{1/2}\subset\mathcal Q_1$ from the proof of~Lemma~\ref{lem:kinetic-upper}, and for $\bar x\in\overline V$ we rescale around $\bar x$ by~Lemma~\ref{lem:thermal-rescaling} with $\mathscr A=\Lop_\eps$, $K=\overline V$ and $D=V'$, on $\mathcal Q_1$. For small $\eps$ its physical phase points lie in $V'$ for every $\bar x$, and the pullback $f_\delta\circ\Phi_{\bar x,\eps}$ satisfies~\eqref{eq:thermal-rescaled} with bounded drift and constant source $\eps M_\delta^{-1}$. Subtracting $\eps M_\delta^{-1}\tau$ removes this source, while $1-f_\delta\circ\Phi_{\bar x,\eps}$ has the nonpositive source $-\eps M_\delta^{-1}$. The weak-class assumptions follow from Step~2 and the affine change of variables. For the truncations we argue in physical variables. The function $f_\delta-1-M_\delta^{-1}t$ solves $(\partial_t-\Lop_\eps)u=0$ and $1-f_\delta$ solves $(\partial_t-\Lop_\eps)u=-M_\delta^{-1}$, so their positive parts and the truncations of these are subsolutions by~Lemma~\ref{ca:lem:local-chain-rule}. The computation in the proof of~Lemma~\ref{lem:thermal-rescaling} applies unchanged to functions of $(t,x)$, since $\partial_\tau$ contributes the additional term $\eps\partial_t$, and it carries these inequalities to the rescaled variables. Hence
  \begin{equation*}
    \bigl(f_\delta\circ\Phi_{\bar x,\eps}-1-\eps M_\delta^{-1}\tau\bigr)_+,
    \qquad
    \bigl(1-f_\delta\circ\Phi_{\bar x,\eps}\bigr)_+
  \end{equation*}
  are nonnegative weak subsolutions of the zero-source inequality. Since $\tau$ is bounded on $\mathcal Q_1$,~\eqref{eq:thermal-norm} bounds the $L^2$ norms of both functions there by
  \begin{equation*}
    C\eps^{-3d/2}\|f_\delta-1\|_{L^2(V')}+C\eps M_\delta^{-1}\,.
  \end{equation*}
  We apply the nonnegative subsolution estimate~\eqref{ca:eq:kinetic-local-upper}, with momentum diffusion coefficient $\gamma$, to each of the two functions, and evaluate at the normalized origin, which continuity permits. There $\tau=0$, so the two values are $(f_\delta(\bar x)-1)_+$ and $(1-f_\delta(\bar x))_+$, and taking the supremum over $\bar x\in\overline V$ we arrive at
  \begin{align}\label{eq:poisson-normalized-sup}
    \sup_V|f_\delta-1|
     & \leq C\left(\eps^{-3d/2}\|f_\delta-1\|_{L^2(V')}+\eps M_\delta^{-1}\right)\notag \\
     & \leq C\left(\eps^{-3d/2}e^{-\Delta/(4\eps)}+\eps^2e^{-\Delta/\eps}\right)
    \leq C\eps^{-3d/2}e^{-\Delta/(4\eps)}\,.
  \end{align}

  \emph{Step 6: Removing the regularization.}
  For each $\eps$, $\log M_\delta=|Q|^{-1}\int_Q\log(T_\eps+\delta)\dd q\dd p$ decreases as $\delta\downarrow0$. It is bounded from below by~\eqref{eq:poisson-normalization}, and from above by Jensen's inequality,
  \begin{equation*}
    \log M_\delta\leq\log\left(\frac1{|Q|}\int_QT_\eps\dd q\dd p+1\right)
    \qquad(0<\delta\leq1)\,.
  \end{equation*}
  Thus $\log M_\delta$ has a finite limit, i.e., $M_\delta$ converges to some $M\in(0,\infty)$. For each $x\in V$ we have $(T_\eps(x)+\delta)/M_\delta\to T_\eps(x)/M$, so~\eqref{eq:poisson-normalized-sup} passes to the limit at every $x\in V$, and after taking the supremum over $V$,
  \begin{equation*}
    \sup_V\left|\frac{T_\eps}{M}-1\right|\leq C\eps^{-3d/2}e^{-\Delta/(4\eps)}\,.
  \end{equation*}
  After decreasing $\eps_0$ so that the right side is at most $1/2$, we have $T_\eps(x_0)/M\geq1/2$, and
  \begin{equation*}
    \sup_{x\in V}\left|\frac{T_\eps(x)}{T_\eps(x_0)}-1\right|
    \leq2\left(\sup_V\left|\frac{T_\eps}{M}-1\right|+\left|\frac{T_\eps(x_0)}M-1\right|\right)
    \leq C\eps^{-3d/2}e^{-\Delta/(4\eps)}\,.
  \end{equation*}
  This proves~\eqref{eq:poisson-flatness-polynomial}. For every $c<\Delta/4$ the positive difference $\Delta/4-c$ absorbs the polynomial factor, i.e., $\eps^{-3d/2}e^{-(\Delta/4-c)/\eps}$ is bounded for $0<\eps\leq1$, and~\eqref{eq:poisson-flatness-exponential} follows.
\end{proof}

\section{Cusp saddles}\label{sh:sec:proof}

At a cusp saddle, $g$ reaches the value $\eps$ within a distance from the saddle that is small compared with the momentum scale. At momenta $p_1=\pm\sqrt\eps P$ near the saddle (see~\eqref{sh:eq:branches}), the sign of $p_1$ determines which boundary value $h_\eps$ approaches. These two limits determine the current through the part $\{0\}\times Y$ of the cut $\Sigma_*$ and hence the capacity. Proposition~\ref{sh:prop:branches} proves the limits under the gradient bounds of~Assumption~\ref{sh:ass:force-general}.

\subsection{Geometry and capacity statement}\label{sh:subsec:assumptions}

\begin{definition}\label{sh:def:cuts}
  Let $A,B$ be the sets~\eqref{eq:terminals} and $\pi_q(q,p)=q$. The class $\mathcal S_q(A,B)$ of configuration cuts consists of the boundaries $\Sigma=\partial O$ of open sets $O\subset\R^d$ such that
  \begin{enumerate}[label=(\roman*)]
    \item\label{sh:item:cut-regular} $O$ lies locally on one side of its boundary, and $\Sigma$ is a closed embedded $C^1$ hypersurface;
    \item\label{sh:item:cut-separates} $\pi_qA\subset O$ and $\pi_qB\subset\R^d\setminus\overline O$;
    \item\label{sh:item:cut-area} $\int_\Sigma e^{-U/\eps}\dd\sigma<\infty$ for every sufficiently small $\eps>0$, where $\sigma$ is the Euclidean surface measure; this threshold may depend on $\Sigma$.
  \end{enumerate}
  Noncompact and disconnected boundaries are allowed. For $d=1$, the cuts are closed discrete sets, as in~Section~\ref{sec:assumptions}.
\end{definition}

The configuration-cut geometric capacity~\eqref{sh:eq:geometric-capacity} is the weighted infimum over this class. As for the phase-space cuts of~Definition~\ref{def:ek-geometry}, $C^1$ regularity suffices; here the cuts are in addition boundaries of open sets, since the flux identity~\eqref{sh:eq:configuration-flux} of~Lemma~\ref{sh:lem:current} uses the outward normal and the divergence theorem on $O$. The standing assumptions of the Introduction remain in force: $U$ satisfies~\eqref{eq:confinement} and has exactly the two local minima $q_a,q_b$, the sets $A,B$ are the tilted ellipsoids~\eqref{eq:terminals}, $h_\eps$ is their equilibrium potential and $c_\eps$ is the capacity~\eqref{eq:ek-source-mass}.

Throughout this section, the coordinates $q=(q_1,q'),p=(p_1,p')$ and the data of~Assumptions~\ref{sh:ass:geometry} and \ref{sh:ass:separation} are those of~Section~\ref{sec:assumptions}.

\begin{remark}\label{sh:rem:saddle-height}
  Assumptions~\ref{sh:ass:geometry} and \ref{sh:ass:separation} identify the saddle height with the communication height~\eqref{eq:communication-height}: $H_*=\Hh(x_a;x_b)$. Moreover, for every $t\leq H_*$, each component of $\{\Hh<t\}$ either lies in $O_*\times\R^d$ and contains $x_a$, or lies in $(\R^d\setminus\overline{O_*})\times\R^d$ and contains $x_b$. The half slabs $(-a_0,0)\times Y_0$ and $(0,a_0)\times Y_0$ lie in $O_*$ and in $\R^d\setminus\overline{O_*}$, respectively. Finally, $\Sigma_*$ belongs to $\mathcal S_q(A,B)$, and $\pi_qA$ and $\pi_qB$ have positive distance from $\Sigma_*$.

  Indeed, $\Hh\geq H_*$ on $\Sigma_*\times\R^d$: on $\{0\}\times Y$, \eqref{sh:eq:split} and $\omega(G)\leq G/8$ give $U(0,q')\geq H_*+7G(q')/8$, and on the rest of $\Sigma_*$ the bound in~Assumption~\ref{sh:ass:separation} applies. A component of $\{\Hh<t\}$ is connected and does not meet $\Sigma_*\times\R^d$, so it lies in $O_*\times\R^d$ or in $(\R^d\setminus\overline{O_*})\times\R^d$. By~Lemma~\ref{lem:sublevel-access} it contains $x_a$ or $x_b$, hence the minimum on its side, since $q_a\in O_*$ and $q_b\notin\overline{O_*}$. Every path from $x_a$ to $x_b$ meets $\Sigma_*\times\R^d$, so $\Hh(x_a;x_b)\geq H_*$. Conversely, $g>0$ on $(-a_0,a_0)\setminus\{0\}$: if $g(s)=0$ for some $s\ne0$, convexity gives $g=0$ between $0$ and $s$, and the points $(t,0)$ strictly between would be non-strict local minima of $U$, which is excluded. Fix $0<s<a_0$ with $g\leq r_*$ on $[-s,s]$. On the zero-momentum axis segment $\{(q_1,0,0,0):|q_1|\leq s\}$, \eqref{sh:eq:split} gives $\Hh\leq H_*-g(q_1)+\omega(g(q_1))\leq H_*$, strictly less at the endpoints $q_1=\pm s$. By~Assumption~\ref{sh:ass:separation}, $(-a_0,0)\times Y_0\subset O_*$, and the connected set $(0,a_0)\times Y_0$ does not meet $\Sigma_*$, so it lies in $O_*$ or in $\R^d\setminus\overline{O_*}$. It does not lie in $O_*$, since otherwise a small ball $\mathcal B$ centered at a point of $\{0\}\times Y_0$ would satisfy $\mathcal B\setminus\Sigma_*\subset O_*$, so $O_*$ would not lie locally on one side of $\Sigma_*$. Hence the endpoints $(\mp s,0,0,0)$ lie in components of $\{\Hh<H_*\}$ in $O_*\times\R^d$ and in $(\R^d\setminus\overline{O_*})\times\R^d$, which contain $x_a$ and $x_b$, respectively. Polygonal paths inside these components (Lemma~\ref{lem:sublevel-access}) and the segment join $x_a$ to $x_b$ at height at most $H_*$. Hence $\Hh(x_a;x_b)\leq H_*$.

  The set $K_a(\lambda)$ is connected, contains $x_a$, and $\Hh\leq\lambda<H_*$ on it, so it does not meet $\Sigma_*\times\R^d$ and lies in $O_*\times\R^d$. Likewise $K_b(\lambda)\subset(\R^d\setminus\overline{O_*})\times\R^d$. Hence $\pi_qA\subset O_*$ and $\pi_qB\subset\R^d\setminus\overline{O_*}$, which is~\ref{sh:item:cut-separates} of~Definition~\ref{sh:def:cuts}, and these compact sets have positive distance from $\Sigma_*$. Since $U\geq0$, the integral of $e^{-U/\eps}$ over $\Sigma_*$ is at most that of $e^{-U/\eps_1}$ for $\eps\leq\eps_1$, so~\ref{sh:item:cut-area} holds, and~\ref{sh:item:cut-regular} is part of~Assumption~\ref{sh:ass:separation}. Thus $\Sigma_*\in\mathcal S_q(A,B)$.
\end{remark}

Define the remainder $R_0$ on the plane $q_1=0$, the profile $W$ there, and the transverse energy $Q$ by
\begin{equation}\label{sh:eq:plane}
  R_0(q')=R(0,q'),\quad
  W=G+R_0,\quad Q(q',p')=W(q')+|p'|^2/2\,.
\end{equation}
Thus $\widetilde R=R-R_0$ by~\eqref{sh:eq:mixed-remainder}, $|W-G|\leq\omega(G)$ and $7G/8\leq W\leq9G/8$ on $Y$. The estimates compare $W$ with the convex profile $G$; $W$ itself may be nonconvex.

Besides~Assumptions~\ref{sh:ass:geometry} and~\ref{sh:ass:separation}, the capacity theorem and its corollaries below use the following condition on the unstable profile. Assumption~\ref{sh:ass:force} implies it (Corollary~\ref{sh:cor:linear}), and in the separable case it is the only condition on the profile (Corollary~\ref{sh:cor:split}).

\begin{assumption}\label{sh:ass:sharp}
  We assume that the convex unstable profile $g$ satisfies
  \begin{equation}\label{sh:eq:sharp}
    \lim_{q_1\to0,\ q_1\ne0}\frac{g(q_1)}{q_1^2}=+\infty\,.
  \end{equation}
\end{assumption}

For each sign $\sigma\in\{-1,1\}$, put $f_\sigma(t)=g(\sigma t)$ for $t\geq0$. By~\eqref{sh:eq:sharp}, convexity and $f_\sigma(0)=0$, the functions $f_\sigma$ are positive and strictly increasing on $(0,a_0)$, and the distances $\ell_{\eps,\sigma}=f_\sigma^{-1}(\eps)$ from the saddle at which $g$ reaches the value $\eps$ satisfy
\begin{equation}\label{sh:eq:thermal-length}
  \ell_{\eps,\sigma}/\sqrt\eps\longrightarrow0\,.
\end{equation}
Conversely, if this limit holds for both signs, then~\eqref{sh:eq:sharp} follows by taking $\eps=f_\sigma(t)$. We also put $D_\sigma(\delta)=\int_0^\delta\sqrt{f_\sigma(t)}\dd t$ for $\delta\geq0$.

By~Theorem~\ref{ca:thm:energy}, \eqref{eq:ek-sources}, and Lemma~\ref{ca:lem:kinetic-continuity}, $h_\eps$ is continuous, its equilibrium measures are finite and nonnegative on $\partial A,\partial B$, and~\eqref{ca:eq:kinetic-equilibrium} holds in the sense of~\eqref{ca:eq:kinetic-distribution-convention}. These results are proved independently of the saddle estimates. In particular $0\leq h_\eps\leq1$ and $c_\eps=\mu_{A,\eps}(\partial A)$. Here we compute $c_\eps$ from the configuration current (Lemma~\ref{sh:lem:current}). The diffusive case instead uses the Dirichlet energy.
The statement for $h_\eps$ in~Theorem~\ref{thm:flatness} bounds $h_\eps$ on low-energy subsets of each well; its hypotheses are verified in the proof of~Proposition~\ref{sh:prop:branches}.

The capacity theorem is proved under the following assumption, which replaces the linear bounds~\eqref{sh:eq:linear-force} by general gradient bounds. Corollary~\ref{sh:cor:linear} shows that~Assumption~\ref{sh:ass:force} implies it. The profile conditions of~Assumption~\ref{sh:ass:force} hold for $g(q_1)=|q_1|^r$ with $1\leq r<2$ and for $g(q_1)=q_1^2\log(1/|q_1|)^\alpha$ near zero with $\alpha>2$, and by~Corollary~\ref{sh:cor:linear} they imply the cusp condition~\eqref{sh:eq:sharp}. The gradient bounds~\eqref{sh:eq:linear-force} hold if $\nabla R$ is Lipschitz on $(-a_1,a_1)\times Y_0$ and $G(q')\geq c|q'|^2$, since then $\partial_{q_1}R(0,0)=0$ by $|R(q_1,0)|\leq\omega(g(q_1))=o(|q_1|)$.

\begin{assumption}\label{sh:ass:force-general}
  For each sign, there are $0<a_1<a_0$, $b>0$, $C_R\geq0$, nonnegative locally bounded measurable functions $F,J$ on $[0,a_1)$, and a nondecreasing locally Lipschitz function $k:[0,a_1)\to[0,\infty)$ with $k(0)=0$ and $k(t)>0$ for $t>0$, with the following properties. Write $f=f_\sigma$ and $D=D_\sigma$.
  Almost everywhere on $0<t<a_1$, $q'\in Y_0$,
  \begin{equation}\label{sh:eq:force}
    |\partial_{q_1}\widetilde R(\sigma t,q')|\leq F(t)+C_R G(q')^b,
    \qquad |\nabla_{q'}\widetilde R(\sigma t,q')|\leq J(t)\,.
  \end{equation}
  As $\delta\downarrow0$, require
  \begin{equation}\label{sh:eq:exit-condition}
    k(\delta)+\int_0^\delta F(t)\dd t+C_R\delta k(\delta)^b=o(D(\delta)),
  \end{equation}
  and
  \begin{align}
    \lim_{\delta\downarrow0}\limsup_{\eps\downarrow0}\frac{f(\delta)}{D(\delta)}
    \int_0^\delta\frac{F(t)+C_R(\eps^b+k(t)^b)}{\eps+f(t)}\dd t         & =0,\label{sh:eq:long-integral}  \\
    \lim_{\delta\downarrow0}\limsup_{\eps\downarrow0}
    \int_0^\delta\frac{\eps+J(t)^2}{\sqrt{\eps+f(t)}\,(\eps+k(t))}\dd t & =0.\label{sh:eq:trans-integral}
  \end{align}
\end{assumption}

The functions and constants in~Assumption~\ref{sh:ass:force-general} may differ between the two signs. Lemma~\ref{sh:lem:force-split} splits~\eqref{sh:eq:long-integral} and \eqref{sh:eq:trans-integral} into conditions without $\eps$, together with two conditions on $\eps$ that hold automatically when $b\geq1/2$ and $k(t)\geq ct^2$ near zero. Theorem~\ref{thm:ek-cusp} remains valid, with the same proof, when~Assumptions~\ref{sh:ass:sharp} and~\ref{sh:ass:force-general} replace~Assumption~\ref{sh:ass:force}.

\begin{theorem}[Capacity at cusp saddles]\label{sh:thm:capacity}
  Assume~Assumptions~\ref{sh:ass:geometry}, \ref{sh:ass:separation}, \ref{sh:ass:sharp}, and \ref{sh:ass:force-general}. Then
  \begin{equation}\label{sh:eq:result}
    c_\eps\eqsim\mathcal G^{\mathrm C}_\eps(A,B)\eqsim
    \eps(2\pi\eps)^{(d-1)/2}e^{-H_*/\eps}\int_Ye^{-G/\eps}\dd q'.
  \end{equation}
  For every fixed $P>0$ and $0\leq T<\infty$, also
  \begin{equation}\label{sh:eq:branches}
    \sup_{Q\leq T\eps}h_\eps(0,q',\sqrt\eps P,p')\to0,\qquad
    \sup_{Q\leq T\eps}[1-h_\eps(0,q',-\sqrt\eps P,p')]\to0.
  \end{equation}
  The transverse sublevels here are taken in $Y\times\R^{d-1}$.
\end{theorem}

\begin{corollary}\label{sh:cor:split}
  Assume~Assumptions~\ref{sh:ass:geometry}, \ref{sh:ass:separation}, and \ref{sh:ass:sharp}. If $\widetilde R=0$ on $(-a_0,a_0)\times Y_0$, then~\eqref{sh:eq:result} and \eqref{sh:eq:branches} hold. In particular they hold whenever $U=H_*-g(q_1)+G(q')$ on $(-a_0,a_0)\times Y_0$, with any convex $g$ satisfying~\eqref{sh:eq:sharp}, provided $U$ satisfies the remaining requirements of~Assumptions~\ref{sh:ass:geometry} and \ref{sh:ass:separation}.
\end{corollary}

\begin{corollary}\label{sh:cor:linear}
  Assume~Assumptions~\ref{sh:ass:geometry}, \ref{sh:ass:separation}, and \ref{sh:ass:sharp}. Suppose there are $0<a_1<a_0$ and $C<\infty$ such that, for each $\sigma\in\{-1,1\}$, almost everywhere on $0<t<a_1$, $q'\in Y_0$,
  \begin{equation*}
    |\partial_{q_1}\widetilde R(\sigma t,q')|\leq C(t+\sqrt{G(q')}),\qquad
    |\nabla_{q'}\widetilde R(\sigma t,q')|\leq Ct.
  \end{equation*}
  For $f=f_\sigma$ and $D=D_\sigma$, require
  \begin{equation}\label{sh:eq:linear-profile}
    \int_0^{a_1}\frac{\dd t}{\sqrt{f(t)}}<\infty,\qquad
    \frac{f(\delta)}{D(\delta)}\int_0^\delta\frac{t}{f(t)}\dd t\longrightarrow0.
  \end{equation}
  Then~Assumption~\ref{sh:ass:force-general} holds, and~\eqref{sh:eq:result} and \eqref{sh:eq:branches} hold. Assumptions~\ref{sh:ass:geometry} and \ref{sh:ass:force} imply~Assumption~\ref{sh:ass:sharp} and the hypotheses of this corollary.
\end{corollary}

Sections~\ref{sh:sec:gibbs}, \ref{sh:sec:comparison}, and \ref{sh:subsec:profiles} collect the transverse Gibbs integral, a comparison principle and two profile lemmas; Section~\ref{sh:subsec:branches} proves the limits~\eqref{sh:eq:branches} with energy barriers; Section~\ref{sh:sec:sharp-capacity} evaluates the configuration current. Its pointwise half-Gaussian bound gives a lower bound for every configuration cut, while the cut $\Sigma_*$ of~Assumption~\ref{sh:ass:separation} gives the matching upper bound. Throughout this section the cusp setup of~Assumptions~\ref{sh:ass:geometry}, \ref{sh:ass:separation}, and \ref{sh:ass:sharp} is in force.

\subsection{Transverse Gibbs integral}\label{sh:sec:gibbs}

\begin{lemma}\label{sh:lem:gibbs}
  Let $N\geq0$, and let $G\geq0$ be finite convex on an open convex $Y_0\subset\R^N$, $G(0)=0$, and $Y=\{G<r_*\}\Subset Y_0$. Let $W$ be continuous near $\overline Y$ and satisfy $|W-G|\leq\omega(G)$ there, where $\omega(t)=o(t)$ and $\omega(t)\leq t/8$ for $0\leq t\leq r_*$. Then
  \begin{equation}\label{sh:eq:gibbs-equivalence}
    I_{W,\eps}:=\int_Ye^{-W/\eps}\dd q'\eqsim I_{G,\eps}:=\int_Ye^{-G/\eps}\dd q',
    \qquad I_{G,\eps}\geq c\eps^N\quad(0<\eps<\eps_0)\,.
  \end{equation}
  Put $Q(q',p')=W(q')+|p'|^2/2$ and $\widehat Z_{\perp,\eps}=(2\pi\eps)^{N/2}I_{W,\eps}$. There is $C<\infty$ such that for $0<\eps<\eps_0$ and $T\geq0$,
  \begin{equation}\label{sh:eq:physical-tail}
    \frac{1}{\widehat Z_{\perp,\eps}}\int_{Y\times\R^N}\mathbf1_{\{Q\geq T\eps\}}e^{-Q/\eps}\dd q'\dd p'
    \leq Ce^{-T/2}\,.
  \end{equation}
  Every closed sublevel $Q\leq t<7r_*/8$, taken in $\overline Y\times\R^N$, is compactly contained in $Y\times\R^N$.
\end{lemma}
\begin{proof}
  If $N=0$, then $Y$ is a point, $W=G=0$, and all the claims are trivial; let $N\geq1$. We have $7G/8\leq W\leq9G/8$. The boundary of $Y$ has $G=r_*$ by continuity and the compact inclusion. Thus the small sublevels of $Q$ stay away from that boundary and have bounded $p'$.

  The set $Y$ is open, bounded and convex and contains zero, and $G$ is finite and convex on a neighborhood of its closure. Lemma~\ref{cg:lem:fixed-comparison} therefore applies on $Y$ with $f=G$ and error $W-G$. It gives $I_{G,\eps}\geq c\eps^N$ and, by~\eqref{cg:eq:fixed-comparison}, $I_{W,\eps}\eqsim I_{G,\eps}$. This proves~\eqref{sh:eq:gibbs-equivalence}.

  On $\{Q\geq T\eps\}$, $e^{-Q/\eps}\leq e^{-T/2}e^{-Q/(2\eps)}$. Since $W\geq7G/8$, Lemma~\ref{cg:lem:convex-scaling} with $c=7/16$ gives
  \begin{equation*}
    \int_{Y\times\R^N}\mathbf1_{\{Q\geq T\eps\}}e^{-Q/\eps}\dd q'\dd p'
    \leq e^{-T/2}(4\pi\eps)^{N/2}\int_Ye^{-7G/(16\eps)}\dd q'
    \leq e^{-T/2}2^{N/2}(16/7)^N(2\pi\eps)^{N/2}I_{G,\eps}\,.
  \end{equation*}
  By~\eqref{sh:eq:gibbs-equivalence}, this proves~\eqref{sh:eq:physical-tail}.
\end{proof}

Under the cusp saddle assumptions, the approximation~\eqref{sh:eq:split} at $q_1=0$ gives precisely the hypotheses of~Lemma~\ref{sh:lem:gibbs} with $N=d-1$ and $W=G+R_0$. Thus $I_{W,\eps}\eqsim I_{G,\eps}$, while the equation and the comparison below use $Q$.

\subsection{Weak comparison with positive longitudinal momentum}\label{sh:sec:comparison}

The energy controls momentum derivatives but not position derivatives. The following comparison uses that the longitudinal momentum has one sign. A positive-level truncation keeps every test away from the moving lateral boundary of $\Omega$ before any integration by parts.

\begin{lemma}\label{sh:lem:comparison}
  Fix $\eps,\gamma>0$ and $\zeta<\delta$. Let $\Omega$ be open with compact closure in $\{\zeta\leq q_1\leq\delta,\ p_1>0\}$. Suppose $z$ is continuous on a neighborhood of $\overline\Omega$, has local $L^2$ momentum derivatives there, and
  \begin{equation*}
    \Lop_\eps z=f\geq0\quad\text{in }\Omega,\qquad f\in L^2_{\loc}(\Omega).
  \end{equation*}
  If $z\leq0$ on $\partial\Omega\cap\{q_1>\zeta\}$, which contains the exit part $\partial\Omega\cap\{q_1=\delta\}$, then $z\leq0$ in $\Omega$.
\end{lemma}
\begin{proof}
  For a smooth function $B$ with bounded first two derivatives on the bounded local range, apply Lemma~\ref{ca:lem:local-chain-rule} to the time-independent $z$ with source $-f$. Its hypotheses hold by continuity and the assumed momentum gradient. Thus
  \begin{equation}\label{sh:eq:renormalization}
    \Lop_\eps B(z)=B'(z)f+\gamma\eps B''(z)|\nabla_pz|^2.
  \end{equation}

  Fix $k>0$ and take smooth convex nondecreasing $B_k$, zero on $(-\infty,k]$ and positive on $(k,\infty)$. Put $u=B_k(z)$ and $Q_k=B_k'(z)f+\gamma\eps B_k''(z)|\nabla_pz|^2\geq0$. On every closed subslab strictly above $\zeta$, compactness, continuity and the boundary inequality give a collar of all lateral and exit faces where $z<k$. Both $u$ and $Q_k$ vanish there. Extend them by zero outside $\Omega$ for $q_1>\zeta$. On each compact $q_1$-subinterval they have common compact transverse support, and~\eqref{sh:eq:renormalization} remains valid after extension: the zero collar prevents boundary distributions. The extended $u$ is continuous and vanishes near and beyond $q_1=\delta$.

  Use a smooth transverse cutoff equal to one near that support, and a compactly supported smooth test $\psi(q_1)$. The test function $\rho_\eps\psi$ is admissible although $U$ is only locally Lipschitz, by~Lemma~\ref{ca:lem:weighted-tests}, which replaces $\rho_\eps$ by $e^{-(U_j+|p|^2/2)/\eps}$ with smooth convolutions $U_j$ of $U$. The extended $u$ is bounded and $Q_k$ is locally $L^1$, so all terms pass to the limit in the ordinary weak equation. Direct cancellation gives~$\Lop_\eps^\dagger(\rho_\eps\psi(q_1))=-p_1\rho_\eps\psi'(q_1)$,
  where $\Lop_\eps^\dagger$ is the formal adjoint of $\Lop_\eps$ in $L^2(\dd q\dd p)$. Consequently, in distributions in $q_1$,
  \begin{equation}\label{sh:eq:positive-flux}
    A_k'(q_1)=\int Q_k\rho_\eps\dd q'\dd p_1\dd p'\geq0,\qquad
    A_k(q_1)=\int p_1 u\rho_\eps\dd q'\dd p_1\dd p'.
  \end{equation}
  The common compact support and continuity give a continuous representative of $A_k$. Since $u\geq0$ and $p_1>0$ on its support, $A_k\geq0$. Equation~\eqref{sh:eq:positive-flux} says that $A_k$ is nondecreasing, while $u=0$ near $q_1=\delta$ gives $A_k=0$ there. Thus $A_k=0$ at every earlier section. If $z>k$ at a point of $\Omega$, continuity gives a neighborhood on which $u=B_k(z)>0$ and $p_1\rho_\eps>0$. The integral defining $A_k$ on that section would then be positive. Hence $z\leq k$ throughout $\Omega$. Send $k\downarrow0$. This proves the comparison.
\end{proof}

\subsection{Estimates for cusp profiles}\label{sh:subsec:profiles}

The following lemma collects the limits in which the cusp condition~\eqref{sh:eq:sharp} for convex profiles replaces comparison with powers $|q_1|^r$; they are used in the proof of~Proposition~\ref{sh:prop:branches} and in the corollaries.

\begin{lemma}\label{sh:lem:profile}
  Let $f=f_\sigma$ be one of the positive one-sided profiles, and $D=D_\sigma$. Then
  \begin{equation}\label{sh:eq:profile-limits}
    \frac{D(\delta)}{\delta^2}\to\infty,\qquad
    \frac{D(\delta)}{f(\delta)}\to0,\qquad
    \eps\int_0^\delta(\eps+f(t))^{-3/2}\dd t\to0
  \end{equation}
  as $\delta\downarrow0$ in the first two limits and $\eps\downarrow0$ at fixed sufficiently small $\delta$ in the third. Moreover, for each fixed small $\delta$,
  \begin{equation}\label{sh:eq:profile-thermal}
    \eps\int_0^\delta\frac{\dd t}{\sqrt{\eps+f(t)}\,(\eps+t^2)}\longrightarrow0,
    \qquad
    \sqrt\eps\int_0^\delta\frac{\dd t}{\eps+f(t)}\longrightarrow0
    \qquad(\eps\downarrow0).
  \end{equation}
\end{lemma}
\begin{proof}
  For every $L>0$, the cusp condition gives $f(t)\geq Lt^2$ on a sufficiently short interval. Hence $D(\delta)\geq\sqrt L\delta^2/2$. Monotonicity gives $D(\delta)\leq\delta\sqrt{f(\delta)}$, so $D(\delta)/f(\delta)\leq\delta/\sqrt{f(\delta)}\to0$.

  Split the last integral in~\eqref{sh:eq:profile-limits} at a fixed small $r_L$ where $f(t)\geq Lt^2$. The part from $r_L$ to $\delta$ is $O(\eps)$, and
  \begin{equation*}
    \eps\int_0^{r_L}(\eps+f(t))^{-3/2}\dd t
    \leq\eps\int_0^\infty(\eps+Lt^2)^{-3/2}\dd t=\frac1{\sqrt L}.
  \end{equation*}
  Send $\eps\downarrow0$, then $L\to\infty$.

  For the first limit in~\eqref{sh:eq:profile-thermal}, change variables $t=\sqrt\eps u$ to write the integral as
  \begin{equation*}
    \int_0^{\delta/\sqrt\eps}
    \frac{\dd u}{(1+u^2)\sqrt{1+f(\sqrt\eps u)/\eps}}.
  \end{equation*}
  At every $u>0$ the square-root denominator tends to infinity by the cusp condition. Domination by $(1+u^2)^{-1}$ proves the limit. For the second limit, split at $r_L$ as before: the part from $r_L$ to $\delta$ is $O(\sqrt\eps)$, and
  \begin{equation*}
    \sqrt\eps\int_0^{r_L}\frac{\dd t}{\eps+f(t)}
    \leq\sqrt\eps\int_0^\infty\frac{\dd t}{\eps+Lt^2}=\frac{\pi}{2\sqrt L}.
  \end{equation*}
  Send $\eps\downarrow0$, then $L\to\infty$.
\end{proof}

The next lemma separates the $\eps$-dependent parts of~\eqref{sh:eq:long-integral} and \eqref{sh:eq:trans-integral}; it is used to verify~Assumption~\ref{sh:ass:force-general} in examples.

\begin{lemma}\label{sh:lem:force-split}
  Let $f=f_\sigma$, $D=D_\sigma$, and let $a_1,b,C_R,F,J,k$ be as in the first sentence of~Assumption~\ref{sh:ass:force-general}. Fix $0<\delta_1<a_1$. Then~\eqref{sh:eq:long-integral} holds if and only if
  \begin{equation}\label{sh:eq:long-split}
    \frac{f(\delta)}{D(\delta)}\int_0^\delta\frac{F(t)+C_Rk(t)^b}{f(t)}\dd t\longrightarrow0
    \quad(\delta\downarrow0),
    \qquad
    C_R\eps^b\int_0^{\delta_1}\frac{\dd t}{\eps+f(t)}\longrightarrow0\quad(\eps\downarrow0),
  \end{equation}
  where the first integrals are finite for small $\delta$; and~\eqref{sh:eq:trans-integral} holds if and only if
  \begin{equation}\label{sh:eq:trans-split}
    \int_0^{\delta_1}\frac{J(t)^2}{\sqrt{f(t)}\,k(t)}\dd t<\infty,
    \qquad
    \eps\int_0^{\delta_1}\frac{\dd t}{\sqrt{\eps+f(t)}\,(\eps+k(t))}\longrightarrow0\quad(\eps\downarrow0).
  \end{equation}
  The second condition in~\eqref{sh:eq:long-split} holds whenever $b\geq1/2$, and the second condition in~\eqref{sh:eq:trans-split} holds whenever $k(t)\geq ct^2$ near zero for some $c>0$.
\end{lemma}
\begin{proof}
  Fix $0<\delta<a_1$. As $\eps\downarrow0$, the integrands $(F+C_Rk^b)/(\eps+f)$ and $J^2/(\sqrt{\eps+f}(\eps+k))$ increase to $(F+C_Rk^b)/f$ and $J^2/(\sqrt f\,k)$, so by monotone convergence their integrals over $(0,\delta)$ converge to the integrals $I_L(\delta),I_T(\delta)\in[0,\infty]$ of the limits. The remaining parts are $P_\eps(\delta)=C_R\eps^b\int_0^\delta(\eps+f)^{-1}$ and $N_\eps(\delta)=\eps\int_0^\delta(\sqrt{\eps+f}(\eps+k))^{-1}$. For $0<\delta'<\delta$, their integrals over $(\delta',\delta)$ are at most $C_R\eps^b\delta/f(\delta')$ and $\eps\delta/(\sqrt{f(\delta')}k(\delta'))$, which tend to zero, since $f,k>0$ on $(0,a_1)$. Hence $\ell_L=\limsup_\eps P_\eps(\delta)$ and $\ell_T=\limsup_\eps N_\eps(\delta)$ do not depend on $\delta$, and
  \begin{align*}
    \limsup_{\eps\downarrow0}\frac{f(\delta)}{D(\delta)}\int_0^\delta\frac{F+C_R(\eps^b+k^b)}{\eps+f}\dd t & =\frac{f(\delta)}{D(\delta)}\bigl(I_L(\delta)+\ell_L\bigr), \\
    \limsup_{\eps\downarrow0}\int_0^\delta\frac{\eps+J^2}{\sqrt{\eps+f}\,(\eps+k)}\dd t                    & =I_T(\delta)+\ell_T.
  \end{align*}
  Since $f(\delta)/D(\delta)\to\infty$ by~\eqref{sh:eq:profile-limits}, the first expression tends to zero if and only if $\ell_L=0$ and $f(\delta)I_L(\delta)/D(\delta)\to0$; this is~\eqref{sh:eq:long-split}. The second tends to zero if and only if $\ell_T=0$ and $I_T(\delta)\to0$. As $J$ is locally bounded and $\sqrt f\,k$ is bounded below on $[\delta,\delta_1]$, $I_T(\delta)\to0$ is equivalent to $I_T(\delta_1)<\infty$, by dominated convergence; this is~\eqref{sh:eq:trans-split}.

  If $b\geq1/2$, then $\eps^b\leq\sqrt\eps$ for $\eps\leq1$, and the second limit in~\eqref{sh:eq:profile-thermal} gives the second condition in~\eqref{sh:eq:long-split}. If $k(t)\geq ct^2$ on $[0,t_0]$, then $\eps+k\geq\min\{1,c\}(\eps+t^2)$ there, so the first limit in~\eqref{sh:eq:profile-thermal} controls the integral over $(0,t_0)$, and the integral over $(t_0,\delta_1)$ is $O(\eps)$.
\end{proof}

For $p_1>0$, the longitudinal energy $E=p_1^2/2-f(q_1)$, with $f=f_1$, satisfies $p_1^{-1}\Lop_\eps E=\gamma(\eps/p_1-p_1)-\partial_{q_1}\widetilde R$; see~\eqref{sh:eq:barrier-op}. The curve below solves the corresponding equation in the variable $q_1$ without $\widetilde R$. It is the centerline of the tube~\eqref{sh:eq:tube} used for the barriers.

\begin{lemma}\label{sh:lem:curve}
  Fix $P>0$. On a sufficiently short interval $[0,\delta_0]$, the curve
  \begin{equation}\label{sh:eq:curve}
    \bar E'=\gamma(\eps/\bar p_1-\bar p_1),\qquad \bar E(0)=\eps P^2/2,
    \qquad \bar p_1^2=2(\bar E+f)
  \end{equation}
  exists and satisfies $c(\eps+f)\leq \bar p_1^2\leq C(\eps+f)$, with constants independent of small $\eps$ and $\delta\leq\delta_0$. For each fixed $\delta>0$ and sufficiently small $\eps$, it satisfies $\bar E(\delta)\leq-c_1\gamma D(\delta)$, with $c_1>0$ independent of $\delta$.
\end{lemma}
\begin{proof}
  First solve $E_0'=-\gamma \underline p_1$, $E_0(0)=\eps P^2/2$, $\underline p_1^2=2(E_0+f)$. Until a possible first turn,
  \begin{equation*}
    E_0(q_1)=\eps P^2/2-\gamma\int_0^{q_1}\underline p_1(t)\dd t,
    \qquad \underline p_1(q_1)\leq C_P\sqrt{\eps+f(q_1)}.
  \end{equation*}
  The loss is at most $C_P\gamma q_1\sqrt{\eps+f(q_1)}$. Its ratio to $\eps+f(q_1)$ is bounded by $C_P\gamma q_1/\sqrt{f(q_1)}$, uniformly small on $(0,\delta_0]$ by the cusp condition. Since $\eps P^2/2+f$ is bounded below by a positive multiple of $\eps+f$, a small fixed $\delta_0$ gives $\underline p_1^2\geq c(\eps+f)$ and prevents a turn. Continuation follows since the coefficient is continuous in $q_1$ and locally Lipschitz in energy at positive speed.

  At a point where $\bar E=E_0$, the two speeds agree, and the equation for $\bar E$ has the additional positive term $\gamma\eps/\bar p_1$. Scalar comparison therefore gives $\bar E\geq E_0$ and $\bar p_1\geq\underline p_1$. Subtracting the equations then gives $(\bar E-E_0)'=\gamma\eps/\bar p_1-\gamma(\bar p_1-\underline p_1)\leq\gamma\eps/\bar p_1$. Integrating from zero and using $\bar p_1\geq\underline p_1\geq c\sqrt{\eps+f}$ yields
  \begin{equation*}
    0\leq \bar E(q_1)-E_0(q_1)\leq\gamma\eps\int_0^{q_1}\bar p_1(t)^{-1}\dd t
    \leq C\gamma q_1\sqrt\eps.
  \end{equation*}
  The ratio of $q_1\sqrt\eps$ to $\eps+f(q_1)$ is at most $q_1/(2\sqrt{f(q_1)})$. This proves uniform upper speed bounds and continuation for $\bar E$. At a fixed exit, the bound is~$\bar E(\delta)\leq\eps P^2/2-c\gamma D(\delta)+C\gamma\delta\sqrt\eps$.
  The positive terms vanish with $\eps$, while $D(\delta)>0$ is fixed. This proves the exit bound.
\end{proof}

\subsection{The equilibrium potential on the saddle plane}\label{sh:subsec:branches}

\begin{proposition}\label{sh:prop:branches}
  Under~Assumptions~\ref{sh:ass:geometry}, \ref{sh:ass:separation}, \ref{sh:ass:sharp}, and \ref{sh:ass:force-general}, the two limits
  in~\eqref{sh:eq:branches} hold.
\end{proposition}
\begin{proof}
  We prove the first limit in~\eqref{sh:eq:branches}; the data for the opposite sign are used after reflection. Constants may depend on the fixed $P,\gamma,d,b,C_R$, the local profiles and the gradient bounds of~Assumption~\ref{sh:ass:force-general}, but are independent of small $\eps,\delta$ and of $K\geq1$ except for displayed factors. Constants in the bound for the exit supremum obtained below from~Theorem~\ref{thm:flatness} may depend on the fixed $K,\delta$. Write $f(q_1)=g(q_1)$, and fix $P>0$, $T\geq0$, $K>\max\{1,T\}$. Let $\bar E$ be the curve of~Lemma~\ref{sh:lem:curve}. The parameters are chosen in the order $P,T$; then $K>\max\{1,T\}$; then $\delta$ small depending on $K$; then $\eps$ small depending on $K,\delta$. The proof has four parts: two barriers $B_\parallel,B_\perp$ on a tube, a bound $M_\eps$ for $h_\eps$ on the exit face from~Theorem~\ref{thm:flatness}, and the comparison $h_\eps\le M_\eps+B_\parallel+B_\perp$ from~Lemma~\ref{sh:lem:comparison}. The limits are then taken in the order $\eps\downarrow0$, $\delta\downarrow0$, $K\to\infty$.

  Set
  \begin{equation}\label{sh:eq:width}
    \Omega_\eps(q_1)=\eps+f(q_1),\qquad s_\eps(q_1)=\eps+k(q_1),\qquad
    \vartheta_\delta=\vartheta_*\gamma\frac{D(\delta)}{f(\delta)},
    \qquad E=p_1^2/2-f(q_1).
  \end{equation}
  The constant $\vartheta_*>0$ is fixed and sufficiently small. By~Lemma~\ref{sh:lem:profile}, $\vartheta_\delta\to0$. For all small $\delta$ and then small $\eps$, the tube
  \begin{equation}\label{sh:eq:tube}
    0<q_1<\delta,\qquad p_1>0,\qquad |E-\bar E(q_1)|<\vartheta_\delta\Omega_\eps(q_1),
    \qquad q'\in Y,\qquad Q<Ks_\eps(q_1)
  \end{equation}
  has $p_1^2\approx\Omega_\eps$. Its lateral boundary consists of the energy faces $|E-\bar E|=\vartheta_\delta\Omega_\eps$ and the transverse face $Q=Ks_\eps$; its exit face is $\{q_1=\delta\}$. On the exit face, the longitudinal energy satisfies $E\leq-c_2\gamma D(\delta)$: choose $\eps\leq f(\delta)$ and use~Lemma~\ref{sh:lem:curve} and a sufficiently small $\vartheta_*$. The small sublevels of $Q$ stay in a fixed compact subset of $Y\times\R^{d-1}$, since $W\geq7G/8$ on $Y$ and $k(\delta)\to0$ (Lemma~\ref{sh:lem:gibbs}).

  Figure~\ref{fig:cusp-tube} illustrates the energy faces and the separate transverse restriction in~\eqref{sh:eq:tube}.
  \begin{figure}[tbp]
\centering
\input{figures/cusp-tube-data.tex}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Stealth,line width=.6pt]
  \begin{scope}[x=8cm,y=2.8cm]
    \draw[->] (-.025,0) -- (1.1,0) node[right] {$q_1$};
    \draw[->] (0,-1.32) -- (0,.31) node[above] {$E$};
    \draw[black!45,densely dashed] (1,0) -- (1,-1.2);
    \node[above] at (1,0) {$\delta$};
    \node[below left] at (0,0) {$0$};
    \draw[line width=.8pt] plot coordinates {\cuspUpper};
    \draw[line width=.8pt] plot coordinates {\cuspLower};
    \draw[densely dashed] plot coordinates {\cuspCenter};
    \node[above right] at (.04,.1) {$\bar E(0)=\eps P^2/2$};
    \node[above] at (.69,-.28) {$\bar E+\vartheta_\delta\Omega_\eps$};
    \draw[black!60] (.67,-.31) -- (.667,-.503);
    \node[below] at (.29,-.64) {$\bar E-\vartheta_\delta\Omega_\eps$};
    \draw[black!60] (.42,-.64) -- (.5,-.313);
    \draw[line width=1pt] (1,-1.1402) -- (1,-1.0596);
    \node[below] at (.86,-1.27) {exit face};
    \draw[black!60] (.94,-1.26) -- (1,-1.1);
    \node[above] at (.5,.39) {(a) Longitudinal energy tube};
  \end{scope}
  \begin{scope}[shift={(11.5,-3.1)}]
    \draw[->] (0,-.2) -- (0,3.65) node[above] {$Q$};
    \draw[line width=2pt,black!35] (0,0) -- (0,2.25);
    \fill (0,0) circle[radius=1.5pt];
    \draw[fill=white] (0,2.25) circle[radius=2pt];
    \node[left] at (-.05,0) {$0$};
    \node[right] at (.12,2.25) {$Ks_\eps(q_1)$};
    \node[right] at (.12,1.1) {$Q<Ks_\eps(q_1)$};
    \node[below,align=center] at (.35,-.35) {at fixed $q_1$\\and $q'\in Y$};
  \end{scope}
  \node[above] at (11.6,1.092) {(b) Transverse energy};
\end{tikzpicture}
\caption{The positive-momentum tube in~\eqref{sh:eq:tube}. (a) Numerical illustration of~\eqref{sh:eq:curve} for $f(q_1)=q_1^{3/2}$, $\gamma=1$, $\eps=3\cdot10^{-4}$, $P=3$, $\delta=0.12$ and $\vartheta_*=0.04$. The dashed curve is $\bar E$; the solid curves are the energy faces $\bar E\pm\vartheta_\delta\Omega_\eps$. The horizontal and vertical plotting units are $\delta$ and $\gamma D(\delta)$, respectively. Both energy faces are negative at the exit. (b) The separate transverse restriction at a fixed longitudinal position, drawn schematically. The full tube also requires $p_1>0$ and $q'\in Y$.}
\label{fig:cusp-tube}
\end{figure}

  For a function of $(q_1,E,q',p')$ the operator $p_1^{-1}\Lop_\eps$, computed in the original coordinates $(q,p)$, is
  \begin{equation}\label{sh:eq:barrier-op}
    \frac1{p_1}\Lop_\eps=\partial_{q_1}+(\mathfrak b_\eps-\partial_{q_1}\widetilde R)\partial_E
    +\gamma\eps p_1\partial_{EE}+\frac1{p_1}L_\perp,
    \qquad \mathfrak b_\eps=\gamma(\eps/p_1-p_1),
  \end{equation}
  where $L_\perp=p'\cdot\nabla_{q'}-(\nabla W+\nabla_{q'}\widetilde R+\gamma p')\cdot\nabla_{p'}+\gamma\eps\Delta_{p'}$. Since $f$ is locally Lipschitz, $f'$ cancels a.e. in~\eqref{sh:eq:barrier-op}.

  Put $\Theta=E-\bar E(q_1)$. The derivative $\partial_E\mathfrak b_\eps=-\gamma(\eps/p_1^3+1/p_1)$ is negative, and $f'\geq0$ a.e. For $Z=\Theta^2/(\vartheta_\delta^2\Omega_\eps^2)$, direct differentiation gives
  \begin{align*}
    \frac1{p_1}\Lop_\eps Z
     & =\frac{2\Theta[\mathfrak b_\eps(E)-\mathfrak b_\eps(\bar E)-\partial_{q_1}\widetilde R]}
    {\vartheta_\delta^2\Omega_\eps^2}
    -\frac{2f'\Theta^2}{\vartheta_\delta^2\Omega_\eps^3}
    +\frac{2\gamma\eps p_1}{\vartheta_\delta^2\Omega_\eps^2}.
  \end{align*}
  The first difference has nonpositive product with $\Theta$, the second term
  is nonpositive, and $|\Theta|\leq\vartheta_\delta\Omega_\eps$.
  Using $p_1\approx\sqrt{\Omega_\eps}$ and the force bound yields
  \begin{equation}\label{sh:eq:long-bound}
    \frac1{p_1}\Lop_\eps\frac{\Theta^2}{\vartheta_\delta^2\Omega_\eps^2}
    \leq\frac{C\eps}{\vartheta_\delta^2\Omega_\eps^{3/2}}
    +\frac{C[F(q_1)+C_RK^b(\eps^b+k(q_1)^b)]}{\vartheta_\delta\Omega_\eps}.
  \end{equation}
  Here $G^b\leq C Q^b\leq C K^b(\eps^b+k^b)$. Set
  \begin{equation*}
    B_\parallel=\frac{\Theta^2}{\vartheta_\delta^2\Omega_\eps^2}+\int_{q_1}^\delta\Bigl[\frac{C\eps}{\vartheta_\delta^2\Omega_\eps(t)^{3/2}}+\frac{C[F(t)+C_RK^b(\eps^b+k(t)^b)]}{\vartheta_\delta\Omega_\eps(t)}\Bigr]\dd t.
  \end{equation*}
  The integral depends only on $q_1$, so applying $p_1^{-1}\Lop_\eps$ to it gives the negative of its integrand. This cancels the upper bound in~\eqref{sh:eq:long-bound}, giving $\Lop_\eps B_\parallel\leq0$. Both terms in $B_\parallel$ are nonnegative, and its squared term equals one on the energy faces. At $q_1=0$, $p_1=\sqrt\eps P$, one has $E=\bar E(0)$, so the squared term is zero and
  \begin{equation}\label{sh:eq:long-start}
    B_\parallel(0)\leq\frac{C}{\vartheta_\delta^2}
    \eps\int_0^\delta\Omega_\eps^{-3/2}\dd q_1
    +\frac{CK^b}{\vartheta_\delta}
    \int_0^\delta\frac{F+C_R(\eps^b+k^b)}{\eps+f}\dd q_1,
  \end{equation}
  since $K\geq1$. At fixed $K,\delta$, the first term vanishes by~Lemma~\ref{sh:lem:profile}. Since $\vartheta_\delta^{-1}=f(\delta)/(\vartheta_*\gamma D(\delta))$, condition~\eqref{sh:eq:long-integral} then gives
  \begin{equation}\label{sh:eq:long-limit}
    \lim_{\delta\downarrow0}\limsup_{\eps\downarrow0}B_\parallel(0)=0
    \quad\text{for each fixed }K.
  \end{equation}
  For the transverse barrier the cancellation is
  \begin{equation*}
    \Lop_\eps Q=-p'\cdot\nabla_{q'}\widetilde R-\gamma|p'|^2+\gamma\eps(d-1)
    \leq C_\gamma(J(q_1)^2+\eps).
  \end{equation*}
  The weak derivative of the plane remainder cancels inside $W$. Set
  \begin{equation}\label{sh:eq:trans-barrier}
    B_\perp=\frac{Q}{Ks_\eps(q_1)}+
    \frac{C}{K}\int_{q_1}^\delta
    \frac{\eps+J(t)^2}{\sqrt{\eps+f(t)}(\eps+k(t))}\dd t.
  \end{equation}
  Since $k$ is nondecreasing and $Q\geq0$, the term $p_1Q(1/s_\eps)'/K$ is nonpositive. The remaining contribution from $Q/(Ks_\eps)$ is at most $C_\gamma(J^2+\eps)/(Ks_\eps)$. Applying $\Lop_\eps$ to the integral in~\eqref{sh:eq:trans-barrier} gives $-Cp_1(\eps+J^2)/(K\sqrt{\eps+f}\,s_\eps)$. Since $p_1/\sqrt{\eps+f}$ is bounded below in the tube, a fixed sufficiently large $C$ makes the sum nonpositive. Thus $\Lop_\eps B_\perp\leq0$. Both terms are nonnegative, and $Q/(Ks_\eps)=1$ on the transverse face. For $Q\leq T\eps$ at $q_1=0$,
  \begin{equation}\label{sh:eq:trans-start}
    B_\perp(0)\leq\frac{T}{K}+\frac{C}{K}
    \int_0^\delta\frac{\eps+J(t)^2}{\sqrt{\eps+f(t)}\,(\eps+k(t))}\dd t.
  \end{equation}
  By~\eqref{sh:eq:trans-integral}, the $\limsup$ of the integral as $\eps\downarrow0$ tends to zero with $\delta$.

  We next verify the boundary inequality on the exit face. Integrating~\eqref{sh:eq:force} along almost every $q_1$-line and then using continuity gives
  \begin{equation*}
    |\widetilde R(\delta,q')|\leq\int_0^\delta F(t)\dd t+C_R\delta G(q')^b.
  \end{equation*}
  On the exit face $\{q_1=\delta\}$ of the tube~\eqref{sh:eq:tube},
  \begin{multline}\label{sh:eq:exit}
    \Hh=H_*+E+Q+\widetilde R
    \\\leq H_*-c_2\gamma D(\delta)+K(\eps+k(\delta))
    +\int_0^\delta F(t)\dd t+CC_RK^b\delta(\eps^b+k(\delta)^b).
  \end{multline}
  For each fixed $K$,~\eqref{sh:eq:exit-condition} allows a small $\delta$, followed by a small $\eps$, such that the right side is at most $H_*-c_3\gamma D(\delta)$. At these fixed choices the exit faces lie in one fixed compact set $K_{\rm eq}\subset((0,a_0)\times Y_0\times\R^d)\cap\{\Hh\le H_*-c_3\gamma D(\delta)\}$. Their momenta have a fixed positive lower bound.

  By~Remark~\ref{sh:rem:saddle-height}, the communication height is exactly $H_*$, and below $H_*$ every component of an open sublevel of $\Hh$ in $(\R^d\setminus\overline{O_*})\times\R^d$ contains only the minimum $x_b$, and every one in $O_*\times\R^d$ only $x_a$; by the same remark, $K_{\rm eq}$ lies in $(\R^d\setminus\overline{O_*})\times\R^d$. Choose a fixed level $\lambda_\delta$ strictly between $\max\{\lambda,H_*-c_3\gamma D(\delta)\}$ and $H_*$, with $\lambda$ from~\eqref{eq:terminals}, and apply the statement for $h_\eps$ in~Theorem~\ref{thm:flatness} with $\lambda=\lambda_\delta$ and the lifting of~Lemma~\ref{lem:separator} at that level. Both $K_{\rm eq}$ and $B$ lie in the component of $\{\Hh<\lambda_\delta\}$ containing $x_b$. Take bounded open sets $V_b\Subset\widetilde V_b$, with $V_b\supset K_{\rm eq}$, $\widetilde V_b\supset B$, and $\overline{\widetilde V_b}$ inside that component; then that lifting vanishes on $\widetilde V_b$ and $\sup_{\widetilde V_b}\Hh<\lambda_\delta$. Choose $V_a\Subset\widetilde V_a$ with $\widetilde V_a\supset A$ in the component containing $x_a$ in the same way. These verify the hypotheses of the statement for $h_\eps$ in~Theorem~\ref{thm:flatness}. Hence the exit supremum $M_\eps$ of $h_\eps$ tends to zero.

  Apply the weak comparison result~Lemma~\ref{sh:lem:comparison} to $h_\eps-M_\eps-B_\parallel-B_\perp$ on each truncated tube $\zeta<q_1<\delta$. We verify its hypotheses. The closure of the tube does not meet $A\cup B$. Indeed, on the configuration projection of the closure $0\leq q_1\leq\delta$ and $q'\in\overline Y$, so~\eqref{sh:eq:split} and $\omega(t)\leq t/8$ give $U\geq H_*-9f(\delta)/8$ once $f(\delta)\leq r_*$, whereas $\Hh\leq\lambda$ on $A\cup B$ and $\lambda<H_*$ by~Remark~\ref{sh:rem:saddle-height}; we take $\delta$ so small that also $9f(\delta)/8<H_*-\lambda$. The barriers are continuous, locally Lipschitz in position, and have locally bounded momentum derivatives through order two. Their distributional images under $\Lop_\eps$ equal the a.e. expressions above, which are locally bounded because $F,J$ are locally bounded and $\eps>0$ is fixed. On an energy face $B_\parallel\geq1$, and on the transverse face $B_\perp\geq1$, so $0\leq h_\eps\leq1$ gives $h_\eps-M_\eps-B_\parallel-B_\perp\leq0$ on the lateral boundary. On the exit face, this follows from $h_\eps\leq M_\eps$ and the nonnegativity of both barriers. In the tube, $\Lop_\eps h_\eps=0$ and $\Lop_\eps B_\parallel,\Lop_\eps B_\perp\leq0$, so the difference has nonnegative image under $\Lop_\eps$. Lemma~\ref{sh:lem:comparison} therefore gives $h_\eps\leq M_\eps+B_\parallel+B_\perp$.
  Let $\zeta\downarrow0$ at fixed $\eps$. By continuity the bound extends to $q_1=0$. Take $\eps\downarrow0$ at fixed $K,\delta$, then $\delta\downarrow0$ at fixed $K$, using~\eqref{sh:eq:long-limit} and \eqref{sh:eq:trans-start}. We obtain a limsup at most $T/K$ on $Q\leq T\eps$. Finally let $K\to\infty$. This proves the first limit in~\eqref{sh:eq:branches}. For the second limit, $w(q,p)=1-h_\eps(-q_1,q',-p_1,p')$ is continuous with values in $[0,1]$ and satisfies the equation of the reflected potential $U(-q_1,q')$. The reflection leaves $W,Q$ unchanged and turns $f_{-1}$ into the profile for positive $q_1$, so we make all the choices above again with the data of~Assumption~\ref{sh:ass:force-general} for $\sigma=-1$: the curve, the tube, the constants $c_2,c_3$, the parameters $K,\delta$ and the level $\lambda_\delta$, now strictly between $\max\{\lambda,H_*-c_3\gamma D_{-1}(\delta)\}$ and $H_*$. In particular we take $\delta$ so small that $f_{-1}(\delta)\leq r_*$ and $9f_{-1}(\delta)/8<H_*-\lambda$, so that the reflection of the closure of the tube does not meet $A\cup B$. The reflection of the new exit set lies in $(-a_0,0)\times Y_0\times\R^d\subset O_*\times\R^d$ and below $H_*-c_3\gamma D_{-1}(\delta)$, hence in the component of $\{\Hh<\lambda_\delta\}$ containing $x_a$. We choose $V_a$ to contain it, with $\widetilde V_a\supset A$ and $V_b\Subset\widetilde V_b\supset B$ as before, and the exit bound for $w$ comes from the bound on $\sup_{V_a}(1-h_\eps)$ in~Theorem~\ref{thm:flatness}. As the choices for the two limits are made separately, the one-sided profiles $f_1$ and $f_{-1}$ may differ.

\end{proof}

\subsection{Configuration current and capacity}\label{sh:sec:sharp-capacity}

The current identity below follows from~\eqref{eq:confinement} and the equation for $h_\eps$. It reduces~\eqref{sh:eq:result} to the flux of $j_\eps$ through $\Sigma_*$.

\begin{lemma}\label{sh:lem:current}
  Define
  \begin{equation*}
    j_\eps(q)=-\int_{\R^d}p h_\eps(q,p)e^{-\Hh(q,p)/\eps}\dd p,
    \qquad k_\eps=\eps(2\pi\eps)^{(d-1)/2}.
  \end{equation*}
  Then $j_\eps$ is continuous, belongs to $L^1(\R^d)$, and
  \begin{equation}\label{sh:eq:current-bound}
    |j_\eps(q)|\leq k_\eps e^{-U(q)/\eps},\qquad
    \operatorname{div}_qj_\eps=(\pi_q)_\#\mu_{A,\eps}-(\pi_q)_\#\mu_{B,\eps}.
  \end{equation}
  where \((\pi_q)_{\#}\mu_{A,\varepsilon}\) and \((\pi_q)_{\#}\mu_{B,\varepsilon}\) denote the pushforwards of \(\mu_{A,\varepsilon}\) and \(\mu_{B,\varepsilon}\), respectively, under \(\pi_q\).
  For each fixed $\eps>0$ and every open $O\subset\R^d$ satisfying~\ref{sh:item:cut-regular} and~\ref{sh:item:cut-separates} of~Definition~\ref{sh:def:cuts}, with boundary $S=\partial O$, outward unit normal $\nu_O$ and finite weighted area $\int_Se^{-U/\eps}\dd\sigma$,
  \begin{equation}\label{sh:eq:configuration-flux}
    c_\eps=\int_Sj_\eps\cdot\nu_O\dd\sigma
    \leq k_\eps\int_Se^{-U/\eps}\dd\sigma.
  \end{equation}
\end{lemma}
\begin{proof}
  For $q$ in a fixed compact set, $0\leq h_\eps\leq1$ and continuity of $U$ bound the absolute value of the integrand defining $j_\eps$ by $C|p|e^{-|p|^2/(2\eps)}$. If $q_j\to q$, continuity of $h_\eps$ and $U$ gives convergence of the integrand at every $p$, so dominated convergence gives $j_\eps(q_j)\to j_\eps(q)$. For a unit vector $e$, maximizing the signed component of $-\int ph\rho_\eps\dd p$ over $0\leq h\leq1$ gives its half-Gaussian first moment:
  \begin{equation*}
    |j_\eps(q)\cdot e|\leq e^{-U(q)/\eps}
    \int_0^\infty t e^{-t^2/(2\eps)}\dd t
    \int_{\R^{d-1}}e^{-|z|^2/(2\eps)}\dd z
    =k_\eps e^{-U(q)/\eps}.
  \end{equation*}
  Choose $e$ along $j_\eps(q)$ for the vector bound. Confinement gives integrability in $q$.

  For the divergence identity use the energy cutoffs $\chi_R=\chi_0(\Hh/R)$ of~\eqref{ca:eq:kinetic-cutoff-approximation}. By~\eqref{ca:eq:kinetic-cauchy-cutoff} and \eqref{ca:eq:kinetic-cutoff-bounds}, $|\Lop_\eps^*\chi_R|$ is bounded at fixed $\eps$, uniformly for $R\geq1$, by a constant times $\mathbf1_{\{R\leq\Hh\leq2R\}}$, and its Gibbs $L^1$ norm tends to zero. By~\eqref{ca:eq:kinetic-cutoff-approximation}, $f\chi_{R,j}\to f\chi_R$ uniformly. Since the equilibrium measures are finite, their integrals converge as well.

  Use $f(q)\chi_R$ in the weak equation~\eqref{ca:eq:kinetic-equilibrium} for the equilibrium measures, for $f\in C_c^\infty(\R^d)$. There is no mixed diffusion term, and~$-\Lop_\eps^*(f\chi_R)=\chi_Rp\cdot\nabla f-f\Lop_\eps^*\chi_R$.
  Letting $R\to\infty$ gives $-\int j_\eps\cdot\nabla f=\int f\dd[(\pi_q)_\#\mu_{A,\eps}-(\pi_q)_\#\mu_{B,\eps}]$.

  Write $\alpha=(\pi_q)_\#\mu_{A,\eps}$ and $\beta=(\pi_q)_\#\mu_{B,\eps}$. Their supports are compact subsets of $\pi_qA$ and $\pi_qB$, hence, by~\ref{sh:item:cut-separates}, of the open sets $O$ and $\R^d\setminus\overline O$, and so they have positive distance from $S$. Mollify the continuous current in configuration space; it converges uniformly on compact sets, and its divergence is the corresponding convolution of $\alpha-\beta$. For a compactly supported smooth cutoff $\zeta$, the divergence theorem for this smooth current, followed by the mollification limit, gives
  \begin{equation*}
    \int_O\zeta\dd(\alpha-\beta)
    =\int_S\zeta j_\eps\cdot\nu_O\dd\sigma-\int_Oj_\eps\cdot\nabla\zeta\dd q.
  \end{equation*}
  Since $S$ has finite area on the compact support of $\zeta$, uniform convergence of the mollified currents gives convergence of the surface integral, and also of the volume integral containing $\nabla\zeta$. The supports of $\alpha$ and $\beta$ have positive distance from $S$, with $\alpha$ supported in $O$ and $\beta$ outside $\overline O$. For small convolution radii their convolutions stay on those respective sides. Thus the measure term converges to $\int_O\zeta\dd(\alpha-\beta)$. Now take radial $\zeta_R$, one on $B_R$, zero outside $B_{2R}$, with $|\nabla\zeta_R|\leq C/R$. The measure term is $c_\eps$ for large $R$, the volume error is at most $C\|j_\eps\|_1/R$, and the surface term converges absolutely by the finite weighted area and~\eqref{sh:eq:current-bound}. This proves~\eqref{sh:eq:configuration-flux}, including noncompact disconnected cuts.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sh:thm:capacity}]
  The limits~\eqref{sh:eq:branches} are~Proposition~\ref{sh:prop:branches}. It remains to prove~\eqref{sh:eq:result}. Use the Gibbs mean of $h_\eps$ over $Y\times\R^{d-1}$,
  \begin{equation*}
    \bar h_\eps(p_1)=\frac{1}{\widehat Z_{\perp,\eps}}
    \int_{Y\times\R^{d-1}}h_\eps(0,q',p_1,p')e^{-Q/\eps}\dd q'\dd p'.
  \end{equation*}
  For fixed $P>0$ and $T\geq0$, split the normalized integral defining $\bar h_\eps(\sqrt\eps P)$ into $Q\leq T\eps$ and its complement. The first part is at most $\sup_{Q\leq T\eps}h_\eps(0,q',\sqrt\eps P,p')$. Since $0\leq h_\eps\leq1$, the second is at most $Ce^{-T/2}$ by~Lemma~\ref{sh:lem:gibbs}. Proposition~\ref{sh:prop:branches} sends the first bound to zero as $\eps\downarrow0$. Applying the same split to $1-\bar h_\eps(-\sqrt\eps P)$ gives the same upper bound. Letting $T\to\infty$ after $\eps\downarrow0$ yields
  \begin{equation*}
    \bar h_\eps(\sqrt\eps P)\to0,\qquad \bar h_\eps(-\sqrt\eps P)\to1.
  \end{equation*}

  Since $(-a_0,0)\times Y_0\subset O_*$ and $(0,a_0)\times Y_0\subset\R^d\setminus\overline{O_*}$ (Remark~\ref{sh:rem:saddle-height}), the outward unit normal of $O_*$ on $\{0\}\times Y$ is $e_1$. The flux of $j_\eps$ through $\{0\}\times Y$ in the direction $e_1$ is exactly
  \begin{equation*}
    J_{Y,\eps}=\eps e^{-H_*/\eps}\widehat Z_{\perp,\eps}
    \int_0^\infty P e^{-P^2/2}
      [\bar h_\eps(-\sqrt\eps P)-\bar h_\eps(\sqrt\eps P)]\dd P.
  \end{equation*}
  The bracket has absolute value at most one, so dominated convergence and $\int_0^\infty Pe^{-P^2/2}\dd P=1$ show that $J_{Y,\eps}\eqsim\eps e^{-H_*/\eps}\widehat Z_{\perp,\eps}$.

  On the rest $\Sigma_*'=\Sigma_*\setminus(\{0\}\times Y)$ of the cut, $U\geq H_*+\eta_*$ by~Assumption~\ref{sh:ass:separation}. Hence, for $\eps<\eps_1$,
  \begin{equation*}
    I_{{\rm out},\eps}:=e^{H_*/\eps}\int_{\Sigma_*'}e^{-U/\eps}\dd\sigma
    \leq e^{H_*/\eps}e^{-(H_*+\eta_*)(1/\eps-1/\eps_1)}\int_{\Sigma_*}e^{-U/\eps_1}\dd\sigma
    =Ce^{-\eta_*/\eps}=o(I_{W,\eps}),
  \end{equation*}
  where the last step uses $I_{W,\eps}\eqsim I_{G,\eps}\geq c\eps^{d-1}$ from~Lemma~\ref{sh:lem:gibbs}. By~\eqref{sh:eq:current-bound}, the integral of $|j_\eps\cdot\nu_{O_*}|$ over $\Sigma_*'$, omitted from $J_{Y,\eps}$, is at most $\eps(2\pi\eps)^{(d-1)/2}e^{-H_*/\eps}I_{{\rm out},\eps}$. The flux of $j_\eps$ through $\Sigma_*$ equals $c_\eps$ by~Lemma~\ref{sh:lem:current} with $O=O_*$, which applies by~Remark~\ref{sh:rem:saddle-height}. Hence
  \begin{equation*}
    c_\eps\eqsim\eps e^{-H_*/\eps}\widehat Z_{\perp,\eps}
    \eqsim\eps(2\pi\eps)^{(d-1)/2}e^{-H_*/\eps}I_{G,\eps}.
  \end{equation*}
  The last step is precisely the comparison $I_{W,\eps}\eqsim I_{G,\eps}$ of~Lemma~\ref{sh:lem:gibbs}.

  Finally, for each fixed $\eps>0$ a cut of finite weighted area satisfies~\eqref{sh:eq:configuration-flux}. By~Remark~\ref{sh:rem:saddle-height}, $\Sigma_*$ belongs to $\mathcal S_q(A,B)$, and it has weighted area $e^{-H_*/\eps}[I_{W,\eps}+I_{{\rm out},\eps}]$. Thus
  \begin{equation*}
    c_\eps\leq\mathcal G^{\mathrm C}_\eps(A,B)
    \leq\eps(2\pi\eps)^{(d-1)/2}e^{-H_*/\eps}[I_{W,\eps}+I_{{\rm out},\eps}]
    \eqsim c_\eps.
  \end{equation*}
  This proves the configuration-cut formula~\eqref{sh:eq:result}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{sh:cor:split}]
  Set $F=C_R=J=0$, choose any $b>0$, and put $k(t)=t^2$ on both sides. Then~\eqref{sh:eq:exit-condition} reads $\delta^2=o(D(\delta))$, \eqref{sh:eq:long-integral} is trivial, and~\eqref{sh:eq:trans-integral} reduces to the first limit in~\eqref{sh:eq:profile-thermal}; both follow from~Lemma~\ref{sh:lem:profile}. Thus all hypotheses of~Theorem~\ref{sh:thm:capacity} hold.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{sh:cor:linear}]
  Set $F(t)=Ct$, $J(t)=Ct$, $C_R=C$, $b=1/2$, and $k(t)=t^2$. The exit errors in~\eqref{sh:eq:exit-condition} are $O(\delta^2)=o(D(\delta))$ by~Lemma~\ref{sh:lem:profile}. We verify~\eqref{sh:eq:long-split} and \eqref{sh:eq:trans-split} of~Lemma~\ref{sh:lem:force-split}. Since $F+C_Rk^b=2Ct$, the first expression in~\eqref{sh:eq:long-split} is $2Cf(\delta)D(\delta)^{-1}\int_0^\delta t/f(t)\dd t$, which tends to zero by the second condition in~\eqref{sh:eq:linear-profile}. Since $J^2/(\sqrt f\,k)=C^2/\sqrt f$, the first condition in~\eqref{sh:eq:linear-profile} gives the first condition in~\eqref{sh:eq:trans-split}. The two conditions in~$\eps$ hold because $b=1/2$ and $k(t)=t^2$. Thus~Assumption~\ref{sh:ass:force-general} holds, and~Theorem~\ref{sh:thm:capacity} gives the conclusion.

  Now assume~Assumptions~\ref{sh:ass:geometry} and \ref{sh:ass:force}. The gradient bounds above are~\eqref{sh:eq:linear-force} at $q_1=\sigma t$. Fix a sign, write $f=f_\sigma$, and put $\psi(t)=\sqrt{f(t)}/t$, which is nonincreasing on $(0,a_1)$. If $f(t_0)=0$ for some $0<t_0<a_1$, then $f=0$ on $[t_0,a_1)$, contradicting~\eqref{sh:eq:force-profile}; hence $\psi>0$. Its limit at zero lies in $(0,\infty]$, and a finite limit would give $f(t)^{-1/2}\geq c/t$ near zero, again contradicting~\eqref{sh:eq:force-profile}. Thus $\psi(t)\to\infty$, which is~\eqref{sh:eq:sharp}. Since $\psi$ is nonincreasing, $D(\delta)=\int_0^\delta t\psi(t)\dd t\geq\delta^2\psi(\delta)/2$, so $f(\delta)/D(\delta)\leq2\psi(\delta)$ and
  \begin{equation*}
    \frac{f(\delta)}{D(\delta)}\int_0^\delta\frac{t}{f(t)}\dd t
    \leq2\psi(\delta)\int_0^\delta\frac{\dd t}{t\psi(t)^2}
    \leq2\int_0^\delta\frac{\dd t}{t\psi(t)}
    =2\int_0^\delta\frac{\dd t}{\sqrt{f(t)}}\longrightarrow0.
  \end{equation*}
  With~\eqref{sh:eq:force-profile}, this gives~\eqref{sh:eq:linear-profile}.
\end{proof}
Examples of separable and coupled cusp profiles are given in~Section~\ref{sh:subsec:examples}.

\section{Diffusive saddles}\label{sec:drift}

For $d\geq1$, we choose coordinates whose longitudinal axis follows the current, with $a=\gamma|\nvec_p|^2>0$. This reduces the capacity calculation to the unstable and stable profiles. The difficulty is that the Dirichlet energy controls momentum derivatives, while the current also contains position derivatives. Adding two integration-by-parts identities cancels the position derivatives and gives the required estimate. Section~\ref{sec:assumptions} specifies the chart, profiles and connections to $A,B$. Section~\ref{sec:ek-examples} checks~Assumption~\ref{ass:ek-defect} in examples; Proposition~\ref{prop:ek-global-corner-example} also verifies the global geometry.

\subsection{Remarks on the assumptions}\label{sec:drift-remarks}

We use the matrices~\eqref{eq:ek-matrices}, the drift-adapted chart~\eqref{eq:ek-chart}, the bridge~\eqref{eq:ek-neck}, the cutoff $\phi_0$ and~Assumptions~\ref{ass:ek-profiles}, \ref{ass:ek-global}, and \ref{ass:ek-defect} of~Section~\ref{sec:assumptions}. The standing assumptions of the Introduction remain in force. Recall that $M_\gamma+M_\gamma^T=2S_\gamma$ and that $\rho_\eps M_\gamma\nabla f$ is the current of $f$.

The split restricts the choice of $\nvec$. At a nondegenerate quadratic saddle, a mixed second-order term in $s$ and $y$ is not bounded by $\omega(g)+\omega(G)$; there $\nvec$ is chosen so that $w$ is orthogonal to $\nvec^\perp$ with respect to the Hessian of $\Hh$ at $z$, as in~Section~\ref{subsec:ek-quadratic}. Since $c_\eps$ does not depend on the chart, all choices of $\nvec$ for which~Assumptions~\ref{ass:ek-profiles}, \ref{ass:ek-global}, and \ref{ass:ek-defect} hold give asymptotically equal right-hand sides in~\eqref{eq:ek-capacity-profile}.

On $\{g\le4r_*\}\times\{G\le r_*\}$, \eqref{eq:ek-split} and $\omega(t)\le t/8$ give
\begin{equation}\label{eq:ek-neck-bounds}
  H_*-\tfrac98g+\tfrac78G\le\Hh\circ\Phi\le H_*-\tfrac78g+\tfrac98G.
\end{equation}
The fractions $\tfrac{47}{64}$, $\tfrac{19}{8}$, $\tfrac92$, $9$ and $\tfrac{19}{64}$ in the potential bounds of~Section~\ref{cg:sec:geometry} come from this bound.

The conditions of~Assumption~\ref{ass:ek-global} connect the two bridge ends to $A$ and $B$ through the islands $O_\pm$ below the saddle height and exclude a competing passage outside the bridge up to the height $H_*+r_*/8$. On $\partial\N\cap W_*$ one has $\phi_0(s)\in\{0,1\}$, with value one exactly when $s<0$ (by~\eqref{eq:ek-neck-bounds}, lateral points with $g\le r_*/8$ have $\Hh\geq H_*+\tfrac{47}{64}r_*$), so $A_\N,B_\N$ of~\eqref{eq:ek-side-sets} do not depend on the choice of $\phi_0$. Lemma~\ref{cg:lem:component-access} constructs the access tube and separator of~Definition~\ref{cg:def:access-geometry} from these conditions.

Longitudinal integration by parts differentiates the remainder factor $e^{-R/\eps}$ of the Gibbs density, producing the integral $D_\eps$ of~\eqref{eq:ek-defect}. The condition $\delta_\eps/(\eps\log(1/\eps))\to\infty$ lets the exponential decay dominate the powers of $\eps^{-1}$ from the chains of cubes in~Lemma~\ref{cp:lem:kinetic-cs-access}. The bound $D_\eps=o(\eps Z_{G,\eps})$ controls the term produced by differentiation. Lemma~\ref{lem:ek-defect-powers} gives a sufficient condition in terms of powers of $s$ and $G$. It is applied to the quadratic saddle of~Section~\ref{subsec:ek-quadratic} and to the degenerate power saddles in~Corollary~\ref{cor:ek-power-saddle}. The scalar example after~Lemma~\ref{lem:ek-defect-powers} also explains why the value bound on $R$ alone does not control this derivative.

Note that, in contrast to the cusp case, no transverse derivative of $R$ is needed. The trial field depends on $s$ alone and points along $\nvec$, and its current points along $w=\partial_s\Phi$, so the remainder enters only through $\partial_sR$. At a cusp saddle, on the other hand, the barriers of~Section~\ref{sh:subsec:branches} are functions of the longitudinal and transverse energies, and the force $-\nabla_{q'}\widetilde R$ transfers energy between them; this is why~Assumption~\ref{sh:ass:force-general} bounds $\nabla_{q'}\widetilde R$.

\subsection{The capacity theorem}

\begin{definition}\label{def:ek-geometry}
  Let $\mathcal C(A,B)$ be the absolutely continuous paths $\sigma:[0,1]\to\R^{2d}$ with $\sigma(0)\in A$ and $\sigma(1)\in B$. Let $\mathcal S(A,B)$ be the $C^1$ embedded hypersurfaces in $\R^{2d}\setminus(A\cup B)$ which are closed in $\R^{2d}$, have no boundary, and meet every such path. Surfaces may be disconnected or noncompact. Define
  \begin{align}
    d_{\eps,P}(A,B) & =\inf_{\sigma\in\mathcal C(A,B)}
    \int_0^1e^{\Hh(\sigma(t))/\eps}|P^{-1}\dot\sigma(t)|\dd t,\label{eq:ek-distance} \\
    V_{\eps,P}(A,B) & =\inf_{\Sigma\in\mathcal S(A,B)}
    \int_\Sigma e^{-\Hh/\eps}\dd\sigma_{\mathfrak g_P}.
    \label{eq:ek-cut}
  \end{align}
  Here $\sigma_{\mathfrak g_P}$ is the surface measure of the metric $\mathfrak g_P$: in a local parametrization $\varphi$, its density is $\sqrt{\det((D\varphi)^T\mathfrak g_P D\varphi)}$.
\end{definition}

\begin{theorem}[Capacity at diffusive saddles]\label{thm:ek-geometric-capacity}
  Assume Assumptions~\ref{ass:ek-profiles}, \ref{ass:ek-global}, and \ref{ass:ek-defect}, and let $c_\eps$ be the capacity~\eqref{eq:ek-source-mass}. Let $Z_{G,\eps}$ be as in~Assumption~\ref{ass:ek-defect}, and put
  \begin{equation}\label{cg:eq:profile-integrals}
    I_{g,\eps}=\int_Ie^{-g/\eps}\dd s.
  \end{equation}
  Then
  \begin{align}
    d_{\eps,P}(A,B) & \eqsim e^{H_*/\eps}I_{g,\eps},                                  &
    V_{\eps,P}(A,B) & \eqsim e^{-H_*/\eps}Z_{G,\eps},\label{eq:ek-geometric-profiles}   \\
    c_\eps          & \eqsim\eps a e^{-H_*/\eps}\frac{Z_{G,\eps}}{I_{g,\eps}}
    \eqsim\mathcal G^{\mathrm D}_\eps(A,B).\label{eq:ek-capacity-profile}
  \end{align}
  Here $\mathcal G^{\mathrm D}_\eps(A,B)$ is the geometric capacity~\eqref{eq:geometric-capacity}.
\end{theorem}

The geometric asymptotics~\eqref{eq:ek-geometric-profiles} are proved in~Proposition~\ref{cg:prop:global-geometry}, and the capacity asymptotic in~Section~\ref{cp:sec:kinetic-global}. Put
\begin{equation}\label{cp:eq:kinetic-cs-model-integrals}
  K_\eps=\eps a e^{-H_*/\eps}\frac{Z_{G,\eps}}{I_{g,\eps}}\,,
\end{equation}
the model capacity. A longitudinal trial field has energy asymptotic to $K_\eps$. Pairing $\nabla h_\eps$ with the current of the field gives $K_\eps$, up to controlled errors. Integration by parts differentiates $e^{-R/\eps}$, and~Assumption~\ref{ass:ek-defect} controls this term. Pairing the field with the current of $h_\eps$ gives $c_\eps$, again up to controlled errors. Each pairing involves position derivatives of $h_\eps$. Their sum, by $M_\gamma+M_\gamma^T=2S_\gamma$, involves only momentum derivatives, so Cauchy--Schwarz applies to the sum and gives
\begin{equation*}
  c_\eps+K_\eps\le(2+o(1))\sqrt{c_\eps K_\eps}+o(K_\eps).
\end{equation*}
This forces $c_\eps/K_\eps\to1$, and~\eqref{eq:ek-geometric-profiles} identifies $K_\eps$ with $\mathcal G^{\mathrm D}_\eps(A,B)$.

\subsection{Geodesic distance and minimal cut}\label{cg:sec:geometry}

The geometric estimates follow from $\Hh$, the chart and Assumptions~\ref{ass:ek-profiles} and \ref{ass:ek-global}. The chart $\Phi$ is a volume-preserving isometry from Euclidean product coordinates to $\mathfrak g_P$.

\subsubsection{Access and separation}
\begin{definition}\label{cg:def:access-geometry}
  We say that the bridge has access geometry at scale $r_*$ if $A\cup B$ is disjoint from $\overline\N$, $\sup_{A\cup B}\Hh\leq H_*-r_*$, and the following objects exist.
  \begin{enumerate}
    \item There are $t_-<s_-<s_+<t_+$ and a $C^1$ diffeomorphism $\Psi$ from a neighborhood of $[t_-,t_+]\times\overline Y$ onto its image, equal to $\Phi$ on $\overline I\times\overline Y$, such that
          \begin{equation}\label{cg:eq:access-tube}
            \Psi(\{t_-\}\times\overline Y)\subset A^\circ\,,\qquad \Psi(\{t_+\}\times\overline Y)\subset B^\circ\,,
          \end{equation}
          and $\Hh(\Psi(t,y))\leq H_*-r_*$ for $t\in[t_-,s_-]\cup[s_+,t_+]$ and $y\in\overline Y$. We call the image of $\Psi$ the access tube, and $\Psi([t_-,s_-]\times\overline Y)$ and $\Psi([s_+,t_+]\times\overline Y)$ its access portions.
    \item There is a separator, that is, a lifting $\zeta\in C_c^2(\R^{2d};[0,1])$ of the boundary values (see~Section~\ref{sec:analytic}) with $\zeta\circ\Phi=\phi_0(s)$ on $\N$ and
          \begin{equation}\label{cg:eq:global-separation}
            \operatorname{supp}\nabla\zeta\setminus\N\subset\{\Hh\geq H_*+r_*/4\}\,.
          \end{equation}
          The number $1/2$ is a regular value of $\zeta$.
  \end{enumerate}
  For $0<r\le r_*$, access geometry at scale $r$ means the same with $r$ in place of $r_*$, and with $I,s_\pm,Y,\N,I_c$ formed as in~\eqref{eq:ek-neck} with $r$ in place of $r_*$ and $\phi_0$ a longitudinal cutoff with the stated properties relative to this $I_c$.
\end{definition}

Figure~\ref{fig:diffusive-neck} shows the access tube and a portion of the separating level set, together with the normal and current directions of the chart.
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Stealth,line width=.6pt]
  \fill[black!5] (1,.25) .. controls (2,.1) and (2.5,.425) .. (3,.6)
    -- (5.8,1.58) .. controls (6.7,1.895) and (7.2,2.5) .. (8,2.45)
    -- (8,3.05) .. controls (7.2,3.3) and (6.7,3.095) .. (5.8,2.78)
    -- (3,1.8) .. controls (2.5,1.625) and (2,1.2) .. (1,.85) -- cycle;
  \draw (1,.25) .. controls (2,.1) and (2.5,.425) .. (3,.6)
    -- (5.8,1.58) .. controls (6.7,1.895) and (7.2,2.5) .. (8,2.45);
  \draw (1,.85) .. controls (2,1.2) and (2.5,1.625) .. (3,1.8)
    -- (5.8,2.78) .. controls (6.7,3.095) and (7.2,3.3) .. (8,3.05);
  \filldraw[fill=white] (1,.55) ellipse [x radius=.6,y radius=.7];
  \filldraw[fill=white] (8,2.75) ellipse [x radius=.6,y radius=.7];
  \node at (1,.55) {$A$};
  \node at (8,2.75) {$B$};
  \fill[black!12] (3,.6) -- (5.8,1.58) -- (5.8,2.78) -- (3,1.8) -- cycle;
  \draw[line width=.9pt] (3,.6) -- (3,1.8) (5.8,1.58) -- (5.8,2.78);
  \draw[densely dashed] (4.4,-.15) -- (4.4,1.09);
  \draw[line width=.9pt] (4.4,1.09) -- (4.4,2.29);
  \draw[densely dashed] (4.4,2.29) -- (4.4,3.55);
  \draw[->] (3.35,1.323) -- (4.05,1.568);
  \fill (4.4,1.69) circle[radius=1.3pt];
  \node[below right] at (4.4,1.69) {$z$};
  \node at (3.55,1.79) {$\N$};
  \node[below] at (3,.58) {$s_-$};
  \node[below] at (5.8,1.56) {$s_+$};
  \node[above] at (4.4,3.55) {$\{\zeta=1/2\}$};
  \node[below,align=center] at (2.05,-.25) {access portion};
  \node[below,align=center] at (7.05,1.25) {access portion};
  \node[above] at (4.4,4.2) {(a) Bridge and access in phase space};
  \begin{scope}[shift={(10.15,1.1)}]
    \draw[black!55] (0,-1) -- (0,2.1);
    \node[above] at (0,2.1) {$s=0$};
    \draw[->,line width=.9pt] (0,0) -- (2.1,0) node[right] {$\nvec$};
    \draw[->,line width=.9pt] (0,0) -- (2,1.4) node[above right] {$w$};
    \draw[->] (0,.55) -- (0,1.5) node[left] {$E$};
    \draw (.18,0) -- (.18,.18) -- (0,.18);
    \fill (0,0) circle[radius=1.3pt];
    \node[below left] at (0,0) {$z$};
    \node[below,align=center] at (1,-.7) {$M_\gamma\nvec=aw$\\$\nvec\cdot w=1$};
  \end{scope}
  \node[above] at (11.35,4.2) {(b) Chart directions};
\end{tikzpicture}
\caption{Diffusive saddle geometry (schematic two-dimensional views of phase space). (a) The bridge $\N=\Phi(I\times Y)$ has end faces $s=s_\pm$ and access portions reaching the terminals. The separating level set agrees with $s=0$ inside the bridge; only a portion is drawn. Its continuation outside the bridge lies at energy at least $H_*+r_*/4$, while the access portions lie below $H_*-r_*$. (b) The Euclidean normal $\nvec$ to a section differs in general from the longitudinal current direction $w$; the transverse frame $E$ spans $\nvec^\perp$. The longitudinal direction has unit speed in the metric $\mathfrak g_P$ of the chart, rather than necessarily in the Euclidean metric.}
\label{fig:diffusive-neck}
\end{figure}

\begin{lemma}\label{cg:lem:component-access}
  Assume \eqref{eq:confinement}, \eqref{eq:terminals} and Assumption~\ref{ass:ek-profiles}, with the chart~\eqref{eq:ek-chart} and the bridge~\eqref{eq:ek-neck}. Then Assumption~\ref{ass:ek-global} implies that the bridge has access geometry at every sufficiently small fixed scale $\widetilde r>0$. The chart and the profiles are unchanged; the new bridge is $\Phi(\{g<4\widetilde r\}\times\{G<\widetilde r\})$.
\end{lemma}
\begin{proof}
  We first extend the longitudinal cutoff to a separator while keeping its gradient away from low-potential points outside the bridge. Off the bridge, the support of the gradient of the separator from the components lies in $\{\Hh\geq H_*+r_*/16\}$, a margin of only $r_*/16$ above the saddle height instead of the $r_*/4$ of~\eqref{cg:eq:global-separation}, and low paths in $O_\pm$ may re-enter the bridge. We therefore shrink the bridge. Its potential then stays above that of $O_\pm$, so polygonal paths in $O_\pm$ avoid it. Collars join its end faces to narrow tubes along these paths. Finally we adjust the separator to the smaller bridge.

  \emph{Step 1: A separator from the components.} Recall $W_*=\{\Hh<H_*+r_*/8\}$. At a lateral boundary point where $\phi_0$ is not locally constant, $g\leq r_*/8$ and $G=r_*$, so~\eqref{eq:ek-neck-bounds} gives
  \begin{equation}\label{cg:eq:component-lateral-gap}
    \Hh\circ\Phi\geq H_*-\tfrac98g+\tfrac78G\geq H_*+\tfrac{47}{64}r_*>H_*+r_*/8\,.
  \end{equation}
  On the end faces $\phi_0$ is locally constant. Thus at every point of $\partial\N\cap W_*$ the function $\phi_0(s)$ is locally zero or one.

  Give a component of $W_*\setminus\overline\N$ value one if its closure meets $A_\N$, and value zero otherwise. The last condition of~Assumption~\ref{ass:ek-global} ensures that every component whose closure meets $B_\N$ has value zero. Define $F=\phi_0(s)$ on $W_*\cap\overline\N$ and use these constant values outside.

  We check the matching at $\partial\N\cap W_*$. The closed bridge is convex, so near each boundary point its exterior is the connected side of a Lipschitz graph. All nearby points outside $\overline\N$ therefore belong to one component of $W_*\setminus\overline\N$. If $\phi_0(s)=1$ at the boundary point, that point belongs to $A_\N$, so the component has value one. If $\phi_0(s)=0$, it belongs to $B_\N$, so the component has value zero. On the bridge side, $\phi_0(s)$ is constant in the same neighborhood. Thus $F$ agrees with one constant on both sides and is smooth across the boundary. Away from the boundary, its defining pieces are smooth, so $F\in C^\infty(W_*;[0,1])$. The check is local and allows infinitely many exterior components. Every point of $A$ or $B$ lies in the open exterior, where its component has the corresponding constant value. Thus $F$ equals one near $A$ and zero near $B$.

  Choose $f_0\in C_c^\infty(\R^{2d};[0,1])$ equal to $\phi_0(s)$ near $\overline\N$. Coercivity makes $K_1=\{\Hh\leq H_*+r_*/16\}$ a compact subset of $W_*$. Take $\beta\in C_c^\infty(W_*;[0,1])$ equal to one near $K_1$, extend $\beta F$ by zero, and set $\zeta_0=\beta F+(1-\beta)f_0$. This function has the boundary values, equals $\phi_0(s)$ on $\N$, and is locally constant off $\N$ near $K_1$. Its exterior gradient support is therefore contained in $\{\Hh\geq H_*+r_*/16\}$.

  The half level $\{\zeta_0=1/2\}$ is regular on $\overline\N$: there it is $s=0$, and $\phi_0'(0)<0$. Off the bridge, $\zeta_0$ takes only the values zero and one near $K_1$. Thus all critical points on its half level lie in a compact set disjoint from $\overline\N\cup K_1$.

  Cover this set by finitely many smooth bumps supported where $1/4<\zeta_0<3/4$ and away from $\overline\N\cup K_1$. The family $\zeta_0+\sum_ja_jb_j$, with the chosen bumps $b_j$, is submersive in the coefficients $a_j$ near the critical points on $\{\zeta_0=1/2\}$. By the parametric transversality theorem (Sard's theorem applied to the projection onto the coefficients), arbitrarily small $a_j$ make $1/2$ a regular value near these points. Near the compact remainder of the original level, $|\nabla\zeta_0|$ has a positive lower bound, which small perturbations preserve. A sufficiently small perturbation preserves the range, the boundary values and the already regular part of the half level; since the bumps vanish near $\overline\N\cup K_1$, it also preserves $\zeta_0\circ\Phi=\phi_0(s)$ on $\N$ and the exterior gradient bound. Keep the notation $\zeta_0$ for the resulting separator. On its half level $\Hh\geq H_*$: in the bridge this follows from $s=0$ and $G-\omega(G)\geq0$, and outside from the exterior gradient bound. Consequently $O_-$ and $O_+$ lie on opposite sides of this level and are distinct.

  \emph{Step 2: A smaller bridge and its collars.} Choose $0<\delta<\min\{\delta_0,r_*\}$, with $\delta_0$ from~Assumption~\ref{ass:ek-global}, so that $O_\pm\subset\{\Hh<H_*-\delta\}$, and fix
  \begin{equation*}
    0<\widetilde r<\tfrac1{100}\min\{r_*,\delta\}\,.
  \end{equation*}
  Write $\widetilde I=\{g<4\widetilde r\}=(\widetilde s_-,\widetilde s_+)$, $\widetilde Y=\{G<\widetilde r\}$ and $\widetilde\N=\Phi(\widetilde I\times\widetilde Y)$. On the closed smaller bridge,
  \begin{equation*}
    \Hh\geq H_*-\tfrac98g+\tfrac78G\geq H_*-\tfrac92\widetilde r>H_*-\delta\,.
  \end{equation*}
  Thus $O_\pm$ do not meet $\overline{\widetilde\N}$. On the strips from the new end faces to the old ones, with $y\in\overline{\widetilde Y}$, we instead have
  \begin{equation}\label{cg:eq:access-collar-gap}
    \Hh\circ\Phi\leq H_*-\tfrac78g+\tfrac98G\leq H_*-\tfrac{19}{8}\widetilde r<H_*-\widetilde r\,.
  \end{equation}
  Contracting $y$ toward zero preserves this bound, since $G(\alpha y)\leq G(y)$ for $0\leq\alpha\leq1$.

  Each island $O_\pm$ is open and connected, so a polygonal path in it joins the old centerline endpoint to a point of a ball in $O_-\cap A^\circ$, respectively $O_+\cap B^\circ$; these open sets contain $x_a$ and $x_b$ by~Assumption~\ref{ass:ek-global}. Prepend the centerline segment from the new endpoint. These paths lie below $H_*-\widetilde r$ and avoid the smaller bridge except at their starting points. The full initial collars, where $4\widetilde r\leq g\leq8\widetilde r$ and $G\leq\widetilde r$, satisfy both
  \begin{equation*}
    H_*-9\widetilde r\leq \Hh\circ\Phi\leq H_*-\tfrac{19}{8}\widetilde r\,.
  \end{equation*}
  The polygonal parts cannot meet these collars because $9\widetilde r<\delta$. Erase loops in the remaining finite paths and smooth their corners in the open set $\{\Hh<H_*-\widetilde r\}\setminus\overline{\widetilde\N}$, keeping the initial centerline segments. This gives smooth simple arcs. The left and right arcs lie, respectively, in $\{\zeta_0>1/2\}$ and $\{\zeta_0<1/2\}$, so they are disjoint.

  \emph{Step 3: The full access tube.} On each initial collar use $\Phi(t,\alpha(t)y)$, where $\alpha$ is smooth and positive, equals one near the new end face, and decreases to the tube radius $\varrho_1>0$, fixed below, before $g=8\widetilde r$; the conditions on $\varrho_1$ below depend on the arcs and fixed sets and are independent of $\alpha$. The map agrees with the original chart near the face. It is injective with nonsingular derivative because its longitudinal coordinate is $t$ and each transverse section is an invertible dilation. Its image stays in the strip of \eqref{cg:eq:access-collar-gap}. The later part of the arc is disjoint from this wide collar, apart from the straight overlap at its end.

  Along each remaining arc choose a smooth transverse frame equal to the transverse columns of $P$ on the straight overlap. Since the arc is simple and compact, the tubular neighborhood theorem gives a radius $\varrho_1$, uniform over the compact cross-section $\overline{\widetilde Y}$, for which the framed map is a diffeomorphism onto its image. Decrease it further so that the tube stays below $H_*-\widetilde r$, avoids the smaller bridge and the other tube, and ends inside that ball.

  Glue the two access maps to $\Phi$ on $\overline{\widetilde I}\times\overline{\widetilde Y}$ along the unchanged affine collars. Reparameterize the outer arcs while preserving those collars. The resulting map is an injective local diffeomorphism on the compact parameter product, and hence also on a neighborhood of it. We have obtained the diffeomorphism and sections inside $A$ and $B$ required in Definition~\ref{cg:def:access-geometry}, with $\widetilde r$ in place of $r_*$.

  \emph{Step 4: The separator on the smaller bridge.} Let $\widetilde \phi_0$ be a longitudinal cutoff at scale $\widetilde r$, chosen with the properties of $\phi_0$ relative to $\widetilde I_c=\{g<\widetilde r/8\}$. Choose $\chi\in C_c^\infty(Y;[0,1])$, equal to one on $\{G\leq r_*/2\}$ and zero on $\{G\geq3r_*/4\}$. In the old bridge set
  \begin{equation*}
    \widetilde\zeta\circ\Phi=\chi(y)\widetilde \phi_0(s)+(1-\chi(y))\phi_0(s)\,;
  \end{equation*}
  outside it use $\zeta_0$. The definitions agree near the old boundary, and $\widetilde\zeta=\widetilde \phi_0(s)$ on the smaller bridge. Off that bridge, the term $\chi\widetilde \phi_0'$ requires $g\leq\widetilde r/8$ and $G\geq\widetilde r$, and hence $\Hh\geq H_*+47\widetilde r/64$. The terms $(1-\chi)\phi_0'$ and $(\widetilde \phi_0-\phi_0)\nabla\chi$ require $g\leq r_*/8$ and $G\geq r_*/2$, giving $\Hh\geq H_*+19r_*/64$. Outside the old bridge, the energy is at least $H_*+r_*/16$. Each bound exceeds $H_*+\widetilde r/4$. Both $\phi_0$ and $\widetilde \phi_0$ cross $1/2$ only at zero, with negative derivative there, so their mixture has a regular half level $s=0$ in the old bridge. Outside it the old regular half level is unchanged. This proves the separator clause at scale $\widetilde r$.
\end{proof}

\begin{remark}\label{rem:ek-saddle-height}
  The global hypotheses identify the saddle height with the communication height~\eqref{eq:communication-height}: $H_*=\Hh(x_a;x_b)$. Indeed, use the access tube and separator constructed in~Lemma~\ref{cg:lem:component-access}. The centerline $y=0$ of the access tube joins $A$ and $B$ at height at most $H_*$: its access portions lie strictly below that height, and on its bridge portion
  \begin{equation*}
    \Hh(\Phi(s,0))\leq H_*-g(s)+\omega(g(s))\leq H_*.
  \end{equation*}
  Connecting its endpoints to the centers $x_a,x_b$ inside the respective ellipsoids gives $\Hh(x_a;x_b)\leq H_*$. Conversely, every path between those centers meets the half level of the separator. In the bridge this level is $s=0$, where $\Hh\geq H_*+G-\omega(G)\geq H_*$; regularity of the level set gives $\nabla\zeta\ne0$ on $\{\zeta=1/2\}\setminus\N$, so $\Hh>H_*$ there. Hence $\Hh(x_a;x_b)\geq H_*$.
\end{remark}

\begin{remark}\label{cg:rem:neck-reduction}
  Assume \eqref{eq:confinement} and \eqref{eq:terminals} and Assumptions~\ref{ass:ek-profiles} and \ref{ass:ek-global}. By~Lemma~\ref{cg:lem:component-access}, the bridge has access geometry at some fixed scale $\widetilde r\in(0,r_*)$, with the same chart and profiles. This does not alter the leading profile integrals. Apply \eqref{cg:eq:tilted-tail} on the bounded convex sets $I$ and $Y$, with $\beta=0$ and thresholds $2\widetilde r$ and $\widetilde r/2$, respectively. The omitted sets have $g\geq4\widetilde r$ and $G\geq\widetilde r$, so their probabilities under the normalized Gibbs measure are exponentially small. Hence
  \begin{equation}\label{cg:eq:neck-shrink-integrals}
    \frac{\displaystyle\int_{\{g<4\widetilde r\}}e^{-g/\eps}\dd s}{I_{g,\eps}}\longrightarrow1\,,\qquad
    \frac{\displaystyle\int_{\{G<\widetilde r\}}e^{-G/\eps}\dd y}{Z_{G,\eps}}\longrightarrow1\,.
  \end{equation}
  If~Assumption~\ref{ass:ek-defect} also holds, write $\widetilde D_\eps,\widetilde Z_{G,\eps}$ for its two integrals over the smaller transverse set. Since $\widetilde D_\eps\leq D_\eps$ and $\widetilde Z_{G,\eps}/Z_{G,\eps}\to1$ by~\eqref{cg:eq:neck-shrink-integrals}, the derivative condition~\eqref{eq:ek-defect} is preserved. The scale $\delta_\eps$ is unchanged and eventually satisfies $2\delta_\eps<\widetilde r/8$, so that $\{g<2\delta_\eps\}\subset\{g<\widetilde r/8\}$.

  Henceforth we denote the smaller scale by $r_*$, the objects formed from it in~\eqref{eq:ek-neck} by $I,s_\pm,Y,\N,I_c$, its longitudinal cutoff by $\phi_0$, and the objects of~Definition~\ref{cg:def:access-geometry} at this scale by $\Psi,t_\pm,\zeta$. The integrals $I_{g,\eps}$, $Z_{G,\eps}$, $D_\eps$ and the model capacity $K_\eps$ of~\eqref{cp:eq:kinetic-cs-model-integrals} are then formed over the smaller $I$ and $Y$. By~\eqref{cg:eq:neck-shrink-integrals}, $I_{g,\eps}$, $Z_{G,\eps}$ and $K_\eps$ differ from the quantities in~Theorem~\ref{thm:ek-geometric-capacity} by factors $1+o(1)$, so it suffices to prove~Proposition~\ref{cg:prop:global-geometry} and Theorem~\ref{thm:ek-geometric-capacity} for the smaller bridge.
\end{remark}

\subsubsection{Asymptotics of the geodesic distance and minimal cut}

Proposition~\ref{cg:prop:global-geometry} below is the phase-space form of~\cite[Propositions~4.1 and~4.2]{AJV}. Steps~1--3 of its proof follow the arguments there: the projection of a path in the bridge onto the longitudinal axis, the centerline path, and the saddle section as a cut. Step~4 replaces the mollified-indicator argument for the lower cut bound in~\cite[Proposition~4.2]{AJV} by the area formula on the access tube.

\begin{proposition}\label{cg:prop:global-geometry}
  Assume \eqref{eq:confinement} and \eqref{eq:terminals} and Assumptions~\ref{ass:ek-profiles} and \ref{ass:ek-global}. Then, as $\eps\downarrow0$,
  \begin{align}
    d_{\eps,P}(A,B) & =(1+o(1))e^{H_*/\eps}I_{g,\eps}\,,\label{cg:eq:global-distance-asymptotic} \\
    V_{\eps,P}(A,B) & =(1+o(1))e^{-H_*/\eps}Z_{G,\eps}\,.\label{cg:eq:global-cut-asymptotic}
  \end{align}
\end{proposition}
\begin{proof}
  We work on the smaller bridge of~Remark~\ref{cg:rem:neck-reduction}, which has access geometry at scale $r_*$.

  \emph{Step 1: Upper bound for $d_{\eps,P}(A,B)$.} The path $t\mapsto\Psi(t,0)$ joins $A$ to $B$ and has finite length $\ell_\Psi$ in the fixed metric $\mathfrak g_P$. On its bridge part the potential is at most $H_*-g+\omega(g)$, since $G(0)=0$, and on its access portions $\Hh\leq H_*-r_*$. Consequently,
  \begin{equation*}
    d_{\eps,P}(A,B)\leq e^{H_*/\eps}\int_Ie^{-(g-\omega(g))/\eps}\dd s+\ell_\Psi e^{(H_*-r_*)/\eps}=(1+o(1))e^{H_*/\eps}I_{g,\eps}\,.
  \end{equation*}
  The last step uses Lemma~\ref{cg:lem:fixed-comparison} with $f=g$ and $I_{g,\eps}\geq c\eps$.

  \emph{Step 2: Lower bound for $d_{\eps,P}(A,B)$.} Consider any connecting path $\sigma$. If it reaches $\{\Hh\geq H_*+r_*/4\}$, then, starting from $A$ where $\Hh\leq H_*-r_*$, it crosses the band from $H_*+r_*/8$ to $H_*+r_*/4$. Choose the first time the path reaches $H_*+r_*/4$ and the last preceding time at height $H_*+r_*/8$. The intervening part stays in the compact band between these levels. On a fixed compact neighborhood of the band, $\Hh$ has a Lipschitz constant $L$ for the metric $\mathfrak g_P$. Since its value changes by $r_*/8$, this part of the path has metric length at least $r_*/(8L)$. Its weighted length is therefore at least $ce^{(H_*+r_*/8)/\eps}$, which is exponentially larger than $e^{H_*/\eps}I_{g,\eps}\leq|I|e^{H_*/\eps}$.

  Otherwise $\sigma$ stays in $\{\Hh<H_*+r_*/4\}$. We show that it traverses the central bridge $\N_c=\Phi(I_c\times Y)$. On the closure of the lateral boundary of $\N_c$, \eqref{cg:eq:component-lateral-gap} gives $\Hh\geq H_*+\tfrac{47}{64}r_*>H_*+r_*/4$, so the path cannot meet it. On the end faces $\Phi(\{s_c^\pm\}\times\overline Y)$ of $\N_c$, $\zeta=\phi_0(s)$ equals one on the left and zero on the right. On the open set $\{\Hh<H_*+r_*/4\}\setminus\overline{\N_c}$ the function $\zeta$ is locally constant: outside $\N$ this follows from \eqref{cg:eq:global-separation}, and inside $\N$ from the constancy of $\phi_0$ on the two longitudinal tails.

  Take the first time $t_1$ at which $\zeta\circ\sigma=0$ and the last preceding time $t_0$ at which $\zeta\circ\sigma=1$, so that $0<\zeta\circ\sigma<1$ on $(t_0,t_1)$. On this interval the path cannot meet $\partial\N_c$: the end faces are excluded by the values of $\zeta$, and the lateral boundary by the potential. It therefore lies either in $\N_c$ or in $\{\Hh<H_*+r_*/4\}\setminus\overline{\N_c}$. In the second case $\zeta\circ\sigma$ would be constant on $(t_0,t_1)$, hence equal to one by continuity, which is impossible. So the path lies in $\N_c$ on $(t_0,t_1)$, and its endpoints lie on the left and right end faces of $\N_c$, respectively.

  Write this subpath as $\sigma(t)=\Phi(s(t),y(t))$. Since $|P^{-1}\dot\sigma|=|(\dot s,\dot y)|\geq|\dot s|$ and $\Hh\circ\Phi\geq H_*-g-\omega(g)$, its weighted length is at least $e^{H_*/\eps}\int_{t_0}^{t_1}e^{-(g(s(t))+\omega(g(s(t))))/\eps}|\dot s(t)|\dd t$. The integrand is a bounded measurable function of $s$ with a Lipschitz antiderivative. Since the endpoints of the path lie on the faces at $s_c^-$ and $s_c^+$, the integral with $|\dot s|$ is at least the integral of this function over $I_c$. Thus the weighted length is at least
  \begin{equation*}
    e^{H_*/\eps}\int_{I_c}e^{-(g+\omega(g))/\eps}\dd s=(1+o(1))e^{H_*/\eps}I_{g,\eps}\,.
  \end{equation*}
  Here~Lemma~\ref{cg:lem:fixed-comparison} with $f=g$ and~\eqref{cg:eq:tilted-tail} for the omitted tails of $I$, where $g\geq r_*/8$, give the asymptotic. Taking the infimum over both classes of paths proves \eqref{cg:eq:global-distance-asymptotic}.

  \emph{Step 3: Upper bound for $V_{\eps,P}(A,B)$.} The regular level surface $\Sigma_0=\{\zeta=1/2\}$ is compact and separates $A$ from $B$. In $\N$ it is precisely the section $s=0$. Outside $\N$ it lies in the support of $\nabla\zeta$, so its potential is at least $H_*+r_*/4$ by \eqref{cg:eq:global-separation}. Since $|R(0,y)|\leq\omega(G(y))$, Lemma~\ref{cg:lem:fixed-comparison} with $f=G$ and the lower bound $Z_{G,\eps}\geq c\eps^{2d-1}$ give
  \begin{equation*}
    V_{\eps,P}(A,B)\leq e^{-H_*/\eps}\int_Ye^{-(G(y)+R(0,y))/\eps}\dd y+Ce^{-(H_*+r_*/4)/\eps}=(1+o(1))e^{-H_*/\eps}Z_{G,\eps}\,.
  \end{equation*}

  \emph{Step 4: Lower bound for $V_{\eps,P}(A,B)$.} Let $\Sigma$ be any admissible separating surface, and on the access tube define $\Pi(\Psi(t,y))=y$. Each fiber $t\mapsto\Psi(t,y)$ joins a point of $A$ to a point of $B$, so $\Pi(\Sigma\cap\Psi((t_-,t_+)\times Y))$ covers $Y$. The tangential Jacobian $J_\Sigma\Pi$, computed with the metric $\mathfrak g_P$ on the source and the Euclidean metric on $Y$, is at most one in $\N$ and at most a fixed constant $C_\Psi$ on the access portions. In the bridge, $\Hh(\Phi(s,y))\leq H_*+G(y)+\omega(G(y))$, so there
  \begin{equation*}
    e^{-\Hh(x)/\eps}\geq e^{-H_*/\eps}e^{-(G(\Pi x)+\omega(G(\Pi x)))/\eps}J_\Sigma\Pi(x)\,.
  \end{equation*}
  On the access portions $\Hh\leq H_*-r_*$, so $e^{-\Hh/\eps}\geq e^{r_*/\eps}e^{-H_*/\eps}$; once $e^{r_*/\eps}\geq C_\Psi$, the same inequality holds there as well. Thus the same pointwise bound holds throughout the access tube. Integrate it over the part of $\Sigma$ in that tube. The area formula expresses the integral of $e^{-(G(\Pi x)+\omega(G(\Pi x)))/\eps}J_\Sigma\Pi(x)$ as the integral over $Y$ of $e^{-(G(y)+\omega(G(y)))/\eps}$ times the number of intersections of the fiber with $\Sigma$. Every fiber joins $A$ to $B$ and therefore has at least one intersection. This gives
  \begin{equation*}
    \int_\Sigma e^{-\Hh/\eps}\dd\sigma_{\mathfrak g_P}\geq e^{-H_*/\eps}\int_Ye^{-(G+\omega(G))/\eps}\dd y=(1+o(1))e^{-H_*/\eps}Z_{G,\eps}\,.
  \end{equation*}
  This also holds for noncompact surfaces, by exhaustion. Taking the infimum proves \eqref{cg:eq:global-cut-asymptotic}.
\end{proof}

\subsection{Capacity from a longitudinal trial field}\label{cp:sec:kinetic-global}

By~Theorem~\ref{ca:thm:energy}, the capacity is the Dirichlet energy of the equilibrium potential~$h_\eps$, which controls only momentum derivatives. The values of $h_\eps$ on thin layers on either side of the saddle section are therefore controlled by a local Poincar\'e estimate for kinetic harmonic functions (solutions of $\Lop_\eps f=0$), (Lemma~\ref{cp:lem:kinetic-cs-local}), along chains of small cubes from the wells (Lemma~\ref{cp:lem:kinetic-cs-access}). The exponential factor from the lower energy along these chains absorbs the polynomial cost of the cubes at the scale $\delta_\eps$ of~Assumption~\ref{ass:ek-defect}.

\subsubsection{Weak identities and the kinetic cancellation}\label{cp:subsec:kinetic-cauchy-schwarz}

We assume the hypotheses of Theorem~\ref{thm:ek-geometric-capacity} throughout this subsection, with the chart \eqref{eq:ek-chart} and the split \eqref{eq:ek-split}, and we work on the smaller bridge of~Remark~\ref{cg:rem:neck-reduction}. In particular $\{g<2\delta_\eps\}\subset I_c$ for all sufficiently small $\eps$.

The proof uses the equilibrium potential only through the following two identities (see Theorem~\ref{ca:thm:energy} and Lemma~\ref{ca:lem:kinetic-weak-capacity}): That is, for every (lifting) $u \in C_c(\R^{2d})$ where $u = 1$ on $A$ and $0$ on $B$, it holds
\begin{equation}\label{cp:eq:kinetic-cs-identities}
  \begin{aligned}
    c_\eps & =\capa_\eps(A,B)=\gamma\eps\int|\nabla_p h_\eps|^2\dd\mu_\eps<\infty\,, \\
    c_\eps & = \int h_\eps(-\Lop_\eps^*u)\dd\mu_\eps \,.
  \end{aligned}
\end{equation}
This weak expression of the capacity is the basis of the method of Lee and Seo~\cite{LeeSeo} for non-reversible elliptic diffusions, which avoids variational principles, and was adapted to the kinetic process by Lee, Ramil and Seo~\cite[Section~11]{LRS}. Its integral involves only the bounded equilibrium potential, the weak gradient of the configuration potential $U$, and derivatives of $u$. Since $|h_\eps|\leq1$ and the coefficients of $\Lop_\eps^*$ and the Gibbs density are locally bounded, the identity extends to compactly supported $C^{1,1}$ liftings $u$, by approximation in $W^{2,1}$ with smooth liftings supported in one fixed compact set and equal to the same constants near $A$ and $B$.

The kinetic matrices give the following cancellation. For $\xi\in\R^{2d}$,
\begin{equation}\label{cp:eq:kinetic-cs-cancellation}
  aw\cdot\xi+\nvec\cdot M_\gamma\xi=\nvec\cdot(M_\gamma^T+M_\gamma)\xi=2\nvec\cdot S_\gamma\xi\,,
\end{equation}
and, for the singular matrix $S_\gamma$,
\begin{equation}\label{cp:eq:kinetic-cs-degenerate-CS}
  |\nvec\cdot S_\gamma\xi|^2\leq a\,\xi\cdot S_\gamma\xi\,.
\end{equation}
With $\xi=\nabla h_\eps$, each term on the left involves position derivatives, which the Dirichlet energy does not control; their sum involves only $\nabla_p h_\eps$.

\subsubsection{Chains of cubes for kinetic harmonic functions}

The Dirichlet energy controls only $\nabla_p h_\eps$, and a function of the position alone has zero Dirichlet energy. The substitute is the equation. On a product of cubes, a kinetic harmonic function is determined up to a constant by its momentum gradient, because the transport term converts moments in momentum into position derivatives.

\begin{lemma}\label{cp:lem:kinetic-cs-local}
  Let $Q=Q_q\times Q_p$ be a product of cubes compactly contained in a region where $\Lop_\eps f=0$ in distributions. Suppose $f,\nabla_p f\in L^2(Q)$ and $\nabla U$ is bounded on $Q_q$. Then
  \begin{equation}\label{cp:eq:kinetic-cs-local-poincare}
    \inf_{b\in\R}\|f-b\|_{L^2(Q)}\leq C_Q\|\nabla_p f\|_{L^2(Q)}\,,\qquad 0<\eps\leq1\,.
  \end{equation}
  For cubes of common side comparable to $\ell\leq1$, with centers in a fixed compact set, $C_Q\leq C\ell^{-N}$ for fixed $C,N$.
\end{lemma}
\begin{proof}
  Lemma~\ref{lem:local-moment} with $r=0$ gives~\eqref{cp:eq:kinetic-cs-local-poincare}. To bound $C_Q$, use the test $\varphi(q)\zeta_j(p)$ in~\eqref{eq:local-moment-test}, where $\zeta_j=-\partial_{p_j}\zeta$ and $\zeta$ is obtained by rescaling a fixed smooth function of integral one supported compactly in the unit cube to $Q_p$. The derivatives of $\zeta$ of order $k=0,1,2$ have $L^2(Q_p)$ norm at most $C\ell^{-d/2-k}$. Since the centers lie in a fixed compact set and $\ell\leq1$, the coefficients $p$ and $\nabla U+\gamma p$ are uniformly bounded, and $\gamma\eps\leq\gamma$. Rescaling the momentum Poincar\'e inequality and using these bounds gives constants bounded by powers of $\ell^{-1}$ in~\eqref{eq:local-moment-velocity} and~\eqref{eq:poisson-tensor-bounds}. Pairing the moment identity~\eqref{eq:local-moment-identity} with $H_0^1(Q_q;\R^d)$ fields gives the corresponding bound for $\nabla_q a$ in $H^{-1}$. The negative-norm estimate on $Q_q$ from~\cite[Lemma~3.1]{AAMN} scales by a power of $\ell$. Combining it with~\eqref{eq:local-moment-velocity} gives $C_Q\leq C\ell^{-N}$ in~\eqref{eq:local-moment}.
\end{proof}

The lemma is applied on chains of cubes of side comparable to $\delta$ that run from a region inside the wells to the two side layers, one on each side of the section $s=0$. Fix $\eta_0=1/32$. For $\delta>0$ let
\begin{equation}\label{cp:eq:kinetic-cs-layers}
  \begin{aligned}
    S_\delta^- & =\Phi\{s<0,\ \delta<g(s)<2\delta,\ G(y)<\eta_0\delta\}\,, \\
    S_\delta^+ & =\Phi\{s>0,\ \delta<g(s)<2\delta,\ G(y)<\eta_0\delta\}\,.
  \end{aligned}
\end{equation}
On $S_\delta^\pm$, $H_*-\Hh$ is of order $\delta$. The first identity in~\eqref{cp:eq:kinetic-cs-identities} therefore gives an exponential factor $e^{-b\delta/\eps}$ in the bound for $\nabla_p h_\eps$. For $\delta=\delta_\eps$, this factor dominates the polynomial number of cubes by~\eqref{eq:ek-defect}.

\begin{lemma}\label{cp:lem:kinetic-cs-access}
  Under the hypotheses of Theorem~\ref{thm:ek-geometric-capacity}, there are fixed $C,N,b,\delta_1>0$ such that, for all $0<\delta\leq\delta_1$ and $0<\eps\leq1$,
  \begin{equation}\label{cp:eq:kinetic-cs-access}
    \|h_\eps-1\|_{L^2(S_\delta^-)}+\|h_\eps\|_{L^2(S_\delta^+)}\leq C\delta^{-N}\eps^{-1/2}e^{(H_*-b\delta)/(2\eps)}\sqrt{c_\eps}\,.
  \end{equation}
\end{lemma}
\begin{proof}
  The following procedure applies to both inequalities (observe that the corresponding regions $S_\delta^-$, $S_\delta^+$ are on opposite sides of the saddle) very similarly. We first consider the case of $S_\delta^-$, where we estimate $h_\eps-1$.

  The proof consists of several steps. First, we will define a cube $O_q\times O_p$ that has one part entirely contained in the interior of $A$ and another in the exterior of $A\cup B$, and we will estimate $h_\eps-1$ in this cube using its value in $A^\circ$. Then, we will construct a chain of cubes that connects the exterior part of this cube to $S_\delta^-$, and we will use Lemma~\ref{cp:lem:kinetic-cs-local} to propagate the estimate of $h_\eps-1$ to $S_\delta^-$.

  \emph{Step 1: Choosing the initial product cube $O_q\times O_p$.}
  By~Definition~\ref{cg:def:access-geometry}, $\Psi(t_-,0)\in A^\circ$ and $\Psi(s_-,0)=\Phi(s_-,0)\notin A$. This last assertion comes from the fact that we have $(s_-,0)\in \overline{I}\times\overline{Y}$ and, since $\Phi$ is continuous and $\mathcal{N}=\Phi(I\times Y)$, we have that $\Phi(s_-,0)\in \overline{\mathcal{N}}$. Again, by Definition~\ref{cg:def:access-geometry}, we know that $A\cup B$ is disjoint from $\overline{\mathcal{N}}$, hence that $\Phi(s_-,0)\notin A$.
  
  Consider now the set $\{t\in[t_-,s_-]:\Psi(t,0)\in A\}$, which is bounded by definition. It is non-empty since $\Psi(t_-,0)\in A^\circ$. Since $A$ is closed and $\Psi$ is continuous, it is closed. Therefore, it is compact and we can define its maximum $t_A=\max\{t\in[t_-,s_-]:\Psi(t,0)\in A\}$. 
  
  The point $x_A=\Psi(t_A,0)$ is in $\partial A$. Indeed, by the definition of $t_A$, $\Psi(t_A,0)\in A$. We also have $\Psi(s_-,0)\notin A$, so $t_A<s_-$ and $\Psi(t,0)\notin A$ for all $t\in(t_A,s_-]$. By letting $t\downarrow t_A$, continuity of $\Psi$ gives $\Psi(t_A,0)\in\overline{A^c}$, so $\Psi(t_A,0)\in\partial A$.

  Now, observe that since $\Psi$ is injective and $\mathcal{N}=\Psi(I\times Y)$ if we consider the curve $t\mapsto\Psi(t,0)$ with $t\in[t_-,s_-]$ we have that $\Psi(t,0)\notin\mathcal{N}$ for any $t\in[t_-,s_-]$, since $t\leq s_-\notin I$. Now, \eqref{cg:eq:global-separation} tells us that outside $\mathcal{N}$, $\nabla\zeta$ can be non-zero only where $\mathcal{H}\geq H_*+r_*/4$. However, by definition of $\Psi$, $\mathcal{H}$ is at most $H_*-r_*$ on the left access portion, which contains the curve $t\mapsto\Psi(t,0)$ for $t\in[t_-,s_-]$. Therefore, $\nabla\zeta=0$ along the curve, and since $\zeta=1$ on $A^\circ$ and we know that $\Psi(t_-,0)\in A^\circ$, we have that $\zeta=1$ along the whole curve. Since $\zeta=0$ on $B$, the curve does not meet $B$. Thus, in particular, we have
  \begin{equation*}
    \Psi((t_A,s_-],0)\subset(A\cup B)^c,\qquad \Hh(\Psi(t_A,0))\leq H_*-r_*.
  \end{equation*}
  Choose an open neighborhood $V_A$ of $x_A$ such that $V_A\cap B=\varnothing$, $\Hh<H_*-r_*/2$ on $V_A$, and $V_A\setminus A$ is connected. We can do this because, since $\partial A$ is smooth, we may choose an arbitrarily small neighborhood $V_A$ of $x_A$ such that $V_A\setminus A$ is connected. Moreover, since $B$ is closed, $x_A\notin B$, and $\Hh(x_A)\leq H_*-r_*$, continuity of $\Hh$ allows us to choose $V_A$ so that $V_A\cap B=\varnothing$ and $\Hh<H_*-r_*/2$ on $V_A$.
  
  By~\eqref{eq:terminals}, the momentum component of the normal to $\partial A$ is proportional to $p+\theta_A(q-q_a)$. The points at which this vector is nonzero are dense in $\partial A$, so we may choose one in $\partial A\cap V_A$. Near this point, $\partial A$ is the graph of one momentum coordinate. Thus there are fixed open cubes $O_q,O_p$ and momentum subballs $O_p^-,O_p^+\Subset O_p$ such that
  \begin{equation*}
    \overline{O_q\times O_p}\subset V_A,\qquad
    \overline{O_q\times O_p^-}\subset A^\circ,\qquad
    \overline{O_q\times O_p^+}\subset(A\cup B)^c.
  \end{equation*}
  Notice too that $O_q\times O_p$ and the subballs are independent of $\delta$ and $\eps$.

  \emph{Step 2: An estimate in $O_q\times O_p$.} In particular, since $O_q\times O_p^-\subset A^\circ$, Lemma~\ref{ca:lem:kinetic-weak-capacity} gives $h_\eps=1$ there. Theorem~\ref{ca:thm:energy} also ensures that $h_\eps$ has an $L^2$ weak momentum gradient on the whole product $O_q\times O_p$.

  Now, for almost every $q\in O_q$, let $m(q)$ be the average of $h_\eps(q,\cdot)$ over $O_p$. For fixed $q$ the standard Poincar\'e inequality gives
  \[ \|h_\eps(q,\cdot)-m(q)\|_{L^2(O_p)}\leq C\|\nabla_ph_\eps(q,\cdot)\|_{L^2(O_p)}\,. \]
  Since $h_\eps=1$ on the fixed subball $O_p^-$, we also have
 \begin{equation*}
  |O_p^-||m(q)-1|^2=\int_{O_p^-}|m(q)-h_\eps|^2\leq\int_{O_p}|m(q)-h_\eps|^2=\|h_\eps(q,\cdot)-m(q)\|^2_{L^2(O_p)}\,.
 \end{equation*}
  Dividing by $|O_p^-|$ and taking the square root gives $|m(q)-1|\leq|O_p^-|^{-1/2}\|h_\eps(q,\cdot)-m(q)\|_{L^2(O_p)}$. Thus, by combining these bounds and integrating in $q$ we get
  \begin{equation*}
    \|h_\eps-1\|_{L^2(O_q\times O_p)}\leq C\|\nabla_p h_\eps\|_{L^2(O_q\times O_p)}\,.
  \end{equation*}

  \emph{Step 3: Connecting $O_q\times O_p$ to $S_\delta^-$.} Let $x_+$ be the center of $O_q\times O_p^+$. Since $x_A=\Psi(t_A,0)\in V_A$ and $\Psi((t_A,s_-],0)\subset(A\cup B)^c$, we can choose a fixed $t_0\in(t_A,s_-)$ such that $x_0:=\Psi(t_0,0)\in V_A\setminus A$. The open set $V_A\setminus A$ is connected, so there is a fixed polygonal path $\Gamma_A\subset V_A\setminus A$ from $x_0$ to $x_+$. It is disjoint from $B$ and satisfies $\Hh<H_*-r_*/2$ by the choice of $V_A$.

  For $0<\delta\leq r_*$ and each $x=\Phi(s,y)\in S_\delta^-$, join $x$ to $x_+$ by following, in order,
  \begin{equation*}
    \Phi(s',y)\quad(s'\colon s\to s_-),\qquad
    \Phi(s_-,\tau y)\quad(\tau\colon1\to0),\qquad
    \Psi(t,0)\quad(t\colon s_-\to t_0),\qquad\Gamma_A.
  \end{equation*}
  On the first part, convexity of $g$, with $g(0)=0$, gives $g(s')\geq g(s)>\delta$, while $G(y)<\eta_0\delta$. Hence~\eqref{eq:ek-neck-bounds} gives
  \begin{equation*}
    \Hh(\Phi(s',y))\leq H_*-\tfrac78g(s')+\tfrac98G(y)
    \leq H_*-\Bigl(\tfrac78-\tfrac98\eta_0\Bigr)\delta\,.
  \end{equation*}
  On the second part, convexity of $G$ and $G(0)=0$ give $G(\tau y)\leq G(y)<r_*$, and $g(s_-)=4r_*$. Thus~\eqref{eq:ek-neck-bounds} gives $\Hh(\Phi(s_-,\tau y))\leq H_*-19r_*/8$. On the third part, $\Hh\leq H_*-r_*$ by~Definition~\ref{cg:def:access-geometry}; on $\Gamma_A$, $\Hh<H_*-r_*/2$. Therefore, for a fixed $b>0$, all these paths satisfy $\Hh\leq H_*-b\delta$.

  The paths lie in the fixed compact set
  \begin{equation*}
    K:=\overline{\N}\cup\Psi([t_0,s_-]\times\{0\})\cup\Gamma_A\subset(A\cup B)^c.
  \end{equation*}
  Here $\overline{\N}$ is disjoint from $A\cup B$ by~Definition~\ref{cg:def:access-geometry}, and the other two pieces are disjoint from $A\cup B$ by their construction. Since $A\cup B$ is closed, $\operatorname{dist}(K,A\cup B)>0$, independently of $\delta$. The paths also have uniformly bounded length: $I$ and $Y$ are bounded, $\Phi$ is affine, $\Psi$ is $C^1$, and $\Gamma_A$ is a fixed polygonal path. The positive distance allows us to choose exterior cubes around the paths. Through the Dirichlet-energy identity~\eqref{cp:eq:kinetic-cs-identities}, the bound on $\Hh$ gives the factor $e^{-b\delta/(2\eps)}$ in~\eqref{cp:eq:kinetic-cs-access}; at $\delta=\delta_\eps$, it dominates the polynomial cost of the chain by~\eqref{eq:ek-defect}.

  \emph{Step 4: Chains of cubes.} Outside $O_q\times O_p$, the fixed part of the connecting path has positive distance from $A\cup B$, and the bridge part has fixed clearance from both $A$ and $B$. Local Lipschitz continuity of $\Hh$ therefore permits exterior neighborhoods of radius $c\delta$ around these curves on which $\Hh\leq H_*-b\delta$, after decreasing fixed $c,b>0$. Cover the paths constructed in Step 3 and $S_\delta^-$ by product cubes $Q_j$ of side comparable to $\delta$, whose slightly enlarged cubes $Q_j^+$ remain in the same exterior region. Choose $Q_0^+\subset O_q\times O_p^+$ of the same side, centered at the endpoint of the path, so that it overlaps its successor in volume at least $c\delta^{2d}$. Choose the cube centers from a lattice of spacing comparable to $\delta$ and use a fixed enlargement factor for $Q_j^+$. The mesh can be chosen small enough that consecutive cubes along each curve have the required overlap and the enlarged cubes stay in the exterior neighborhoods. Only lattice points in one fixed bounded set are needed, so the number of cubes is at most $M\leq C\delta^{-2d}$. Each target cube is joined to $Q_0$ by a chain of at most $M$ cubes, with consecutive enlarged cubes overlapping in volume at least $c\delta^{2d}$.

  Let $\mathcal U_\delta$ be the union of the enlarged cubes and $O_q\times O_p$, and put $E_\delta=\|\nabla_p h_\eps\|_{L^2(\mathcal U_\delta)}$. Let $m_j$ be the average of $h_\eps$ on $Q_j^+$. Since $\Lop_\eps h_\eps=0$ there, Lemma~\ref{cp:lem:kinetic-cs-local} gives, for a fixed $N_0\geq0$,
  \begin{equation*}
    e_j:=\|h_\eps-m_j\|_{L^2(Q_j^+)}\leq C\delta^{-N_0}\|\nabla_p h_\eps\|_{L^2(Q_j^+)}
    \leq C\delta^{-N_0}E_\delta\,.
  \end{equation*}
  The estimate in Step~2 gives $|m_0-1|\leq|Q_0^+|^{-1/2}\|h_\eps-1\|_{L^2(Q_0^+)}\leq C\delta^{-d}E_\delta$. For consecutive cubes, integrate $m_i-m_j=(m_i-h_\eps)+(h_\eps-m_j)$ over their overlap and apply Cauchy--Schwarz:
  \begin{equation*}
    |m_i-m_j|\leq|Q_i^+\cap Q_j^+|^{-1/2}(e_i+e_j)
    \leq C\delta^{-(N_0+d)}E_\delta\,.
  \end{equation*}
  Summing along a chain of at most $C\delta^{-2d}$ cubes gives $|m_j-1|\leq C\delta^{-(N_0+3d)}E_\delta$. Consequently,
  \begin{align*}
    \|h_\eps-1\|_{L^2(Q_j)}
     & \leq e_j+|Q_j|^{1/2}|m_j-1|
    \leq C\delta^{-(N_0+2d)}E_\delta\,,                                         \\
    \|h_\eps-1\|_{L^2(S_\delta^-)}^2
     & \leq\sum_{j:\,Q_j\cap S_\delta^-\ne\varnothing}\|h_\eps-1\|_{L^2(Q_j)}^2
    \leq C\delta^{-(2N_0+6d)}E_\delta^2\,.
  \end{align*}
  Throughout $\mathcal U_\delta$, including $O_q\times O_p$ for small $\delta$, the potential is at most $H_*-b\delta$. Hence
  \begin{equation*}
    E_\delta^2=\int_{\mathcal U_\delta}|\nabla_p h_\eps|^2\dd x
    \leq\frac{e^{(H_*-b\delta)/\eps}}{\gamma\eps}\,c_\eps\,.
  \end{equation*}
  This proves the left estimate with $N=N_0+3d$. For the right estimate, use the product meeting $B^\circ$, replace $h_\eps-1$ by $h_\eps$ (since $\zeta=1$ in $B^\circ$), use the right access portion and start the chain with $|m_0|\leq C\delta^{-d}E_\delta$. Every subsequent inequality is unchanged. All constants depend only on the fixed geometry, local coefficient bounds, and the starting sets in $A$ and $B$, and are independent of $h_\eps$ and $c_\eps/K_\eps$.
\end{proof}

\subsubsection{Proof of the capacity theorem}

\begin{proof}[Proof of Theorem~\ref{thm:ek-geometric-capacity}]
  \phantom{.}

  \emph{Step 1: Construction of the field $x_\eps$ and the lifting $u_\eps$.} Take a smooth nonincreasing $\vartheta:[0,\infty)\to[0,1]$, equal to one on $[0,1]$ and zero on $[2,\infty)$. Put
  \begin{align}
    \psi_\eps(s) & =\vartheta(g(s)/\delta_\eps)\,,                                                                         & L_\eps & =\int_I\psi_\eps(s)e^{-g(s)/\eps}\dd s\,,\notag \\
    f_\eps(s)    & =L_\eps^{-1}\int_s^{s_+}\psi_\eps(t)e^{-g(t)/\eps}\dd t\quad(s\in I)\,.\label{cp:eq:kinetic-cs-profile}
  \end{align}
  Extend $f_\eps$ by one and zero on the respective sides. Choose $\chi\in C_c^\infty(Y;[0,1])$ equal to one on $\{G\leq r_*/2\}$ and zero on $\{G\geq3r_*/4\}$. Define, with zero extension,
  \begin{equation}\label{cp:eq:kinetic-cs-field}
    x_\eps(\Phi(s,y))=\chi(y)f_\eps'(s)\nvec=-\frac{\chi(y)\psi_\eps(s)e^{-g(s)/\eps}}{L_\eps}\nvec\,,
  \end{equation}
  and use the admissible compact lifting
  \begin{equation}\label{cp:eq:kinetic-cs-lifting}
    u_\eps=\begin{cases}\phi_0(s)+\chi(y)(f_\eps(s)-\phi_0(s))\,,&x=\Phi(s,y)\in\N\,,\\ \zeta(x)\,,&x\notin\N\,.\end{cases}
  \end{equation}
  Convex profiles are locally Lipschitz. Thus $f_\eps$ and the lifting are locally $C^{1,1}$ (and $\zeta\in C^2_c$), so the second identity in \eqref{cp:eq:kinetic-cs-identities} applies to $u_\eps$. The lifting coincides with $\zeta$ in a neighborhood of the bridge boundary.

  Lemma~\ref{cg:lem:fixed-comparison}, applied on $I\times Y$ with $f=g+G$, and the tail estimate~\eqref{cg:eq:tilted-tail} at the threshold $\delta_\eps$, with $\delta_\eps/\eps\to\infty$, give
  \begin{equation}\label{cp:eq:kinetic-cs-norm}
    L_\eps/I_{g,\eps}\to1\,,\qquad \|x_\eps\|_{S_\gamma,\eps}^2:=\eps\int\rho_\eps x_\eps\cdot S_\gamma x_\eps\dd x=(1+o(1))K_\eps\,.
  \end{equation}
  Indeed, after $R$ is removed by~\eqref{cg:eq:fixed-comparison}, the ratio $\|x_\eps\|_{S_\gamma,\eps}^2/K_\eps$ is $(I_{g,\eps}/L_\eps)^2$ times the average of $\chi^2\psi_\eps^2$ under the product Gibbs measure. This function equals one on $\{g\leq\delta_\eps,\ G\leq r_*/2\}$, and~\eqref{cg:eq:tilted-tail} makes the complement negligible. The same estimates imply $I_{g,\eps}\geq c\eps$ and $Z_{G,\eps}\geq c\eps^{2d-1}$; these polynomial lower bounds suffice for all comparisons of exponential and polynomial factors below.

  The gradient of the lifting differs from the field only above the saddle height. In the bridge, the terms of $\nabla u_\eps-x_\eps$ are $(1-\chi)\phi_0'\nvec$ and $(f_\eps-\phi_0)\nabla\chi$, with $\chi$ pulled back by the chart, and their supports have $g\leq r_*/8$ and $G\geq r_*/2$. Since $\Hh\geq H_*-9g/8+7G/8$, and using \eqref{cg:eq:global-separation} outside the bridge, there is a fixed compact set $K_0$ such that
  \begin{equation}\label{cp:eq:kinetic-cs-remainder-support}
    \supp(\nabla u_\eps-x_\eps)\subset K_0\cap\{\Hh\geq H_*+r_*/4\}\,.
  \end{equation}
  Both $\nabla u_\eps-x_\eps$ and its first weak derivatives are bounded by a fixed power of $\eps^{-1}$. In particular $|f_\eps'|\leq L_\eps^{-1}\leq C\eps^{-1}$.

  \emph{Step 2: Pairing $\nabla h_\eps$ with the flux of $x_\eps$.} Set $\widetilde h_\eps=h_\eps\circ\Phi$. Define
  \begin{equation}\label{cp:eq:kinetic-cs-pairings}
    \begin{aligned}
      P_\eps & =-\eps\int h_\eps\,\diver(\rho_\eps M_\gamma x_\eps)\dd x\,,  \\
      Q_\eps & =-\eps\int h_\eps\,\diver(\rho_\eps M_\gamma^Tx_\eps)\dd x\,.
    \end{aligned}
  \end{equation}
  The vector fields are compactly supported and locally Lipschitz, so their weak divergences are integrable. These are the distributional pairings of $\nabla h_\eps$ with the two fields, with the derivatives acting on the fields.

  Since $M_\gamma \nvec=aw$ and $\rho_\eps\circ\Phi=e^{-(H_*-g+G+R)/\eps}$,
  \begin{equation*}
    (\rho_\eps M_\gamma x_\eps)\circ\Phi
    =-\frac{ae^{-H_*/\eps}}{L_\eps}\chi(y)\psi_\eps(s)e^{-(G(y)+R(s,y))/\eps}w\,.
  \end{equation*}
  Since $w=\partial_s\Phi$, the derivative $w\cdot\nabla$ is $\partial_s$ in the chart and annihilates $\chi(y)$. The weak product rule therefore gives
  \begin{equation*}
    \diver(\rho_\eps M_\gamma x_\eps)\circ\Phi
    =-\frac{ae^{-H_*/\eps}}{L_\eps}\chi e^{-(G+R)/\eps}
    \left(\psi_\eps'-\eps^{-1}\psi_\eps\partial_sR\right)\,.
  \end{equation*}
  Substituting in $P_\eps$ and using that the chart has determinant one, we obtain
  \begin{align}
    P_\eps={} & \frac{\eps ae^{-H_*/\eps}}{L_\eps}\int\chi\psi_\eps'e^{-(G+R)/\eps}\widetilde h_\eps\dd s\dd y\label{cp:eq:kinetic-cs-path-ibp} \\
              & -\frac{ae^{-H_*/\eps}}{L_\eps}\int\chi\psi_\eps e^{-(G+R)/\eps}\partial_sR\,\widetilde h_\eps\dd s\dd y\,.\notag
  \end{align}
  There are no endpoint terms, because $\psi_\eps$ vanishes near $s_\pm$. The factor $e^{g/\eps}$ of the weight cancels the factor $e^{-g/\eps}$ of the field, and the derivative falls on the cutoff and on $e^{-R/\eps}$. The second term is at most $ae^{-H_*/\eps}D_\eps/L_\eps$, which is $o(K_\eps)$ by~\eqref{eq:ek-defect} and $L_\eps\eqsim I_{g,\eps}$.

  In the first integral we replace the weight by its value on the section $s=0$. Write $F_\eps(s,y)=e^{-(G(y)+R(s,y))/\eps}$. For almost every $y$,
  \begin{equation}\label{cp:eq:kinetic-cs-weight-variation}
    |F_\eps(s,y)-F_\eps(0,y)|\leq\eps^{-1}\int_{[0,s]}F_\eps(t,y)|\partial_sR(t,y)|\dd t\,,
  \end{equation}
  where $[0,s]$ denotes the unoriented intervening segment; it stays in $\{g<2\delta_\eps\}$ for active $s$, by convexity. On the left $\psi_\eps'\geq0$, on the right $\psi_\eps'\leq0$, and each unsigned derivative has integral one. For almost every $y$, Fubini and the unit mass on the left give
  \begin{align*}
     & \int_{s<0}(\psi_\eps')_+(s)|F_\eps(s,y)-F_\eps(0,y)|\dd s                        \\
     & \quad\leq\eps^{-1}\int_{s<0}(\psi_\eps')_+(s)
    \int_{[s,0]}F_\eps(t,y)|\partial_sR(t,y)|\dd t\dd s                                 \\
     & \quad\leq\eps^{-1}\int_{\{g<2\delta_\eps\}}F_\eps(t,y)|\partial_sR(t,y)|\dd t\,.
  \end{align*}
  After multiplication by $\chi(y)\leq1$ and integration in $y$, the last bound is $D_\eps/\eps$, with $D_\eps$ as in \eqref{eq:ek-defect}. Hence
  \begin{equation}\label{cp:eq:kinetic-cs-path-mass}
    \int\chi(\psi_\eps')_+F_\eps\dd s\dd y=\int_Y\chi F_\eps(0,y)\dd y+O(D_\eps/\eps)=(1+o(1))Z_{G,\eps}\,;
  \end{equation}
  Lemma~\ref{cg:lem:fixed-comparison} with $f=G$ and $|R(0,y)|\leq\omega(G(y))$ gives $\int_YF_\eps(0,y)\dd y\eqsim Z_{G,\eps}$. Where $\chi\ne1$, $G\geq r_*/2$ and $|R(0,y)|\leq G/8$, so~\eqref{cg:eq:tilted-tail} with $\beta=1/8$ makes this part exponentially small relative to $Z_{G,\eps}$. Thus $\int_Y\chi F_\eps(0,y)\dd y\eqsim Z_{G,\eps}$. Finally $D_\eps/\eps=o(Z_{G,\eps})$ by~\eqref{eq:ek-defect}, giving~\eqref{cp:eq:kinetic-cs-path-mass}.

  It remains to replace $\widetilde h_\eps$ by one on the left part of $\{\psi_\eps'\ne0\}$ and by zero on the right. On $\{G<\eta_0\delta_\eps\}$ these sets lie, up to a null set, in the side layers of~\eqref{cp:eq:kinetic-cs-layers}. Because $g$ is locally Lipschitz, $\|\psi_\eps'\|_\infty\leq C\delta_\eps^{-1}$. On these layers $|R|\leq\omega(2\delta_\eps)+\omega(\eta_0\delta_\eps)=o(\delta_\eps)$, since $\omega$ is nondecreasing and $\omega(t)=o(t)$, so $F_\eps\leq\exp(o(\delta_\eps)/\eps)$. For all sufficiently small $\eps$, $\delta_\eps\leq\delta_1$, so Lemma~\ref{cp:lem:kinetic-cs-access} applies with $\delta=\delta_\eps$ and constants independent of $\eps$. Cauchy--Schwarz in volume and the chain estimate~\eqref{cp:eq:kinetic-cs-access} therefore bound the error, including the first prefactor in~\eqref{cp:eq:kinetic-cs-path-ibp}, by
  \begin{equation*}
    \frac{C\eps e^{-H_*/\eps}}{L_\eps}\delta_\eps^{-N-1}\eps^{-1/2}e^{(H_*-b\delta_\eps)/(2\eps)+o(\delta_\eps)/\eps}\sqrt{c_\eps}\,.
  \end{equation*}
  By the definition of $K_\eps$, this is $\sqrt{K_\eps c_\eps}$ times the coefficient
  \begin{equation*}
    \frac{C\delta_\eps^{-N-1}}{L_\eps}\sqrt{\frac{I_{g,\eps}}{aZ_{G,\eps}}}\exp\!\left(-\frac{b\delta_\eps}{2\eps}+\frac{o(\delta_\eps)}{\eps}\right)\,.
  \end{equation*}
  Here $I_{g,\eps}\leq|I|$, while $Z_{G,\eps}$ and $L_\eps$ have polynomial lower bounds. Also $\delta_\eps>\eps$ eventually, and $o(\delta_\eps)$ can be absorbed into $b\delta_\eps/4$. Hence the error is at most
  \begin{equation}\label{cp:eq:kinetic-cs-path-access-error}
    C\eps^{-N'}\exp(-b\delta_\eps/(4\eps))\sqrt{K_\eps c_\eps}=o(1)\sqrt{K_\eps c_\eps}
  \end{equation}
  for a fixed $N'$; the coefficient tends to zero by the first condition in~\eqref{eq:ek-defect}.

  On $\{G\geq\eta_0\delta_\eps\}$ we use only $|\widetilde h_\eps-1|,|\widetilde h_\eps|\leq1$. Since $\omega$ is nondecreasing and $\omega(G)\leq G/8$, the estimate $|R|\leq\omega(2\delta_\eps)+G/8$ gives
  \begin{equation*}
    \int_{\{G\geq\eta_0\delta_\eps\}}e^{-(G+R)/\eps}\dd y\leq e^{\omega(2\delta_\eps)/\eps}e^{-3\eta_0\delta_\eps/(8\eps)}\int_Ye^{-G/(2\eps)}\dd y\,.
  \end{equation*}
  The last integral divided by $Z_{G,\eps}$ is at most $C\eps^{-(2d-1)}$, and integrating $|\psi_\eps'|$ contributes at most two. Eventually $\omega(2\delta_\eps)\le\eta_0\delta_\eps/8$, so this part of the error is at most $C\eps^{-(2d-1)}e^{-\eta_0\delta_\eps/(4\eps)}K_\eps$, which is $o(K_\eps)$ by the first condition in~\eqref{eq:ek-defect}. Combining these estimates with \eqref{cp:eq:kinetic-cs-path-mass} proves
  \begin{equation}\label{cp:eq:kinetic-cs-P}
    P_\eps=K_\eps+o(K_\eps)+o(1)\sqrt{K_\eps c_\eps}\,.
  \end{equation}

  \emph{Step 3: Pairing $x_\eps$ with the current of $h_\eps$.} By the second identity in \eqref{cp:eq:kinetic-cs-identities} for $u_\eps$,
  \begin{equation*}
    Q_\eps-c_\eps=\eps\int h_\eps\,\diver\bigl(\rho_\eps M_\gamma^T(\nabla u_\eps-x_\eps)\bigr)\dd x\,.
  \end{equation*}
  All derivatives in this expression fall on known coefficients, and the integrand is supported on a compact set disjoint from $A\cup B$. Since $0\leq h_\eps\leq1$, \eqref{cp:eq:kinetic-cs-remainder-support} and local boundedness of $\nabla\Hh$ show that
  \begin{equation}\label{cp:eq:kinetic-cs-Q}
    \begin{aligned}
      |Q_\eps-c_\eps| & \leq\int_{K_0}\rho_\eps\Bigl[\eps\bigl|\diver\bigl(M_\gamma^T(\nabla u_\eps-x_\eps)\bigr)\bigr| \\
                      & \hspace{5em}+\bigl|\nabla\Hh\cdot M_\gamma^T(\nabla u_\eps-x_\eps)\bigr|\Bigr]\dd x             \\
                      & \leq C\eps^{-N_2}e^{-(H_*+r_*/4)/\eps}=o(K_\eps)\,.
    \end{aligned}
  \end{equation}
  The estimates $Z_{G,\eps}\geq c\eps^{2d-1}$ and $I_{g,\eps}\leq|I|$ give $K_\eps\geq c\eps^{2d}e^{-H_*/\eps}$. Dividing~\eqref{cp:eq:kinetic-cs-Q} by this lower bound gives $|Q_\eps-c_\eps|/K_\eps\leq C\eps^{-N_2-2d}e^{-r_*/(4\eps)}\to0$.

  \emph{Step 4: Identification with $\mathcal G^{\mathrm D}_\eps(A,B)$ and approximating the capacity.} Adding the weak pairings before estimating them gives
  \begin{align*}
    P_\eps+Q_\eps & =-2\eps\int h_\eps\,\diver(\rho_\eps S_\gamma x_\eps)\dd x      \\
                  & =2\gamma\eps\int\rho_\eps(x_\eps)_p\cdot\nabla_p h_\eps\dd x\,.
  \end{align*}
  The first equality is the weak form of~\eqref{cp:eq:kinetic-cs-cancellation}, and the second uses $\nabla_p h_\eps\in L^2(\mu_\eps)$ from~Theorem~\ref{ca:thm:energy}. Since $x_\eps$ is parallel to $\nvec$, \eqref{cp:eq:kinetic-cs-degenerate-CS} and Cauchy--Schwarz in $L^2(\mu_\eps)$, followed by \eqref{cp:eq:kinetic-cs-norm}, \eqref{cp:eq:kinetic-cs-P}, and \eqref{cp:eq:kinetic-cs-Q}, yields
  \begin{equation*}
    c_\eps+K_\eps\leq(2+o(1))\sqrt{K_\eps c_\eps}+o(K_\eps)\,.
  \end{equation*}
  Dividing by $K_\eps$ gives $(t_\eps-1)^2\leq o(1)(1+t_\eps)$ for $t_\eps=\sqrt{c_\eps/K_\eps}$. Hence $t_\eps\to1$, i.e., $c_\eps\eqsim K_\eps$.

  By~Proposition~\ref{cg:prop:global-geometry},
  \begin{equation*}
    d_{\eps,P}(A,B)\eqsim e^{H_*/\eps}I_{g,\eps}\,,\qquad V_{\eps,P}(A,B)\eqsim e^{-H_*/\eps}Z_{G,\eps}\,.
  \end{equation*}
  Substituting these expressions into $K_\eps$ proves Theorem~\ref{thm:ek-geometric-capacity}.
\end{proof}

\section{Eyring--Kramers formula and examples}\label{sec:ek-applications}

The averaging identity~\eqref{eq:ek-averaging} and relative exponential leveling (Theorem~\ref{thm:poisson-flatness}) near $x_a$ now give the mean hitting time asymptotically as the Gibbs measure of the starting well divided by $c_\eps$. The examples after the proof evaluate this ratio for quadratic and power-law wells and for the two saddle geometries.

\subsection{Proof of the Eyring--Kramers formula}\label{sec:ek-proof}

We combine capacity averaging (Proposition~\ref{lem:ek-averaging}), the Gibbs measure of the well (Theorem~\ref{thm:well-mass}) and relative exponential leveling (Theorem~\ref{thm:poisson-flatness}) with either capacity theorem (Theorem~\ref{sh:thm:capacity} or
Theorem~\ref{thm:ek-geometric-capacity}), as in the proof of~\cite[Theorem~2.6]{LRS}.

\begin{proof}[Proof of Theorems~\ref{thm:ek-cusp} and~\ref{thm:ek-diffusive}]
  The neighborhood $V_0$ in~Theorems~\ref{thm:ek-cusp}, \ref{thm:ek-diffusive} and~\ref{thm:ek-separable} comes from relative exponential leveling (Theorem~\ref{thm:poisson-flatness}), applied with $x_0=x_a$ on the open set $\R^{2d}\setminus B$. Indeed, choose the radius $\varrho$, levels $b_1<b_2<b_3$, cube $Q_0$ and neighborhood $V_0$ as in~Theorem~\ref{thm:poisson-flatness}, with $Q_0$ and $V_0$ in the roles of $Q$ and $V$ there: a closed ball $\overline B_{2d}(x_a,\varrho)$, disjoint from $B$, on which $x_a$ is the unique minimum of $\Hh$; levels between $\Hh(x_a)$ and the minimum of $\Hh$ on its boundary sphere; an open product cube $Q_0$ centered at $x_a$ with $\overline{Q_0}\subset\{\Hh<b_1\}$; and an open neighborhood $V_0$ of $x_a$ with $\overline{V_0}\subset Q_0$. Let $\Delta_0=b_1-\sup_{Q_0}\Hh>0$ be the positive difference $\Delta$ of~\eqref{eq:poisson-gap} for $Q_0$.

  Now, since the ball $\overline B_{2d}(x_a,\varrho)$ is disjoint from $B$, \eqref{eq:ek-poisson-global} allows the application of Theorem~\ref{thm:poisson-flatness}, which gives, for every fixed $0<c<\Delta_0/4$, the existence of some constant $C_{c}$ and some $\eps\in(0,\eps_{c})$ (the same constants as in~\eqref{eq:poisson-flatness-exponential}) such that $T_\eps(x_a)>0$ and
    \begin{equation}\label{eq:ek-uniform}
    \sup_{x\in V_0}\left|\frac{T_\eps(x)}{T_\eps(x_a)}-1\right|
    \le C_{c}e^{-c/\eps}\qquad(0<\eps<\eps_{c}),
  \end{equation}

  In particular, $A\subset V_0$ implies that the bound also satisfies for points in the boundary of $A$:
  \begin{equation*}
    \sup_{x\in\partial A}\left|\frac{T_\eps(x)}{T_\eps(x_a)}-1\right|
    \le C_{c}e^{-c/\eps}\quad(0<\eps<\eps_{c}),\qquad T_\eps(x_a)>0.
  \end{equation*}
  The measure $\eta_{A,\eps}$ is nonnegative. Therefore \eqref{eq:ek-source-mass} and \eqref{eq:ek-averaging} give
  \begin{equation}\label{eq:ek-average-to-center}
    \int h_\eps^*\dd\mu_\eps
    =T_\eps(x_a)c_\eps\,[1+O(e^{-c/\eps})].
  \end{equation}
  At a cusp saddle, Corollary~\ref{sh:cor:linear} gives $c_\eps\eqsim\mathcal G^{\mathrm C}_\eps(A,B)$. At a diffusive saddle, Theorem~\ref{thm:ek-geometric-capacity} gives $c_\eps\eqsim\mathcal G^{\mathrm D}_\eps(A,B)$. In particular the geometric capacity is positive and finite for all sufficiently small $\eps$. Insert Theorem~\ref{thm:well-mass} and the chosen capacity asymptotic into~\eqref{eq:ek-average-to-center} to obtain~\eqref{eq:ek-cusp-time} at a cusp saddle and~\eqref{eq:ek-diffusive-time} at a diffusive saddle.
\end{proof}

\begin{remark}\label{rem:ek-uniform}
  Combining~\eqref{eq:ek-uniform} with the asymptotic at $x_a$ shows that~\eqref{eq:ek-cusp-time} and~\eqref{eq:ek-diffusive-time} also hold uniformly for $x\in V_0$ in place of $x_a$, with the exponentially small relative variation of~\eqref{eq:ek-uniform}.
\end{remark}

At a separable cusp saddle the gradient bounds of~Assumption~\ref{sh:ass:force} are not needed, and we get the following result.

\begin{theorem}[Eyring--Kramers formula at separable cusp saddles]\label{thm:ek-separable}
  Let Assumptions~\ref{sh:ass:geometry}, \ref{sh:ass:separation} and~\ref{sh:ass:sharp} hold, and let $\widetilde R$ of~\eqref{sh:eq:mixed-remainder} vanish on $(-a_0,a_0)\times Y_0$. Then there is a neighborhood $V_0$ of $x_a$, depending only on $U$ and $B$, such that if $A\subset V_0$, then~\eqref{eq:ek-cusp-time} holds for every small enough $r>0$.
\end{theorem}
\begin{proof}
  The proof of~Theorem~\ref{thm:ek-cusp} applies verbatim, with Corollary~\ref{sh:cor:split} in place of Corollary~\ref{sh:cor:linear}.
\end{proof}

\subsection{Gibbs measure of the starting well}

The common numerator in~\eqref{eq:ek-cusp-time} and~\eqref{eq:ek-diffusive-time} depends on $U$ near $q_a$. We evaluate it for quadratic and power-law expansions. We write $\mathcal G^\star_\eps(A,B)$ for $\mathcal G^{\mathrm C}_\eps(A,B)$ under the hypotheses of Theorem~\ref{thm:ek-cusp} or~\ref{thm:ek-separable}, and for $\mathcal G^{\mathrm D}_\eps(A,B)$ under those of Theorem~\ref{thm:ek-diffusive}.

\begin{corollary}\label{cor:ek-quadratic}
  Under the hypotheses of one of~Theorems~\ref{thm:ek-cusp}, \ref{thm:ek-separable} and~\ref{thm:ek-diffusive}, suppose~\eqref{eq:quadratic-minima}, i.e.
  \begin{equation*}
    U(q_a+z)=U(q_a)+\frac{1}{2} z^TQ_az+o(|z|^2)\quad(z\to0),\qquad Q_a=Q_a^T>0.
  \end{equation*} Then
  \begin{equation}\label{eq:ek-quadratic}
    T_\eps(x_a)\eqsim
    \frac{(2\pi\eps)^d e^{-U(q_a)/\eps}}
    {\sqrt{\det Q_a}\,\mathcal G^{\star}_\eps(A,B)}\,.
  \end{equation}
  Under the hypotheses of~Theorem~\ref{thm:ek-diffusive}, this is equivalently
  \begin{equation}\label{sh:eq:quadratic-drift}
    T_\eps(x_a)\eqsim
    \frac{(2\pi\eps)^d e^{-U(q_a)/\eps}}{\sqrt{\det Q_a}}
    \frac{d_{\eps,P}(A,B)}{\eps a e^{H_*/\eps}V_{\eps,P}(A,B)}\,.
  \end{equation}
\end{corollary}
\begin{proof}
  Using \eqref{eq:laplace-mass}, obtained in the proof of~Corollary~\ref{thm:mass}, along with the corresponding hypotheses of one of Theorems~\ref{thm:ek-cusp}, \ref{thm:ek-separable} and~\ref{thm:ek-diffusive} we get \eqref{eq:ek-quadratic}. We get \eqref{sh:eq:quadratic-drift} by substituting~\eqref{eq:geometric-capacity} into~\eqref{eq:ek-quadratic}.
\end{proof}

\begin{corollary}\label{cor:ek-power}
  Under the hypotheses of one of~Theorems~\ref{thm:ek-cusp}, \ref{thm:ek-separable} and~\ref{thm:ek-diffusive}, suppose that
  \begin{equation*}
    U(q_a+y)=U(q_a)+\sum_{j=1}^d c_j|y_j|^{\beta_j}+o\Bigl(\sum_{j=1}^d|y_j|^{\beta_j}\Bigr)
    \quad(y\to0),\qquad c_j>0,\quad\beta_j\ge1.
  \end{equation*}
  Put $\sigma=\sum_j\beta_j^{-1}$ and
  \begin{equation*}
    \kappa_a=\prod_{j=1}^d2\Gamma(1+\beta_j^{-1})c_j^{-1/\beta_j}.
  \end{equation*}
  Then
  \begin{equation}\label{eq:ek-power}
    T_\eps(x_a)\eqsim
    \frac{(2\pi)^{d/2}\kappa_a\eps^{d/2+\sigma}e^{-U(q_a)/\eps}}
    {\mathcal G^{\star}_\eps(A,B)}\,.
  \end{equation}
\end{corollary}
\begin{proof}
  Write $\Phi_a(y)=\sum_jc_j|y_j|^{\beta_j}$. By the expansion, there is some $\delta>0$ such that, for all $|y|<\delta$, $U(q_a+y)-U(q_a)\geq\tfrac12\Phi_a(y)$. Since~\eqref{eq:ek-cusp-time} and~\eqref{eq:ek-diffusive-time} hold for every sufficiently small fixed $r>0$, we may take $r<\delta$. Substitute $y_j=\eps^{1/\beta_j}z_j$, so that $\dd y=\eps^\sigma\dd z$ and $\Phi_a(y)=\eps\Phi_a(z)$.
  Writing $y_\eps(z)=(\eps^{1/\beta_j}z_j)_{j=1}^d$, the change of variables $q=q_a+y_\eps(z)$ gives
  \begin{equation*}
    \int_{B_d(q_a,r)}e^{-U(q)/\eps}\dd q
    =\eps^\sigma e^{-U(q_a)/\eps}
    \int_{|y_\eps(z)|<r}
    e^{\left(-{U(q_a+y_\eps(z))-U(q_a)}\right)/\eps}\dd z\,.
  \end{equation*}

  For each fixed $z$, $y_\eps(z)\to0$ as $\eps\to0$, so $|y_\eps(z)|<r$ for all sufficiently small $\eps$. Hence, the previous integral has the same value as the integral over all $z\in\R^d$ for all sufficiently small $\eps$. By the lower bound on $U(q_a+y)-U(q_a)$, the integrand is bounded by $e^{-\Phi_a(z)/2}$. Additionally, by $\Phi_a(y_\eps(z))=\eps\Phi_a(z)$, $U(q_a+y_\eps(z))-U(q_a)-\Phi_a(y_\eps(z))=o(\eps)$. Therefore, by dominated convergence,
  \begin{equation*}
    \int_{|y_\eps(z)|<r}
    e^{\left(-{U(q_a+y_\eps(z))-U(q_a)}\right)/\eps}\dd z
    \longrightarrow\int_{\R^d}e^{-\Phi_a(z)}\dd z
    =\prod_{j=1}^d\int_\R e^{-c_j|t|^{\beta_j}}\dd t
    =\kappa_a\,.
  \end{equation*}
  Thus the common numerator of~\eqref{eq:ek-cusp-time} and~\eqref{eq:ek-diffusive-time} is asymptotic to $(2\pi)^{d/2}\kappa_a\eps^{d/2+\sigma}e^{-U(q_a)/\eps}$, and these asymptotics give~\eqref{eq:ek-power}.
\end{proof}

For $\beta_j=1$, the well has a corner in the corresponding direction; for $\beta_j>2$ it is flatter than quadratic. The power of $\eps$ in the Gibbs measure of the starting well changes accordingly. The geometric hypotheses at the saddle must still be checked independently for $U$.

\subsection{Cusp profiles and examples}\label{sh:subsec:examples}

For a separable saddle, profiles such as $g(q_1)=q_1^2\log(1/|q_1|)$ and $g(q_1)=q_1^2\log\log(e^e/|q_1|)$, restricted to a sufficiently short interval and defined to be zero at the origin, are convex and satisfy~\eqref{sh:eq:sharp}. Their second derivatives are positive near zero, and their first derivatives tend to zero at zero. They are therefore finite convex profiles across zero as well. Both are covered by~Corollary~\ref{sh:cor:split} and~Theorem~\ref{thm:ek-separable}, although $\int_0^\delta1/\sqrt{g(q_1)}\dd q_1=\infty$.

For quadratic transverse and starting wells, the cusp case gives an explicit mean hitting time.

\begin{corollary}\label{sh:cor:cusp-time}
  Assume the hypotheses of~Theorem~\ref{thm:ek-separable}, where~Assumption~\ref{sh:ass:geometry} holds with $G(q')=\frac12q'^TQ_\perp q'$ and $R=0$, that is,
  \begin{equation*}
    U(q_1,q')=H_*-g(q_1)+\tfrac12q'^TQ_\perp q'\quad\text{on }(-a_0,a_0)\times Y_0,\qquad Q_\perp=Q_\perp^T>0,
  \end{equation*}
  where for $d=1$ the term in $q'$ is absent and $\det Q_\perp=1$, and suppose~\eqref{eq:quadratic-minima}. Then
  \begin{equation}\label{sh:eq:cusp-time}
    T_\eps(x_a)\eqsim2\pi\sqrt{\frac{\det Q_\perp}{\det Q_a}}\,
    e^{(H_*-U(q_a))/\eps}.
  \end{equation}
\end{corollary}
\begin{proof}
  Here $R=0$ and $G(q')=\frac12q'^TQ_\perp q'$, so~Corollary~\ref{sh:cor:split} gives~\eqref{sh:eq:result}. For $d=1$, by our assumptions on $U$, $Y=\{0\}$ and the integral over $Y$ of~\eqref{sh:eq:result} is one. For $d\geq2$, by~\eqref{cg:eq:tilted-tail} with $K=\R^{d-1}$, $\beta=0$ and $f=G$, we have
  \begin{equation*}
    \int_{\{G>r_*\} }e^{-G/\eps}\dd q'\leq e^{-r_*/(4\eps)}\int_{\R^{d-1}}e^{-G/(4\eps)}\dd q'=e^{-r_*/(4\eps)}2^{d-1}\int_{\R^{d-1}}e^{-G/\eps}\dd u\,.
  \end{equation*}
  where in the last equality we did the change of variables $q'=2u$ and used that $G(2u)=4G(u)$ by its definition. Now, since the set $Y=\{G<r_*\}$ is a fixed set, we have that the integral of $e^{-G/\eps}$ over $\{G>r_*\}$ is exponentially small compared to the integral over $\R^{d-1}$. Moreover, since $Y$ is an ellipsoid (hence convex), the set $\{G=r_*\}$ has measure zero and the integral of $e^{-G/\eps}$ over $Y$ is asymptotically equivalent to the integral over $\R^{d-1}$. Therefore, by doing the change of variables $z=\eps^{-1/2}Q_\perp^{1/2}q'$, we have that $G(q'(z))/\eps=|z|^2/2$, and
  \begin{equation*}
    \int_Ye^{-G/\eps}\dd q'\eqsim \int_{\R^{d-1}}e^{-G(q')/\eps}\dd q'=\frac{\eps^{(d-1)/2}}{\sqrt{\det Q_\perp}}\left(\int_\R e^{-t^2/2}\dd t\right)^{d-1}=\frac{(2\pi\eps)^{(d-1)/2}}{\sqrt{\det Q_\perp}}
  \end{equation*}
  Hence
  \begin{equation*}
    \mathcal G^{\mathrm C}_\eps(A,B)\eqsim\frac{\eps(2\pi\eps)^{d-1}}{\sqrt{\det Q_\perp}}e^{-H_*/\eps}.
  \end{equation*}
  and we can plug it into Corollary~\ref{cor:ek-quadratic} to get~\eqref{sh:eq:cusp-time}. Since $\det Q_\perp=1$ for $d=1$, the formula holds in that case as well.
\end{proof}

The prefactor in~\eqref{sh:eq:cusp-time} depends neither on $\eps$ nor on the friction $\gamma$ or the cusp profile $g$. It is also the limit of the quadratic-saddle prefactor in~\eqref{eq:ek-quadratic-time} as the unstable eigenvalue $\lambda_1$ tends to infinity: for a quadratic saddle with the same transverse Hessian $Q_\perp$, one has $|\det A_*|=\lambda_1\det Q_\perp$, and $\mu/\sqrt{\lambda_1}\to1$, with $A_*$, $\lambda_1$ and $\mu$ as in~\eqref{eq:ek-quadratic-expansion} and~\eqref{eq:ek-quadratic-rate}. The two formulas are compared after taking $\eps\downarrow0$ with $\lambda_1$ fixed; the asymptotics need not be uniform in $\lambda_1$.

\subsubsection{Power-law profiles and force bounds}\label{sh:subsec:power-force}

In the notation of~Assumption~\ref{sh:ass:force-general}, with $D(\delta)=\int_0^\delta\sqrt{f(t)}\dd t$ as in~Section~\ref{sh:subsec:assumptions}, suppose $f(t)\approx t^r$ with $1\leq r<2$, $F(t)\leq Ct^{e_F}$, $J(t)\leq Ct^{e_J}$, and choose $k(t)=t^\nu$. Then $D(\delta)\approx\delta^{1+r/2}$, and~Assumption~\ref{sh:ass:force-general} holds whenever
\begin{equation*}
  e_F>r/2,\qquad \nu>1+r/2,\qquad b\nu>r/2,\qquad
  \nu<2e_J+1-r/2,\qquad b>1-1/r.
\end{equation*}
The exit condition~\eqref{sh:eq:exit-condition} reads $\delta^\nu,\delta^{1+e_F},\delta^{1+b\nu}=o(\delta^{1+r/2})$. We verify the conditions of~Lemma~\ref{sh:lem:force-split}. The first expression in~\eqref{sh:eq:long-split} is bounded by $C\delta^{e_F-r/2}+CC_R\delta^{b\nu-r/2}$, and the integrand in the first condition of~\eqref{sh:eq:trans-split} is bounded by $Ct^{2e_J-r/2-\nu}$. These strict inequalities ensure all stated integrals are finite. For the second condition in~\eqref{sh:eq:long-split}, scaling $t=\eps^{1/r}u$ gives
\begin{equation*}
  C_R\eps^b\int_0^\delta\frac{\dd t}{\eps+f(t)}\leq
  \begin{cases}C C_R\eps^{b+1/r-1},             & 1<r<2, \\
             C C_R\eps^b\log(1+C\delta/\eps), & r=1,
  \end{cases}
\end{equation*}
which tends to zero by the last condition (at $r=1$ it reads $b>0$).
Finally the integrand $\eps/(\sqrt{\eps+f}(\eps+k))$ in the second condition of~\eqref{sh:eq:trans-split} tends to zero at each positive $t$ and is dominated by $C t^{-r/2}$, since $\eps/(\eps+k)\leq1$; dominated convergence proves that condition.

\subsubsection{A coupled logarithmic profile}\label{sh:subsec:coupled-log}

Let $f(t)=t^2(\log(1/t))^\alpha$ on a sufficiently short interval, where $\alpha>2$, and write $L=\log(1/\delta)$. The substitution $u=\log(1/t)$ gives
\begin{equation*}
  D(\delta)\approx\delta^2L^{\alpha/2},\qquad
  \int_0^\delta\frac{\dd t}{\sqrt{f(t)}}=\frac{2L^{1-\alpha/2}}{\alpha-2},\qquad
  \frac{f(\delta)}{D(\delta)}\int_0^\delta\frac{t}{f(t)}\dd t\approx L^{1-\alpha/2}\longrightarrow0.
\end{equation*}
Here $f(t)/t^2=(\log(1/t))^\alpha$ is nonincreasing, and~\eqref{sh:eq:force-profile} holds exactly when $\alpha>2$. Thus, for $\alpha>2$,~Assumption~\ref{sh:ass:force} holds for every remainder satisfying~Assumptions~\ref{sh:ass:geometry} and \ref{sh:ass:separation} whose gradients satisfy~\eqref{sh:eq:linear-force}. For example, if $d\geq2$, it holds locally for $G(q')=|q'|^2/2$ and $R(q_1,q')=\ell q_1q_2$ with fixed $\ell$, whenever a global extension satisfies~Assumption~\ref{sh:ass:separation}. Here $\widetilde R=R$, $|\partial_{q_1}\widetilde R|=|\ell q_2|\leq\sqrt2|\ell|\sqrt{G(q')}$ and $|\nabla_{q'}\widetilde R|=|\ell q_1|$, which are the gradient bounds~\eqref{sh:eq:linear-force}. For the value bound in~\eqref{sh:eq:split},
\begin{equation*}
  \frac{|\ell q_1q_2|}{g(q_1)+G(q')}\leq C_\ell\frac{|q_1|}{\sqrt{g(q_1)}}\longrightarrow0
  \quad\text{as }g(q_1)+G(q')\downarrow0.
\end{equation*}
The left quotient is taken as zero when its numerator and denominator both vanish, and the right quotient is taken as zero at $q_1=0$. Let $\eta(u)$ be the supremum of that quotient on $0<g+G\leq u$, within the cylinder $(-a_0,a_0)\times Y_0$ of~Assumption~\ref{sh:ass:geometry}. Then $\eta$ is nondecreasing and tends to zero. The choice $\omega(t)=2t\eta(2t)$ gives $|R|\leq\omega(g)+\omega(G)$ on a sufficiently small cylinder: apply the quotient bound with $u=2\max\{g,G\}$.

The restriction $\alpha>2$ in this coupled example belongs to the profile condition~\eqref{sh:eq:force-profile} of~Assumption~\ref{sh:ass:force}, not to the definition of a cusp saddle. For a separable model every $\alpha>0$ is covered. For a coupled remainder, the result requires~Assumption~\ref{sh:ass:force} in addition to the value bound and~\eqref{sh:eq:sharp}.

In dimension one, the potential $U(q)=(|q|-1)^2=1-2|q|+q^2$ satisfies~\eqref{eq:confinement}, and its only local minima are $q_a=-1$ and $q_b=1$. Assumption~\ref{sh:ass:geometry} holds with $H_*=1$, $a_0=1$, $g(q_1)=2|q_1|$, $R(q_1)=q_1^2$ and $\omega(t)=t^2/4$, and Assumption~\ref{sh:ass:separation} holds with $O_*=(-\infty,0)$. For Assumption~\ref{sh:ass:force}, note that $g(\sigma t)/t^2=2/t$ is nonincreasing, that $1/\sqrt{2t}$ is integrable at zero, and that $\widetilde R=R$ has $|\partial_{q_1}\widetilde R|=2|q_1|$. By~\eqref{sh:eq:result}, $c_\eps\eqsim\eps e^{-1/\eps}$, and Corollary~\ref{cor:ek-quadratic} with $Q_a=2$ gives $T_\eps(x_a)\eqsim\sqrt2\,\pi e^{1/\eps}$. This is~\eqref{sh:eq:cusp-time} with $\det Q_\perp=1$, although $R\neq0$.

\subsection{Diffusive saddle examples}\label{sec:ek-examples}

We give a power criterion for~Assumption~\ref{ass:ek-defect}, show that a value bound alone does not suffice, and verify the local hypotheses at quadratic, quartic and degenerate power saddles and in one global example.

\subsubsection{Verifying the derivative condition}

The following criterion verifies the derivative condition by powers of the two saddle profiles.

\begin{lemma}\label{lem:ek-defect-powers}
  Assume Assumption~\ref{ass:ek-profiles}, and use the fixed bridge \eqref{eq:ek-neck}. Suppose there are $\ell\geq1$, $c>0$ and $h>0$ such that $[-h,h]\subset I$ and $g(s)\geq c|s|^\ell$ for $|s|\leq h$. Suppose also that, a.e. on $I\times Y$,
  \begin{equation}\label{eq:ek-defect-powers}
    R\geq-\theta G-Cg^\kappa,
    \qquad
    |\partial_sR|\leq C\sum_{j=1}^J |s|^{r_j}G^{\nu_j},
  \end{equation}
  where $C<\infty$, $0\leq\theta<1$, $\kappa>1$, $J<\infty$, and $r_j,\nu_j\geq0$. If $\sigma\in(0,1)$ satisfies
  \begin{equation}\label{eq:ek-defect-powers-exponents}
    \sigma\kappa>1,
    \qquad \frac{\sigma(r_j+1)}{\ell}+\nu_j>1\quad(1\leq j\leq J),
  \end{equation}
  then Assumption~\ref{ass:ek-defect} holds with $\delta_\eps=\eps^\sigma$. Powers with exponent zero are understood to be one, including at zero.
\end{lemma}
\begin{proof}
  All constants below depend only on the fixed profiles, bridge and constants in the hypotheses. By convexity and $g(0)=0$, $g(s)\geq\min\{g(h),g(-h)\}\geq ch^\ell$ on $I\setminus(-h,h)$. For sufficiently small $\delta>0$, the active interval $S_\delta=\{s\in I:g(s)<2\delta\}$ is therefore contained in $(-h,h)$, and
  \begin{equation}\label{eq:ek-defect-active-length}
    S_\delta\subset\{|s|<(2\delta/c)^{1/\ell}\},
    \qquad
    \int_{S_\delta}|s|^r\dd s\leq C_r\delta^{(r+1)/\ell}\quad(r\geq0).
  \end{equation}

  Put $\bar\theta=1-\theta>0$. For every $\nu\geq0$, the elementary bound $u^\nu e^{-\bar\theta u}\leq C_{\nu,\bar\theta}e^{-\bar\theta u/2}$ for $u\geq0$, followed by Lemma~\ref{cg:lem:convex-scaling} on the same set $Y$, gives
  \begin{equation}\label{eq:ek-defect-convex-moment}
    \frac{\int_YG^\nu e^{-\bar\theta G/\eps}\dd y}{Z_{G,\eps}}
    \leq C_{\nu,\bar\theta}\eps^\nu
    \frac{\int_Ye^{-\bar\theta G/(2\eps)}\dd y}{\int_Ye^{-G/\eps}\dd y}
    \leq C'_{\nu,\bar\theta}\eps^\nu.
  \end{equation}
  The last ratio in~\eqref{eq:ek-defect-convex-moment} is at most $(2/\bar\theta)^{2d-1}$ by~Lemma~\ref{cg:lem:convex-scaling} with $c=\bar\theta/2$.

  On $S_\delta\times Y$, the lower bound for $R$ yields
  \begin{equation*}
    e^{-(G+R)/\eps}\leq
    e^{C(2\delta)^\kappa/\eps}e^{-\bar\theta G/\eps}.
  \end{equation*}
  Tonelli's theorem, \eqref{eq:ek-defect-active-length} and \eqref{eq:ek-defect-convex-moment}, and the derivative bound give
  \begin{equation}\label{eq:ek-defect-power-estimate}
    \frac{D_\eps}{\eps Z_{G,\eps}}
    \leq C e^{C'\delta^\kappa/\eps}
    \sum_{j=1}^J\delta^{(r_j+1)/\ell}\eps^{\nu_j-1}.
  \end{equation}
  With $\delta=\eps^\sigma$, the exponential factor tends to one and every term tends to zero by \eqref{eq:ek-defect-powers-exponents}. Finally,
  $\eps^\sigma/(\eps\log(1/\eps))\to\infty$ since $\sigma<1$. This proves both conditions in Assumption~\ref{ass:ek-defect}.
\end{proof}

For finitely many derivative terms, such an exponent $\sigma$ exists precisely when
\begin{equation*}
  \frac{r_j+1}{\ell}+\nu_j>1\quad(1\leq j\leq J),
\end{equation*}
provided $\kappa>1$. Indeed, one may choose any $\sigma\in(0,1)$ larger than $1/\kappa$ and all the numbers $\ell(1-\nu_j)/(r_j+1)$. Thus a flatter unstable profile requires either a higher longitudinal power in the derivative or a higher transverse power.

The distinction between value control and derivative control is already visible in a scalar calculation. Set $g(s)=s^2$ and
\begin{equation*}
  r(s)=\tfrac14s^4\sin(s^{-2})\quad(s\ne0),\qquad r(0)=0.
\end{equation*}
This function is locally Lipschitz and $|r(s)|\leq g(s)^2/4$, but its derivative violates~Assumption~\ref{ass:ek-defect}. To see this, put $L_\eps=\sqrt{\eps\log(1/\eps)}$. Any scale allowed by Assumption~\ref{ass:ek-defect} has $\{0<s<L_\eps\}\subset\{g<2\delta_\eps\}$ for small $\eps$, and $\sup_{0<s<L_\eps}|r(s)|/\eps\to0$. Since
\begin{equation*}
  r'(s)=s^3\sin(s^{-2})-\tfrac12s\cos(s^{-2}),\qquad
  \int_0^L s\cos^2(s^{-2})\dd s=\tfrac14L^2+O(L^4),
\end{equation*}
the inequalities $|r'(s)|\geq\tfrac12s|\cos(s^{-2})|-s^3\geq\tfrac12s\cos^2(s^{-2})-s^3$ give $\int_0^L|r'(s)|\dd s\geq L^2/8-O(L^4)$. This is at least $cL^2$ for small $L$, and we apply it with $L=L_\eps$. The integral identity follows by writing $\cos^2=(1+\cos(2s^{-2}))/2$ and integrating the oscillatory term by parts. Consequently
\begin{equation*}
  \frac1\eps\int_{\{g<2\delta_\eps\}}e^{-r(s)/\eps}|r'(s)|\dd s
  \geq c\log(1/\eps)\longrightarrow\infty.
\end{equation*}
For the remainder $R(s,y)=r(s)$, the transverse Gibbs integral $Z_{G,\eps}$ of~Assumption~\ref{ass:ek-defect} factors out exactly. Thus even an error of order $g^2$ does not, by its value alone, imply the derivative condition.

\subsubsection{A nondegenerate quadratic saddle}\label{subsec:ek-quadratic}

At a nondegenerate saddle the longitudinal coordinate must account for both position and momentum. Every unit vector $\nvec$ with $\nvec_p\ne0$ defines a chart~\eqref{eq:ek-chart} with $M_\gamma\nvec=aw$; the configuration Hessian direction $(e_1,0)$ is not admissible, since its momentum component vanishes. We choose $\nvec$ from the positive eigenvalue $\mu$ of the linearized kinetic drift at the saddle, given in~\eqref{eq:ek-quadratic-rate}. Then $w$ is orthogonal to $\nvec^\perp$ for the quadratic form of the Hamiltonian Hessian, so the quadratic Hamiltonian has no mixed longitudinal and transverse terms. The metric $\mathfrak g_P$ makes this affine coordinate change an isometry, while $\det P=1$ preserves volume.

Suppose that $U$ is $C^3$ near a critical point $q_*$ and that, in orthonormal configuration coordinates,
\begin{equation}\label{eq:ek-quadratic-expansion}
  U(q_*+\xi)=H_*+\frac12\xi^TA_*\xi+O(|\xi|^3),\qquad
  A_*=\operatorname{diag}(-\lambda_1,\lambda_2,\ldots,\lambda_d),
  \qquad \lambda_1,\lambda_2,\ldots,\lambda_d>0.
\end{equation}
Put $z=(q_*,0)$ and define
\begin{equation}\label{eq:ek-quadratic-rate}
  \mu=\frac{\sqrt{\gamma^2+4\lambda_1}-\gamma}{2},\qquad
  r_\gamma=\gamma+\mu,\qquad
  \nvec=\frac{(r_\gamma e_1,e_1)}{\sqrt{1+r_\gamma^2}},\qquad
  a=\frac{\gamma}{1+r_\gamma^2}.
\end{equation}
Choose $E,w,P,\Phi$ as in~\eqref{eq:ek-chart}, with this $\nvec$, and set
\begin{equation}\label{eq:ek-quadratic-profiles}
  D_*=\operatorname{diag}(A_*,\Id),\qquad
  B_*=E^TD_*E,\qquad
  g(s)=\frac{\mu}{2a}s^2,\qquad
  G(y)=\frac12y^TB_*y.
\end{equation}

\begin{proposition}\label{prop:ek-quadratic}
  The matrix $B_*$ is positive definite and
  \begin{equation}\label{eq:ek-quadratic-determinant}
    \det B_*=\frac a\mu|\det A_*|.
  \end{equation}
  On a sufficiently small fixed bridge, the profiles in~\eqref{eq:ek-quadratic-profiles} satisfy~Assumptions~\ref{ass:ek-profiles} and \ref{ass:ek-defect}. The remainder is $C^3$, has zero derivatives through order two at zero, and satisfies
  \begin{equation}\label{eq:ek-quadratic-remainder}
    |R(s,y)|\le C\bigl(g(s)+G(y)\bigr)^{3/2},\qquad
    |\partial_sR(s,y)|\le C\bigl(s^2+G(y)\bigr).
  \end{equation}
  One may take $\delta_\eps=\eps^{3/4}$.

  If \eqref{eq:confinement} and \eqref{eq:terminals} and Assumption~\ref{ass:ek-global} hold for this chart and bridge, then
  \begin{equation}\label{eq:ek-quadratic-capacity}
    c_\eps=[1+o(1)]\frac{\mu}{2\pi}
    \frac{(2\pi\eps)^d}{\sqrt{|\det A_*|}}e^{-H_*/\eps}.
  \end{equation}
  Assume in addition the hypotheses of~Theorem~\ref{thm:ek-diffusive}. If
  \begin{equation}\label{eq:ek-quadratic-minimum}
    U(q_a+\xi)=U(q_a)+\frac12\xi^TQ_a\xi+o(|\xi|^2),\qquad Q_a=Q_a^T>0,
  \end{equation}
  then
  \begin{equation}\label{eq:ek-quadratic-time}
    T_\eps(x_a)=[1+o(1)]\frac{2\pi}{\mu}
    \sqrt{\frac{|\det A_*|}{\det Q_a}}
    \exp\left(\frac{H_*-U(q_a)}\eps\right).
  \end{equation}
\end{proposition}

\begin{proof}
  Since $\mu r_\gamma=\lambda_1$, direct multiplication gives
  \begin{equation*}
    M_\gamma \nvec=\frac{(e_1,-\mu e_1)}{\sqrt{1+r_\gamma^2}},\qquad
    D_*w=-\frac\mu a \nvec,\qquad \nvec\cdot w=1,\qquad
    w^TD_*w=-\frac\mu a.
  \end{equation*}
  Thus $w$ and $\nvec^\perp$ are orthogonal for the bilinear form with matrix $D_*$. The matrix $P=(w,E)$ has determinant one, because replacing its first column by $\nvec$ does not change its determinant. Consequently
  \begin{equation*}
    P^TD_*P=\begin{pmatrix}-\mu/a&0\\0&B_*\end{pmatrix}.
  \end{equation*}
  The matrix $D_*$ is nonsingular and has exactly one negative eigenvalue. By Sylvester's law of inertia, the same holds for $P^TD_*P$, so the negative block $-\mu/a$ leaves a positive definite block $B_*$. Taking determinants and using $\det D_*=-|\det A_*|$ proves~\eqref{eq:ek-quadratic-determinant}.

  Taylor's formula applied to $\Hh\circ\Phi$ now gives the split $H_*-g+G+R$, with $|R|\le C(|s|+|y|)^3$ and $|\partial_sR|\le C(|s|+|y|)^2$. Positive definiteness of $B_*$ gives~\eqref{eq:ek-quadratic-remainder}. Also $(u+p)^{3/2}\le\sqrt2(u^{3/2}+p^{3/2})$ for $u,p\ge0$, so the value bound of~Assumption~\ref{ass:ek-profiles} holds with $\omega(t)=C t^{3/2}$. The quadratic profiles are convex and have compact small sublevels.

  Fix $0<\vartheta<1$. After shrinking the bridge, the preceding cubic bound gives
  \begin{equation*}
    R(s,y)\ge-\vartheta G(y)-C g(s)^{3/2}.
  \end{equation*}
  Indeed the bound splits into $C g^{3/2}+C G^{3/2}$, and $C G^{1/2}\le\vartheta$ on a sufficiently small $Y$. This lower bound and the derivative bound in~\eqref{eq:ek-quadratic-remainder} are the hypotheses~\eqref{eq:ek-defect-powers} of~Lemma~\ref{lem:ek-defect-powers} with $\theta=\vartheta$, $\kappa=3/2$ and $(r_1,\nu_1)=(2,0)$, $(r_2,\nu_2)=(0,1)$, and $g(s)=\mu s^2/(2a)$ gives the power bound of the lemma with $\ell=2$. The exponent $\sigma=3/4$ satisfies~\eqref{eq:ek-defect-powers-exponents}, since $\sigma\kappa=9/8$, $3\sigma/2=9/8$ and $\sigma/2+1$ exceed one. The lemma therefore gives~Assumption~\ref{ass:ek-defect} with $\delta_\eps=\eps^{3/4}$.

  Under the stated global assumptions, Theorem~\ref{thm:ek-geometric-capacity}, in the form~\eqref{eq:ek-capacity-profile} with $I_{g,\eps}$ from~\eqref{cg:eq:profile-integrals}, gives $c_\eps=[1+o(1)]\eps ae^{-H_*/\eps}Z_{G,\eps}/I_{g,\eps}$. Gaussian scaling on the fixed sublevel domains, with the whole-space tails outside them controlled by~\eqref{cg:eq:tilted-tail} with $K=\R^N$ and $\beta=0$, gives
  \begin{equation*}
    I_{g,\eps}=[1+o(1)]\sqrt{\frac{2\pi a\eps}\mu},\qquad
    Z_{G,\eps}=[1+o(1)]\frac{(2\pi\eps)^{(2d-1)/2}}{\sqrt{\det B_*}}.
  \end{equation*}
  Substituting~\eqref{eq:ek-quadratic-determinant} proves~\eqref{eq:ek-quadratic-capacity}. Since~\eqref{eq:ek-quadratic-minimum} is~\eqref{eq:quadratic-minima}, Corollary~\ref{cor:ek-quadratic} with~\eqref{eq:ek-quadratic-capacity} proves~\eqref{eq:ek-quadratic-time}.
\end{proof}

Formula~\eqref{eq:ek-quadratic-time} agrees at leading order with the underdamped Eyring--Kramers law of Lee--Ramil--Seo~\cite[Theorem~2.6]{LRS}, which is stated for Morse potentials and target balls of radius $\eps$. For Morse double wells whose communication height~\eqref{eq:communication-height} is attained at a single critical point, the connection and separation conditions of~Assumption~\ref{ass:ek-global} hold automatically for a small bridge and small sets $A,B$.

\begin{lemma}\label{lem:ek-morse-global}
  Let $U\in C^2(\R^d)$ satisfy~\eqref{eq:confinement}, let $q_a,q_b$ be its only local minima, and put $H_*=\Hh(x_a;x_b)$. Suppose that $U$ has exactly one critical point $q_*$ with $U(q_*)=H_*$, that $\nabla^2U(q_*)$ is nonsingular with exactly one negative eigenvalue, and that $U$ is $C^3$ near $q_*$. Use the chart and profiles of~Proposition~\ref{prop:ek-quadratic} at $q_*$, with the orientation of the first configuration coordinate fixed in the proof. Then, there is $r_1>0$ such that, for every bridge~\eqref{eq:ek-neck} with $0<r_*\le r_1$, Assumption~\ref{ass:ek-global} holds, and for every choice of tilts $\theta_A,\theta_B>0$ there is $\varrho>0$, depending also on $\theta_A,\theta_B$, such that the sets~\eqref{eq:terminals} with these tilts and $r_A,r_B<\varrho$ satisfy the conditions of the diffusive case stated after~\eqref{eq:terminals}.
\end{lemma}
\begin{proof}
  Write $z=(q_*,0)$ and $F=\Hh\circ\Phi-H_*=-g+G+R$ on the chart neighborhood. In the coordinates of~Proposition~\ref{prop:ek-quadratic}, $g(s)=\mu s^2/(2a)$ and $c_1|y|^2\le G(y)\le C_1|y|^2$. The remainder is $C^3$ with zero derivatives through order two at the origin, so $|\nabla_yR|\le C_2(|s|+|y|)^2$ near the origin. For $\rho>0$ put $\mathcal U_\rho=\Phi(\{g<\rho\}\times\{G<\rho\})$. Fix $\rho_1>0$ so small that these bounds and $|R|\le(g+G)/8$ hold on $\mathcal U_{\rho_1}$, and $x_a,x_b\notin\overline{\mathcal U_{\rho_1}}$. Then
  \begin{equation}\label{eq:ek-morse-local}
    H_*-\tfrac98g+\tfrac78G\le\Hh\circ\Phi\le H_*-\tfrac78g+\tfrac98G\qquad\text{on }\mathcal U_{\rho_1}.
  \end{equation}

  \emph{Step 1: Local structure.} On $\mathcal U_{\rho_1}\cap\{\Hh<H_*\}$,~\eqref{eq:ek-morse-local} gives $G<9g/7$, hence $s\ne0$ and $|y|\le C_3|s|$. Let $S_\mp=\mathcal U_{\rho_1}\cap\{\Hh<H_*\}\cap\{\pm s<0\}$. We show that $S_-$ is connected; $S_+$ is treated in the same way. Let $\Phi(s,y)\in S_-$ and $0\le t\le1$. The segment from $y$ to $ty$ stays in $\{G<\rho_1\}$, and the mean value theorem gives
  \begin{equation*}
    F(s,ty)-F(s,y)=-(1-t^2)G(y)+R(s,ty)-R(s,y)\le(1-t)\,|y|\,(-c_1|y|+C_4s^2).
  \end{equation*}
  If $c_1|y|\ge C_4s^2$, the right side is nonpositive, so $F(s,ty)<0$. Otherwise~\eqref{eq:ek-morse-local} gives $F(s,ty)\le-\tfrac78g(s)+\tfrac98C_1|y|^2\le-\tfrac{7\mu}{16a}s^2+C_5s^4<0$ after decreasing $\rho_1$. Decreasing $\rho_1$ preserves the properties fixed above. Thus $\Phi(s,ty)\in S_-$ for $0\le t\le1$. The axis segment $\{\Phi(s,0):s<0,\ g(s)<\rho_1\}$ lies in $S_-$, since $F(s,0)\le-\tfrac78g(s)<0$, and it is connected. Hence $S_-$ is connected, and $z$ lies in the closures of $S_-$ and $S_+$.

  \emph{Step 2: The two components below $H_*$.} By~Lemma~\ref{lem:sublevel-access} and the definition of $H_*$, as in the proof of~Lemma~\ref{lem:separator}, the open sublevel $\{\Hh<H_*\}$ has exactly two components $C_a\ni x_a$ and $C_b\ni x_b$. A point with $\Hh=H_*$ outside the closure of $\{\Hh<H_*\}$ would be a local minimum of $\Hh$, hence $x_a$ or $x_b$, whose values are smaller than $H_*$ by~Lemma~\ref{lem:separator}. Thus $\{\Hh\le H_*\}=\overline{C_a}\cup\overline{C_b}$. For $t>H_*$, the points $x_a,x_b$ lie in one component $D_t$ of $\{\Hh<t\}$. The compact connected sets $\overline{D_t}$ decrease as $t\downarrow H_*$, and their intersection is a connected subset of $\overline{C_a}\cup\overline{C_b}$ containing $x_a$ and $x_b$. Hence $\overline{C_a}\cap\overline{C_b}\neq\varnothing$. Let $Y$ be a point of this intersection. Since $C_a,C_b$ are open and disjoint, $\Hh(Y)=H_*$. If $\nabla\Hh(Y)\ne0$, the implicit function theorem gives a neighborhood $V$ of $Y$ in which $V\cap\{\Hh<H_*\}$ is connected; it meets both $C_a$ and $C_b$, which is impossible. Hence $Y$ is a critical point of $\Hh$ at height $H_*$, that is, $Y=z$, and $\overline{C_a}\cap\overline{C_b}=\{z\}$.

  Since $z\in\overline{C_a}$, the component $C_a$ meets $\mathcal U_{\rho_1}\cap\{\Hh<H_*\}=S_-\cup S_+$, so it contains $S_-$ or $S_+$; the same holds for $C_b$, and $C_a\ne C_b$. Replacing the first configuration coordinate by its negative if necessary, we assume $S_-\subset C_a$ and $S_+\subset C_b$. This replacement changes the sign of $s$ and leaves $g$, $G$, the sets $\mathcal U_\rho$ and the constants above unchanged, so it only exchanges $S_-$ and $S_+$. Then $C_a\cap\mathcal U_{\rho_1}=S_-$ and $C_b\cap\mathcal U_{\rho_1}=S_+$. Consequently, for $\rho<\rho_1$,
  \begin{equation}\label{eq:ek-morse-sides}
    \overline{C_a}\cap\overline{\mathcal U_\rho}\subset\{s\le0\},\qquad
    \overline{C_b}\cap\overline{\mathcal U_\rho}\subset\{s\ge0\},
  \end{equation}
  because $\overline{\mathcal U_\rho}\subset\mathcal U_{\rho_1}$ and every point of $\overline{C_b}\cap\mathcal U_{\rho_1}$ is a limit of points of $S_+$.

  \emph{Step 3: Choice of constants.} Put $\rho'=\rho_1/2$ and $\rho_2=\rho_1/4$. If $0<r\le3\rho_2/8$, then $\{\Hh<H_*+r\}\cap(\overline{\mathcal U_{\rho'}}\setminus\mathcal U_{\rho_2})\subset\{|s|\ge c_0\}$ for a fixed $c_0>0$: either $g\ge\rho_2$, or $G\ge\rho_2$ and~\eqref{eq:ek-morse-local} gives $\tfrac98g\ge\tfrac78\rho_2-r\ge\tfrac12\rho_2$. By compactness and Step 2, there is $\mathrm{dist}_0>0$ such that
  \begin{enumerate}[label=(\alph*)]
    \item every point within distance $2\mathrm{dist}_0$ of both $\overline{C_a}$ and $\overline{C_b}$ lies in $\mathcal U_{\rho_2}$;
    \item $\overline{C_b}$ has distance greater than $2\mathrm{dist}_0$ from $\overline{\mathcal U_{\rho'}}\cap\{s\le-c_0\}$, and $\overline{C_a}$ from $\overline{\mathcal U_{\rho'}}\cap\{s\ge c_0\}$, by~\eqref{eq:ek-morse-sides};
    \item $\operatorname{dist}(x_a,\overline{C_b})>2\mathrm{dist}_0$ and $\operatorname{dist}(x_b,\overline{C_a})>2\mathrm{dist}_0$.
  \end{enumerate}
  The compact sublevels $\{\Hh\le H_*+r\}$ decrease to $\{\Hh\le H_*\}=\overline{C_a}\cup\overline{C_b}$ as $r\downarrow0$. Choose $r_1>0$ so small that, for $0<r_*\le r_1$, the bridge of~Proposition~\ref{prop:ek-quadratic} is admissible, $4r_*<\rho_2$ (so that $\overline\N\subset\mathcal U_{\rho_2}$), $r_*/8\le3\rho_2/8$, $\max\{U(q_a),U(q_b)\}<H_*-2r_*$, and every point of $W_*=\{\Hh<H_*+r_*/8\}$ has distance less than $\mathrm{dist}_0$ from $\overline{C_a}\cup\overline{C_b}$. Given such $r_*$, choose $\varrho$ so small that sets~\eqref{eq:terminals} with $r_A,r_B<\varrho$ satisfy $A\subset B_{2d}(x_a,\mathrm{dist}_0)\cap\{\Hh<H_*-r_*\}$ and $B\subset B_{2d}(x_b,\mathrm{dist}_0)\cap\{\Hh<H_*-r_*\}$, and $A\cup B$ is disjoint from $\overline{\mathcal U_{\rho_1}}$; in particular $(A\cup B)\cap\overline\N=\varnothing$.

  \emph{Step 4: Connection.} On the end face $\Phi(\{s_-\}\times\overline Y)$ we have $g=4r_*$ and $G\le r_*$, so~\eqref{eq:ek-morse-local} gives $\Hh\le H_*-\tfrac{19}8r_*$. This face is connected and lies in $S_-\subset C_a$. Let $O_-$ be the component of $\{\Hh<H_*-2r_*\}$ containing it, and put $\delta_0=2r_*$. Then $O_-\subset C_a$, and by~Lemma~\ref{lem:sublevel-access} it contains a local minimum of $\Hh$, which can only be $x_a$. The end face at $s_+$ is treated in the same way, with $O_+\ni x_b$.

  \emph{Step 5: Separation.} On $\mathcal U_{\rho'}\cap\{s=0\}\cap W_*$,~\eqref{eq:ek-morse-local} gives $\tfrac78G<r_*/8$, so $G<r_*$ and the point lies in $\N$. Let $D$ be a component of $W_*\setminus\overline\N$, and set
  \begin{align*}
    D_a & =(D\cap\mathcal U_{\rho'}\cap\{s<0\})\cup\{x\in D\setminus\overline{\mathcal U_{\rho_2}}:\operatorname{dist}(x,\overline{C_a})<\mathrm{dist}_0\}, \\
    D_b & =(D\cap\mathcal U_{\rho'}\cap\{s>0\})\cup\{x\in D\setminus\overline{\mathcal U_{\rho_2}}:\operatorname{dist}(x,\overline{C_b})<\mathrm{dist}_0\}.
  \end{align*}
  Both sets are open. They cover $D$: a point of $D\cap\mathcal U_{\rho'}$ has $s\ne0$, and a point of $D$ outside $\mathcal U_{\rho'}$ lies outside $\overline{\mathcal U_{\rho_2}}$ and at distance less than $\mathrm{dist}_0$ from $\overline{C_a}\cup\overline{C_b}$. They are disjoint: the first parts have opposite signs of $s$; a point of both second parts would lie in $\mathcal U_{\rho_2}$ by~(a); and a point of $D\cap\mathcal U_{\rho'}\cap\{s<0\}$ outside $\overline{\mathcal U_{\rho_2}}$ has $s\le-c_0$ by Step 3, hence distance greater than $2\mathrm{dist}_0$ from $\overline{C_b}$ by~(b), and symmetrically. Since $D$ is connected, $D=D_a$ or $D=D_b$.

  Suppose $D=D_a$. Then $\overline D$ lies in $\overline{\mathcal U_{\rho'}}\cap\{s\le0\}$ union the set of points outside $\mathcal U_{\rho_2}$ within distance $\mathrm{dist}_0$ of $\overline{C_a}$. The set $B$ meets neither: it is disjoint from $\overline{\mathcal U_{\rho_1}}$, and it lies within $\mathrm{dist}_0$ of $x_b$, hence at distance greater than $\mathrm{dist}_0$ from $\overline{C_a}$ by~(c). The points of $B_\N$ on $\partial\N$ have $\phi_0(s)=0$, hence $s\ge s_c^+>0$ (see~\eqref{eq:ek-side-sets} and~\eqref{eq:ek-neck}), and lie in $\overline\N\subset\mathcal U_{\rho_2}$; they meet neither set either. Thus $\overline D\cap B_\N=\varnothing$, and symmetrically $\overline D\cap A_\N=\varnothing$ when $D=D_b$. This proves~Assumption~\ref{ass:ek-global}.
\end{proof}

\begin{corollary}[Morse double wells]\label{cor:ek-morse}
  Under the hypotheses of~Lemma~\ref{lem:ek-morse-global}, suppose also that $\nabla^2U(q_a)$ is positive definite, and let $-\lambda_1<0$ be the negative eigenvalue of $\nabla^2U(q_*)$. Fix the bridge of~Lemma~\ref{lem:ek-morse-global}, and let $A,B$ be tilted ellipsoids~\eqref{eq:terminals} with radii so small that the lemma applies and the requirements of~Theorem~\ref{thm:ek-diffusive} on $A,B$ hold. Then~Theorem~\ref{thm:ek-diffusive} applies, and
  \begin{equation}\label{eq:ek-morse-time}
    T_\eps(x_a)=[1+o(1)]\frac{2\pi}{\mu}
    \sqrt{\frac{|\det\nabla^2U(q_*)|}{\det\nabla^2U(q_a)}}
    \exp\left(\frac{H_*-U(q_a)}\eps\right),\qquad
    \mu=\frac{\sqrt{\gamma^2+4\lambda_1}-\gamma}{2},
  \end{equation}
  uniformly for $x\in V_0$ in place of $x_a$.
\end{corollary}
\begin{proof}
  Orthonormal coordinates diagonalizing $\nabla^2U(q_*)$, with the first coordinate along the negative eigendirection and oriented as in~Lemma~\ref{lem:ek-morse-global}, give~\eqref{eq:ek-quadratic-expansion} with $|\det A_*|=|\det\nabla^2U(q_*)|$, since $U$ is $C^3$ near $q_*$. By~Proposition~\ref{prop:ek-quadratic}, Assumptions~\ref{ass:ek-profiles} and \ref{ass:ek-defect} hold on the fixed bridge, and~Lemma~\ref{lem:ek-morse-global} gives~Assumption~\ref{ass:ek-global}. Taylor's formula at $q_a$ gives~\eqref{eq:ek-quadratic-minimum} with $Q_a=\nabla^2U(q_a)$. The final conclusion of~Proposition~\ref{prop:ek-quadratic} gives~\eqref{eq:ek-morse-time}, and~\eqref{eq:ek-uniform} gives the uniformity on $V_0$.
\end{proof}

Formula~\eqref{eq:ek-morse-time} is~\cite[Theorem~2.6, (2.12)]{LRS} with $m=q_a$ and $\sigma=q_*$, for the fixed tilted ellipsoid $B$ in place of their ball of radius $\eps$ centered at $(q_b,0)$. Their growth condition~\cite[Assumption~2.3]{LRS} implies~\eqref{eq:confinement}: it gives $\langle q,\nabla U(q)\rangle\ge c|q|^2$ for large $|q|$, and integration along rays yields $U(q)\ge c|q|^2/2-C$. Their unique saddle linking the two minima~\cite[Assumption~2.1]{LRS} is replaced here by the uniqueness of the critical point at the communication height. The third derivatives of $U$ near $q_*$ enter only through~\eqref{eq:ek-quadratic-remainder}; the corresponding second-order Taylor bound for $\nabla U$ at the saddle also enters the proof of~\cite[Proposition~11.11]{LRS}.

\subsubsection{Degenerate saddles $|q_1|^m$, $m>2$}\label{sh:subsec:flat-power}\label{cp:subsec:kinetic-quartic}

We verify~Assumptions~\ref{ass:ek-profiles} and \ref{ass:ek-defect} at saddles whose unstable profile is a power $m>2$. The remainder does not vanish, and its longitudinal derivative must be estimated. For the overdamped dynamics with quadratic stable directions, the asymptotics at quartic saddles are due to Berglund--Gentz~\cite[Theorem~3.2 and Corollary~3.3]{BG}; for even integer exponents and smooth potentials, the overdamped counterpart is~\cite[Remark~3.4(2)]{BG}.

Let $d\geq1$ and write $q=(q_1,q')$ and $p=(p_1,p')$, where $q'$, $p'$ and $U_\perp$ are absent when $d=1$. Fix $\Lambda>0$ and real $m>2$. Let $U_\perp$ be finite, nonnegative and convex on an open convex neighborhood of zero in $\R^{d-1}$, with $U_\perp(0)=0$ and compact small sublevel sets. In particular $U_\perp$ is locally Lipschitz. Suppose that
\begin{equation}\label{eq:ek-power-saddle-potential}
  U(q_1,q')=H_*-\Lambda|q_1|^m+U_\perp(q')
\end{equation}
on a fixed configuration neighborhood of zero. To apply the capacity theorem, extend this local potential to a confining double well satisfying the global assumptions.

The chart centered at $z=0$ uses
\begin{equation*}
  L=\sqrt{1+\gamma^2},\quad \nvec=(\gamma e_1,e_1)/L,\quad a=\gamma/L^2,
  \qquad \alpha=L/\gamma,\quad \beta_0=1/L.
\end{equation*}
Complete the transverse frame using the vector $(-e_1,\gamma e_1)/L$ in the $(q_1,p_1)$ plane and the remaining coordinate vectors, with orientation adjusted, and denote this transverse scalar coordinate by $t$. Then $q_1=\alpha s-\beta_0t$ and $p_1=\gamma t/L$, and $(q',p')$ is unchanged. The chart has determinant one, and its longitudinal column is $M_\gamma\nvec/a$. Set
\begin{align*}
  g(s)   & =\Lambda\alpha^m|s|^m,\qquad
  G(t,q',p')=c_*t^2+U_\perp(q')+|p'|^2/2,\quad c_* =\gamma^2/(2L^2), \\
  R(s,t) & =\Lambda\alpha^m|s|^m-\Lambda|\alpha s-\beta_0t|^m.
\end{align*}
For a fixed small $Y_\perp=\{U_\perp<\rho\}$, put $Z_{\mathrm{tr},\eps}=(2\pi\eps)^{(d-1)/2}\int_{Y_\perp}e^{-U_\perp/\eps}\dd q'$, with $Z_{\mathrm{tr},\eps}=1$ when $d=1$.

\begin{corollary}\label{cor:ek-power-saddle}
  Let $U$ satisfy~\eqref{eq:ek-power-saddle-potential} on a fixed neighborhood of zero, choose $r_0$ so that the configuration projection of $\Phi(\{g<r_0\}\times\{G<r_0\})$ lies in that neighborhood, and take the fixed bridge of~\eqref{eq:ek-neck} sufficiently small, with $r_*<r_0/4$. Then~\eqref{eq:ek-split} holds with $g,G,R$ as above and $\omega$ a constant multiple of $u^{3/2-1/m}$, and~Assumption~\ref{ass:ek-defect} holds with $\delta_\eps=\eps^\sigma$ for every $m/(2m-2)<\sigma<1$. Consequently, if $U$ is extended to a potential satisfying~\eqref{eq:confinement} for which~Assumption~\ref{ass:ek-global} holds for this bridge, and $A,B$ are as in~\eqref{eq:terminals}, then~\eqref{eq:ek-capacity-profile} holds with $a=\gamma/(1+\gamma^2)$, and
  \begin{equation}\label{sh:eq:flat-capacity}
    c_\eps\eqsim\frac{\sqrt{2\pi}\Lambda^{1/m}}{2\gamma\Gamma(1+1/m)}
    \eps^{3/2-1/m}e^{-H_*/\eps}Z_{\mathrm{tr},\eps}.
  \end{equation}
\end{corollary}
\begin{proof}
  \phantom{.}

  \emph{Step 1: The split.} The mean value theorem gives $|R|\leq C(|s|^{m-1}|t|+|t|^m)$. With $h=g+G$ and $\eta_m=1/2-1/m>0$, this implies
  \begin{equation*}
    |R|\leq C(h^{3/2-1/m}+h^{m/2})
    \leq C'(g^{1+\eta_m}+G^{1+\eta_m})
  \end{equation*}
  on a sufficiently small fixed bridge. The approximation has the form of~Assumption~\ref{ass:ek-profiles} with the stated $\omega$.

  \emph{Step 2: The derivative condition.} We estimate $\partial_sR$ directly. Young's inequality and a reduction of the fixed bridge give, for some $0<\vartheta<1$,
  \begin{equation}\label{sh:eq:power-defect-bounds}
    R\geq-\vartheta G-Cg^{\kappa},\qquad \kappa=2-2/m>1,
    \qquad |\partial_sR|\leq C\bigl(|s|^{m-2}G^{1/2}+G^{(m-1)/2}\bigr).
  \end{equation}
  For the last estimate apply the mean value theorem to $|u|^{m-2}u$, whose derivative is $(m-1)|u|^{m-2}$, and then use $|t|\leq C\sqrt G$. The first estimate follows by absorbing $C|s|^{m-1}|t|$ into $\vartheta c_*t^2/2+C|s|^{2m-2}$ and $C|t|^m$ into $\vartheta c_*t^2/2$ on a small bridge.

  Apply Lemma~\ref{lem:ek-defect-powers} with $\ell=m$, $\theta=\vartheta$, $\kappa=2-2/m$ and $(r_j,\nu_j)=(m-2,1/2),(0,(m-1)/2)$.
  As noted after~Lemma~\ref{lem:ek-defect-powers}, the exponent conditions~\eqref{eq:ek-defect-powers-exponents} hold for every $\sigma\in(0,1)$ larger than $1/\kappa$ and the numbers $\ell(1-\nu_j)/(r_j+1)$, here $m/(2m-2)$, $m/(2m-2)$ and $m(3-m)/2$. Since $m/(2m-2)-m(3-m)/2=m(m-2)^2/(2(m-1))>0$, this is the range $m/(2m-2)<\sigma<1$, and the lemma gives~Assumption~\ref{ass:ek-defect} with $\delta_\eps=\eps^\sigma$.

  \emph{Step 3: The capacity.} Theorem~\ref{thm:ek-geometric-capacity} gives~\eqref{eq:ek-capacity-profile}. The local profile integrals are
  \begin{equation*}
    I_{g,\eps}\eqsim\frac{2\Gamma(1+1/m)}{\Lambda^{1/m}\alpha}\eps^{1/m},\qquad
    Z_{G,\eps}\eqsim\frac{L}{\gamma}\sqrt{2\pi\eps}\,Z_{\mathrm{tr},\eps},
  \end{equation*}
  and substituting them gives~\eqref{sh:eq:flat-capacity}.
  The fixed sublevel truncations preserve these integral equivalents, including when $U_\perp$ has a nontrivial zero set. Its Gibbs integral has a polynomial lower bound by~Lemma~\ref{cg:lem:fixed-comparison}, applied with $f=U_\perp$, zero error and the fixed domain $Y_\perp$. For $G=c_*t^2+U_\perp+|p'|^2/2$ and $0<\eta<\min\{r_*,\rho\}/3$, both $Y=\{G<r_*\}$ and $\R\times Y_\perp\times\R^{d-1}$ contain the product set $\{c_*t^2<\eta\}\times\{U_\perp<\eta\}\times\{|p'|^2/2<\eta\}$, and off it one of the three energy terms is at least $\eta$. Applied to each factor,~\eqref{cg:eq:tilted-tail} with $\beta=0$ shows that the integrals over the two domains differ by a relative $o(1)$. The integral over $\R\times Y_\perp\times\R^{d-1}$ factors into the Gaussian integral $L\sqrt{2\pi\eps}/\gamma$ and $Z_{\mathrm{tr},\eps}$, giving the displayed formula for $Z_{G,\eps}$. Extending the longitudinal integral from the fixed interval $I$ to $\R$ similarly adds only the tail where $g\geq4r_*$, which is exponentially small relative to its polynomial lower bound. This proves the two integral formulas.
\end{proof}

For example, when $d\geq2$ one may take
\begin{equation}\label{cp:eq:kinetic-nonsmooth-stable}
  U_\perp(q')=\sum_{j=2}^d c_j|q_j|^{\beta_j}\,,\qquad c_j>0\,,\quad \beta_j\geq1\,.
\end{equation}
The choices $\beta_j=1$ give nondifferentiable stable profiles, while $\beta_j>2$ give flat ones. The remainder and its longitudinal derivative do not depend on $U_\perp$, so~Corollary~\ref{cor:ek-power-saddle} applies to all these choices.

\begin{remark}\label{cp:cor:kinetic-quartic}
  For $m=4$, Corollary~\ref{cor:ek-power-saddle} gives~\eqref{eq:ek-split} with $\omega$ a constant multiple of $u^{5/4}$, and~Assumption~\ref{ass:ek-defect} with $\delta_\eps=\eps^{3/4}$. In configuration dimension one,~\eqref{sh:eq:flat-capacity} with $\Gamma(5/4)=\Gamma(1/4)/4$ gives the explicit capacity scale
  \begin{equation}\label{eq:ek-quartic-capacity}
    c_\eps\eqsim\frac{2\sqrt{2\pi}\Lambda^{1/4}}{\gamma\Gamma(1/4)}
    \eps^{5/4}e^{-H_*/\eps}.
  \end{equation}
  If the starting well also has the quadratic expansion with scalar $Q_a>0$, Corollary~\ref{cor:ek-quadratic} gives
  \begin{equation}\label{eq:ek-quartic-time}
    T_\eps(x_a)\eqsim
    \frac{\gamma\Gamma(1/4)}{\Lambda^{1/4}\sqrt{Q_a}}
    \sqrt{\frac\pi2}\,\eps^{-1/4}
    e^{(H_*-U(q_a))/\eps}.
  \end{equation}
  The factor $\Gamma(1/4)$ and the power $\eps^{-1/4}$ also occur in the overdamped asymptotics of~\cite[Theorem~3.2 and Corollary~3.3]{BG}.
\end{remark}

\subsubsection{An example with nonsmooth minima}

We take $d=1$ and fix $\gamma>0$. Define
\begin{equation}\label{eq:ek-global-corner-potential}
  U(q)=|1-q^4|,\qquad \Hh(q,p)=|1-q^4|+\tfrac12p^2.
\end{equation}
The minima have a corner, while the saddle has a quartic unstable profile.

\begin{proposition}\label{prop:ek-global-corner-example}
  For the potential in \eqref{eq:ek-global-corner-potential}, the only local minima are $q_a=-1$ and $q_b=1$, both strict, and the communication height is $\Hh(x_a;x_b)=H_*=1$. For every fixed $\gamma>0$ and positive tilts $\theta_A,\theta_B$, there are a fixed bridge scale $r_*>0$ and sufficiently small radii $r_A,r_B>0$ such that the sets $A,B$ of~\eqref{eq:terminals} satisfy all the hypotheses of Theorem~\ref{thm:ek-geometric-capacity}. The radii can also be chosen so that $A\subset V_0$ for the neighborhood $V_0$ of Theorem~\ref{thm:poisson-flatness} fixed in Section~\ref{sec:ek-proof}. With these fixed choices,
  \begin{equation}\label{eq:ek-global-corner-capacity}
    c_\eps\eqsim \frac{2\sqrt{2\pi}}{\gamma\Gamma(1/4)}
    \eps^{5/4}e^{-1/\eps}.
  \end{equation}
  For the mean hitting time~\eqref{eq:ek-t-selection},
  \begin{equation}\label{eq:ek-global-corner-time}
    T_\eps(x_a)\eqsim\frac{\gamma\Gamma(1/4)}4
    \eps^{1/4}e^{1/\eps}.
  \end{equation}
  The latter asymptotic holds uniformly on the fixed neighborhood $V_0$.
\end{proposition}
\begin{proof}
  The function $U$ is nonnegative and locally Lipschitz. Since $q^4-1-q^2$ is bounded below, it satisfies \eqref{eq:confinement}. Its strict monotonicity on each of $(-\infty,-1)$, $(-1,0)$, $(0,1)$ and $(1,\infty)$ shows that $\pm1$ are its only local minima. Near either minimum $q_i$, we have
  \begin{equation*}
    U(q_i+y)=4|y|+O(y^2).
  \end{equation*}
  Every path from $(-1,0)$ to $(1,0)$ meets $q=0$, where $\Hh\ge1$. The segment $p=0$, $-1\le q\le1$, has maximum energy one. Hence $\Hh(x_a;x_b)=1$.

  On $(-1,1)$, $U$ has the form~\eqref{eq:ek-power-saddle-potential} with $H_*=1$, $\Lambda=1$ and $m=4$. We use the chart, profiles and error of Section~\ref{sh:subsec:flat-power} with $d=1$; thus $\Phi(s,t)=(\alpha s-\beta_0t,\gamma t/L)$, $g(s)=\alpha^4s^4$ and $G(t)=c_*t^2$. Both profiles are convex and have compact small sublevels. The split is exact. Choose $r_0>0$ such that $\Phi(\{g<r_0\}\times\{G<r_0\})$ has configuration projection in $(-1,1)$. By~Corollary~\ref{cor:ek-power-saddle} with $m=4$ and $\Lambda=1$ (see~Remark~\ref{cp:cor:kinetic-quartic}), the value bound holds with $\omega(u)=Cu^{5/4}$. We choose $r_*>0$ so small that $4r_*<r_0$, $\omega(u)\le u/8$ on $[0,4r_*]$, the closed bridge lies in this chart neighborhood, and the bridge is as small as required in~Corollary~\ref{cor:ek-power-saddle}; that corollary then gives the derivative condition with $\delta_\eps=\eps^{3/4}$. All further smallness conditions below depend only on $\gamma$ and are imposed on this same fixed $r_*$.

  We verify the connections for the end faces $\Phi(\{s_\pm\}\times\overline Y)$. Here
  \begin{equation*}
    s_\pm=\pm(4r_*)^{1/4}/\alpha,
    \qquad |t|\le\sqrt{r_*/c_*}.
  \end{equation*}
  Thus $|\alpha s_\pm|=(4r_*)^{1/4}$ and
  $|\beta_0 t|\le\sqrt{2r_*}/\gamma$. After decreasing $r_*$, the negative face has $q<0$ and the positive face has $q>0$. On either end face the split gives
  \begin{equation*}
    \Hh\le1-4r_*+r_*+\frac{4r_*}8+\frac{r_*}8
    =1-\frac{19r_*}8<1-2r_*.
  \end{equation*}
  We may therefore take $\delta_0=2r_*$.

  For every $0<\lambda<1$, the set $\{\Hh<\lambda\}$ has exactly two path connected components, distinguished by the sign of $q$. Indeed its configuration projection is
  \begin{equation*}
    \{q:1-\lambda<q^4<1+\lambda\},
  \end{equation*}
  the union of two intervals containing $-1$ and $1$, respectively. From any point of the sublevel, first replace $p$ continuously by zero, which decreases the energy, and then move $q$ to its minimum along the corresponding interval, again without increasing the energy. The two signs cannot be connected because $\Hh(0,p)\ge1$. Applied with $\lambda=1-2r_*$, this proves that each end face lies in the corresponding component $O_-$ or $O_+$.

  We next verify separation outside the bridge. If $q=0$ and $\Hh(q,p)\le1+r_*/8$, then $p^2/2\le r_*/8$. In the coordinates of the chart at such a point,
  \begin{equation*}
    G(t)=p^2/2\le r_*/8<r_*,\qquad
    g(s)=(p/\gamma)^4\le r_*^2/(16\gamma^4)<4r_*.
  \end{equation*}
  Hence every such point is in the open bridge $\N$. Consequently each connected component of $W_*\setminus\overline\N$, with $W_*=\{\Hh<H_*+r_*/8\}$ as before~\eqref{eq:ek-side-sets}, has a fixed nonzero sign of $q$.

  Since $g$ is even, $I_c=(-b_c,b_c)$, where $\alpha b_c=(r_*/8)^{1/4}$. Choose an even smooth function $\eta$ supported on $[-b_c,b_c]$, positive on $I_c$, and flat at both endpoints, and define
  \begin{equation*}
    \phi_0(s)=\frac{\int_s^{b_c}\eta(u)\dd u}{\int_{-b_c}^{b_c}\eta(u)\dd u}
    \quad(-b_c<s<b_c),
  \end{equation*}
  extending it by one and zero to the left and right. This is a longitudinal cutoff as required after~\eqref{eq:ek-neck}, with $\phi_0(0)=1/2$ and $\phi_0'(0)<0$. On $\partial\N$, we have $|\beta_0 t|\le\sqrt{2r_*}/\gamma$. If $\phi_0(s)=1$, then $\alpha s\le-(r_*/8)^{1/4}$; if $\phi_0(s)=0$, then $\alpha s\ge(r_*/8)^{1/4}$. Choose $r_*$ small enough that
  \begin{equation*}
    \sqrt{2r_*}/\gamma<(r_*/8)^{1/4}.
  \end{equation*}
  The corresponding boundary sets therefore have strictly negative and strictly positive $q$, respectively.

  We now choose the sets $A,B$. The closed bridge is contained in a small neighborhood of $(0,0)$ disjoint from the two minima. Continuity of $\Hh$ and the fact that $\Hh(\pm1,0)=0$ allow the radii in \eqref{eq:terminals}, for the prescribed positive tilts, to be chosen so small that $A$ and $B$ lie in the negative and positive components of $\{\Hh<1-2r_*\}$, are disjoint from $\overline\N$, and satisfy $\sup_{A\cup B}\Hh<1-2r_*$. Thus $A,B$ satisfy the conditions of the diffusive case stated after~\eqref{eq:terminals}. Moreover, $x_a=(-1,0)$ and $x_b=(1,0)$ lie outside $\overline\N$ and in $O_-$ and $O_+$, respectively, and $U(\pm1)=0<1-r_*$, so the conditions of~Assumption~\ref{ass:ek-global} before the separation condition hold.

  These choices make $A_\N\subset\{q<0\}$ and $B_\N\subset\{q>0\}$. A component of $W_*\setminus\overline\N$ with negative $q$ has closure contained in $\{q\le0\}$ and cannot meet $B_\N$; the analogous statement holds for a positive component and $A_\N$. This proves the separation condition of Assumption~\ref{ass:ek-global}.

  For any prescribed $\lambda\in(0,1)$ we can further decrease the radii $r_A,r_B$ to put $A,B$ in the respective components $K_a(\lambda)$ and $K_b(\lambda)$ of $\{\Hh\le\lambda\}$. To meet the requirement $A\subset V_0$, first choose a sufficiently small closed ball $\overline B_2((-1,0),\varrho)$ disjoint from a fixed neighborhood of $(1,0)$. Strict minimality and compactness give a strictly positive minimum energy on its boundary. Choose the levels, cube $Q_0$ and neighborhood $V_0$ of Theorem~\ref{thm:poisson-flatness} inside it. Decrease the radii $r_A,r_B$ once more so that $A\subset V_0$ and $B$ remains outside that ball. All previously proved conditions persist.

  The verified hypotheses allow \eqref{eq:ek-quartic-capacity} with $\Lambda=1$ and $H_*=1$ for this same pair $A,B$, proving \eqref{eq:ek-global-corner-capacity}.
  The expansion $U(-1+y)=4|y|+O(y^2)$ is the hypothesis of~Corollary~\ref{cor:ek-power} with $d=1$, $c_1=4$ and $\beta_1=1$, so that $\kappa_a=2\Gamma(2)/4=1/2$. The Gibbs measure of the starting well, the numerator of~\eqref{eq:ek-diffusive-time}, is therefore asymptotic to $(2\pi)^{1/2}\kappa_a\eps^{3/2}=\sqrt{2\pi}\eps^{3/2}/2$. Dividing it by the capacity asymptotic~\eqref{eq:ek-global-corner-capacity}, as in~\eqref{eq:ek-power}, gives~\eqref{eq:ek-global-corner-time}. \eqref{eq:ek-uniform} gives uniformity on $V_0$.
\end{proof}

\appendix

\section{Cauchy problem, equilibrium potentials and capacity}\label{ca:sec:kinetic}

In this appendix we construct the equilibrium potentials by driving a parabolic equation towards the prescribed values on $A$ and $B$. At a fixed penalty rate, comparison gives a stationary limit. The decay of the homogeneous equation then allows us to let the penalty rate tend to infinity. The source measures obtained in this limit lie on $\partial A$ and $\partial B$, and they define the capacity. When $A$ and $B$ are tilted ellipsoids, $h_\eps$ attains its boundary values continuously. For these sets, and for every fixed $\eps>0$, the equation identifies the capacity with the Dirichlet energy of $h_\eps$.

The energy estimates are taken with respect to the Gibbs density. The Hamiltonian transport then drops out, and only $\nabla_pu$ is left. The construction uses the whole-space equation, and the boundary values are imposed through the penalty. For Dirichlet problems on bounded domains, see~\cite[Theorem~1.1]{LN} and~\cite[Theorems~1, 2 and~4]{AH}. For trace theory we refer to~\cite{Bardos,Mischler} for transport and Vlasov equations, and to~\cite[Question~1.8]{AAMN}, \cite[Proposition~4.3]{Silvestre} and~\cite[Lemma~3.1]{AH} for kinetic Fokker--Planck equations. The proof of Proposition~\ref{prop:pde-input} is assembled in~Appendix~\ref{app:cauchy}.

\subsection{The operator and its energy}

Throughout this section we fix $\gamma>0$ and assume \eqref{eq:confinement}. We use the locally Lipschitz representative of $U$ and a Borel, locally bounded representative of its weak gradient; the evolution constructed below does not depend on this choice. Adding a constant to $U$ if necessary, we may assume $U\geq0$. We use the Hamiltonian, Gibbs density and operator of \eqref{eq:gibbs} and \eqref{eq:generator}, and we write $\mu_\eps(\dd x)=\rho_\eps(x)\dd x$. With $M_\gamma$ from \eqref{eq:ek-matrices}, the weak product rule puts $\Lop_\eps$ in divergence form,
\begin{equation}\label{ca:eq:kinetic-divergence}
  \Lop_\eps{}f=\eps\rho_\eps^{-1}\diver(\rho_\eps M_\gamma\nabla f)\,.
\end{equation}
The symmetric part of $-\Lop_\eps$ in $L^2(\mu_\eps)$ is $\gamma p\cdot\nabla_p-\gamma\eps\Delta_p$, and its quadratic form is the whole-space Dirichlet energy
\begin{equation}\label{ca:eq:kinetic-form}
  \mathcal E_\eps(u)=\gamma\eps\int_{\R^{2d}}|\nabla_pu|^2\dd\mu_\eps\,.
\end{equation}
The formal weighted adjoint~\eqref{eq:adjoint} is obtained from $\Lop_\eps$ by reversing the momentum, i.e., with $\mathcal R(q,p)=(q,-p)$,
\begin{equation}\label{ca:eq:kinetic-adjoint}
  \Lop_\eps^*\phi=(\Lop_\eps(\phi\circ\mathcal R))\circ\mathcal R\,.
\end{equation}
Consequently, if $u$ solves one of the equations below for $\Lop_\eps$ with data, source, absorption and penalty sets $f\circ\mathcal R$, $g\circ\mathcal R$, $\kappa\circ\mathcal R$, $\mathcal RA$, $\mathcal RB$, then $u\circ\mathcal R$ solves the corresponding equation for $\Lop_\eps^*$ with $f,g,\kappa,A,B$. We call this transfer momentum reflection. Note that the map $\phi\mapsto\phi\circ\mathcal R$ preserves $\mu_\eps$, $L^2(\mu_\eps)$ norms, the Dirichlet energy, pointwise order, continuity and local uniform convergence.

We use real weighted $L^2$ spaces. For a locally bounded $u$ and a signed Radon measure $\sigma$, the equation $-\rho_\eps\Lop_\eps{}u=\sigma$ in the weighted distributional formulation means
\begin{equation}\label{ca:eq:kinetic-distribution-convention}
  \int u(-\Lop_\eps^*\varphi)\dd\mu_\eps=\int\varphi\dd\sigma\qquad(\varphi\in C_c^\infty(\R^{2d}))\,,
\end{equation}
and the adjoint equation interchanges the two operators. For tests supported in a fixed compact set, this formulation is equivalent to the ordinary distributional equation $-\Lop_\eps u=\rho_\eps^{-1}\sigma$, and the same holds for the parabolic equation~\eqref{ca:eq:kinetic-cauchy-weak}. As $U$ is only locally Lipschitz, the product of a test function with $\rho_\eps^{-1}$ need not be a test function, and we prove the equivalence in Lemma~\ref{ca:lem:weighted-tests} below by smoothing $U$.

\subsection{Local estimates and cutoffs}

Write $\mathcal T=p\cdot\nabla_q-\nabla U\cdot\nabla_p$ for the Hamiltonian transport. The weak derivatives of $\rho_\eps$ satisfy
\begin{equation*}
  \nabla_q\rho_\eps=-\frac{\nabla U}{\eps}\rho_\eps\,,\qquad \nabla_p\rho_\eps=-\frac{p}{\eps}\rho_\eps\,,\qquad \diver_{q,p}\bigl(\rho_\eps(p,-\nabla U)\bigr)=0\,.
\end{equation*}
Consequently, $\mathcal T$ is antisymmetric and $\gamma\eps\Delta_p-\gamma p\cdot\nabla_p$ is symmetric in $L^2(\mu_\eps)$, i.e., for $a,b\in C_c^\infty(\R^{2d})$,
\begin{align*}
  \int a\mathcal Tb\dd\mu_\eps                                  & =-\int b\mathcal Ta\dd\mu_\eps\,,                     \\
  \int a(\gamma\eps\Delta_pb-\gamma p\cdot\nabla_pb)\dd\mu_\eps & =-\gamma\eps\int\nabla_pa\cdot\nabla_pb\dd\mu_\eps\,.
\end{align*}
With $a=b$ we obtain
\begin{equation}\label{ca:eq:pde-k1-core-energy}
  \int a(-\Lop_\eps{}a)\dd\mu_\eps=\gamma\eps\int|\nabla_pa|^2\dd\mu_\eps\,.
\end{equation}

\begin{lemma}\label{ca:lem:weighted-tests}
  Let $D\subset\R^{2d}$ be open, and assume only that $U$ is locally Lipschitz on the configuration projection $\pi_qD$. Put $U_j=U*\vartheta_j$ and $\Hh_j=U_j+|p|^2/2$, where $\vartheta_j(q)=j^d\vartheta(jq)$ for a fixed nonnegative symmetric $\vartheta\in C_c^\infty(\R^d)$ supported in the unit ball with integral one.
  \begin{enumerate}[label=(\roman*)]
    \item\label{item:weighted-tests-convergence} Let $\varphi\in C_c^2(D)$. For large $j$, the functions $\varphi e^{\pm\Hh_j/\eps}$ are of class $C^2$ with support in $\supp\varphi$. As $j\to\infty$, they converge uniformly to $\varphi\rho_\eps^{\mp1}$, together with their momentum derivatives of order at most two; their position gradients are bounded independently of $j$ and converge in $L^r$, $r<\infty$, to the weak position gradient of $\varphi\rho_\eps^{\mp1}$.
    \item\label{item:weighted-tests-equivalence} Let $\mathscr A\in\{\Lop_\eps,\Lop_\eps^*\}$, and let $\mathscr A^*$ be the other operator of the pair. Let $u\in L^1_{\loc}(D)$, and let $\sigma$ be a signed Radon measure on $D$. Then $\int u(-\mathscr A^*\varphi)\dd\mu_\eps=\int\varphi\dd\sigma$ for every $\varphi\in C_c^\infty(D)$ if and only if $-\mathscr Au=\rho_\eps^{-1}\sigma$ in distributions on $D$. The same equivalence holds for inequalities tested against nonnegative functions, for parabolic equations on $I\times D$ with an open interval $I$, and for the weak Cauchy formulation~\eqref{ca:eq:kinetic-cauchy-weak}.
  \end{enumerate}
\end{lemma}
\begin{proof}
  Since $U$ is locally Lipschitz, $U_j\to U$ locally uniformly, and $\nabla U_j=\nabla U*\vartheta_j$ is locally bounded independently of $j$ and converges to $\nabla U$ in $L^r_{\loc}$, $r<\infty$. The function $U_j$ enters the momentum derivatives of $\varphi e^{\pm\Hh_j/\eps}$ only through the factor $e^{\pm U_j/\eps}$. The position gradient is $(\nabla_q\varphi\pm\eps^{-1}\varphi\nabla U_j)e^{\pm\Hh_j/\eps}$, and the weak product rule for $\rho_\eps^{\mp1}$ identifies the limits. This proves~\ref{item:weighted-tests-convergence}.

  For~\ref{item:weighted-tests-equivalence}, let $\mathscr A^\dagger$ be the formal adjoint of $\mathscr A$ in $L^2(\dd x)$. By the weak product rule and the identities for the weight above, $\mathscr A^\dagger(\rho_\eps\varphi)=\rho_\eps\mathscr A^*\varphi$ for $\varphi\in C_c^2(D)$. Suppose first that the weighted equation holds, let $\psi\in C_c^\infty(D)$, and test the equation with $\psi e^{\Hh_j/\eps}$. Then $\rho_\eps\mathscr A^*(\psi e^{\Hh_j/\eps})=\mathscr A^\dagger(\psi e^{(U_j-U)/\eps})$, and the argument of~\ref{item:weighted-tests-convergence} shows that these functions converge to $\mathscr A^\dagger\psi$ in $L^r$ and, along a subsequence, almost everywhere. They are bounded independently of $j$ and supported in $\supp\psi$. On the left we pass to the limit by dominated convergence, with the majorant $C|u|\mathbf1_{\supp\psi}$, and on the right by the uniform convergence $\psi e^{\Hh_j/\eps}\to\psi/\rho_\eps$. The resulting identity is the ordinary equation tested with $\psi$. Conversely, we test the ordinary equation with $\varphi e^{-\Hh_j/\eps}$ and use $\mathscr A^\dagger(\varphi e^{-\Hh_j/\eps})\to\mathscr A^\dagger(\varphi\rho_\eps)=\rho_\eps\mathscr A^*\varphi$. These tests are nonnegative when $\psi$ or $\varphi$ is, which proves the equivalence for inequalities. As the weight does not depend on time, the same argument applies to parabolic equations.
\end{proof}

In order to pass from compactly supported tests to the whole space we cut off in the energy. Fix a smooth nonincreasing $\chi_0:[0,\infty)\to[0,1]$, equal to one on $[0,1]$ and zero on $[2,\infty)$, and set $\chi_R=\chi_0(\Hh/R)$. These functions are compactly supported and increase to one. As $\mathcal T\Hh=0$, they also satisfy $\mathcal T\chi_R=0$. With $U_j$ and $\Hh_j$ from~Lemma~\ref{ca:lem:weighted-tests}, put $\chi_{R,j}=\chi_0(\Hh_j/R)$. Convolution preserves $U_j\geq0$ and $U_j(q)\geq c|q|^2-C$, so at fixed $R$ the supports lie in one compact set. Moreover,
\begin{equation}\label{ca:eq:kinetic-cutoff-approximation}
  \begin{aligned}
    \chi_{R,j}           & \to\chi_R\,,\quad\nabla_p\chi_{R,j}\to\nabla_p\chi_R
    \quad\text{uniformly},                                                            \\
    \mathcal T\chi_{R,j} & =\frac{\chi_0'(\Hh_j/R)}R\,p\cdot(\nabla U_j-\nabla U)\to0
    \quad\text{in }L^2\,.
  \end{aligned}
\end{equation}
The convergence of $\mathcal T\chi_{R,j}$ follows from $\nabla U_j\to \nabla U$ locally in $L^2$, and the terms with momentum derivatives converge uniformly. Hence $\Lop_\eps\chi_{R,j}$ and $\Lop_\eps^*\chi_{R,j}$ converge in $L^2$ to the common expression
\begin{equation}\label{ca:eq:kinetic-cauchy-cutoff}
  \Lop_\eps\chi_R=\Lop_\eps^*\chi_R
  =\frac{\gamma\chi_0'(\Hh/R)}R(d\eps-|p|^2)
  +\frac{\gamma\eps\chi_0''(\Hh/R)}{R^2}|p|^2\,.
\end{equation}
Since $|p|^2\leq4R$ on $\{R\leq\Hh\leq2R\}$, we have for $R\geq1$, with constants depending on $\gamma,\eps,d,\chi_0$,
\begin{equation}\label{ca:eq:kinetic-cutoff-bounds}
  \begin{aligned}
    |\nabla_p\chi_R|                      & \leq CR^{-1/2}\,,\qquad
    |\Lop_\eps^*\chi_R|\leq C\mathbf1_{\{R\leq\Hh\leq2R\}}\,,                              \\
    \|\Lop_\eps^*\chi_R\|_{L^1(\mu_\eps)} & \leq C\mu_\eps\{\Hh\geq R\}\longrightarrow0\,.
  \end{aligned}
\end{equation}
As $\chi_R$ is only Lipschitz in $q$, it need not be a test function. An identity proved for tests in $C_c^\infty(\R^{2d})$ is applied to $\chi_{R,j}$ and passed to $\chi_R$ by~\eqref{ca:eq:kinetic-cutoff-approximation}. In this limit, the uniform convergence of $\chi_{R,j}$ and $\nabla_p\chi_{R,j}$ handles the terms with locally integrable densities or locally finite measures. The terms with locally bounded factors are handled by the $L^2$ convergence of $\mathcal T\chi_{R,j}$, $\Lop_\eps\chi_{R,j}$ and $\Lop_\eps^*\chi_{R,j}$. As $R\to\infty$, the $L^1$ bound shows that $\int a\Lop_\eps^*\chi_R\dd\mu_\eps\to0$ for bounded $a$. The bound on $\nabla_p\chi_R$ takes care of the remaining terms.

The backward kinetic cylinder of radius $r$ centered at $z_0=(t_0,y_0,p_0)$ is
\begin{equation*}
  Q_r(z_0)=\{(t,y,p):t_0-r^2<t\leq t_0,\ |y-y_0-(t-t_0)p_0|<r^3,\ |p-p_0|<r\}\,.
\end{equation*}

\begin{lemma}\label{ca:lem:kinetic-local-estimates}
  Let $0<r_1<r_0$, $Q'=Q_{r_1}(z_0)$ and $Q=Q_{r_0}(z_0)$. Suppose $B\in L^\infty(Q;\R^d)$ and $z$ is a bounded weak solution of
  \begin{equation}\label{ca:eq:kinetic-local-equation}
    (\partial_t+p\cdot\nabla_y)z=\gamma\eps\Delta_pz+B\cdot\nabla_pz+s\,,
  \end{equation}
  with $\nabla_pz\in L^2(Q)$ and $s\in L^\infty(Q)$. Then, for some $\alpha>0$,
  \begin{equation}\label{ca:eq:kinetic-local-holder}
    \|z\|_{C^\alpha(Q')}\leq C\bigl(\|z\|_{L^2(Q)}+\|s\|_{L^\infty(Q)}\bigr)\,.
  \end{equation}
  If instead $z\geq0$ is bounded and satisfies
  \begin{equation*}
    (\partial_t+p\cdot\nabla_y)z\leq\gamma\eps\Delta_pz+B\cdot\nabla_pz
    \quad\text{in distributions},\qquad\nabla_pz\in L^2(Q)\,,
  \end{equation*}
  and if $z$ is a weak subsolution in the sense used in the proofs of~\cite[Theorems~2.1, 2.3 and~3.1]{GIMV}, where truncations $(z-C)_+$ of subsolutions are again subsolutions, then
  \begin{equation}\label{ca:eq:kinetic-local-upper}
    \operatorname*{ess\,sup}_{Q'}z\leq C\|z\|_{L^2(Q)}\,.
  \end{equation}
  Here $\alpha,C$ depend only on $d,\gamma\eps$, the two cylinders and an upper bound for $\|B\|_\infty$; a common time translation of the cylinders does not change them.
\end{lemma}
\begin{proof}
  Theorems~1.4 and~3.1 of~\cite{GIMV} are stated for one fixed pair of cylinders, and we first reduce to that pair. For a general pair $Q_{r_1}(z_0)\subset Q_{r_0}(z_0)$, the reduction uses the Galilean shift $(t,y,p)\mapsto(t-t_0,y-y_0-(t-t_0)p_0,p-p_0)$ and the kinetic scaling $(t,y,p)\mapsto(t/r^2,y/r^3,p/r)$, which multiplies the drift by $r$. It also uses a covering of $Q'$ by finitely many small cylinders whose enlargements lie in $Q$. The constants therefore depend only on the coefficient bound and the two radii, and they do not change under a common time translation.

  The diffusion matrix $\gamma\eps\Id$ is positive definite. As $z$ is bounded, $z\in L^\infty_tL^2_{y,p}(Q)$, as required by the weak class of~\cite[Theorems~1.4 and~3.1]{GIMV}. The constants of these theorems do not involve $\|z\|_\infty$. For a solution, the right-hand side of~\eqref{ca:eq:kinetic-local-equation} puts $(\partial_t+p\cdot\nabla_y)z$ locally in $L^2_{t,y}H^{-1}_p$, because its diffusion term is the momentum divergence of an $L^2$ field and its other terms belong to $L^2$. Thus~\eqref{ca:eq:kinetic-local-holder} follows from~\cite[Theorem~1.4]{GIMV}. For a nonnegative subsolution, let $\delta_*>0$ be the $L^2$ threshold in~\cite[Theorem~3.1]{GIMV} for these cylinders and zero source. If $N=\|z\|_{L^2(Q)}>0$, that theorem applied to $\delta_*z/(2N)$ yields $\operatorname*{ess\,sup}_{Q'}z\leq N/\delta_*$, and if $N=0$, then $z=0$ almost everywhere. This proves~\eqref{ca:eq:kinetic-local-upper}.
\end{proof}

For $\partial_tu-\Lop_\eps{}u=s$, the substitution $z(t,y,p)=u(t,-y,p)$ leads to~\eqref{ca:eq:kinetic-local-equation} with $B(y,p)=-\nabla U(-y)-\gamma p$ and source $s(t,-y,p)$. For $\partial_tu-\Lop_\eps^*u=s$ we take $y=q$ and $B(y,p)=\nabla U(y)-\gamma p$. These drifts are bounded on every compact cylinder. The same substitutions apply to inequalities and to stationary functions after adjoining a time variable. Every subsolution to which we apply~\eqref{ca:eq:kinetic-local-upper} in this paper is either a bounded $z\geq0$ with $\nabla_pz\in L^2_{\loc}$ and $(\partial_t-\mathscr A)z=-cz$ for a bounded $c\geq0$, or the positive part of a solution. In both cases the truncations $(z-C)_+$ are again subsolutions, by~Lemma~\ref{ca:lem:local-chain-rule} as in the proof of~Lemma~\ref{lem:kinetic-upper}. For a compact set $K\subset\R^{2d}$, we cover by finitely many cylinders the image of $K$ under $(q,p)\mapsto(-q,p)$ for $\Lop_\eps$, and $K$ itself for $\Lop_\eps^*$. Transferring back to $(q,p)$, we use~\eqref{ca:eq:kinetic-local-upper} in the following form. Let $z\geq0$ be continuous on $(T_0,\infty)\times\R^{2d}$, with $\nabla_pz\in L^2_{\loc}$, and let $z$ be a subsolution of $(\partial_t-\mathscr A)z\leq0$ in the sense of~Lemma~\ref{ca:lem:kinetic-local-estimates}, where $\mathscr A\in\{\Lop_\eps,\Lop_\eps^*\}$. Then there are a compact $K'\supset K$ and $\tau_K,C_K>0$, independent of $T$, such that
\begin{equation}\label{ca:eq:kinetic-uniform-transfer}
  \sup_Kz(T)\leq C_K\sup_{t\geq T-\tau_K}\|z(t)\|_{L^2(K',\mu_\eps)}\qquad(T>T_0+\tau_K)\,.
\end{equation}

Several proofs below mollify a weak solution in the phase variables, as such, fix a nonnegative symmetric $\varphi\in C_c^\infty(\R^{2d})$ supported in the unit ball with integral one, and put $\varphi_\delta(x)=\delta^{-2d}\varphi(x/\delta)$.

\begin{lemma}\label{ca:lem:commutator}
  Let $I\subset\R$ be an open interval and $D\subset\R^{2d}$ open, and assume only that $U$ is locally Lipschitz on $\pi_qD$. Let $\mathscr A\in\{\Lop_\eps,\Lop_\eps^*\}$. Since $\nabla U$ does not depend on $p$, $\mathscr Aw=b\cdot\nabla w-\varsigma\diver_p((\nabla U)w)+\gamma\eps\Delta_pw$, where $b(q,p)=(p,-\gamma p)$ and $\varsigma=1$ for $\Lop_\eps$, and $b(q,p)=(-p,-\gamma p)$ and $\varsigma=-1$ for $\Lop_\eps^*$. For $w\in L^2_{\loc}(I\times D)$, let $w_\delta=w*\varphi_\delta$ be the convolution in $x$, defined at points of $D$ with distance greater than $\delta$ from $\R^{2d}\setminus D$, and put
  \begin{equation*}
    \mathcal C_\delta=b\cdot\nabla w_\delta-(b\cdot\nabla w)*\varphi_\delta,\qquad
    \mathcal F_\delta=(\nabla U)w_\delta-((\nabla U)w)*\varphi_\delta.
  \end{equation*}
  \begin{enumerate}[label=(\roman*)]
    \item\label{item:commutator-equation} If $(\partial_t-\mathscr A)w=s$ in distributions on $I\times D$, with $s\in L^1_{\loc}(I\times D)$, then
          \begin{equation}\label{ca:eq:kinetic-mollified-equation}
            (\partial_t-\mathscr A)w_\delta=s*\varphi_\delta-\mathcal C_\delta+\varsigma\diver_p\mathcal F_\delta.
          \end{equation}
    \item\label{item:commutator-convergence} With the constant matrix $Db$ of the linear field $b$,
          \begin{equation}\label{ca:eq:kinetic-commutator}
            \mathcal C_\delta(t,x)=\int(w(t,y)-w(t,x))\bigl[Db(x-y)\cdot\nabla\varphi_\delta(x-y)+(\operatorname{tr}Db)\varphi_\delta(x-y)\bigr]\dd y.
          \end{equation}
          For every compact $K\subset I\times D$, as $\delta\downarrow0$,
          \begin{equation}\label{ca:eq:kinetic-force-commutator}
            \|\mathcal C_\delta\|_{L^2(K)}\longrightarrow0,\qquad\|\mathcal F_\delta\|_{L^2(K)}\longrightarrow0.
          \end{equation}
          If $w$ does not depend on $t$ and is continuous on an open set $G\subset D$, then for compact sets $K\subset K'\subset G$, with $K'$ a neighborhood of $K$, and for small $\delta$,
          \begin{equation}\label{ca:eq:kinetic-commutator-bound}
            \|\mathcal C_\delta\|_{L^\infty(K)}\leq C_0\,\omega_{w,K'}(\delta)\longrightarrow0,
          \end{equation}
          where $\omega_{w,K'}(\delta)=\sup\{|w(x)-w(y)|:x,y\in K',\ |x-y|\leq\delta\}$ and $C_0$ depends only on $d,\gamma$ and $\varphi$.
    \item\label{item:commutator-pairing} Let $\chi\in C_c^\infty(I\times D)$, let $K'\subset I\times D$ be a compact set containing its support, and let $a\in L^\infty(K')$ with $\nabla_pa\in L^2(K')$. The pairing
          \begin{equation}\label{ca:eq:kinetic-force-energy-error}
            \int\!\!\int\chi a\rho_\eps\diver_p\mathcal F_\delta\dd x\dd t=-\int\!\!\int\mathcal F_\delta\cdot\nabla_p(\chi a\rho_\eps)\dd x\dd t
          \end{equation}
          has absolute value at most $C\|\mathcal F_\delta\|_{L^2(K')}(\|a\|_{L^\infty(K')}+\|\nabla_pa\|_{L^2(K')})$ and, if $\chi\geq0$, at most
          \begin{equation*}
            \frac{\gamma\eps}2\int\!\!\int\chi|\nabla_pa|^2\dd\mu_\eps\dd t+C\bigl(\|\mathcal F_\delta\|_{L^2(K')}^2+\|a\|_{L^\infty(K')}\|\mathcal F_\delta\|_{L^2(K')}\bigr),
          \end{equation*}
          where $C$ depends only on $\chi$, $\gamma$, $\eps$, $K'$ and $\sup_{K'}\rho_\eps$. Under the standing normalization $U\geq0$, one has $\rho_\eps\leq1$.
  \end{enumerate}
  The same statements hold for functions of $x$ alone, with $I$ and $t$ omitted; then $s$ in~\ref{item:commutator-equation} may be a locally finite signed measure. Since the coefficients do not depend on $t$, an additional convolution in time commutes with $\partial_t-\mathscr A$ and with the formation of $\mathcal C_\delta$ and $\mathcal F_\delta$.
\end{lemma}
\begin{proof}
  Convolution in $x$ commutes with $\partial_t$, $\diver_p$ and $\Delta_p$, and hence $\mathscr Aw_\delta-(\mathscr Aw)*\varphi_\delta=\mathcal C_\delta-\varsigma\diver_p\mathcal F_\delta$. Here $b\cdot\nabla w$ is the distribution $\diver(bw)-(\operatorname{tr}Db)w$, and its convolution, like that of a measure source, is smooth in $x$. This proves~\ref{item:commutator-equation}.

  For~\ref{item:commutator-convergence}, we integrate by parts in this distribution and find that $\mathcal C_\delta$ is the convolution of $w$ with $K_\delta(z)=Dbz\cdot\nabla\varphi_\delta(z)+(\operatorname{tr}Db)\varphi_\delta(z)$. The kernel $K_\delta$ has integral $-\operatorname{tr}Db+\operatorname{tr}Db=0$, which allows us to subtract $w(t,x)$ in~\eqref{ca:eq:kinetic-commutator}. Moreover, $K_\delta$ is supported in the ball of radius $\delta$, and by scaling $\|K_\delta\|_{L^1}\leq|Db|\int|z||\nabla\varphi(z)|\dd z+|\operatorname{tr}Db|=:C_0$. By Minkowski's inequality, $\|\mathcal C_\delta\|_{L^2(K)}\leq C_0\sup_{|z|\leq\delta}\|w(\cdot,\cdot-z)-w\|_{L^2(K)}$, and the right-hand side tends to zero by continuity of translations in $L^2$. If $w$ is continuous on $G$, we take $\delta$ so small that every translate $x-z$ with $x\in K$ and $|z|\leq\delta$ lies in $K'$. Then $|w(x-z)-w(x)|\leq\omega_{w,K'}(\delta)$ in~\eqref{ca:eq:kinetic-commutator}, and~\eqref{ca:eq:kinetic-commutator-bound} follows from the bound $\|K_\delta\|_{L^1}\leq C_0$. The right-hand side of~\eqref{ca:eq:kinetic-commutator-bound} tends to zero by uniform continuity of $w$ on $K'$. Finally, since $\nabla U$ is bounded on a compact neighborhood of the configuration projection of $K$ and $(\nabla U)w\in L^2_{\loc}$,
  \begin{equation*}
    \|\mathcal F_\delta\|_{L^2(K)}\leq\|\nabla U\|_{L^\infty}\|w_\delta-w\|_{L^2(K)}+\|((\nabla U)w)*\varphi_\delta-(\nabla U)w\|_{L^2(K)}\longrightarrow0.
  \end{equation*}

  For~\ref{item:commutator-pairing}, we expand $\nabla_p(\chi a\rho_\eps)=\rho_\eps(\chi\nabla_pa+a\nabla_p\chi-\eps^{-1}\chi ap)$, and the first bound follows from the Cauchy--Schwarz inequality. If $\chi\geq0$, we apply Young's inequality to the pairing of $(\chi\rho_\eps)^{1/2}\mathcal F_\delta$ with $(\chi\rho_\eps)^{1/2}\nabla_pa$; the other two terms are at most $C\|a\|_{L^\infty(K')}\|\mathcal F_\delta\|_{L^2(K')}$. The statements for functions of $x$ alone are proved in the same way.
\end{proof}

\begin{lemma}\label{ca:lem:position-constant}
  Let $V\subset\R^d$ be open and nonempty, and let $w\in L^1_{\loc}(\R^{2d})$ satisfy $\nabla_pw=0$ in distributions on $\R^{2d}$. If $\mathscr Aw=0$ in distributions on $\R^d\times V$ for some $\mathscr A\in\{\Lop_\eps,\Lop_\eps^*\}$, then $w$ is almost everywhere equal to a constant.
\end{lemma}
\begin{proof}
  The mollifications $w*\varphi_\delta$ are smooth with zero momentum gradient, i.e., they are functions of $q$ alone. Their averages over a fixed momentum ball converge in $L^1_{\loc}(\R^d)$, and hence $w(q,p)=a(q)$ almost everywhere, for some $a\in L^1_{\loc}(\R^d)$. In $\mathscr Aw$, every term other than $\pm p\cdot\nabla_qw$ contains a momentum derivative of $w$ or of $(\nabla U)w=\nabla U(q)a(q)$, and therefore vanishes. We are left with $p\cdot\nabla_qa=0$ in distributions on $\R^d\times V$. In order to extract $\nabla_qa$ from this, choose $\eta\in C_c^\infty(V)$ with $\int\eta\dd p=1$, and put $\psi_i=-\partial_{p_i}\eta$. By integration by parts, $\int p_j\psi_i(p)\dd p=\delta_{ij}$. Testing with $\phi(q)\psi_i(p)$, where $\phi\in C_c^\infty(\R^d)$, we therefore obtain
  \begin{equation*}
    0=\int a(q)\,p\cdot\nabla_q\phi(q)\,\psi_i(p)\dd q\dd p
    =\int a(q)\partial_{q_i}\phi(q)\dd q\,.
  \end{equation*}
  Hence $\nabla_qa=0$ in distributions on $\R^d$, and $a$ is almost everywhere constant on the connected space $\R^d$.
\end{proof}

\subsection{Weak Cauchy problems}

We solve the Cauchy problem in the whole space, with bounded data, source and absorption. On the bounded products $B_R^q\times B_R^p$ the weak theory of Zhu~\cite{Zhu2024} supplies approximating solutions. With the Gibbs density as weight, the Hamiltonian transport cancels, which leads to energy estimates independent of $R$. They pass to the whole space, because $\nabla U$ is locally bounded and~\eqref{eq:confinement} makes $\mu_\eps$ finite and the cutoffs $\chi_R$ compactly supported.

For $T>0$, bounded initial data $f$, a bounded source $g$ on $(0,T)\times\R^{2d}$, and $0\leq\kappa\in L^\infty(\R^{2d})$, consider
\begin{equation}\label{ca:eq:kinetic-cauchy}
  \partial_tu-\Lop_\eps{}u+\kappa u=g\,,\qquad u(0)=f\,.
\end{equation}
Its weak formulation reads
\begin{equation}\label{ca:eq:kinetic-cauchy-weak}
  \int_0^T\!\!\int u(-\partial_t\varphi-\Lop_\eps^*\varphi+\kappa\varphi)\dd\mu_\eps\dd t
  =\int_0^T\!\!\int g\varphi\dd\mu_\eps\dd t+\int f\varphi(0)\dd\mu_\eps
\end{equation}
for every smooth test function with compact support in $[0,T)\times\R^{2d}$. We call a bounded function $u_1$ in the class of~Lemma~\ref{ca:lem:pde-kinetic-evolution} below a subsolution with datum $f_1$ and source $g_1$ if $u_1(0)=f_1$ and $\partial_tu_1-\Lop_\eps u_1+\kappa u_1\leq g_1$ in distributions on $(0,T)\times\R^{2d}$. Supersolutions are defined by the reverse inequality.

\begin{lemma}\label{ca:lem:local-chain-rule}
  Let $I$ be an open time interval and $D\subset\R^{2d}$ open. Assume that $U$ is locally Lipschitz on $\pi_qD$, and fix $\gamma,\eps>0$. Let $\mathscr A\in\{\Lop_\eps,\Lop_\eps^*\}$, and let $\mathscr A^*$ denote the other operator of the pair, its formal Gibbs adjoint, with the operators and Gibbs density defined locally by \eqref{eq:gibbs}, \eqref{eq:generator}, and \eqref{eq:adjoint}. Suppose that $u$ is locally bounded on $I\times D$, $\nabla_pu,r\in L^2_{\loc}(I\times D)$, and $(\partial_t-\mathscr A)u=r$ in distributions. If $\beta\in C^2(\R)$, then, in distributions,
  \begin{equation*}
    (\partial_t-\mathscr A)\beta(u)=\beta'(u)r-\gamma\eps\beta''(u)|\nabla_pu|^2.
  \end{equation*}
  For $\eta\in C_c^\infty(I\times D)$ the corresponding weighted identity is
  \begin{equation*}
    \int\!\!\int\bigl[\beta(u)(-\partial_t\eta-\mathscr A^*\eta)
      -\eta\beta'(u)r+\gamma\eps\eta\beta''(u)|\nabla_pu|^2\bigr]\dd\mu_\eps\dd t=0.
  \end{equation*}
  The same conclusions hold for stationary $u$ and $-\mathscr A u=r$, with the time derivative omitted.
\end{lemma}
\begin{proof}
  Let $u_\delta=u*\varphi_\delta$, $\eta\in C_c^\infty(I\times D)$, and let $\mathcal C_\delta,\mathcal F_\delta$ be the commutators of~Lemma~\ref{ca:lem:commutator} for $u$, on a compact neighborhood of $\operatorname{supp}\eta$ in $I\times D$. By that lemma, $(\partial_t-\mathscr A)u_\delta=r*\varphi_\delta-\mathcal C_\delta+\varsigma\diver_p\mathcal F_\delta$ and $\mathcal C_\delta,\mathcal F_\delta\to0$ in $L^2_{\mathrm{loc}}(I\times D)$. Moreover, $r*\varphi_\delta\to r$ and $\nabla_pu_\delta\to\nabla_pu$ also in $L^2_{\mathrm{loc}}(I\times D)$.

  For fixed $\delta$, the mollified equation shows that the time derivative of $u_\delta$ is locally in $L^2$. We multiply the equation by $\eta\beta'(u_\delta)\rho_\eps$ and integrate. This weighted integration by parts rests on the identity $\diver_{q,p}(\rho_\eps(p,-\nabla U))=0$, which is justified for locally Lipschitz $U$ by~Lemma~\ref{ca:lem:weighted-tests}\ref{item:weighted-tests-convergence}. On a smaller compact set the mollifications stay uniformly bounded, so the first two derivatives of $\beta$ are bounded on their range. By~Lemma~\ref{ca:lem:commutator}\ref{item:commutator-pairing}, with $a=\beta'(u_\delta)$, the force error is at most a constant times $\|\mathcal F_\delta\|_2(1+\|\nabla_pu_\delta\|_2)$, and hence it vanishes in the limit. Along a subsequence $u_\delta\to u$ almost everywhere, and $\beta''(u_\delta)$ is bounded by one constant. As also $\nabla_pu_\delta\to\nabla_pu$ in local $L^2$, dominated convergence yields $\beta''(u_\delta)|\nabla_pu_\delta|^2\to\beta''(u)|\nabla_pu|^2$ in local $L^1$. In the other integrals, the bounded factors $\beta(u_\delta)$ and $\beta'(u_\delta)$ converge by the same almost-everywhere convergence and the local $L^2$ convergence of $r*\varphi_\delta$. This proves the weighted identity, and the ordinary distributional identity follows from~Lemma~\ref{ca:lem:weighted-tests}\ref{item:weighted-tests-equivalence}. For a stationary equation we adjoin an independent time variable and use a time test of integral one.
\end{proof}

\begin{lemma}\label{ca:lem:pde-kinetic-evolution}
  Assume \eqref{eq:confinement}. Problem \eqref{ca:eq:kinetic-cauchy} has a unique bounded weak solution with
  \begin{equation*}
    u\in C([0,T];L^2(\mu_\eps))\,,\qquad \nabla_pu\in L^2((0,T)\times\R^{2d},\dd t\dd\mu_\eps)\,.
  \end{equation*}
  If $u_1$ is a bounded subsolution and $u_2$ a bounded supersolution in this class, with the same $\kappa$, data $f_1\leq f_2$ and sources $g_1\leq g_2$, then $u_1\leq u_2$. The solution is locally H\"older continuous for positive time and obeys
  \begin{equation}\label{ca:eq:kinetic-cauchy-energy}
    \frac12\|u(t)\|_2^2+\int_0^t\!\!\left[\mathcal E_\eps(u(s))+\int\kappa u(s)^2\dd\mu_\eps\right]\dd s
    =\frac12\|f\|_2^2+\int_0^t\!\!\int gu\dd\mu_\eps\dd s\,.
  \end{equation}
  Moreover, $|u(t)|\leq\|f\|_\infty+t\|g\|_\infty$ almost everywhere. If $u_1,u_2$ are two such solutions with data $f_1,f_2$ and the same source and absorption, then $\|(u_1(t)-u_2(t))_+\|_2\leq\|(f_1-f_2)_+\|_2$. If $w,r\in L^\infty(\R^{2d})$ and $-\Lop_\eps w=r$ in distributions, then $\nabla_pw\in L^2(\mu_\eps)$ and $\gamma\eps\int|\nabla_pw|^2\dd\mu_\eps=\int rw\dd\mu_\eps$; if, moreover, $r=g_0-\kappa w$ for a bounded $g_0$, then the time-independent function $u(t)=w$ is the solution of~\eqref{ca:eq:kinetic-cauchy} with datum $w$ and source $g_0$. The same conclusions hold with $\Lop_\eps^*$ in place of $\Lop_\eps$. The solutions do not depend on the representative of $\nabla U$.
\end{lemma}
\begin{proof}
  Fix $\gamma,\eps,T>0$, and put $M=\|f\|_\infty$, $S=\|g\|_\infty$, $M_T=M+TS$, and $Z_\eps=\mu_\eps(\R^{2d})<\infty$. Throughout the proof, constants may depend on $\gamma,\eps,T$. We construct $u$ as a limit of solutions on bounded boxes, and then derive the energy identity and comparison from the chain rule.

  \emph{Step 1: Construction on a bounded product ball $B_R^q\times B_R^p$.} For integers $R\geq1$, let $D_R=B_R^q\times B_R^p$, and let $\varphi_\delta$ be the mollifier fixed before~Lemma~\ref{ca:lem:commutator}. Choose $0\leq\eta_R\leq1$ smooth, equal to one on $D_{R/2}$ and compactly supported in $D_R$, and set $f_R=\eta_R(f*\varphi_{1/R})$. Then $|f_R|\leq M$, and by differentiation of integrals and dominated convergence, $f_R\to f$ almost everywhere and in $L^2(\mu_\eps)$.

  We then solve
  \begin{equation*}
    \partial_tu_R-\Lop_\eps{}u_R+\kappa u_R=g\quad\text{in }(0,T)\times D_R\,,\qquad u_R(0)=f_R\,,
  \end{equation*}
  with zero trace on $B_R^q\times\partial B_R^p$. On $\partial B_R^q\times B_R^p$ the trace $\operatorname{Tr}_qu_R$, i.e., the boundary function in the weak formulation of~\cite[Lemma~2.5]{Zhu2024}, is zero on
  \begin{equation*}
    \Gamma_{R,\mathrm{in}}=\{(q,p)\in\partial B_R^q\times B_R^p:p\cdot\nvec_q>0\}\,,\qquad \nvec_q=q/R\,.
  \end{equation*}
  In order to apply~\cite[Lemma~2.7]{Zhu2024}, we set $z_R(t,y,p)=u_R(t,-y,p)$, which solves
  \begin{equation*}
    \partial_tz_R+p\cdot\nabla_yz_R
    =\gamma\eps\Delta_pz_R-(\nabla U(-y)+\gamma p)\cdot\nabla_pz_R-\kappa(-y,p)z_R+g(t,-y,p)\,.
  \end{equation*}
  On $D_R$ the matrix $\gamma\eps\Id$ is positive definite and $\nabla U(-y)+\gamma p$ is bounded. Both factors of $D_R$ have smooth boundaries. As the extension required by that lemma we use $f_R(-y,p)$, constant in time. It vanishes near both parts of the boundary, and $f_R$, $\nabla_pf_R$ and $p\cdot\nabla_y[f_R(-y,p)]$ are square integrable. The lemma therefore provides $u_R\in C([0,T];L^2(D_R))$ with $\nabla_pu_R\in L^2((0,T)\times D_R)$ and the prescribed traces. In order to bound $u_R$ we compare it with the functions $a_\pm(t)=\pm(M+tS)$, which satisfy
  \begin{equation*}
    (\partial_t-\Lop_\eps+\kappa)a_+=S+\kappa(M+tS)\geq g\,,\qquad
    (\partial_t-\Lop_\eps+\kappa)a_-\leq g\,.
  \end{equation*}
  Testing the differences with their positive parts, as in~\cite[Lemma~2.8]{Zhu2024}, we obtain $a_-\leq u_R\leq a_+$.

  For the weighted energy bound we use~\cite[Lemma~2.5]{Zhu2024} with $\beta(z)=z^2/2$. We first show, by approximation, that $\rho_\eps$ is an admissible test function in this formula. With $\Hh_j$ from~Lemma~\ref{ca:lem:weighted-tests}, put $\rho_{\eps,j}=e^{-\Hh_j/\eps}$. We first test with $\rho_{\eps,j}\zeta_h$, where $\zeta_h(p)$ is zero near $\partial B_R^p$, equals one when $|p|\leq R-h$, takes values in $[0,1]$, and satisfies $|\nabla_p\zeta_h|\leq C/h$. Let~$E_h=(0,t)\times B_R^q\times\{R-h<|p|<R\}$.
  Integrating along radii to $\partial B_R^p$ and using the zero momentum trace, we get
  \begin{equation*}
    \int_{E_h}u_R^2\dd x\dd\tau\leq C_Rh^2\int_{E_h}|\nabla_pu_R|^2\dd x\dd\tau\,.
  \end{equation*}
  Consequently, both $h^{-1}\int_{E_h}u_R^2$ and
  \begin{equation*}
    \frac1h\left(\int_{E_h}u_R^2\right)^{1/2}
    \left(\int_{E_h}|\nabla_pu_R|^2\right)^{1/2}
    \leq C_R\int_{E_h}|\nabla_pu_R|^2
  \end{equation*}
  tend to zero as $h\downarrow0$, which removes every term containing $\nabla_p\zeta_h$. The integral on $\partial B_R^q\times B_R^p$ converges by the trace bound in~\cite[Lemma~2.5]{Zhu2024} and the boundedness of the momentum domain. Now let $j\to\infty$. We apply Lemma~\ref{ca:lem:weighted-tests}\ref{item:weighted-tests-convergence} with $D=\R^{2d}$ and a $\varphi\in C_c^2(\R^{2d})$ equal to one on $\overline{D_R}$. On this fixed set, the weights and their first two momentum derivatives converge uniformly, and their first position derivatives converge in $L^2$. Thus $\rho_\eps$ is an admissible test, and we use it in formula (2.3). In the interior, the weight identities displayed at the start of the preceding subsection cancel the terms containing $\nabla U$ and those containing $\gamma p$. On $\partial B_R^q\times B_R^p$ the contribution from $-\mathcal T$ is $-\frac12(p\cdot\nvec_q)(\operatorname{Tr}_qu_R)^2\rho_\eps$. As $\operatorname{Tr}_qu_R=0$ on $\Gamma_{R,\mathrm{in}}$, we obtain
  \begin{align}\label{ca:eq:kinetic-box-energy}
     & \frac12\int_{D_R}u_R(t)^2\dd\mu_\eps
    +\int_0^t\!\!\int_{D_R}\bigl(\gamma\eps|\nabla_pu_R|^2+\kappa u_R^2\bigr)\dd\mu_\eps\dd\tau\notag                                    \\
     & \quad+\frac12\int_0^t\!\!\int_{\partial B_R^q\times B_R^p}(-p\cdot\nvec_q)_+(\operatorname{Tr}_qu_R)^2\rho_\eps\dd S\dd\tau\notag \\
     & =\frac12\int_{D_R}f_R^2\dd\mu_\eps+\int_0^t\!\!\int_{D_R}gu_R\dd\mu_\eps\dd\tau\,.
  \end{align}
  The term on $\partial B_R^q\times B_R^p$ is nonnegative, and the right-hand side is at most $Z_\eps(M^2/2+TSM_T)$, independently of $R$.

  \emph{Step 2: The whole-space solution and its initial value.} In the following convergence statements we extend $u_R$ and $\nabla_pu_R$ by zero. By the bounds of Step~1 there is a subsequence such that
  \begin{equation}\label{ca:eq:u_R-weak*limit}
    u_R\rightharpoonup^*u\quad\text{in }L^\infty((0,T)\times\R^{2d})\,,\qquad
    \nabla_pu_R\rightharpoonup W\quad\text{in }L^2(\dd t\dd\mu_\eps)\,.
  \end{equation}
  Let $\psi\in C_c^\infty((0,T)\times\R^{2d})$. As $\rho_\eps$ is bounded above and below on $\supp\psi$, the function $\psi/\rho_\eps$ is an admissible weighted $L^2$ test. Testing with it and integrating by parts, we see that $W=\nabla_pu$ in distributions. By the weighted bound, $\nabla_pu\in L^2(\dd t\dd\mu_\eps)$. Next we test the equation for $u_R$ with a smooth function compactly supported in $[0,T)\times\R^{2d}$. Letting $R\to\infty$, the convergence of $u_R$ and $f_R$ yields~\eqref{ca:eq:kinetic-cauchy-weak}.

  We also need a representative of $u$ at every time. For $\psi\in C_c^\infty(\R^{2d})$ and $R$ large enough that $\supp\psi\subset D_R$, the weak equation reads
  \begin{equation*}
    \frac{\dd}{\dd t}\int u_R(t)\psi\dd\mu_\eps
    =\int u_R(t)(\Lop_\eps^*\psi-\kappa\psi)\dd\mu_\eps+\int g(t)\psi\dd\mu_\eps\,.
  \end{equation*}
  The absolute value of this derivative is at most
  \begin{equation*}
    M_T\|\Lop_\eps^*\psi-\kappa\psi\|_{L^1(\mu_\eps)}+S\|\psi\|_{L^1(\mu_\eps)}\,.
  \end{equation*}
  We combine this bound with the uniform bound $\|u_R(t)\|_{L^2(\mu_\eps)}\leq M_TZ_\eps^{1/2}$ and the density of such $\psi$ in $L^2(\mu_\eps)$. By the Arzel\`a--Ascoli theorem and a diagonal argument, there is a subsequence along which $u_R(t)$ converges weakly in $L^2(\mu_\eps)$, uniformly in $t\in[0,T]$, to a weakly continuous representative $u(t)$. This representative coincides, for almost every $t$ with the weak limit of $u_R$ of \eqref{ca:eq:u_R-weak*limit}. At $t=0$ we have $u_R(0)=f_R\to f$ in $L^2(\mu_\eps)$, so $u(0)=f$. For each $t$, we test $-(M+tS)\leq u_R(t)\leq M+tS$ against nonnegative $L^2(\mu_\eps)$ functions and take the limit, and we conclude that $|u(t)|\leq M+tS$ almost everywhere.

  If we drop the two nonnegative integrals on the left of \eqref{ca:eq:kinetic-box-energy}, lower semicontinuity yields
  \begin{equation*}
    \|u(t)\|_2^2\leq\|f\|_2^2+2tSM_TZ_\eps\,.
  \end{equation*}
  Thus $\limsup_{t\downarrow0}\|u(t)\|_2\leq\|f\|_2$, which together with weak continuity shows that $u(t)\to f$ strongly in $L^2(\mu_\eps)$.

  \emph{Step 3: The chain rule for $\beta(u)$.} Fix $0<s<t\leq T$ and $0\leq\chi\in C_c^\infty(\R^{2d})$. By Steps 1--2 and~Lemma~\ref{ca:lem:weighted-tests}, Lemma~\ref{ca:lem:local-chain-rule} applies with source $g-\kappa u$. Its weighted identity yields, at almost every pair of endpoints,
  \begin{align}\label{ca:eq:kinetic-local-chain-rule}
     & \int\chi\beta(u(t))\dd\mu_\eps
    +\int_s^t\!\!\int\chi\bigl(\gamma\eps\beta''(u)|\nabla_pu|^2+\kappa u\beta'(u)\bigr)\dd\mu_\eps\dd\tau\notag \\
     & =\int\chi\beta(u(s))\dd\mu_\eps
    +\int_s^t\!\!\int\chi g\beta'(u)\dd\mu_\eps\dd\tau
    +\int_s^t\!\!\int\beta(u)\Lop_\eps^*\chi\dd\mu_\eps\dd\tau\,.
  \end{align}
  where $\beta$ is to be determined later.
  For the weakly continuous representative from Step 2, the identity holds at every pair of the stated endpoints. In order to see this, we repeat the spatial mollification of~Lemma~\ref{ca:lem:commutator} with $w=u$, as in the proof of Lemma~\ref{ca:lem:local-chain-rule}, and integrate the mollified equation \eqref{ca:eq:kinetic-mollified-equation} from $s$ to $t$. For a fixed mollification radius $\delta$, the time derivative is in $L^2_{\loc}$, and the endpoint values are the spatial convolutions of that representative. These converge strongly in local $L^2$ at each endpoint. The integrals from $s$ to $t$ with source $g-\kappa u$converge to those in~\eqref{ca:eq:kinetic-local-chain-rule} and, as in the lemma, $\mathcal{C}_\delta,\mathcal{F}_\delta$ converge to 0 in $L^2_{\loc}$. This is the interior calculation of~\cite[Lemma~2.5]{Zhu2024}, with the $\mathcal{C}_\delta,\mathcal{F}_\delta$ justified for the present coefficients and weight. For $\beta(r)=r^2/2$ we get
  \begin{align}\label{ca:eq:kinetic-cauchy-local-energy}
     & \frac12\int\chi u(t)^2\dd\mu_\eps
    +\int_s^t\!\!\int\chi\bigl(\gamma\eps|\nabla_pu|^2+\kappa u^2\bigr)\dd\mu_\eps\dd\tau\notag \\
     & =\frac12\int\chi u(s)^2\dd\mu_\eps
    +\int_s^t\!\!\int\chi gu\dd\mu_\eps\dd\tau
    +\frac12\int_s^t\!\!\int u^2\Lop_\eps^*\chi\dd\mu_\eps\dd\tau\,.
  \end{align}

  \emph{Step 4: The energy identity, comparison and uniqueness.} We now use the cutoffs $\chi_R$ defined before~Lemma~\ref{ca:lem:kinetic-local-estimates}. As $u$ is bounded and the densities in~\eqref{ca:eq:kinetic-cauchy-local-energy} are locally integrable over $[s,t]$, the approximation argument after~\eqref{ca:eq:kinetic-cutoff-bounds} shows that~\eqref{ca:eq:kinetic-cauchy-local-energy} holds with $\chi_R$. The last term satisfies
  \begin{equation*}
    \left|\int_s^t\!\!\int u^2\Lop_\eps^*\chi_R\dd\mu_\eps\dd\tau\right|
    \leq (t-s)M_T^2\|\Lop_\eps^*\chi_R\|_{L^1(\mu_\eps)}\longrightarrow0
  \end{equation*}
  by~\eqref{ca:eq:kinetic-cutoff-bounds}. Since $\chi_R\uparrow1$, we may now let $R\to\infty$ in \eqref{ca:eq:kinetic-cauchy-local-energy}. The integrals containing $u^2$, $\kappa u^2$ and $gu$ converge because $u$ is bounded and $Z_\eps$ is finite. The integral of $\chi_R|\nabla_pu|^2$ converges by monotone convergence. Letting $s\downarrow0$, we then obtain \eqref{ca:eq:kinetic-cauchy-energy}, since $u(s)\to f$ in $L^2$ and the time integrands are integrable. In particular, $t\mapsto\|u(t)\|_2$ is continuous, and this continuity of the norm together with weak continuity yields strong continuity.

  In order to prove comparison, let $z=u_1-u_2$, where $u_1,u_2$ have initial values $f_1\leq f_2$ and sources $g_1\leq g_2$, with the same $\kappa$. We approximate $\frac12r_+^2$ as follows. Let $\beta_a\in C^2(\R)$, $a>0$, be convex with $\beta_a(0)=0$, $0\leq\beta_a''\leq1$ and $0\leq\beta_a'(r)\leq r_+$. As $a\downarrow0$, we require that $\beta_a\to\frac12r_+^2$, $\beta_a'\to r_+$, $\beta_a''\to\mathbf1_{\{r>0\}}$ pointwise. For instance, we may take $\beta_a''(r)=h(r/a)$ with a smooth nondecreasing $h$ equal to zero on $(-\infty,0]$ and to one on $[1,\infty)$. We apply~\eqref{ca:eq:kinetic-local-chain-rule} to $z$, with source $g_1-g_2$ and $\beta=\beta_a$. On the range of $z$ we have $0\leq\beta_a''\leq1$ and $0\leq\beta_a'\leq z_+$, so every term is integrable with bounds independent of $a$. When $a\downarrow0$, dominated convergence applies in every term, because $z$ is bounded and $\nabla_pz$ is locally square integrable. Moreover, $\nabla_pz_+=\mathbf1_{\{z>0\}}\nabla_pz$ and $\kappa z z_+=\kappa z_+^2$. Taking $\chi=\chi_R$ and letting first $R\to\infty$ and then $s\downarrow0$, we arrive at
  \begin{align*}
    \frac12\|z_+(t)\|_2^2
    +\int_0^t\!\!\int\bigl(\gamma\eps|\nabla_pz_+|^2+\kappa z_+^2\bigr)\dd\mu_\eps\dd\tau
     & \leq\frac12\|(f_1-f_2)_+\|_2^2                               \\
     & \quad+\int_0^t\!\!\int(g_1-g_2)z_+\dd\mu_\eps\dd\tau\leq0\,.
  \end{align*}
  Thus $u_1\leq u_2$. 

  For a bounded subsolution $u_1$ and a bounded supersolution $u_2$ in the stated $C_tL^2\cap L^2_tH^1_p$ class, the equation for $z$ has an additional term $-\nu$ on the right. Here $\nu$ is a nonnegative distribution, hence a nonnegative locally finite measure. For $0<s<t<T$ we also convolve in time, with a nonnegative smooth kernel $\theta_\eta$, and the additional term in the preceding calculation is
  \begin{equation*}
    -\int_s^t\!\!\int\chi\beta_a'(z_{\delta,\eta})\rho_\eps\,
    (\nu*(\theta_\eta\otimes\varphi_\delta))\dd x\dd\tau\leq0\,.
  \end{equation*}
  We discard it before passing to the limit. We first let $\eta\downarrow0$, then $\delta\downarrow0$ and $a\downarrow0$; the integrals and endpoint values converge by the strong local $L^2$ convergence and the time continuity assumed in this class. The limits $R\to\infty$ and $s\downarrow0$ yield the same inequality for $z_+$ when $t<T$, and continuity in $L^2$ extends it to $t=T$. This proves comparison for these subsolutions and supersolutions. Applying it in both directions with identical data, we obtain uniqueness.

  \emph{Step 5: Bounded stationary solutions.} Let $w,r\in L^\infty(\R^{2d})$ satisfy $-\Lop_\eps{}w=r$ in distributions. As $\nabla U$ does not depend on $p$, we may write $\nabla U\cdot\nabla_pw=\diver_p((\nabla U)w)$, as in~\eqref{ca:eq:kinetic-distribution-convention}. We first prove that $\nabla_pw\in L^2_{\loc}$. Put $w_\delta=w*\varphi_\delta$, and let $\mathcal C_\delta^w,\mathcal F_\delta^w$ be as in~Lemma~\ref{ca:lem:commutator} for $w$ and $\mathscr A=\Lop_\eps$. By that lemma,
  \begin{equation*}
    -\Lop_\eps{}w_\delta=r*\varphi_\delta-\mathcal C_\delta^w+\diver_p\mathcal F_\delta^w\,,
  \end{equation*}
  and both $\mathcal C_\delta^w,\mathcal F_\delta^w$ tend to zero in local $L^2$, which uses only $w,\nabla U\in L^\infty_{\loc}$. We take $\chi=\eta^2$ with $\eta\in C_c^\infty$, multiply this equation by $\chi w_\delta\rho_\eps$ and integrate, which leads to
  \begin{align*}
    \gamma\eps\int\chi|\nabla_pw_\delta|^2\dd\mu_\eps
     & =\int\chi w_\delta(r*\varphi_\delta-\mathcal C_\delta^w)\dd\mu_\eps
    +\frac12\int w_\delta^2\Lop_\eps^*\chi\dd\mu_\eps                             \\
     & \quad-\int\mathcal F_\delta^w\cdot\nabla_p(\chi w_\delta\rho_\eps)\dd x\,.
  \end{align*}
  Fix a compact $K'$ containing $\supp\eta$. By Lemma~\ref{ca:lem:commutator}\ref{item:commutator-pairing}, with $a=w_\delta$, the absolute value of the last term is at most
  \begin{equation*}
    \frac{\gamma\eps}2\int\chi|\nabla_pw_\delta|^2\dd\mu_\eps
    +C_{\eta,\eps}\left(\|\mathcal F_\delta^w\|_{L^2(K')}^2+\|w\|_\infty\|\mathcal F_\delta^w\|_{L^2(K')}\right)\,.
  \end{equation*}
  The other terms are bounded uniformly in $\delta$. Indeed, $|w_\delta|\leq\|w\|_\infty$ and $|r*\varphi_\delta|\leq\|r\|_\infty$ for every $\delta$. Moreover, $\Lop_\eps^*\chi$ is bounded on $K'$. Absorbing the displayed gradient term, we obtain a uniform bound for $\int\eta^2|\nabla_pw_\delta|^2\dd\mu_\eps$. On each compact set where $\eta=1$, a subsequence of $\nabla_pw_\delta$ then converges weakly in $L^2$, and its limit is $\nabla_pw$, as $w_\delta\to w$ in $L^2_{\loc}$. Choosing $\eta$ equal to one on each member of a compact exhaustion, we conclude that $\nabla_pw\in L^2_{\loc}$.

  Thus the hypotheses of~Lemma~\ref{ca:lem:local-chain-rule} for the stationary equation $-\Lop_\eps w=r$ hold. Its weighted identity with $\beta(z)=z^2/2$ and $\eta=\chi\in C_c^\infty(\R^{2d})$ reads
  \begin{equation*}
    \gamma\eps\int\chi|\nabla_pw|^2\dd\mu_\eps
    =\int\chi rw\dd\mu_\eps+\frac12\int w^2\Lop_\eps^*\chi\dd\mu_\eps\,.
  \end{equation*}
  By the approximation argument after~\eqref{ca:eq:kinetic-cutoff-bounds}, we may use $\chi_R$ in this identity. The last term then tends to zero by \eqref{ca:eq:kinetic-cutoff-bounds} and $|w|\leq\|w\|_\infty$. The integral of $\chi_Rrw$ converges because $|rw|\leq\|r\|_\infty\|w\|_\infty$ and $Z_\eps<\infty$. By monotone convergence we conclude that
  \begin{equation*}
    \nabla_pw\in L^2(\mu_\eps)\,,\qquad
    \gamma\eps\int|\nabla_pw|^2\dd\mu_\eps=\int rw\dd\mu_\eps\,.
  \end{equation*}
  Finally, let $r=g_0-\kappa w$ with a bounded $g_0$. By~Lemma~\ref{ca:lem:weighted-tests}, the stationary equation holds in the weighted formulation~\eqref{ca:eq:kinetic-distribution-convention}. We apply it at each time to a test function on $[0,T)\times\R^{2d}$ and use $\int_0^T\!\!\int w(-\partial_t\varphi)\dd\mu_\eps\dd t=\int w\varphi(0)\dd\mu_\eps$. In this way we see that $u(t)=w$ satisfies~\eqref{ca:eq:kinetic-cauchy-weak} with datum $w$ and source $g_0$. This function is bounded, constant in time with values in $L^2(\mu_\eps)$, and $\nabla_pw\in L^2(\mu_\eps)$, so by uniqueness it is the solution.

  \emph{Step 6: Continuity for $t>0$ and the equation with $\Lop_\eps^*$.} Put $z(t,y,p)=u(t,-y,p)$. On each compact cylinder in positive time, $z$ is bounded and $\nabla_pz\in L^2$. By the substitution after~Lemma~\ref{ca:lem:kinetic-local-estimates}, $z$ solves~\eqref{ca:eq:kinetic-local-equation} with bounded drift and bounded source $(g-\kappa u)(t,-y,p)$. Thus Lemma~\ref{ca:lem:kinetic-local-estimates} applies, and its estimate provides a H\"older continuous representative on each smaller cylinder. These representatives patch to a locally H\"older continuous representative for all positive times.

  For the equation with $\Lop_\eps^*$, momentum reflection transfers all of the above, including the stationary case of Step~5. Finally, two representatives of $\nabla U$ agree almost everywhere and therefore lead to identical integrals in \eqref{ca:eq:kinetic-cauchy-weak}. By uniqueness, they give the same $u$.
\end{proof}

\begin{lemma}\label{ca:lem:duality}
  Assume \eqref{eq:confinement} and fix $\gamma,\eps>0$.
  \begin{enumerate}[label=(\roman*)]
    \item If $u,w$ are bounded, $\nabla_pu,\nabla_pw\in L^2(\mu_\eps)$, and $-\Lop_\eps u=r$, $-\Lop_\eps^*w=r^*$ in distributions with bounded $r,r^*$, then
          \begin{equation}\label{ca:eq:stationary-pairing}
            \int rw\dd\mu_\eps=\int ur^*\dd\mu_\eps.
          \end{equation}
    \item Let $u$ be the solution of~\eqref{ca:eq:kinetic-cauchy} with datum $f$, source $g$ and absorption $\kappa$, and let $u^*$ be the solution of the corresponding equation with $\Lop_\eps^*$, datum $f^*$, source $g^*$ and the same absorption, all data bounded. Then, for $0<t\leq T$,
          \begin{equation}\label{ca:eq:cauchy-duality}
            \int u(t)f^*\dd\mu_\eps-\int fu^*(t)\dd\mu_\eps
            =\int_0^t\!\!\int\bigl[g(\tau)u^*(t-\tau)-u(\tau)g^*(t-\tau)\bigr]\dd\mu_\eps\dd\tau.
          \end{equation}
  \end{enumerate}
\end{lemma}
\begin{proof}
  Formally, both identities express that $\Lop_\eps^*$ is the adjoint of $\Lop_\eps$ in $L^2(\mu_\eps)$. Recall that $\mathcal T=p\cdot\nabla_q-\nabla U\cdot\nabla_p$.

  \emph{Step 1: Stationary identity with a cutoff.} Under the hypotheses of (i), we prove that, for every compactly supported smooth $\chi$,
  \begin{equation}\label{ca:eq:local-pairing}
    \int\chi(rw-ur^*)\dd\mu_\eps
    =\int uw\,\mathcal T\chi\dd\mu_\eps
    +\gamma\eps\int(w\nabla_pu-u\nabla_pw)\cdot\nabla_p\chi\dd\mu_\eps\,.
  \end{equation}
  For smooth functions this follows from the antisymmetry of $\mathcal T$ and the symmetry of $\gamma\eps\Delta_p-\gamma p\cdot\nabla_p$ in $L^2(\mu_\eps)$, recorded before~\eqref{ca:eq:pde-k1-core-energy}. In general, we mollify and set $u_\delta=u*\varphi_\delta$ and $w_\delta=w*\varphi_\delta$, where the star between two functions denotes convolution in $(q,p)$. Let $\mathcal C_\delta,\mathcal F_\delta$ be as in of~Lemma~\ref{ca:lem:commutator} for $u$ and $\Lop_\eps$, and $\mathcal C_\delta^*,\mathcal F_\delta^*$ those for $w$ and $\Lop_\eps^*$. By that lemma, the convolved equations are
  \begin{equation*}
    -\Lop_\eps{}u_\delta=r*\varphi_\delta-\mathcal C_\delta+\diver_p\mathcal F_\delta\,,\qquad
    -\Lop_\eps^*w_\delta=r^* *\varphi_\delta-\mathcal C_\delta^*-\diver_p\mathcal F_\delta^*\,,
  \end{equation*}
  and each of $\mathcal C_\delta,\mathcal F_\delta,\mathcal C_\delta^*,\mathcal F_\delta^*$ tend to zero in local $L^2$, while the convolutions of the momentum gradients converge in that space. Fix a compact $K'$ containing $\supp\chi$. When we pair the equations, Lemma~\ref{ca:lem:commutator}\ref{item:commutator-pairing} bounds the divergence errors by
  \begin{equation*}
    C_\chi\bigl(\|\mathcal F_\delta\|_{2,K'}+\|\mathcal F_\delta^*\|_{2,K'}\bigr)
    \bigl(1+\|\nabla_pu_\delta\|_{2,K'}
    +\|\nabla_pw_\delta\|_{2,K'}\bigr)\longrightarrow0\,.
  \end{equation*}
  The mollifications $u_\delta,w_\delta,r*\varphi_\delta,r^**\varphi_\delta$ converge strongly in $L^2(K')$, and $\mathcal C_\delta,\mathcal C_\delta^*\to0$ there. By Cauchy--Schwarz, all products in the remaining terms therefore converge in $L^1(K')$, and this proves~\eqref{ca:eq:local-pairing}.

  \emph{Step 2: Removal of the cutoff.} By the approximation argument after~\eqref{ca:eq:kinetic-cutoff-bounds},~\eqref{ca:eq:local-pairing} holds with $\chi=\chi_R$. As $\mathcal T\chi_R=0$, only the term with $\nabla_p\chi_R$ remains on the right, and by the bound $|\nabla_p\chi_R|\leq CR^{-1/2}$ in~\eqref{ca:eq:kinetic-cutoff-bounds} it is at most
  \begin{equation*}
    C\gamma\eps R^{-1/2}Z_\eps^{1/2}
    \bigl(\|w\|_\infty\|\nabla_pu\|_{L^2(\mu_\eps)}
    +\|u\|_\infty\|\nabla_pw\|_{L^2(\mu_\eps)}\bigr)\longrightarrow0\,.
  \end{equation*}
  The left-hand side converges by bounded convergence, since $r,r^*,u,w$ are bounded and $Z_\eps<\infty$. This proves~\eqref{ca:eq:stationary-pairing}.

  \emph{Step 3: The evolution identity.} Here we run $u$ forward and $u^*$ backward in time. Fix $t$ and $0<s<t/2$. For $s<\tau<t-s$, the functions $u(\tau)$ and $u^*(t-\tau)$ satisfy $\partial_\tau u=\Lop_\eps u-\kappa u+g$ and $\partial_\tau[u^*(t-\tau)]=-(\Lop_\eps^*u^*-\kappa u^*+g^*)(t-\tau)$. We mollify both in space and time on a compact neighborhood of $[s,t-s]\times\supp\chi$, multiply them and integrate against $\chi\rho_\eps$. The corresponding $\mathcal{C}_\delta,\mathcal{F}_\delta$ defined for $u(\tau)$ and $u^*(t-\tau)$ converge to $0$ by~Lemma~\ref{ca:lem:commutator}, which also covers the convolution in time, and the absorption terms cancel. As in Step~3 of the proof of Lemma~\ref{ca:lem:pde-kinetic-evolution}, the weakly continuous representatives give the endpoint values. With the sign computation of Step~1, we obtain
  \begin{multline*}
    \int\chi u(t-s)u^*(s)\dd\mu_\eps-\int\chi u(s)u^*(t-s)\dd\mu_\eps
    =\int_s^{t-s}\!\!\int\chi\bigl[g(\tau)u^*(t-\tau)-u(\tau)g^*(t-\tau)\bigr]\dd\mu_\eps\dd\tau\\
    -\int_s^{t-s}\!\!\int\Bigl[uu^*\mathcal T\chi+\gamma\eps\bigl(u^*\nabla_pu-u\nabla_pu^*\bigr)\cdot\nabla_p\chi\Bigr]\dd\mu_\eps\dd\tau,
  \end{multline*}
  where $u$ and $u^*$ are evaluated at $\tau$ and $t-\tau$ in the last integral. Next we take $\chi=\chi_{R,j}$ and let first $j\to\infty$ and then $R\to\infty$. The last integral tends to zero by the bounds in Step~2, now integrated in time with the $L^2((0,T)\times\mathbb R^{2d},\dd t\dd\mu_\varepsilon)$ bounds for $\nabla_p u$ and $\nabla_p u^*$ of Lemma~\ref{ca:lem:pde-kinetic-evolution}. The other terms converge by bounded convergence. Finally, let $s\downarrow0$. By strong continuity, $u(t-s)\to u(t)$ and $u^*(s)\to f^*$ in $L^2(\mu_\eps)$. As these functions have bounded $L^2$ norms, Cauchy--Schwarz shows that $u(t-s)u^*(s)\to u(t)f^*$ in $L^1(\mu_\eps)$. In the same way, the other endpoint product converges to $fu^*(t)$. In the time integrals all factors are bounded on $[0,t]$ and $\mu_\eps$ is finite, so the integrals over $(0,s)\cup(t-s,t)$ tend to zero. This proves~\eqref{ca:eq:cauchy-duality}.
\end{proof}

\subsection{Penalization and the equilibrium potentials}

Fix $\eps>0$. Let $A,B$ be disjoint closures of bounded Lipschitz domains. Their boundaries have zero Lebesgue measure, so we omit the interior symbol in integrals and indicator functions below. For $k>0$ let $u_k$ be the solution of
\begin{equation}\label{ca:eq:kinetic-parabolic-penalty}
  \partial_tu_k-\Lop_\eps{}u_k+k\mathbf1_{A^\circ\cup B^\circ}u_k=k\mathbf1_A\,,\qquad u_k(0)=0\,.
\end{equation}
Heuristically, $u_k(t,x)$ is the probability that the process started at $x$, killed at rate $k$ in $A^\circ\cup B^\circ$, has been killed in $A$ before time $t$. By comparison, $0\leq u_k\leq1$. We denote its limit in time by $h_{k,\eps}$, which exists because $u_k$ is increasing in time and bounded (shown in the proof of Lemma~\ref{ca:lem:kinetic-soft}). The adjoint equation defines $h_{k,\eps}^*$ in the same way.

\begin{lemma}\label{ca:lem:kinetic-soft}
  For each $k>0$, $h_{k,\eps}$ and $h_{k,\eps}^*$ take values in $[0,1]$, have finite Dirichlet energy and locally H\"older continuous representatives. With the continuous positive-time representatives of $u_k(t)$ from~Lemma~\ref{ca:lem:pde-kinetic-evolution}, $h_{k,\eps}(x)=\sup_{t>0}u_k(t,x)=\lim_{t\to\infty}u_k(t,x)$ for every $x$, and $u_k(t)\to h_{k,\eps}$ in $L^2(\mu_\eps)$; likewise for $h_{k,\eps}^*$. They satisfy
  \begin{align}
    -\Lop_\eps{}h_{k,\eps}   & =k\mathbf1_A(1-h_{k,\eps})-k\mathbf1_Bh_{k,\eps}\,,\label{ca:eq:kinetic-soft-equation}             \\
    -\Lop_\eps^*h_{k,\eps}^* & =k\mathbf1_A(1-h_{k,\eps}^*)-k\mathbf1_Bh_{k,\eps}^*\,.\label{ca:eq:kinetic-soft-adjoint-equation}
  \end{align}
  Each is the unique bounded distributional solution of its equation. Define
  \begin{equation}\label{ca:eq:kinetic-soft-measures}
    \mu_{A,k,\eps}=k\mathbf1_A(1-h_{k,\eps})\mu_\eps\,,\qquad\mu_{B,k,\eps}=k\mathbf1_Bh_{k,\eps}\mu_\eps\,,
  \end{equation}
  and define $\eta_{A,k,\eps},\eta_{B,k,\eps}$ using $h_{k,\eps}^*$. The four masses are bounded independently of $k$, and
  \begin{equation}\label{ca:eq:kinetic-soft-mass-equality}
    \mu_{A,k,\eps}(A)=\eta_{A,k,\eps}(A)\,.
  \end{equation}
  Fix $f_A\in C_c^\infty(\R^{2d})$ equal to one near $A$ and zero near $B$, and put $C_\eps=\|\Lop_\eps^*f_A\|_{L^1(\mu_\eps)}$. Moreover,
  \begin{equation}\label{ca:eq:pde-soft-energy}
    \mathcal E_\eps(h_{k,\eps})+k\int_A(1-h_{k,\eps})^2\dd\mu_\eps+k\int_Bh_{k,\eps}^2\dd\mu_\eps=\mu_{A,k,\eps}(A)\leq C_\eps\,.
  \end{equation}
  The corresponding identity holds for $h_{k,\eps}^*$ and $\eta_{A,k,\eps}$.
\end{lemma}
\begin{proof}
  Let
  \begin{equation*}
    r_k=k\mathbf1_A-k\mathbf1_{A^\circ\cup B^\circ}h_{k,\eps}\,,\qquad
    r_k^*=k\mathbf1_A-k\mathbf1_{A^\circ\cup B^\circ}h_{k,\eps}^*\,.
  \end{equation*}
  We first prove that these are the right-hand sides of the two stationary equations.

  \emph{Step 1: The limit as $t\to\infty$.} The functions $0$ and $1$ are a subsolution and a supersolution (respectively) of \eqref{ca:eq:kinetic-parabolic-penalty}, because its source is $k\mathbf1_A$ and $\mathbf1_A\leq\mathbf1_{A^\circ\cup B^\circ}$. Hence, by comparison, $0\leq u_k\leq1$. Here and below we use the locally H\"older representatives at positive times from Lemma~\ref{ca:lem:pde-kinetic-evolution}, so that each comparison holds pointwise. For $s>0$, the function $u_k(t+s)$ solves the same equation as $u_k(t)$ by~Proposition~\ref{prop:pde-input}\ref{item:cauchy-existence}, with initial value $u_k(s)\geq u_k(0)=0$. By comparison, $u_k(t+s)\geq u_k(t)$. Thus
  \begin{equation*}
    h_{k,\eps}(x)=\sup_{t>0}u_k(t,x)\,,\qquad
    \|u_k(t)-h_{k,\eps}\|_{L^2(\mu_\eps)}\longrightarrow0\,,
  \end{equation*}
  where the $L^2$ convergence follows from $|u_k-h_{k,\eps}|\leq1$ and $Z_\eps<\infty$.

  In order to find the equation of $h_{k,\eps}$ we average in time. We apply \eqref{ca:eq:kinetic-cauchy-energy} between $T$ and $T+1$, and as the squared norm of $u_k(t)$ increases with $t$, we get
  \begin{align*}
    \int_T^{T+1}\mathcal E_\eps(u_k(t))\dd t
     & \leq k\int_T^{T+1}\!\!\int_Au_k\dd\mu_\eps\dd t
    -\frac12\bigl(\|u_k(T+1)\|_2^2-\|u_k(T)\|_2^2\bigr) \\
     & \leq k\mu_\eps(A)\,.
  \end{align*}
  Let $\overline u_{k,T}=\int_T^{T+1}u_k(t)\dd t$. Then
  \begin{equation*}
    \int|\nabla_p\overline u_{k,T}|^2\dd\mu_\eps
    \leq\int_T^{T+1}\!\!\int|\nabla_pu_k(t)|^2\dd\mu_\eps\dd t\,,
  \end{equation*}
  so the momentum gradients of $\overline u_{k,T}$ are bounded uniformly in $T$, while $\overline u_{k,T}\to h_{k,\eps}$ strongly in $L^2(\mu_\eps)$. Hence every weak limit of these gradients is $\nabla_ph_{k,\eps}$. By~Proposition~\ref{prop:pde-input}\ref{item:cauchy-stationary}, the time average solves
  \begin{equation*}
    -\Lop_\eps\overline u_{k,T}+k\mathbf1_{A^\circ\cup B^\circ}\overline u_{k,T}
    =k\mathbf1_A-u_k(T+1)+u_k(T)\,.
  \end{equation*}
  Both $u_k(T+1)$ and $u_k(T)$ converge to $h_{k,\eps}$ in $L^2$. Testing against a compactly supported smooth function and letting $T\to\infty$, we obtain $-\Lop_\eps{}h_{k,\eps}=r_k$, and also $\nabla_ph_{k,\eps}\in L^2(\mu_\eps)$.

  For fixed $k$, $0\leq h_{k,\eps}\leq1$, $\nabla_ph_{k,\eps}\in L^2(\mu_\eps)$ and $r_k$ is bounded. We adjoin a time variable and set $z(t,y,p)=h_{k,\eps}(-y,p)$. By the substitution after~Lemma~\ref{ca:lem:kinetic-local-estimates}, $z$ then satisfies the assumptions of that lemma with source $r_k(-y,p)$. Therefore $z$ has a H\"older continuous representative on each smaller cylinder. As $z$ is independent of time almost everywhere, this representative is independent of time everywhere, by continuity. We thus obtain a locally H\"older representative of $h_{k,\eps}$, whose constants may depend on $k$.

  This representative equals $\lim_{t\to\infty}u_k(t,x)$ at every $x$. Indeed, $z_k(t)=h_{k,\eps}-u_k(t)\geq0$ almost everywhere satisfies
  \begin{equation*}
    \partial_tz_k-\Lop_\eps{}z_k=-k\mathbf1_{A^\circ\cup B^\circ}z_k\leq0\,.
  \end{equation*}
  The function $z_k$ is continuous for positive times, and once the nonpositive penalty term is discarded, the bound on the drift does not involve $k$. By~\eqref{ca:eq:kinetic-uniform-transfer} and the convergence $u_k(t)\to h_{k,\eps}$ in $L^2(\mu_\eps)$ proved above, $u_k(T)\to h_{k,\eps}$ uniformly on every compact $K$.

  The adjoint case reduces to the forward one. Let $\widehat u_k$ solve the forward equation with the sets $\mathcal RA,\mathcal RB$. By momentum reflection and uniqueness in~Lemma~\ref{ca:lem:pde-kinetic-evolution}, $\widehat u_k\circ\mathcal R$ is the adjoint solution $u_k^*$. We apply the preceding construction to $\widehat u_k$ and reflect back, and obtain $-\Lop_\eps^*h_{k,\eps}^*=r_k^*$ together with all the preceding bounds for $h_{k,\eps}^*$.

  \emph{Step 2: Uniqueness.} Let $w$ be the difference of two bounded distributional solutions of the first stationary equation. Then $-\Lop_\eps{}w=-k\mathbf1_{A^\circ\cup B^\circ}w$ has a bounded right-hand side, and by the stationary calculation in Lemma~\ref{ca:lem:pde-kinetic-evolution},
  \begin{equation*}
    \gamma\eps\int|\nabla_pw|^2\dd\mu_\eps
    =-k\int_{A^\circ\cup B^\circ}w^2\dd\mu_\eps\,.
  \end{equation*}
  The two sides have opposite signs, so $\nabla_pw=0$ and $\mathbf1_{A^\circ\cup B^\circ}w=0$ almost everywhere. The equation then reduces to $\Lop_\eps{}w=0$ in distributions. By~Lemma~\ref{ca:lem:position-constant}, with $V=\R^d$, it follows that $w$ is almost everywhere constant. The constant is zero, since $w=0$ on $A^\circ\cup B^\circ$, which has positive measure. For two adjoint solutions we reflect, and their difference is handled by the same argument with the sets $\mathcal RA,\mathcal RB$.

  \emph{Step 3: Bounds and equality of the masses.} Let $f_A$ be as in the statement. As $A$ and $B$ are disjoint compact sets, we may also choose $f_B\in C_c^\infty$ equal to one near $B$ and zero near $A$. Testing the stationary equations against $f_A$ and $f_B$, we obtain
  \begin{align}
    \mu_{A,k,\eps}(A)  & =\int h_{k,\eps}(-\Lop_\eps^*f_A)\dd\mu_\eps\,,                                         &
    \mu_{B,k,\eps}(B)  & =\int h_{k,\eps}\Lop_\eps^*f_B\dd\mu_\eps\,,\label{ca:eq:kinetic-mass-bounds}             \\
    \eta_{A,k,\eps}(A) & =\int h_{k,\eps}^*(-\Lop_\eps{}f_A)\dd\mu_\eps\,,                                       &
    \eta_{B,k,\eps}(B) & =\int h_{k,\eps}^*\Lop_\eps{}f_B\dd\mu_\eps\,.\label{ca:eq:kinetic-adjoint-mass-bounds}
  \end{align}
  For instance, $\int f_A r_k\dd\mu_\eps=k\int_A(1-h_{k,\eps})\dd\mu_\eps$. Each right-hand side is bounded in absolute value by the $L^1(\mu_\eps)$ norm of the image of its test function under the operator. These four norms are finite, because $\nabla U$ is bounded on the fixed compact supports, and they do not depend on $k$.

  The functions $h_{k,\eps},h_{k,\eps}^*$ are bounded and have momentum gradients in $L^2(\mu_\eps)$. Moreover, their stationary equations have the bounded right-hand sides $r_k,r_k^*$. By the stationary pairing in Lemma~\ref{ca:lem:duality}, we thus obtain $\int r_kh_{k,\eps}^*\dd\mu_\eps=\int h_{k,\eps}r_k^*\dd\mu_\eps$, i.e.,
  \begin{equation*}
    k\int_Ah_{k,\eps}^*\dd\mu_\eps-k\int_{A^\circ\cup B^\circ}h_{k,\eps}h_{k,\eps}^*\dd\mu_\eps
    =k\int_Ah_{k,\eps}\dd\mu_\eps-k\int_{A^\circ\cup B^\circ}h_{k,\eps}h_{k,\eps}^*\dd\mu_\eps\,.
  \end{equation*}
  Cancelling the common integral and subtracting both sides from $k\mu_\eps(A)$, we arrive at \eqref{ca:eq:kinetic-soft-mass-equality}.

  \emph{Step 4: The penalized energy identity.} By the stationary identity of Lemma~\ref{ca:lem:pde-kinetic-evolution}, or by \eqref{ca:eq:kinetic-cauchy-energy} applied to the time-independent function $h_{k,\eps}$,
  \begin{equation*}
    \mathcal E_\eps(h_{k,\eps})
    =\int h_{k,\eps}r_k\dd\mu_\eps
    =k\int_Ah_{k,\eps}(1-h_{k,\eps})\dd\mu_\eps-k\int_Bh_{k,\eps}^2\dd\mu_\eps\,.
  \end{equation*}
  We add $k\int_A(1-h_{k,\eps})^2+k\int_Bh_{k,\eps}^2$ to both sides and use
  $h_{k,\eps}(1-h_{k,\eps})+(1-h_{k,\eps})^2=1-h_{k,\eps}$. This proves \eqref{ca:eq:pde-soft-energy}, where the bound $\mu_{A,k,\eps}(A)\leq\|\Lop_\eps^*f_A\|_{L^1(\mu_\eps)}=C_\eps$ comes from Step 3. The adjoint energy identity for $h_{k,\eps}^*$ gives the formula with $\eta_{A,k,\eps}$, and $\eta_{A,k,\eps}(A)=\mu_{A,k,\eps}(A)\leq C_\eps$ by \eqref{ca:eq:kinetic-soft-mass-equality}.
\end{proof}

Heuristically, the solution $\varpi_j(t,x)$ below is the probability that the process started at $x$ survives up to time $t$, when it is killed at rate $j$ in $A^\circ\cup B^\circ$.

\begin{lemma}\label{ca:lem:pde-absorption-decay}
  For $j>0$, let $\varpi_j$ solve
  \begin{equation*}
    \partial_t\varpi_j-\Lop_\eps{}\varpi_j+j\mathbf1_{A^\circ\cup B^\circ}\varpi_j=0\,,\qquad \varpi_j(0)=1\,.
  \end{equation*}
  Then $\varpi_j(t)\to0$ in $L^2(\mu_\eps)$ and locally uniformly as $t\to\infty$. The same holds for the adjoint equation. Increasing $j$ decreases each of these solutions.
\end{lemma}
\begin{proof}
  Fix $j>0$. The functions $0$ and $1$ are a subsolution and a supersolution, so $0\leq \varpi_j\leq1$. For $s>0$, $\varpi_j(t+s)$ solves the same equation as $\varpi_j(t)$ and starts at $\varpi_j(s)\leq1=\varpi_j(0)$. By comparison,~$0\leq \varpi_j(t+s,x)\leq \varpi_j(t,x)\leq1$, i.e., $\varpi_j$ is nonincreasing in time.
  Hence the limit $\varpi_{j,\infty}(x)=\inf_{t>0}\varpi_j(t,x)$ exists, and by dominated convergence, as $\mu_\eps(\R^{2d})<\infty$, $\varpi_j(t)\to \varpi_{j,\infty}$ strongly in $L^2(\mu_\eps)$.

  It remains to show that $\varpi_{j,\infty}=0$. We subtract the energy identities at $T+1$ and $T$:
  \begin{equation*}
    \int_T^{T+1}\!\!\left[\mathcal E_\eps(\varpi_j(t))
      +j\int_{A^\circ\cup B^\circ}\varpi_j(t)^2\dd\mu_\eps\right]\dd t
    =\frac12\bigl(\|\varpi_j(T)\|_2^2-\|\varpi_j(T+1)\|_2^2\bigr)\longrightarrow0\,.
  \end{equation*}
  Let $\overline \varpi_{j,T}=\int_T^{T+1}\varpi_j(t)\dd t$. Then $\overline \varpi_{j,T}\to \varpi_{j,\infty}$ strongly in $L^2$, while
  \begin{equation*}
    \gamma\eps\|\nabla_p\overline \varpi_{j,T}\|_2^2
    +j\|\mathbf1_{A^\circ\cup B^\circ}\overline \varpi_{j,T}\|_2^2
    \leq\int_T^{T+1}\!\!\left[
      \mathcal E_\eps(\varpi_j(t))+j\int_{A^\circ\cup B^\circ}\varpi_j(t)^2\dd\mu_\eps
      \right]\dd t\longrightarrow0\,.
  \end{equation*}
  By the strong local $L^2$ convergence of $\overline\varpi_{j,T}$ and the gradient bound in this display, $\nabla_p\varpi_{j,\infty}=0$ in distributions. Moreover, $\mathbf1_{A^\circ\cup B^\circ}\overline\varpi_{j,T}\to\mathbf1_{A^\circ\cup B^\circ}\varpi_{j,\infty}$ in $L^2(\mu_\eps)$, and the norm of the left-hand side tends to zero by the second term in the display. Hence $\mathbf1_{A^\circ\cup B^\circ}\varpi_{j,\infty}=0$. Integrating the equation in time, as in~Proposition~\ref{prop:pde-input}\ref{item:cauchy-stationary}, we obtain
  \begin{equation*}
    -\Lop_\eps\overline \varpi_{j,T}+j\mathbf1_{A^\circ\cup B^\circ}\overline \varpi_{j,T}
    =\varpi_j(T)-\varpi_j(T+1)\longrightarrow0\quad\text{in }L^2(\mu_\eps)\,.
  \end{equation*}
  Thus $-\Lop_\eps{}\varpi_{j,\infty}+j\mathbf1_{A^\circ\cup B^\circ}\varpi_{j,\infty}=0$ in distributions. As $\mathbf1_{A^\circ\cup B^\circ}\varpi_{j,\infty}=0$, this reads $\Lop_\eps{}\varpi_{j,\infty}=0$. Lemma~\ref{ca:lem:position-constant}, with $V=\R^d$, then shows that $\varpi_{j,\infty}$ is almost everywhere constant. The constant is zero, since $\mathbf1_{A^\circ\cup B^\circ}\varpi_{j,\infty}=0$ and $\mu_\eps(A^\circ\cup B^\circ)>0$. This proves the $L^2$ limit.

  For the local uniform convergence, note that $\varpi_j\geq0$, so that~$(\partial_t-\Lop_\eps)\varpi_j=-j\mathbf1_{A^\circ\cup B^\circ}\varpi_j\leq0$.
  As $\varpi_j$ is continuous for positive times by~Lemma~\ref{ca:lem:pde-kinetic-evolution}, we conclude from~\eqref{ca:eq:kinetic-uniform-transfer} and the $L^2$ limit that $\sup_K\varpi_j(T)\to0$ for every compact $K$.

  If $k\geq j$, then
  \begin{equation*}
    (\partial_t-\Lop_\eps+k\mathbf1_{A^\circ\cup B^\circ})\varpi_j
    =(k-j)\mathbf1_{A^\circ\cup B^\circ}\varpi_j\geq0\,,\qquad \varpi_j(0)=\varpi_k(0)=1\,,
  \end{equation*}
  and comparison with the equation for $\varpi_k$ shows that $\varpi_k\leq \varpi_j$. Finally, the corresponding decay, convergence and monotonicity for the adjoint equation follow by momentum reflection of the forward equation with penalty set $\mathcal R(A^\circ\cup B^\circ)$.
\end{proof}

Heuristically, as $k\to\infty$ the penalty forces the values one in $A^\circ$ and zero in $B^\circ$. We call the limits $h_\eps$ and $h_\eps^*$ the equilibrium potential and the adjoint equilibrium potential.

\begin{lemma}\label{ca:lem:kinetic-weak-capacity}
  The limits $h_\eps=\lim_{k\to\infty}h_{k,\eps}$ and $h_\eps^*=\lim_{k\to\infty}h_{k,\eps}^*$ exist pointwise and strongly in $L^2(\mu_\eps)$. They lie in $[0,1]$, have finite Dirichlet energy, and equal one in $A^\circ$ and zero in $B^\circ$. Both are locally H\"older continuous outside $A\cup B$. There are finite nonnegative measures $\mu_{A,\eps},\mu_{B,\eps},\eta_{A,\eps},\eta_{B,\eps}$, the weak limits as $k\to\infty$ of the finite measures $\mu_{A,k,\eps},\mu_{B,k,\eps},\eta_{A,k,\eps},\eta_{B,k,\eps}$ of~Lemma~\ref{ca:lem:kinetic-soft}, supported on the respective boundaries of $A$ and $B$, such that
  \begin{equation}\label{ca:eq:kinetic-equilibrium}
    -\rho_\eps\Lop_\eps{}h_\eps=\mu_{A,\eps}-\mu_{B,\eps}\,,\qquad-\rho_\eps\Lop_\eps^*h_\eps^*=\eta_{A,\eps}-\eta_{B,\eps}\,.
  \end{equation}
  The masses $\mu_{A,\eps}(\partial A)$ and $\eta_{A,\eps}(\partial A)$ agree; their common value is the capacity $\capa_\eps(A,B)$ of~\eqref{eq:ek-source-mass}. For any compactly supported smooth $f$ equal to one near $A$ and zero near $B$,
  \begin{equation}\label{ca:eq:kinetic-weak-capacity}
    \begin{aligned}
      \capa_\eps(A,B) & =\mu_{A,\eps}(\partial A)=\eta_{A,\eps}(\partial A)                               \\
                      & =\int h_\eps(-\Lop_\eps^*f)\dd\mu_\eps=\int h_\eps^*(-\Lop_\eps{}f)\dd\mu_\eps\,.
    \end{aligned}
  \end{equation}
  The equations and these identities extend to compactly supported $C^2$ tests. If $\mathcal R(q,p)=(q,-p)$ and the subscripts after the semicolon record the sets, then
  \begin{equation}\label{ca:eq:kinetic-reversal}
    h_{k,\eps;A,B}^*=h_{k,\eps;\mathcal RA,\mathcal RB}\circ\mathcal R\quad(k>0),\qquad h_{\eps;A,B}^*=h_{\eps;\mathcal RA,\mathcal RB}\circ\mathcal R\,.
  \end{equation}
\end{lemma}
\begin{proof}
  \phantom{.}
  
  \emph{Step 1: The limit of $h_{k,\eps}$.} Choose $f\in C_c^\infty(\R^{2d})$ with $0\leq f\leq1$, $f=1$ near $A$ and $f=0$ near $B$. Then $\mathbf1_{A^\circ\cup B^\circ}f=\mathbf1_A$, and $\Lop_\eps{}f$ is bounded and compactly supported. For each $k>0$, let $w_{k,+},w_{k,-}$ solve
  \begin{equation*}
    (\partial_t-\Lop_\eps+k\mathbf1_{A^\circ\cup B^\circ})w_{k,\pm}=(\Lop_\eps{}f)_\pm\,,
    \qquad w_{k,\pm}(0)=0\,.
  \end{equation*}
  Comparison with $0$ and $t\|\Lop_\eps{}f\|_\infty$ shows that~$0\leq w_{k,\pm}(T)\leq T\|\Lop_\eps{}f\|_\infty$.
  If $k\geq j$, the equation for $w_{j,\pm}$ can be written
  \begin{equation*}
    (\partial_t-\Lop_\eps+k\mathbf1_{A^\circ\cup B^\circ})w_{j,\pm}
    =(\Lop_\eps{}f)_\pm+(k-j)\mathbf1_{A^\circ\cup B^\circ}w_{j,\pm}
    \geq(\Lop_\eps{}f)_\pm\,,
  \end{equation*}
  and as the initial values agree, $w_{k,\pm}\leq w_{j,\pm}$. For each fixed $T$, the family $w_{k,\pm}(T)$ is therefore nonincreasing in $k$ and bounded. Hence the limits $W_\pm(T)=\lim_{k\to\infty}w_{k,\pm}(T)$ exist pointwise and, as $\mu_\eps$ is finite, in $L^2(\mu_\eps)$.

  Let $V_k=f+w_{k,+}-w_{k,-}$. Since $(\Lop_\eps{}f)_+-(\Lop_\eps{}f)_-=\Lop_\eps{}f$,
  \begin{equation*}
    (\partial_t-\Lop_\eps+k\mathbf1_{A^\circ\cup B^\circ})V_k
    =-\Lop_\eps{}f+k\mathbf1_{A^\circ\cup B^\circ}f+\Lop_\eps{}f=k\mathbf1_A\,,
    \qquad V_k(0)=f\,.
  \end{equation*}
  On the other hand, by the stationary case of~Lemma~\ref{ca:lem:pde-kinetic-evolution}, with $r=k\mathbf1_A-k\mathbf1_{A^\circ\cup B^\circ}h_{k,\eps}$ from~\eqref{ca:eq:kinetic-soft-equation}, the time-independent function $h_{k,\eps}$ is the solution of the same equation with datum $h_{k,\eps}$. Hence $V_k-h_{k,\eps}$ solves the homogeneous penalized equation with initial value $f-h_{k,\eps}\in[-1,1]$. By comparison with $\pm \varpi_k$ and by Lemma~\ref{ca:lem:pde-absorption-decay}, we get
  \begin{equation}\label{ca:eq:pde-lifting-selection}
    \bigl|h_{k,\eps}-f-w_{k,+}(T)+w_{k,-}(T)\bigr|
    \leq \varpi_k(T)\leq \varpi_j(T)\qquad(k\geq j)\,.
  \end{equation}
  In particular, for $k,k'\geq j$,
  \begin{align*}
    |h_{k,\eps}-h_{k',\eps}|
     & \leq |w_{k,+}(T)-w_{k',+}(T)|
    +|w_{k,-}(T)-w_{k',-}(T)|+2\varpi_j(T)\,, \\
    \|h_{k,\eps}-h_{k',\eps}\|_2
     & \leq\|w_{k,+}(T)-w_{k',+}(T)\|_2
    +\|w_{k,-}(T)-w_{k',-}(T)\|_2+2\|\varpi_j(T)\|_2\,.
  \end{align*}
  Fix $j$, for instance $j=1$. Given a positive tolerance, we first choose $T$ so that $\varpi_j(T,x)$, or its $L^2$ norm, is sufficiently small, which is possible by Lemma~\ref{ca:lem:pde-absorption-decay}. At this fixed $T$, the two remaining terms are small for all sufficiently large $k,k'$, as $w_{k,\pm}(T)$ converge. Thus the full family $h_{k,\eps}$ is Cauchy at every $x$ and in $L^2(\mu_\eps)$, and its limit $h_\eps$ satisfies $0\leq h_\eps\leq1$. For $h_\eps^*$ we repeat the comparison with $\Lop_\eps^*$, the sources $(\Lop_\eps^*f)_\pm$ and the adjoint $\varpi_j$, and obtain the pointwise and $L^2(\mu_\eps)$ limit $h_\eps^*$.

  \emph{Step 2: Gradient bound, values in $A^\circ,B^\circ$ and H\"older continuity.} By \eqref{ca:eq:pde-soft-energy},
  \begin{equation*}
    \gamma\eps\|\nabla_ph_{k,\eps}\|_2^2\leq C_\eps\,,\qquad
    \int_A(1-h_{k,\eps})^2\dd\mu_\eps+\int_Bh_{k,\eps}^2\dd\mu_\eps
    \leq C_\eps/k\,.
  \end{equation*}
  By the first bound, a subsequence satisfies $\nabla_ph_{k,\eps}\rightharpoonup G$ in $L^2(\mu_\eps)$. As $h_{k,\eps}\to h_\eps$ in local $L^2$, integration by parts identifies $G$ as $\nabla_ph_\eps$. Lower semicontinuity of the norm then gives $\gamma\eps\|\nabla_ph_\eps\|_2^2\leq C_\eps$. Letting $k\to\infty$ in the second bound, we obtain $\int_A(1-h_\eps)^2\dd\mu_\eps+\int_Bh_\eps^2\dd\mu_\eps=0$. Both integrands are nonnegative, so $h_\eps=1$ almost everywhere in $A^\circ$ and $h_\eps=0$ almost everywhere in $B^\circ$. For $h_\eps^*$, the starred energy estimate gives the same gradient bound and the same boundary values almost everywhere.

  Next we show that the pointwise limits take these values everywhere in $A^\circ$ and $B^\circ$. If $K\Subset A^\circ$, choose $K'$ with $K\Subset K'\Subset A^\circ$. In $A^\circ$ the stationary function $a_k=1-h_{k,\eps}\geq0$ satisfies $\Lop_\eps{}a_k=ka_k$, so $(\partial_t-\Lop_\eps)a_k=-ka_k\leq0$. The penalty term has the right sign and is dropped, so the constant $C_K$ below does not depend on $k$. We apply~\eqref{ca:eq:kinetic-local-upper} on finitely many fixed cylinders inside the image of $K'$ under $(q,p)\mapsto(-q,p)$, and obtain
  \begin{equation*}
    \sup_K(1-h_{k,\eps})\leq C_K\|1-h_{k,\eps}\|_{L^2(K',\mu_\eps)}
    \leq C_K(C_\eps/k)^{1/2}\longrightarrow0\,.
  \end{equation*}
  If $K\Subset B^\circ$, then $\Lop_\eps{}h_{k,\eps}=kh_{k,\eps}$ there, and the same estimate with $h_{k,\eps}$ in place of $1-h_{k,\eps}$ shows that $\sup_Kh_{k,\eps}\to0$. For $h_{k,\eps}^*$, we apply these two estimates in $\mathcal RA^\circ,\mathcal RB^\circ$ and transfer them back to $A^\circ,B^\circ$ by momentum reflection.

  Let now $K\Subset\R^{2d}\setminus(A\cup B)$ be compact, and choose a compact neighborhood $K'$ of $K$ inside $\R^{2d}\setminus(A\cup B)$. There all $h_{k,\eps}$ solve $\Lop_\eps{}h_{k,\eps}=0$, and by~\eqref{ca:eq:pde-soft-energy} their momentum gradients are bounded in $L^2(K')$ independently of $k$. By the substitution after~Lemma~\ref{ca:lem:kinetic-local-estimates}, the functions $h_{k,\eps}(-y,p)$, with time adjoined, solve~\eqref{ca:eq:kinetic-local-equation} with zero source. We cover the image of $K$ under $(q,p)\mapsto(-q,p)$ by finitely many cylinders whose larger cylinders remain in the image of $K'$, and on these the drift is bounded independently of $k$. Thus~\eqref{ca:eq:kinetic-local-holder} applies on each smaller cylinder. Its right-hand side is bounded independently of $k$, since $0\leq h_{k,\eps}\leq1$. The H\"older exponents and constants can therefore be chosen uniformly in $k$. Over the finite cover, and after transferring the estimate back by $(-y,p)\mapsto(y,p)$, we obtain, for some $\alpha_K>0$,
  \begin{equation*}
    |h_{k,\eps}(x)-h_{k,\eps}(Y)|\leq C_K|x-Y|^{\alpha_K}\qquad(x,Y\in K)\,.
  \end{equation*}
  For each fixed pair $x,Y\in K$ we let $k\to\infty$ in this inequality, and $h_\eps$ satisfies the same bound with the same $\alpha_K,C_K$. By reflection, the same holds for $h_{k,\eps}^*$ and $h_\eps^*$.

  \emph{Step 3: Convergence as $k\to\infty$ and supports of the four measures.} The measures $\mu_{A,k,\eps},\eta_{A,k,\eps}$ are supported in the fixed compact set $A$, and $\mu_{B,k,\eps},\eta_{B,k,\eps}$ in $B$. By Lemma~\ref{ca:lem:kinetic-soft}, their masses are bounded uniformly in $k$. Along any sequence $k\to\infty$ we can therefore extract a subsequence on which all four converge weakly as finite measures, and we write the limits as $\mu_{A,\eps},\mu_{B,\eps},\eta_{A,\eps},\eta_{B,\eps}$. They are nonnegative and keep these supports. For $\phi\in C_c^\infty$, by the strong $L^2(\mu_\eps)$ convergence of Step~1,
  \begin{align*}
    \int\phi\dd(\mu_{A,\eps}-\mu_{B,\eps})
     & =\lim_{k\to\infty}\int h_{k,\eps}(-\Lop_\eps^*\phi)\dd\mu_\eps
    =\int h_\eps(-\Lop_\eps^*\phi)\dd\mu_\eps\,,                      \\
    \int\phi\dd(\eta_{A,\eps}-\eta_{B,\eps})
     & =\lim_{k\to\infty}\int h_{k,\eps}^*(-\Lop_\eps\phi)\dd\mu_\eps
    =\int h_\eps^*(-\Lop_\eps\phi)\dd\mu_\eps\,.
  \end{align*}
  These are precisely \eqref{ca:eq:kinetic-equilibrium}.

  Let $\phi$ be supported in $A^\circ$. There $h_\eps=1$, and $\mu_{B,\eps}$ does not meet the support of $\phi$. As $\Lop_\eps1=0$, integration by parts with the compactly supported test $\phi$ yields
  \begin{equation*}
    \int\phi\dd\mu_{A,\eps}=\int(-\Lop_\eps^*\phi)\dd\mu_\eps=0\,.
  \end{equation*}
  Taking all nonnegative such $\phi$, we conclude that $\mu_{A,\eps}(A^\circ)=0$. In the same way, tests supported in $B^\circ$, where $h_\eps=0$, show that $\mu_{B,\eps}(B^\circ)=0$. The same tests in the starred equation, where $h_\eps^*=1$ in $A^\circ$ and $h_\eps^*=0$ in $B^\circ$, give $\eta_{A,\eps}(A^\circ)=\eta_{B,\eps}(B^\circ)=0$. Hence all four measures are supported on the boundaries of their sets.

  The limits do not depend on the subsequence. Suppose that another subsequence gives $\widetilde\mu_{A,\eps},\widetilde\mu_{B,\eps}$. Then subtraction of the two weak equations shows that
  $\mu_{A,\eps}-\widetilde\mu_{A,\eps}=\mu_{B,\eps}-\widetilde\mu_{B,\eps}$ as distributions. The left side is supported in $A$ and the right side in $B$. We multiply this measure identity by $f_A\in C_c^\infty$, with $f_A=1$ near $A$ and $f_A=0$ near $B$, and obtain
  \begin{equation*}
    \mu_{A,\eps}-\widetilde\mu_{A,\eps}
    =f_A(\mu_{A,\eps}-\widetilde\mu_{A,\eps})
    =f_A(\mu_{B,\eps}-\widetilde\mu_{B,\eps})=0\,.
  \end{equation*}
  Inserting this into the signed identity, we find that $\mu_{B,\eps}=\widetilde\mu_{B,\eps}$ as well. The same argument with the starred equation applies to $\eta_{A,\eps},\eta_{B,\eps}$. Every subsequential limit is thus the same, and all four families converge as $k\to\infty$.

  \emph{Step 4: Capacity, $C^2$ tests and reflection.} The lifting $f$ of Step~1 equals one on the supports of $\mu_{A,k,\eps},\eta_{A,k,\eps}$ and zero on those of $\mu_{B,k,\eps},\eta_{B,k,\eps}$. By the weak convergence of the measures and by \eqref{ca:eq:kinetic-soft-mass-equality}, \eqref{ca:eq:kinetic-mass-bounds}, and \eqref{ca:eq:kinetic-adjoint-mass-bounds}, with $f$ in place of $f_A$, we get
  \begin{align*}
    \mu_{A,\eps}(\partial A)
                             & =\lim_{k\to\infty}\mu_{A,k,\eps}(A)
    =\lim_{k\to\infty}\eta_{A,k,\eps}(A)=\eta_{A,\eps}(\partial A)\,,          \\
    \mu_{A,\eps}(\partial A) & =\int h_\eps(-\Lop_\eps^*f)\dd\mu_\eps\,,\qquad
    \eta_{A,\eps}(\partial A)=\int h_\eps^*(-\Lop_\eps{}f)\dd\mu_\eps\,.
  \end{align*}
  The same calculation applies to any compactly supported smooth $f$ with the stated boundary values, and proves \eqref{ca:eq:kinetic-weak-capacity}.

  Let $\phi\in C_c^2$. By convolution there are $\phi_m\in C_c^\infty$ with supports in one fixed compact set and $\|\phi_m-\phi\|_{C^2}\to0$. As $\nabla U$ is bounded on that set,
  \begin{equation*}
    \|\Lop_\eps(\phi_m-\phi)\|_\infty+
    \|\Lop_\eps^*(\phi_m-\phi)\|_\infty
    \leq C\|\phi_m-\phi\|_{C^2}\longrightarrow0\,.
  \end{equation*}
  In the identities tested with $\phi_m$, the measure terms converge since $\phi_m\to\phi$ uniformly. The operator terms converge by this bound, as $\mu_\eps$ is finite. Hence the equations and the capacity pairings extend to $C^2$ tests.

  Finally, at finite $k$, momentum reflection and uniqueness in~Lemma~\ref{ca:lem:pde-kinetic-evolution} identify the reflected forward Cauchy solution for the sets $\mathcal RA,\mathcal RB$ with the adjoint Cauchy solution for $A,B$. Their pointwise limits as $t\to\infty$ satisfy~$h_{k,\eps;A,B}^*=h_{k,\eps;\mathcal RA,\mathcal RB}\circ\mathcal R$.
  The pointwise limit $k\to\infty$ then proves \eqref{ca:eq:kinetic-reversal}.
\end{proof}
\subsection{Boundary continuity at tilted ellipsoids}

We now take the tilted ellipsoids of~\eqref{eq:terminals}. For $i\in\{A,B\}$ we write $D_i$ for the set, $(q_i,0)$ for its center ($q_A=q_a$, $q_B=q_b$) and $\theta_i,r_i$ for its parameters. Heuristically, $h_\eps$ attains its boundary value at $z\in\partial D_i$ if the process started at $z$ almost surely enters the interior $D_i^\circ$ immediately. The delicate points are the characteristic points of $\partial D_i$, where the momentum component of the normal vanishes. At these points the tilt makes the forward transport point into $D_i$. As a consequence, a kinetic cylinder ending at a boundary point meets $D_i$ in a fixed fraction of its volume at earlier times. Here the kinetic scales are $r^2$ in time, $r^3$ in position and $r$ in momentum. From this volume fraction we obtain decay at the boundary for every fixed $\eps>0$. The role of the tilt and the comparison with the literature are discussed in~Remark~\ref{ca:rem:tilt}.

\begin{lemma}\label{ca:lem:kinetic-regularity}
  For the tilted ellipsoids and every fixed $\gamma,\eps>0$, the pointwise limit $h_\eps=\lim_{k\to\infty}h_{k,\eps}$ of~Lemma~\ref{ca:lem:kinetic-weak-capacity} satisfies $h_\eps=1$ on $\partial A$ and $h_\eps=0$ on $\partial B$, and $h_\eps(x)\to1$ as $x\to z\in\partial A$ and $h_\eps(x)\to0$ as $x\to z\in\partial B$.
\end{lemma}
\begin{proof}
  \phantom{.}

  \emph{Step 1: Subsolutions.} Fix $D=D_i$ and a point $z=(q_z,p_z)\in\partial D$. We put $u_k=1-h_{k,\eps}$ if $D=A$ and $u_k=h_{k,\eps}$ if $D=B$, and define $u$ from $h_\eps$ in the same way. It is enough to show that $u(x)\to0$ as $x\to z$ and that $u(z)=0$. Throughout the proof, constants may depend on $z$, $\gamma$ and $\eps$. On a neighborhood of $z$ disjoint from the other set we then have
  \begin{equation}\label{ca:eq:pde-boundary-subsolutions}
    0\leq u_k\leq1\,,\qquad\Lop_\eps{}u_k=k\mathbf1_{D^\circ}u_k\geq0\,,\qquad\int_Du_k^2\dd\mu_\eps\leq C_\eps/k\,.
  \end{equation}
  Each $u_k$ has a locally square-integrable momentum gradient. For fixed $k$ the equation of $u_k$ has a bounded source, so its transport derivative belongs locally to $L^2_qH^{-1}_p$. Thus $u_k$ lies in the weak class used below. We derive the estimates for $u_k$ and only then pass to $u$, whose equation has a measure source.

  We adjoin an artificial time variable and put $f_k(t,y,p)=u_k(-y,p)$. Then
  \begin{equation}\label{ca:eq:pde-boundary-parabolic}
    (\partial_t+p\cdot\nabla_y)f_k\leq\gamma\eps\Delta_pf_k-(\nabla U(-y)+\gamma p)\cdot\nabla_pf_k\,.
  \end{equation}
  We write $f(t,y,p)=u(-y,p)$ for its pointwise and local $L^2$ limit, and we use the backward kinetic cylinders
  \begin{equation*}
    \mathcal Q_r^z=\{(t,y,p):-r^2<t\leq0,\ |y+q_z-tp_z|<r^3,\ |p-p_z|<r\}\,.
  \end{equation*}
  All the cylinders $\mathcal Q_r^z$ have the same center $(0,-q_z,p_z)$.

  \emph{Step 2: Kinetic scaling.} In order to work on cylinders of a fixed size, we change variables by
  \begin{equation}\label{ca:eq:pde-boundary-scaling}
    t=\ell^2\tau\,,\qquad y=-q_z+\ell^2\tau p_z+\ell^3\xi\,,\qquad p=p_z+\ell\eta\,,
  \end{equation}
  which maps $\mathcal Q_r=\{(\tau,\xi,\eta):-r^2<\tau\leq0,\ |\xi|<r^3,\ |\eta|<r\}$ onto $\mathcal Q_{\ell r}^z$. Let $F_{k,\ell}(\tau,\xi,\eta)=f_k(\ell^2\tau,-q_z+\ell^2\tau p_z+\ell^3\xi,p_z+\ell\eta)$. By the chain rule,
  \begin{equation*}
    (\partial_\tau+\eta\cdot\nabla_\xi)F_{k,\ell}
    =\ell^2(\partial_t+p\cdot\nabla_y)f_k\,,\qquad
    \nabla_\eta F_{k,\ell}=\ell\nabla_pf_k\,,\qquad
    \Delta_\eta F_{k,\ell}=\ell^2\Delta_pf_k\,,
  \end{equation*}
  and we obtain
  \begin{align*}
    (\partial_\tau+\eta\cdot\nabla_\xi)F_{k,\ell}
     & \leq\gamma\eps\Delta_\eta F_{k,\ell}                   \\
     & \quad-\ell\bigl[\nabla U(q_z-\ell^2\tau p_z-\ell^3\xi)
      +\gamma(p_z+\ell\eta)\bigr]\cdot\nabla_\eta F_{k,\ell}\,.
  \end{align*}
  For sufficiently small $\ell$, all positions and momenta in the bracket lie in a fixed compact neighborhood of $z$ when $(\tau,\xi,\eta)$ belongs to the fixed scaled cylinder $\mathcal Q_4$. As $\nabla U$ is locally bounded, the bracket is bounded there by a constant $B_z$, and the drift by $\ell B_z$, independently of $k$.

  \emph{Step 3: Points of $D$ in an earlier cylinder.} The measure-to-pointwise estimate in Step~4 needs a set, at times strictly before the boundary point, on which $f_k$ is small. We say that a point $(t,y,p)$ lies in $D$ if $(-y,p)\in D$. By~\eqref{ca:eq:pde-boundary-subsolutions}, $f_k$ is small in $L^2$ on the points that lie in $D$. Let
  \begin{equation*}
    \hat q=q-q_i\,,\qquad \hat p=p+\theta_i\hat q\,,\qquad\Theta(q,p)=|\hat q|^2+|\hat p|^2-r_i^2\,,
  \end{equation*}
  so that $D=\{\Theta\leq0\}$. For $\tau=-\sigma$ with $1\leq\sigma\leq5/4$, we put $\delta x=\ell^2\sigma p_z-\ell^3\xi$, and we write $\hat q_z=q_z-q_i$ and $\hat p_z=p_z+\theta_i \hat q_z$. Since $\Theta(z)=0$, an exact expansion shows that
  \begin{align*}
    \Theta(q_z+\delta x,p_z+\ell\eta)
     & =2\ell \hat p_z\cdot\eta+2(\hat q_z+\theta_i\hat p_z)\cdot\delta x
    +\ell^2|\eta|^2+2\theta_i\ell\eta\cdot\delta x
    +(1+\theta_i^2)|\delta x|^2\,.
  \end{align*}
  On bounded scaled sets we have $|\delta x|\leq C\ell^2$, and hence, when $\hat p_z\ne0$,
  \begin{equation*}
    \Theta(q_z+\ell^2\sigma p_z-\ell^3\xi,p_z+\ell\eta)=2\ell \hat p_z\cdot\eta+O(\ell^2)\,.
  \end{equation*}
  For $0<\omega\leq1/2$ we take the momentum ball
  \begin{equation*}
    \left|\eta+\frac\omega2\frac{\hat p_z}{|\hat p_z|}\right|<\frac\omega4\,.
  \end{equation*}
  It lies in $\{|\eta|<\omega\}$ and occupies the fraction $4^{-d}$ of it. On this ball, $\hat p_z\cdot\eta\leq-\omega|\hat p_z|/4$. Let $C_z\ell^2$ bound the remainder in the expansion. Choosing $\ell<\omega|\hat p_z|/(4C_z)$, we get $\Theta<0$ throughout the ball, for all the earlier times and position coordinates under consideration.

  It remains to treat the characteristic points, where $\hat p_z=0$. There $|\hat q_z|=r_i$ and $p_z=-\theta_i\hat q_z$, and expanding to the next order we get
  \begin{equation}\label{ca:eq:pde-characteristic-fraction}
    \ell^{-2}\Theta(q_z+\ell^2\sigma p_z-\ell^3\xi,p_z+\ell\eta)=-2\theta_ir_i^2\sigma+|\eta|^2+O(\ell)\,,
  \end{equation}
  with the explicit remainder
  \begin{equation*}
    -2\ell \hat q_z\cdot\xi
    +2\theta_i\ell\eta\cdot(\sigma p_z-\ell\xi)
    +(1+\theta_i^2)\ell^2|\sigma p_z-\ell\xi|^2\,,
  \end{equation*}
  whose absolute value is at most $C_z\ell$ on bounded scaled sets. Note that the leading term $-2\theta_ir_i^2\sigma$ is the transport term $\sigma p_z\cdot\nabla_q\Theta(z)$, and it is negative because the tilt is positive. Set $a_i=\min\{1/2,\sqrt{\theta_i}\,r_i\}$. For $|\eta|<a_i\omega$ with $\omega\leq1/2$ we have $|\eta|^2\leq\theta_ir_i^2/4$, whereas $2\theta_ir_i^2\sigma\geq2\theta_ir_i^2$. Taking $C_z\ell<\theta_ir_i^2$ therefore makes the expression negative. This time the momentum ball occupies the fraction $a_i^d$ of $\{|\eta|<\omega\}$.

  We may therefore take $\delta_0=\min\{4^{-d},a_i^d\}>0$, independently of $\omega\in(0,1/2]$. For each fixed $\omega$ and all sufficiently small $\ell$, the part lying in $D$ of the image under \eqref{ca:eq:pde-boundary-scaling} of
  \begin{equation*}
    \widehat{\mathcal Q}_\omega=\{(\tau,\xi,\eta):-1-\omega^2<\tau\leq-1,\ |\xi|<\omega^3,\ |\eta|<\omega\}
  \end{equation*}
  has relative measure at least $\delta_0$. The threshold for $\ell$ may depend on $\omega$, which is why we fix $\omega$ before choosing $\ell$ in the next step.

  \emph{Step 4: A contraction on nested cylinders.} We use the zero-source measure-to-pointwise estimate~\cite[Lemma~4.5]{GIMV} with the fraction $\delta_0/2$ of the earlier cylinder on which the subsolution is nonpositive. It supplies fixed $\omega\in(0,1/2)$ and $\vartheta_0\in(0,1)$. We then choose $\ell$ so small that Step~3 provides the volume fraction and Step~2 the bound on the scaled coefficients. Let~$M_\ell=\operatorname*{ess\,sup}_{\mathcal Q_{4\ell}^z}f$.
  In order to compare $f_k$ with $M_\ell$, we use the truncation $(f_k-M_\ell)_+$. It is a nonnegative subsolution by~Lemma~\ref{ca:lem:local-chain-rule}, with smooth convex nondecreasing $\Psi$ converging to $s\mapsto(s-M_\ell)_+$, as in the proof of~Lemma~\ref{lem:kinetic-upper}. Since the term $-k\mathbf1_D(-y,p)f_k\leq0$ was dropped in~\eqref{ca:eq:pde-boundary-parabolic}, its drift is bounded independently of $k$ by Step~2. Thus we may apply~\eqref{ca:eq:kinetic-local-upper} to $(f_k-M_\ell)_+$, with a constant independent of $k$, and we obtain
  \begin{equation}\label{ca:eq:pde-soft-upper-transfer}
    \operatorname*{ess\,sup}_{\mathcal Q_{2\ell}^z}f_k\leq M_\ell+e_k\,,\qquad e_k\longrightarrow0\quad(k\to\infty)\,,
  \end{equation}
  where $e_k$ is a constant depending on $\ell$ times $\|(f_k-M_\ell)_+\|_{L^2(\mathcal Q_{4\ell}^z)}$. At fixed $\ell$, $e_k\to0$ because $f_k\to f$ in local $L^2$ and $(f-M_\ell)_+=0$ almost everywhere on $\mathcal Q_{4\ell}^z$.

  Suppose first that $M_\ell>0$, and fix $\beta\in(0,M_\ell)$. Let $E_{\ell,\omega}$ be the image of $\widehat{\mathcal Q}_\omega$ under \eqref{ca:eq:pde-boundary-scaling}, and let $c_{z,\ell}>0$ be a lower bound for $\rho_\eps(-y,p)$ on its projection to the $(y,p)$ variables. Then
  \begin{equation*}
    |E_{\ell,\omega}|=|B_1^d|^2\ell^{2+4d}\omega^{2+4d}\,,\qquad
    \int_{E_{\ell,\omega}\cap\{(-y,p)\in D\}}f_k^2\dd t\dd y\dd p
    \leq\frac{C_\eps\ell^2\omega^2}{kc_{z,\ell}}\,,
  \end{equation*}
  where the last estimate follows from \eqref{ca:eq:pde-boundary-subsolutions}, since the time interval has length $\ell^2\omega^2$. By Chebyshev's inequality,
  \begin{equation*}
    \frac{|E_{\ell,\omega}\cap\{(-y,p)\in D,\ f_k>\beta\}|}{|E_{\ell,\omega}|}
    \leq\frac{C_\eps}{kc_{z,\ell}\beta^2|B_1^d|^2\ell^{4d}\omega^{4d}}\longrightarrow0\,,
  \end{equation*}
  with $\ell,\omega,\beta$ fixed as $k\to\infty$. As at least a fraction $\delta_0$ of $E_{\ell,\omega}$ lies in $D$ in this sense, at least a fraction $\delta_0/2$ of it has $f_k\leq\beta$ for all sufficiently large $k$. The function
  \begin{equation*}
    \frac{f_k-\beta}{M_\ell+e_k-\beta}
  \end{equation*}
  is then a subsolution bounded above by one on $\mathcal Q_{2\ell}^z$, with the required fraction of nonpositive values. After scaling, we may apply~\cite[Lemma~4.5]{GIMV}, and we get
  \begin{equation*}
    f_k\leq(1-\vartheta_0)(M_\ell+e_k)+\vartheta_0\beta\qquad\text{on }\mathcal Q_{\omega\ell/2}^z\,.
  \end{equation*}
  We let $k\to\infty$ and then $\beta\downarrow0$. If $M_\ell=0$, the local upper bound alone leads to the same conclusion. In both cases we have proved
  \begin{equation}\label{ca:eq:pde-cylinder-contraction}
    \operatorname*{ess\,sup}_{\mathcal Q_{\omega\ell/2}^z}f\leq(1-\vartheta_0)\operatorname*{ess\,sup}_{\mathcal Q_{4\ell}^z}f\,.
  \end{equation}
  As $\omega$ and $\vartheta_0$ do not depend on $\ell$, we may iterate this along $\ell_j=(\omega/8)^j\ell_0$, for a sufficiently small $\ell_0$. Since $4\ell_{j+1}=\omega\ell_j/2$, we get
  \begin{equation*}
    M_{\ell_{j+1}}\leq(1-\vartheta_0)M_{\ell_j}\,,\qquad
    M_{\ell_j}\leq(1-\vartheta_0)^jM_{\ell_0}\longrightarrow0\,.
  \end{equation*}

  \emph{Step 5: Transfer to phase space.} A point of the smaller time-zero section
  \begin{equation*}
    |y+q_z|<(r/2)^3\,,\qquad|p-p_z|<r/2
  \end{equation*}
  belongs, as a spatial point, to $\mathcal Q_r^z$ whenever $-\tau_r<t<0$, where, for $r\leq1$,
  \begin{equation*}
    \tau_r=\frac{r^3}{16(1+|p_z|)}<r^2\,,\qquad
    |y+q_z-tp_z|<\frac{r^3}{8}+\frac{r^3}{16}<r^3\,.
  \end{equation*}
  As the functions do not depend on the artificial time, Fubini's theorem transfers a cylinder bound to almost every point of this section. We apply this first to the finite-$k$ estimate preceding \eqref{ca:eq:pde-cylinder-contraction}, and by continuity of $u_k$ the bound then holds at every point of the section.

  With $r=\omega\ell/2$, we first let $k\to\infty$ in this pointwise bound and then $\beta\downarrow0$. This leads to $u(-y,p)\leq(1-\vartheta_0)M_\ell$ on the section. Now take $\ell=\ell_j$. Given $m>0$, we choose $j$ so large that $(1-\vartheta_0)^{j+1}M_{\ell_0}<m$. The corresponding section is an open neighborhood of $(-q_z,p_z)$, and $0\leq u(-y,p)<m$ at each of its points. This means that $u(x)\to0$ as $x\to z$. Since $(-q_z,p_z)$ belongs to every section, we also get $u(z)=0$.
\end{proof}

\begin{lemma}\label{ca:lem:kinetic-continuity}
  The equilibrium potential $h_\eps$ is continuous on $\R^{2d}$ and locally H\"older continuous outside $A\cup B$. It satisfies $\Lop_\eps{}h_\eps=0$ there in distributions.
\end{lemma}
\begin{proof}
  We use the pointwise representative $h_\eps=\lim_{k\to\infty}h_{k,\eps}$ from Lemma~\ref{ca:lem:kinetic-weak-capacity}. By that lemma, it is locally H\"older continuous on $\R^{2d}\setminus(A\cup B)$. The same lemma shows that it equals one on $A^\circ$ and zero on $B^\circ$. For $z\in\partial A$, Lemma~\ref{ca:lem:kinetic-regularity} shows that $h_\eps(z)=1$ and~$\lim_{x\to z}h_\eps(x)=1=h_\eps(z)$.
  Similarly, for $z\in\partial B$ we have $h_\eps(z)=0$ and $\lim_{x\to z}h_\eps(x)=0$. Hence $h_\eps$ is continuous on $\R^{2d}$.

  If $\phi\in C_c^\infty(\R^{2d}\setminus(A\cup B))$, the supports of $\mu_{A,\eps},\mu_{B,\eps}$ do not meet $\supp\phi$, and the first equation in \eqref{ca:eq:kinetic-equilibrium} reduces to
  \begin{equation*}
    \int h_\eps(-\Lop_\eps^*\phi)\dd\mu_\eps
    =\int\phi\dd(\mu_{A,\eps}-\mu_{B,\eps})=0\,.
  \end{equation*}
  By~Lemma~\ref{ca:lem:weighted-tests}, this means that $\Lop_\eps{}h_\eps=0$ outside $A\cup B$.
\end{proof}

\subsection{Energy identity with a measure source}

Formally, the identity between capacity and Dirichlet energy follows by testing the equation for $h_\eps$ with $h_\eps$ itself. The Hamiltonian transport contributes zero, and the source $\mu_{A,\eps}-\mu_{B,\eps}$ on $\partial A\cup\partial B$ contributes $\int h_\eps\dd\mu_{A,\eps}=\mu_{A,\eps}(\partial A)$. The continuity of $h_\eps$ from Lemma~\ref{ca:lem:kinetic-continuity} lets us pair $h_\eps$ with these measures, and we justify the computation by mollifying $h_\eps$.

\begin{lemma}\label{ca:lem:kinetic-energy}
  Assume \eqref{eq:confinement}. Let $u:\R^{2d}\to\R$ be bounded and continuous, and suppose that $-\rho_\eps\Lop_\eps{}u=\mu$ in the sense of \eqref{ca:eq:kinetic-distribution-convention}, where $\mu$ is a finite signed measure of compact support. Then $\nabla_pu\in L^2(\mu_\eps)$ and
  \begin{equation}\label{ca:eq:kinetic-potential-energy}
    \gamma\eps\int|\nabla_pu|^2\dd\mu_\eps=\int u\dd\mu\,.
  \end{equation}
  More precisely, for every nonnegative $\chi\in C_c^\infty$,
  \begin{equation}\label{ca:eq:kinetic-localized-energy}
    \gamma\eps\int\chi|\nabla_pu|^2\dd\mu_\eps=\int\chi u\dd\mu+\frac12\int u^2\Lop_\eps^*\chi\dd\mu_\eps\,.
  \end{equation}
\end{lemma}
\begin{proof}
  We prove the localized identity by mollifying $u$, and then let the cutoff tend to one. Since $\nabla U$ does not depend on $p$, we can write
  \begin{equation*}
    \Lop_\eps{}u=p\cdot\nabla_qu-\gamma p\cdot\nabla_pu-\diver_p((\nabla U)u)+\gamma\eps\Delta_pu\,.
  \end{equation*}
  As $\nabla U$ is locally bounded, this expression is defined in ordinary distributions for bounded $u$. Put $\nu=\rho_\eps^{-1}\mu$, which is a finite signed measure of compact support since the weight is continuous and strictly positive. By~Lemma~\ref{ca:lem:weighted-tests}, the hypothesis is then the ordinary distributional equation $-\Lop_\eps{}u=\nu$.

  \emph{Step 1: Mollification of the transport and the force.} Let $u_\delta=u*\varphi_\delta$, and let $\mathcal C_\delta,\mathcal F_\delta$ as in~Lemma~\ref{ca:lem:commutator} for $u$ and $\mathscr A=\Lop_\eps$. The constant diffusion matrix commutes with convolution, so the only additional terms in the mollified equation are $-\mathcal{C}_\delta$ and $\operatorname{div}p\mathcal F\delta$. With the measure source $\nu$, the mollified equation~\eqref{ca:eq:kinetic-mollified-equation} reads $-\Lop_\eps{}u_\delta=\nu*\varphi_\delta-\mathcal C_\delta+\diver_p\mathcal F_\delta$, where $\mathcal{F}_\delta$ is kept in momentum-divergence form. As $u$ is continuous, $\mathcal C_\delta\to0$ uniformly on compact sets by~\eqref{ca:eq:kinetic-commutator-bound}, and $\mathcal F_\delta\to0$ in local $L^2$ by~\eqref{ca:eq:kinetic-force-commutator}.

  \emph{Step 2: Local energy and strong gradient convergence.} For a smooth function $w$ and a compactly supported $\chi$,
  \begin{equation}\label{ca:eq:kinetic-smooth-local-energy}
    \gamma\eps\int\chi|\nabla_pw|^2\dd\mu_\eps=\int\chi w(-\Lop_\eps{}w)\dd\mu_\eps+\frac12\int w^2\Lop_\eps^*\chi\dd\mu_\eps\,.
  \end{equation}
  In order to see this, we integrate the chain rule $\Lop_\eps(w^2)=2w\Lop_\eps{}w+2\gamma\eps|\nabla_pw|^2$ against $\chi\rho_\eps$ and use the weighted adjoint relation, with the weak derivatives of the locally Lipschitz weight. By distributional integration by parts, the identity still applies when the right-hand side of the equation for $w$ contains a momentum divergence. The pairing of $\diver_p\mathcal F_\delta$ with $\chi w\rho_\eps$ is then~\eqref{ca:eq:kinetic-force-energy-error}. We fix a compact neighborhood $K'$ of $\supp\chi$, and $C_\chi$ denotes constants depending only on $\chi$, $K'$, $\gamma$ and $\eps$. For $\chi\geq0$, Lemma~\ref{ca:lem:commutator}\ref{item:commutator-pairing}, with $a=w$, bounds its absolute value by
  \begin{equation*}
    \frac{\gamma\eps}2\int\chi|\nabla_pw|^2\dd\mu_\eps+C_\chi\|\mathcal F_\delta\|_{L^2(K')}^2+C_\chi\|w\|_{L^\infty(K')}\|\mathcal F_\delta\|_{L^2(K')}\,.
  \end{equation*}
  We apply the identity first to $w=u_\delta$ and bound the right-hand side term by term. As $\|\nu*\varphi_\delta\|_{L^1}\leq|\nu|(\R^{2d})$, the measure contribution is at most $C_\chi\|u\|_\infty|\nu|(\R^{2d})$. The contribution of $\mathcal C_\delta$ is at most $C_\chi\|u\|_\infty\|\mathcal C_\delta\|_{L^\infty(K')}$, and the final term in \eqref{ca:eq:kinetic-smooth-local-energy} is at most $\frac12\|u\|_\infty^2\int|\Lop_\eps^*\chi|\dd\mu_\eps$. After absorbing the gradient term and using~\eqref{ca:eq:kinetic-force-commutator}, we conclude that $\nabla_pu_\delta$ is bounded in $L^2_{\loc}$, independently of $\delta$.

  Given a compact set $K_0$, we choose $\chi$ equal to one on $K_0$. By the bound just proved and the local equivalence of weighted and unweighted $L^2$, there is a sequence $\delta_j\downarrow0$ along which $\nabla_pu_{\delta_j}$ converges weakly in $L^2(K_0)$. As $u_{\delta_j}\to u$ in $L^2_{\loc}$, the limit is $\nabla_pu$ in the interior of $K_0$. Exhausting phase space by such compact sets, we obtain $\nabla_pu\in L^2_{\loc}$. Since differentiation commutes with convolution, the approximation property of mollifiers in $L^2$ now yields convergence of the whole family,
  \begin{equation*}
    \nabla_pu_\delta=(\nabla_pu)*\varphi_\delta\longrightarrow\nabla_pu
    \quad\text{strongly in }L^2_{\loc}\,.
  \end{equation*}

  It remains to let $\delta\to0$ in \eqref{ca:eq:kinetic-smooth-local-energy} for $w=u_\delta$. On the left we use the strong local convergence of the gradients. In the measure term the continuity of $u$ enters again. We put $a_\delta=\chi u_\delta\rho_\eps$ and $a=\chi u\rho_\eps$, and by the symmetry of $\varphi_\delta$ and Fubini's theorem,
  \begin{equation*}
    \int a_\delta(x)(\nu*\varphi_\delta)(x)\dd x
    =\int(a_\delta*\varphi_\delta)(Y)\dd\nu(Y)\,.
  \end{equation*}
  The function $a$ is continuous and compactly supported, and $a_\delta\to a$ uniformly. Hence
  \begin{equation*}
    \|a_\delta*\varphi_\delta-a\|_\infty
    \leq\|a_\delta-a\|_\infty+\|a*\varphi_\delta-a\|_\infty\longrightarrow0\,,
  \end{equation*}
  and multiplying this bound by $|\nu|(\R^{2d})$, we get
  \begin{equation*}
    \int\chi u_\delta\rho_\eps(\nu*\varphi_\delta)\dd x\longrightarrow\int\chi u\rho_\eps\dd\nu=\int\chi u\dd\mu\,.
  \end{equation*}
  The transport error vanishes, since $\mathcal C_\delta\to0$ uniformly on compact sets. The force error vanishes by \eqref{ca:eq:kinetic-force-commutator}, the local gradient bound and \eqref{ca:eq:kinetic-force-energy-error}, and the cutoff term converges by bounded convergence. This proves \eqref{ca:eq:kinetic-localized-energy}.

  \emph{Step 3: Removal of the cutoff at infinity.} As $u$ is bounded and $u\mu$ is a finite measure, the approximation argument after~\eqref{ca:eq:kinetic-cutoff-bounds} allows us to use~\eqref{ca:eq:kinetic-localized-energy} with $\chi_R$. By~\eqref{ca:eq:kinetic-cutoff-bounds},
  \begin{equation*}
    \left|\int u^2\Lop_\eps^*\chi_R\dd\mu_\eps\right|
    \leq\|u\|_\infty^2\|\Lop_\eps^*\chi_R\|_{L^1(\mu_\eps)}\longrightarrow0\,.
  \end{equation*}
  Since $\mu$ has compact support, $\chi_R=1$ on its support for all sufficiently large $R$, and for these $R$ the measure term in~\eqref{ca:eq:kinetic-localized-energy} is exactly $\int u\dd\mu$. As the cutoff term tends to zero, the right-hand side converges to $\int u\dd\mu$. On the left, $\chi_R|\nabla_pu|^2\uparrow|\nabla_pu|^2$, and by monotone convergence we obtain $\gamma\eps\int|\nabla_pu|^2\dd\mu_\eps=\int u\dd\mu<\infty$. In particular $\nabla_pu\in L^2(\mu_\eps)$, and~\eqref{ca:eq:kinetic-potential-energy} holds.
\end{proof}

\begin{theorem}\label{ca:thm:energy}
  Assume \eqref{eq:confinement}, and let $A,B$ be disjoint tilted ellipsoids from \eqref{eq:terminals}. For every $\gamma,\eps>0$, the equilibrium potential $h_\eps$ is continuous on $\R^{2d}$, locally H\"older continuous outside $A\cup B$, and has weak momentum gradient in $L^2(\mu_\eps)$. Moreover,
  \begin{equation}\label{ca:eq:kinetic-main-energy}
    \begin{aligned}
      \capa_\eps(A,B) & =\gamma\eps\int_{\R^{2d}}|\nabla_ph_\eps|^2\dd\mu_\eps                             \\
                      & =\gamma\eps\int_{\R^{2d}\setminus(A\cup B)}|\nabla_ph_\eps|^2e^{-\Hh/\eps}\dd x\,.
    \end{aligned}
  \end{equation}
  Finally, $\capa_\eps(A,B)>0$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{ca:thm:energy}]
  By Lemmas~\ref{ca:lem:kinetic-soft} and \ref{ca:lem:kinetic-weak-capacity}, the pointwise limit $h_\eps$ satisfies $0\leq h_\eps\leq1$, $\nabla_ph_\eps\in L^2(\mu_\eps)$ and
  \begin{equation*}
    -\rho_\eps\Lop_\eps{}h_\eps=\mu_{A,\eps}-\mu_{B,\eps}\,,\qquad
    \supp\mu_{A,\eps}\subset\partial A\,,\quad\supp\mu_{B,\eps}\subset\partial B\,,
  \end{equation*}
  with finite nonnegative measures $\mu_{A,\eps},\mu_{B,\eps}$. Since the boundaries of $A$ and $B$ are compact, the source has compact support. By Lemma~\ref{ca:lem:kinetic-regularity}, this same representative equals one on $\partial A$ and zero on $\partial B$. It is continuous on $\R^{2d}$ by Lemma~\ref{ca:lem:kinetic-continuity}. Thus $u=h_\eps$ and $\mu=\mu_{A,\eps}-\mu_{B,\eps}$ satisfy the hypotheses of Lemma~\ref{ca:lem:kinetic-energy}, and we obtain
  \begin{align*}
    \gamma\eps\int_{\R^{2d}}|\nabla_ph_\eps|^2\dd\mu_\eps
     & =\int h_\eps\dd(\mu_{A,\eps}-\mu_{B,\eps})                           \\
     & =\int_{\partial A}1\dd\mu_{A,\eps}-\int_{\partial B}0\dd\mu_{B,\eps}
    =\mu_{A,\eps}(\partial A)=\capa_\eps(A,B)\,.
  \end{align*}
  As $\nabla_ph_\eps=0$ on $A^\circ\cup B^\circ$ and the boundaries of the ellipsoids are $\mu_\eps$-null, this proves both equalities in \eqref{ca:eq:kinetic-main-energy}. The local H\"older regularity is part of~Lemma~\ref{ca:lem:kinetic-continuity}.

  It remains to show that the capacity is positive. Suppose that it is zero. Then the identity just proved implies $\nabla_ph_\eps=0$ almost everywhere, since $\rho_\eps>0$. Choose $R>0$ such that $A\cup B\subset\{|p|<R\}$. By~Lemma~\ref{ca:lem:kinetic-continuity}, $\Lop_\eps{}h_\eps=0$ in distributions on $\R^d_q\times\{|p|>R\}$, and~Lemma~\ref{ca:lem:position-constant}, with $V=\{|p|>R\}$, shows that $h_\eps$ is almost everywhere equal to a constant. By continuity, $h_\eps$ equals that constant everywhere, which contradicts $h_\eps|_A=1$ and $h_\eps|_B=0$.
\end{proof}

\begin{remark}\label{ca:rem:tilt}
  As mentioned after~\eqref{eq:terminals}, the positive tilt is there to make every boundary point of $A$ and $B$ regular. For smooth $U$ under the standing assumptions of~\cite[Section~2.1]{RR}, including its exit-time condition~(2.5), this can be read off from the classification of regular boundary points by Ramil and Rousset~\cite[Theorem~2.6]{RR}. Near each boundary point of $D=D_i$, we apply it to a domain which satisfies these assumptions and agrees with the complement of $D$ near that point. Regularity of the point then transfers to the complement of $D$, since regularity of a point depends only on the domain near it, as in the proof of~\cite[Theorem~2.6]{RR}. The characteristic points of $\partial D$ are those where $p=-\theta_i(q-q_i)$ and $|q-q_i|=r_i$. There the defining function $\Theta(q,p)=|q-q_i|^2+|p+\theta_i(q-q_i)|^2-r_i^2$ of the proof of~Lemma~\ref{ca:lem:kinetic-regularity} has momentum Hessian $2\Id$ and $p\cdot\nabla_q\Theta=-2\theta_ir_i^2$. For $\theta_i>0$ the momentum therefore points into $D$, i.e., these points have exiting velocities for the complement of $D$. This makes them regular in every dimension. Without tilt, the complement $\{|q-q_i|^2+|p|^2>r_i^2\}$ is a superlevel set of a separable Hamiltonian. Its characteristic points are then grazing, and they are regular for $d\leq2$ but irregular for $d\geq3$~\cite[Section~2.1.3 and the discussion after Theorem~2.6]{RR}. The reflected sets $\mathcal RA,\mathcal RB$, which carry the adjoint problem, have the opposite tilt. Their characteristic points have entering velocities. Such points are irregular, which is why the boundary regularity result above concerns only $h_\eps$. In all cases, the characteristic points form a polar set~\cite[Theorem~2.7]{RR}.

  The volume-fraction condition in Step~3 of the proof of~Lemma~\ref{ca:lem:kinetic-regularity} is a kinetic counterpart of the measure-density and exterior cone criteria of~\cite[Corollary~1.3]{KLT} for constant-coefficient Kolmogorov operators. For smooth coefficients, regular boundary points are classified in~\cite[Proposition~2.8]{LRR} for cylindrical domains. The classification in~\cite[Theorem~2.6]{RR} covers $C^{3,1}$ domains, including their characteristic points.

  Ramil~\cite[Theorem~3.13 and Remark~3.14]{Ramil} considers smooth $U$ satisfying the growth condition of~\cite[Assumption~2.1]{Ramil}, and bounded connected $C^{3,1}$ sets $A,B$ whose complement satisfies the path-connectedness condition of~\cite[Assumption~3.3]{Ramil}. In this setting, the Dirichlet energy of the equilibrium potential can fall below the capacity only through certain characteristic boundary points. These are the points with entering velocities for the complement of $A\cup B$ where, in addition, the momentum Hessian of the distance function vanishes. At the characteristic points of an ellipsoid of any tilt this Hessian does not vanish. Under these assumptions the energy therefore equals the capacity, consistently with~Theorem~\ref{ca:thm:energy}.
\end{remark}

\subsection{An exact error identity}

The equation for $h_\eps$ also computes the Dirichlet energy of $h_\eps-u$ for a smooth trial function $u$. In the resulting bound the error is measured by $\int|\Lop_\eps u|\dd\mu_\eps$.

\begin{corollary}\label{ca:cor:kinetic-error}
  Under the hypotheses of Theorem~\ref{ca:thm:energy}, let $u\in C_c^\infty(\R^{2d})$ equal one near $A$ and zero near $B$. Then
  \begin{equation}\label{ca:eq:kinetic-error-identity}
    \mathcal E_\eps(h_\eps-u)=\int(h_\eps-u)\Lop_\eps{}u\dd\mu_\eps\,.
  \end{equation}
  In particular, if $0\leq u\leq1$, then
  \begin{equation}\label{ca:eq:kinetic-error-bound}
    \mathcal E_\eps(h_\eps-u)\leq\int|\Lop_\eps{}u|\dd\mu_\eps\,.
  \end{equation}
\end{corollary}
\begin{proof}
  Put $r=h_\eps-u$, which is bounded and continuous by Theorem~\ref{ca:thm:energy}. Subtracting the distributional equation for $u$ from that for $h_\eps$, we get
  \begin{equation*}
    -\rho_\eps\Lop_\eps{}r
    =\mu_{A,\eps}-\mu_{B,\eps}+\rho_\eps\Lop_\eps{}u\dd x
    =:\sigma\,.
  \end{equation*}
  As $u\in C_c^\infty(\R^{2d})$ and the coefficients of $\rho_\eps\Lop_\eps$ are locally bounded, the last summand has a bounded density on its compact support. Hence
  \begin{equation*}
    |\sigma|(\R^{2d})
    \leq\mu_{A,\eps}(\partial A)+\mu_{B,\eps}(\partial B)
    +\int|\Lop_\eps{}u|\dd\mu_\eps<\infty\,,
  \end{equation*}
  and $\sigma$ is supported in $\partial A\cup\partial B\cup\supp u$. We may therefore apply Lemma~\ref{ca:lem:kinetic-energy} to $r$ and $\sigma$, and we obtain
  \begin{align*}
    \mathcal E_\eps(r)
     & =\int r\dd\sigma                            \\
     & =\int_{\partial A}(h_\eps-u)\dd\mu_{A,\eps}
    -\int_{\partial B}(h_\eps-u)\dd\mu_{B,\eps}
    +\int(h_\eps-u)\Lop_\eps{}u\dd\mu_\eps\,.
  \end{align*}
  Both $h_\eps$ and $u$ equal one on $\partial A$ and zero on $\partial B$. Hence the first two integrals vanish, which proves \eqref{ca:eq:kinetic-error-identity}. If $0\leq u\leq1$, then $|h_\eps-u|\leq1$, since also $0\leq h_\eps\leq1$, and thus
  \begin{equation*}
    \mathcal E_\eps(h_\eps-u)
    \leq\int|h_\eps-u|\,|\Lop_\eps{}u|\dd\mu_\eps
    \leq\int|\Lop_\eps{}u|\dd\mu_\eps\,,
  \end{equation*}
  which is \eqref{ca:eq:kinetic-error-bound}.
\end{proof}

For a compactly supported smooth trial function $0\leq u\leq1$, integration by parts gives
\begin{equation}\label{ca:eq:kinetic-residual-obstruction}
  \mathcal E_\eps(u)=\int u(-\Lop_\eps{}u)\dd\mu_\eps\leq\int|\Lop_\eps{}u|\dd\mu_\eps\,.
\end{equation}
For a family with $\mathcal E_\eps(u)\eqsim c_\eps$ we therefore have $\int|\Lop_\eps u|\dd\mu_\eps\geq[1+o(1)]c_\eps$. On the other hand, a function of $q$ alone may take different values on $A$ and $B$ and still have $\mathcal E_\eps(u)=0$. Thus, although~\eqref{ca:eq:kinetic-main-energy} identifies the energy of $h_\eps$ with $c_\eps$, minimizing $\mathcal E_\eps$ over trial functions need not give $c_\eps$.

\subsection{Proof of the Cauchy-problem proposition}\label{app:cauchy}

\begin{proof}[Proof of~Proposition~\ref{prop:pde-input}]
  Existence, uniqueness, the energy identity and comparison for equal absorptions, including the contraction of positive parts, are contained in Lemma~\ref{ca:lem:pde-kinetic-evolution}. By uniqueness, the solutions on $[0,T]$ are restrictions of one another, and hence they define one solution on $[0,\infty)$ that is bounded on every finite time strip. The identity~\eqref{eq:cauchy-energy} for $0\leq t_1<t_2$ is~\eqref{ca:eq:kinetic-cauchy-energy} at $t_2$ when $t_1=0$, and otherwise it follows by subtracting~\eqref{ca:eq:kinetic-cauchy-energy} at the two times.

  Suppose next that $g$ does not depend on time, and let $s>0$. The function $u(\cdot+s)$ is then bounded on finite strips, continuous in $L^2(\mu_\eps)$, and has the same gradient integrability. Let $\theta_n$ approximate the indicator of $[s,\infty)$. Testing~\eqref{ca:eq:kinetic-cauchy-weak} with $\theta_n(t)\phi(t-s,x)$ and using strong continuity at $t=s$, we see that $u(\cdot+s)$ is a weak solution with datum $u(s)$. By uniqueness, it is the solution with this datum, finishing with the proof of Proposition~\ref{prop:pde-input}(i).

  It remains to compare solutions with ordered absorptions $\kappa_1\geq\kappa_2$ and nonnegative data and source. By comparison with zero, $u_2\geq0$. Thus $(\partial_t-\Lop_\eps+\kappa_1)u_2=g+(\kappa_1-\kappa_2)u_2\geq g$, i.e., $u_2$ is a supersolution of the problem with absorption $\kappa_1$. The comparison of subsolutions and supersolutions in Lemma~\ref{ca:lem:pde-kinetic-evolution} now yields $u_1\leq u_2$, proving the rest of Proposition~\ref{prop:pde-input}(ii).

  Let $w$ be bounded, with $\nabla_pw\in L^2(\mu_\eps)$ and $-\Lop_\eps w+\kappa w=g_0$ in distributions. Then, by the stationary case of~Lemma~\ref{ca:lem:pde-kinetic-evolution} with $r=g_0-\kappa w$, the function $u(t)=w$ is the solution with datum $w$ and source $g_0$. For the time integral we test~\eqref{ca:eq:kinetic-cauchy-weak} with $\theta(t)\phi(x)$, where $\phi\in C_c^\infty(\R^{2d})$ and $\theta$ is a smooth approximation of the indicator of $[t_1,t_2]$. Strong continuity in $L^2(\mu_\eps)$ identifies the endpoint terms. We obtain the equation in~\eqref{eq:cauchy-time-integral} in the weighted formulation, and hence, by~Lemma~\ref{ca:lem:weighted-tests}, in ordinary distributions. As $\nabla_pW=\int_{t_1}^{t_2}\nabla_pu(t)\dd t$ against compactly supported tests, the gradient bound follows from Cauchy--Schwarz in time and we have proven Proposition~\ref{prop:pde-input}(iii). The same arguments apply to $\Lop_\eps^*$.

  The duality identity and the stationary pairing of Proposition~\ref{prop:pde-input}(iv) are the two parts of Lemma~\ref{ca:lem:duality}.

  Since $A,B$ are disjoint closures of bounded Lipschitz domains, the construction of the equilibrium potentials in~Lemmas~\ref{ca:lem:kinetic-soft} and \ref{ca:lem:kinetic-weak-capacity} applies. From Lemma~\ref{ca:lem:kinetic-soft} we have the bounds $0\leq h_{k,\eps}^*\leq1$, the global Dirichlet energy and the stationary equation in~\eqref{eq:finite-penalty-equation}. With $u_{k,\eps}^*$ from~\eqref{eq:adjoint-penalty-evolution}, and using the continuous representative of $u_{k,\eps}^*(t)$ for $t>0$, the same lemma shows that $\lim_{t\to\infty}u_{k,\eps}^*(t,x)$ exists at every $x$. This limit is the representative of $h_{k,\eps}^*$ selected by the time evolution, and it is locally H\"older continuous on $\R^{2d}$, including across $\partial A$ and $\partial B$. The pointwise and strong $L^2(\mu_\eps)$ convergence as $k\to\infty$ is part of Lemma~\ref{ca:lem:kinetic-weak-capacity}. With that we finish the proof of Proposition~\ref{prop:pde-input}(v).
\end{proof}

\end{document}